\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={In Every Dimension, Hadwiger's (1957) Illumination Conjecture Holds Within Banach-Mazur Distance 3/2 of the Cube},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\bd}{\partial}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\supp}{h}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dBM}{d_{\mathrm{BM}}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}

\title[Hadwiger's conjecture near the cube]{In Every Dimension, Hadwiger's (1957) Illumination Conjecture Holds Within Banach--Mazur Distance~3/2~of~the~Cube}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25807623}{December 30, 2026, 20:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JBLTL.KBJPF}{mathpreprints.org/JBLTL.KBJPF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture says that the boundary of every convex body in $\mathbb{R}^n$ can be illuminated by at most $2^n$ directions, and that only parallelotopes need all $2^n$. We prove it, in every dimension, for all convex bodies whose Banach--Mazur distance from the cube is at most $3/2$. No symmetry or smoothness is needed. Livshyts and Tikhomirov proved this in a neighborhood of the cube that depends on the dimension. The conjecture also holds if the body lies in $Q=[-1,1]^n$ and contains the $2n$ cubes of half the size centered at the points $\pm0.29e_j$. Such bodies can have distances from the cube that tend to $2$. We then study how many directions can be saved. If a body contains $Q/\sqrt2$, lies in $Q$, and needs $2^n-k$ directions, where $n$ is large and $k\le2^{0.605n}$, then it has a unique enclosing parallelotope of least volume, and at least $k$ and at most $8k$ of the vertices of this parallelotope lie outside the body. For large $n$ the inner cube can be replaced by a truncated cube: the conjecture holds for every body that lies in $Q$ and contains the points of $Q$ with $\sum_i|x_i|\le n/4$, or a slightly smaller copy of this set. Finally, we treat bodies that only touch a cube in prescribed places. If a body lies in $B\times[0,1]^m$, projects onto an arbitrary convex body $B$, and its fibers over the extreme points of $B$ meet all $j$-dimensional faces of the cube, then $2^m$ times as many directions as for $B$ are enough for $m\ge3j$, and for large $j$ already for $m\ge2.6j$. For bodies in a cube that meet all open edges but contain no vertex, the largest illumination number is $5$ in dimension $3$ and $72$ in dimension $7$. The conjecture remains open in general.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JBLTL.KBJPF}{mathpreprints.org/JBLTL.KBJPF} and \href{https://github.com/david44hello/paper_hadwiger_illumination_near_cube/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 20:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25807623}{doi:10.5281/zenodo.25807623} (latest \href{https://doi.org/10.5281/zenodo.25807622}{25807622}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_near_cube/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_near_cube/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:main-intro}

A \emph{convex body} is a compact convex set in $\R^n$ with nonempty interior. A direction
$v\in\R^n\setminus\{0\}$ \emph{illuminates} a boundary point $x$ of a convex body $K$ if
$x+tv\in\intr K$ for some $t>0$. The \emph{illumination number} $I(K)$ is the least number of
directions that together illuminate every point of $\bd K$. By a theorem of
Boltyanski~\cite{Bol} it is also the least number of smaller positive homothetic copies of $K$
that cover $K$. Hadwiger's illumination conjecture~\cite{Had} says that $I(K)\le 2^n$ for every
convex body $K\subset\R^n$, with equality exactly for the parallelotopes, that is, for the
invertible affine images of the cube
\[
  Q=Q_n=[-1,1]^n .
\]
Levi~\cite{Lev} proved the conjecture in the plane. In dimension three, Aiger, Har-Peled and
\v{Z}u\v{z}i\'c~\cite{AHZ} recently proved the bound $I(K)\le 8$. The full conjecture, with its
equality case, is open in every dimension $n\ge3$.

The cube is the extreme case of the conjecture, so it is natural to look at the bodies near it.
Livshyts and Tikhomirov~\cite[Theorem~1]{LT} proved that for each $n\ge3$ every convex body that
is close enough to the cube and is not a parallelotope satisfies $I(K)\le 2^n-1$. How close it has
to be depends on $n$. In this paper we ask how much of a cube a convex body must contain, or
touch, so that the conjecture holds for it. Table~\ref{tab:results} shows the answers. The first
one is a neighborhood of the cube whose size is the same in every dimension.

\begin{table}[t]
\centering\small
\caption{How much of a cube is enough. In each row an affine image of $K$ lies in the outer cube, or
in the product of a base $B$ and a cube. Here $B_1=\{x:\|x\|_1\le1\}$, and
$C(\alpha)=\{x\in[-1,1]^m:\sum_i|x_i|\le\alpha m\}$.}\label{tab:results}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.41\textwidth}p{0.34\textwidth}p{0.17\textwidth}@{}}
\toprule
What $K$ contains or touches & What follows & Where\\
\midrule
a cube of scale $1-\varepsilon(n)$, $n=\dim K\ge3$ & $I(K)\le2^{\dim K}$, equality only for parallelotopes
  & Livshyts and Tikhomirov~\cite{LT}\\
a translated cube of scale $2/3$, every $n$ & the same & Theorem~\ref{r-thm:translated}\\
$\tfrac12Q+0.29\,B_1$, every $n$ & the same & Theorem~\ref{r-thm:half}\\
$B\times(1-\delta)C(\alpha)$ with a parallelotope $B$, for fixed $1/4\le\alpha<1$, a small $\delta=\delta(\alpha)>0$, and large $m$ & the same
  & Theorem~\ref{t-thm:robust}\\
every $k$-face of $[0,1]^m$, over each extreme point of any base $B$, $m\ge3k$
  & $I(K)\le2^mI(B)$ & Theorem~\ref{f-thm:3k}\\
the same, large $k$, $m\ge\frac{13}5k$ & $I(K)\le2^mI(B)$ & Theorem~\ref{f-thm:below3k}\\
every open edge of $[0,1]^D$, $D\ge3$, over each vertex of a parallelotope $B$
  & $I(K)\le2^{\dim K}-|A|$ for the sets $A$ of missing vertices that satisfy the hypotheses of the theorem
  & Theorem~\ref{e-thm:open-lift}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A neighborhood of the cube that does not depend on the dimension}
We measure the distance from the cube by the multiplicative Banach--Mazur distance
\[
 \dBM(K,Q)=\inf\{d\ge1:\ z+d^{-1}Q\subseteq G(K)\subseteq Q\},
\]
where $G$ runs over the invertible affine maps and $z\in\R^n$ is arbitrary. So the inner cube may
be translated freely inside the outer one.

\begin{theorem}[Translated cubes]\label{r-thm:translated}
Let $n\ge1$ and let $K\subset\R^n$ be a convex body. If $z+\frac23 Q\subseteq K\subseteq Q$ for
some $z\in\R^n$, then $I(K)\le2^n$, with equality if and only if $K$ is a parallelotope.
Equivalently, this conclusion holds for every convex body $K$ with $\dBM(K,Q)\le3/2$.
\end{theorem}

The body need not be symmetric or smooth. For the equivalence, note that illumination is affine
invariant, since the linear part of the map transports the directions, and that the infimum in the
distance is attained. Indeed, in a minimizing sequence let $G_j^{-1}(y)=A_jy+c_j$. The columns of
$A_j$ are bounded by considering differences of opposite points of $z_j+d_j^{-1}Q$ mapped into
$K$. Since $z_j\in Q$ and $A_j z_j+c_j\in K$, the translations are bounded too. Finally, the outer
inclusion gives $|\det A_j|\ge2^{-n}\vol(K)$. A convergent subsequence of these data gives an
invertible limit with both inclusions, by compactness and continuity of inversion.

Taking $z=0$ gives the following special case.
\begin{corollary}[Concentric cubes]\label{r-thm:centered}
If $\frac23 Q\subseteq K\subseteq Q$, then $I(K)\le2^n$, with equality if and only if $K$ is a
parallelotope.
\end{corollary}

A second sufficient condition replaces the inner cube by the convex hull of $2n$ cubes of half the
size, centered at the points $\pm0.29\,e_j$, where $e_1,\dots,e_n$ is the standard basis. With
$B_1=\{x\in\R^n:\|x\|_1\le1\}$ this convex hull is $\frac12Q+0.29\,B_1$.

\begin{theorem}[Half-size cubes]\label{r-thm:half}
Let $n\ge1$. If $\tfrac12 Q+0.29\, B_1\subseteq K\subseteq Q$, then $I(K)\le2^n$, with equality if
and only if $K$ is a parallelotope.
\end{theorem}

For $n\ge2$ neither of the two inner regions contains the other. In the all-ones direction the support
function of $\tfrac12 Q+0.29\,B_1$ is $n/2+0.29$, which is less than the value $2n/3$ for $\frac23 Q$. In a
coordinate direction it is $0.79$, which is more than $2/3$. Proposition~\ref{r-prop:asymptotic} and the
examples after it show that, even after the best choice of affine coordinates,
Theorem~\ref{r-thm:half} covers bodies whose distance from the cube tends to $2$ as $n\to\infty$, with
and without central symmetry. We do not know whether the conjecture holds
for all bodies at distance at most $2$.

\subsection{Further results}
\paragraph{Small deficits (Part~\ref{part:deficit}).} We call $k=2^n-I(K)$ the \emph{deficit} of $K$.
Suppose that $\frac1{\sqrt2}Q\subseteq K\subseteq Q$, that $n$ is large, and that
$k\le2^{0.605n}$. Then $K$ has a unique enclosing parallelotope of least volume, and the number $h$
of its vertices outside $K$ satisfies $k\le h\le8k$ (Theorem~\ref{s-thm:frame}). For
$0\le k\le n-2$ the largest possible $h$ is exactly $2k$, and at $k=n-1$ it jumps to $2n$
(Theorem~\ref{s-thm:sharp-transition}). For large $n$ we also determine, up to absolute factors, the
smallest deficit of a centrally symmetric body at a given distance $d\in(1,\sqrt2]$ from the cube,
uniformly in $d$ (Theorems~\ref{s-thm:caps} and~\ref{s-thm:cap-formula}).

\paragraph{Truncated cubes (Part~\ref{part:truncated}).} In high dimensions the inner cube can be
replaced by the truncated cube $C(\alpha)$ of Table~\ref{tab:results}, which contains no concentric cube
of a scale larger than $\alpha$. We determine the exponential growth rate of the least number of
directions that illuminate all bodies between $C(\alpha)$ and $Q_m$ at once. This rate equals $2$ if and
only if $\alpha\ge\alpha^*$, for an explicit constant $\alpha^*\in(0.20,0.25)$
(Theorem~\ref{t-thm:rate}). For each $\alpha>\alpha^*$ and all
large $m$ we prove the conjecture, with its equality case, for all bodies between
$B\times(1-\delta)C(\alpha)$ and $B\times Q_m$, where $B$ is a parallelotope of any dimension and
$\delta>0$ depends only on $\alpha$ (Theorem~\ref{t-thm:robust}).

\paragraph{Contacts with faces and edges (Parts~\ref{part:faces} and~\ref{part:edges}).} Here the
body need not contain a large set. It only touches the cube in prescribed places. From here on $k$ is
the dimension of a face and no longer the deficit. If
$K\subseteq B\times[0,1]^m$ projects onto an arbitrary convex body $B$, and the fiber over each
extreme point of $B$ meets every $k$-dimensional face of $[0,1]^m$, then $I(K)\le2^mI(B)$ for all
$m\ge3k$, and also for $m\ge\frac{13}5k$ if $k$ is large (Theorems~\ref{f-thm:3k}
and~\ref{f-thm:below3k}). For bodies in $[0,1]^D$, $D\ge3$, that meet every open edge, a simple lower bound
for $I(K)$ is $2^D$ minus the largest number of missing vertices of the cube no two of which are joined by an
edge. Among the bodies for which this largest number and the number of all missing vertices are given, we
bound the maximal excess of $I(K)$ over the lower bound from both sides, by packings and coverings of the
binary cube by balls of radius one. Together with a separate argument for small independent sets, these
bounds determine the maximal excess asymptotically as $D\to\infty$, uniformly in the two prescribed
numbers. The two bounds agree whenever $D$ is a power of two. Separately, if the body contains no vertex of the cube, then
the largest value of $I(K)$ is $5$ in dimension $3$ and $72$ in dimension $7$
(Theorems~\ref{e-thm:coding} and~\ref{e-thm:perfect}).

\subsection{Relation to earlier work}
Our starting point is the idea of Livshyts and Tikhomirov~\cite[pp.~6--7]{LT} to replace two
neighboring sign directions by a single one and to change nearby directions. Their theorem gives a
strict inequality in a neighborhood that depends on $n$. We study what follows when every such
replacement \emph{fails}, and this leads to bounds without a dependence on $n$.

Davis~\cite{Dav} proved the conjecture, with its equality case, for every convex body that a
projection along a line maps onto a parallelotope, using work of Pullagurla~\cite{Pul} and
Schejter~\cite{Sch}. In~\cite{GoelAF} we extended this to further images, among them all polytopes with
the face lattice of a cube. If a fiber meets every edge of $[0,1]^m$, then deleting one
coordinate maps it onto $[0,1]^{m-1}$. So for $k=1$ and a parallelotope $B$ the bound
$I(K)\le2^{\dim K}$ in Part~\ref{part:faces}, and the fact that equality holds only if $K$ is a
parallelotope, are due to Davis. Our further results there include the estimate for arbitrary bases, the stated
regimes for $k\ge2$, and quantitative savings. Part~\ref{part:edges} uses two
limits of Kabatiansky and Panchenko~\cite{KP} on binary codes, for which we include a proof.

\subsection{Organization and conventions}
Section~\ref{sec:idea} explains the main ideas. Part~\ref{part:near} proves
Theorems~\ref{r-thm:translated} and~\ref{r-thm:half}. The other parts can be read independently of
each other, except that the last step of Theorem~\ref{t-thm:robust} uses
Corollary~\ref{r-thm:centered} and that Section~\ref{r-sec:cross} uses Section~\ref{r-sec:half}.
Parts~\ref{part:deficit} to~\ref{part:edges} begin with their main statements and fix their own
notation, so a letter such as $k$, $\alpha$ or $T$ can have different meanings in different parts. In
Parts~\ref{part:faces} and~\ref{part:edges} the cubes are $[0,1]^m$ and $[0,1]^D$. Finite decimals in
inequalities denote exact rational numbers. We write $\|x\|_1$ and $\|x\|_\infty$ for the sum norm and the
maximum norm, and $\dist_\infty$ for the distance in the maximum norm.

We write $h_K(u)=\max_{x\in K}u\cdot x$ for the support function. A \emph{support} of $K$ at
$x\in\bd K$ is a nonzero $u$ with $u\cdot x=h_K(u)$. A direction $v$ illuminates $x$ if and only if
$u\cdot v<0$ for every support $u$ at $x$. This follows by separating the positive ray from the
open interior when entry fails. Illumination is an open condition in both the point and the
direction. For a vertex $w\in\{-1,1\}^n$ of $Q$ we call $-w$ the \emph{inward sign} at $w$. A direction that
illuminates $w$ in $Q$ has the same signs as $-w$ in all coordinates. So the cube needs $2^n$ directions,
and the $2^n$ inward signs suffice on its whole boundary. This proves $I(K)=2^n$ for every parallelotope.
In dimension one every convex body is an interval, with $I(K)=2$.

\section{Idea of the proofs}\label{sec:idea}

\paragraph{Learning from failure.} Let $K$ lie in the cube $Q$ and contain a large part of it, as in
Theorem~\ref{r-thm:translated}. We start with one direction for each vertex $w\in\{-1,1\}^n$ of $Q$. It has
the signs of $-w$, and the magnitudes of its entries are adapted to the translated inner cube. These $2^n$
directions illuminate $K$. To save one of them we choose an edge of the cube, leave one direction free in
place of the two directions at its ends, and change the directions at the neighboring vertices. If
$I(K)=2^n$, then this must fail for every edge, every choice of the magnitudes, and every free direction.
So each time some boundary point is missed, and the missed points tell us what $K$ looks like.

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item For a first choice of the magnitudes we consider limits of missed points, as a small parameter
tends to zero. They lie near one chosen end $w$ of the edge. Comparing the supports at two such limits
shows that the limit does not depend on the edge. So each vertex $w$ of the cube gets one point
$p_w\in\bd K$, and its distance from $w$ in the maximum norm is bounded independently of $n$.
\item For a second choice of the magnitudes no single direction illuminates all limits of missed points.
Hence some positive combination of their supports is zero. Splitting this combination gives, for each
coordinate, a linear form whose extreme values on $K$ are nearly attained at the points $p_w$.
\item These $n$ linear forms are new coordinates. In them $K$ lies in the cube $Q$ again and contains a
concentric cube that is strictly larger than the inner cube we started with. If we start with the
largest possible inner cube, this is a contradiction, unless $K$ is a parallelotope.
\end{enumerate}
For Theorem~\ref{r-thm:half} the first step is enough. There the points $p_w$ are so close to the vertices
that $K$ contains the concentric cube of scale $0.667>2/3$, and Corollary~\ref{r-thm:centered} applies.
All estimates compare the maximum norm of a displacement with the sum norm of a support, and so they
do not get worse as $n$ grows.

\paragraph{Small deficits.} If the deficit $k$ is positive but small, we take a maximal family of disjoint
groups of vertices on which such a replacement succeeds. It has at most $k$ members. We discard all vertices
within Hamming distance five of the ends of the corresponding edges. At the remaining vertices the
replacement fails, and we can argue as above. A fixed point argument gives full width on each
retained pair. Thus $p_w$ is a vertex of the resulting parallelotope whenever $w$ and all its neighbors are
retained. So almost all of these points are vertices of one
parallelotope.

\paragraph{Truncated cubes.} For the bodies of Part~\ref{part:truncated} signs alone are not enough. We
combine them with directions drawn at random from one fixed distribution. To estimate the chance that such
a direction illuminates a given point, we tilt the distribution exponentially towards that point. As
$\alpha$ grows, the exponential rate of the least size of a universal list drops to two at $\alpha^*$.

\paragraph{Contacts.} In Part~\ref{part:faces} we write each point of a
fiber as $tx+(1-t)y$, where $x$ lies in the fiber and at most $k$ coordinates of $y$ differ from $0$
and $1$. We take a step from $y$ to a point $c$ with all coordinates in $(0,1)$. If
$\sum_j\min(c_j,1-c_j)>k$, then $c$ lies in the interior of every convex body in the cube that meets all
$k$-faces. In Part~\ref{part:edges} no direction is needed at the vertices of a set $A$ of missing vertices, if
no two of them are joined by an edge and every other vertex has a neighbor outside $A$. The direction at
that vertex is then usually turned towards such a neighbor, and isolated stars in the graph of the
remaining vertices are treated separately. If all neighbors of a vertex lie in $A$, then our construction has to
remove one of them from $A$. How often this happens is a question about packings and coverings of the binary
cube by balls of radius one, and so about codes.

\part{A neighborhood of the cube}\label{part:near}

\section{Illumination in an optimal translated sandwich}\label{r-sec:translated}

We prove Theorem~\ref{r-thm:translated}. In dimension $n\ge2$ take
$\lambda=\dBM(K,Q)^{-1}\ge2/3$. By attainment, in suitable
affine coordinates we have
\[
 z+\lambda Q\subseteq K\subseteq Q .
\]
If $\lambda=1$ this forces $K=Q$. Suppose $\lambda<1$ and put
$e=1-\lambda$, so $0<e\le1/3$.
Tighten the outer box to the coordinate ranges of $K$, and map each
range increasingly onto $[-1,1]$. The scale factors are at least one,
so the resulting body still contains a translate of $\lambda Q$.
Continue to use $K,z$ for the body and inner center. Now $K$ meets
every facet of $Q$, and $\|z\|_\infty\le e$. We will show that
equality in the illumination bound would produce a new frame
with a concentric inner cube of scale strictly larger than $\lambda$.

We first obtain one boundary point for each sign label. To recenter
the sandwich we shall choose a new linear form for each coordinate.
The main estimates will control its values on these same points.
When the two ends of an edge have very different depths we shall
allow extra movement at the shallower end, then estimate the two
endpoint errors separately.

\subsection{Shifted cells and limits of missed points}

Fix a cube edge in coordinate $i$, with common outside signs $s$
(the signs off $i$). The body, the edge, and the two reductions chosen below are fixed first.
For a sufficiently small $\epsilon>0$, which may depend on them, put
$R=1-\epsilon$ and $\delta=\epsilon^2$. Use the closed cells indexed
by $w\in\{-1,1\}^n$ given in original coordinates by
\[
 w_i(x_i-ez_i)\ge0,\qquad
 w_l\bigl(x_l-(e-2\delta)s_l\bigr)\ge0\quad(l\ne i).
\]
These cells cover $Q$. They may depend on the edge. To work at a
specified sign, reflect it to positive and use $x,z,u$ for the
reflected point, center and support vector. In this reflection put
\[
 b_l=1-z_l,\qquad a_l=b_l-\lambda\in[0,2e],\qquad d_l=1-x_l.
\]
In the cell of this sign we have $d_i\le\lambda+e b_i$. Outside $i$
we have $d_l\le\lambda+2\delta$ when $w_l=s_l$ and
$d_l\le1+e-2\delta$ otherwise. By the inner cube, every nonzero
outward support $u$ at $x$ satisfies
\begin{equation}\label{r-eq:tr-support}
 \sum_{u_l>0}(a_l-d_l)u_l
 \ \ge\ \sum_{u_l<0}(b_l+\lambda-d_l)|u_l|.
\end{equation}
By separation a direction $-m$ illuminates $x$ exactly when
$m\cdot u>0$ for all such supports. Thus it suffices that all $m_l$
lie strictly between the respective factors in
\eqref{r-eq:tr-support}. Multiplying all magnitudes by a common positive
factor is allowed. The ordinary inward magnitudes $\nu(a_l)=a_l+\delta$
work throughout each label's own cell. Indeed the negative costs are
at least $\lambda b_i$ in $i$ and $a_l+2\delta$ outside $i$, since
$2\lambda-1-e\ge0$. Also $\lambda b_i-a_i\ge\lambda^2-2e^2>\delta$.
This proves $I(K)\le2^n$. Suppose henceforth that equality holds.

Choose nonnegative reductions at the two ends of the edge, of sum
$2e$. For the perturbed list multiply both by $1-\epsilon/(2e)$,
giving sum $2e-\epsilon$. Write $A$ for the reduction at the end
under consideration, using the perturbed value until we take limits.
Replace the two endpoint directions by one free direction. At each
neighbor differing from an endpoint in a single outside bit $j$,
use its own inward sign with magnitudes
\[
  \mu(a_j)=a_j/R+\delta\text{ in }j,\qquad b_i-A\text{ in }i,
  \qquad b_l\text{ elsewhere}.
\]
Use the $a,b$ of this neighbor and the reduction for its $i$ sign.
Keep ordinary directions at all other labels. Let $X_\epsilon$ be
the set of boundary points missed before adding the free direction.
It is compact by openness of illumination, nonempty, and cannot be
illuminated by one direction, since that would give $2^n-1$ lights.

Only endpoint cells can contain a miss. Indeed a miss in a
$j$-neighbor cell would have $d_l\le2e+\delta$ for $l$ outside
$i,j$. Otherwise the ordinary flip of $l$ works, since even its
signed inward entry $-\nu(2e-a_l)$ lies strictly between the
factors in \eqref{r-eq:tr-support}. Choose one of the two $j$-neighbors
such that, in original coordinates,
\begin{equation}\label{r-eq:tr-choice}
 \lambda+w_i(x_i-z_i)>R(b_i-A).
\end{equation}
Here $b_i=1-w_i z_i$ in original coordinates. The two left sides
sum to $2\lambda$, and the right sides to $R(2\lambda+\epsilon)<2\lambda$.
Reflect this chosen neighbor to positive, even if across the $i$-cell
boundary. All its magnitudes multiplied by $R$ lie strictly between
the factors. In $i$ use \eqref{r-eq:tr-choice} and
\[
 a_i/(b_i-A)\le 2e/(1+e-A)
 \le\lambda/(\lambda+\epsilon)<R.
\]
In $j$ use $a_j+2\delta>R\mu(a_j)>a_j$. Elsewhere use
$d_l\le\lambda+\delta$ and $\epsilon b_l>\delta$. This single
direction therefore works against all supports, a contradiction.

In the reflection of a missed endpoint cell put $S(u)=\sum_l b_lu_l$.
For each outside bit $j$, failure of the corresponding neighbor with
this $i$ sign supplies a support $u$ with
\begin{equation}\label{r-eq:tr-neighbor}
 S(u)-A u_i\le [b_j+\mu(2e-a_j)]u_j .
\end{equation}
Every positive factor in \eqref{r-eq:tr-support} divided by its weight
$b_l$ (using $b_i-A$ in $i$) is at most $p_A=2e/(1+e-A)$.
The negative ratios exceed $p_A$. Outside $i$ they are at least
$1-2\delta/\lambda>R$, and in $i$ at least
$\lambda(1+e)/(1+e-A)>p_A$. Consequently
$S(u)-A u_i>0$ and $u_j>0$. Retaining the $j$ term and bounding the
others in \eqref{r-eq:tr-support} by $p_A$ times the signed weighted
entries gives
\begin{equation}\label{r-eq:tr-depth}
 d_j\le a_j+p_A\mu(2e-a_j)\le2e+\delta\le\lambda+\delta .
\end{equation}

For each choice of limiting reductions let $X$ be the set of limits
of points of $X_\epsilon$ as $\epsilon\to0$, passing to a subsequence
with fixed endpoint sign. This set is compact by a diagonal argument.
For any fixed free direction there is such a limit still missed by
that direction, by compactness and openness. Thus $X$ cannot be
illuminated by one direction.

At a limiting point, \eqref{r-eq:tr-support} and \eqref{r-eq:tr-neighbor}
hold with the limiting reduction $A$ and $\mu(a)=a$, by passing to
limits of unit supports. For $A<2e$ the ratio comparison remains
strict. In particular $u_j>0$ and $d_j<\lambda$. For the latter,
if $a_j<\lambda$ use \eqref{r-eq:tr-depth} with $p_A<1$. If
$a_j=d_j=\lambda$, the other weighted entries sum to at most zero by
\eqref{r-eq:tr-neighbor}. By \eqref{r-eq:tr-support} and strictness on
negative entries there are then no negative coefficients, hence no
other positive ones either. A pure $j$ support would force $d_j=0$
by facet contact.

\subsection{Fixed representatives}

Designate one end of the edge. Take limiting $A=0$ there and $2e$
at the other end. In the perturbed list use the free direction inward
at the other end with $i$ magnitude $\nu(a_i)/R$ for that end and
outside magnitudes $b_l$. It illuminates every miss there. Indeed
multiply by $R$ and use \eqref{r-eq:tr-support} and \eqref{r-eq:tr-depth},
so that $R b_l$ lies strictly below the negative costs and above the
positive factors outside $i$. A limiting miss remains at the
designated end and has tests \eqref{r-eq:tr-neighbor} off $i$.
Before passage to the limit the free direction points outward in $i$
in this reflection. Its limiting $i$ entry is $2e-a_i$, so
\[
 S(u)\le[b_i+2e-a_i]u_i=(1+e)u_i\le2\lambda u_i.
\]
As for \eqref{r-eq:tr-neighbor} with $A=0$, we have $u_i>0$ and
$d_i<\lambda$. All scales $\phi_l=\lambda-d_l$ are therefore positive.
In every bit $j$ this point has a test $S(u)\le(1+e)u_j$, with a
possibly different witness for each $j$.

For a test $S(u)\le2\lambda u_j+A u_i$ with $u_j>0$, expansion
of \eqref{r-eq:tr-support} gives
\begin{equation}\label{r-eq:tr-allowance}
 \phi_j u_j\ge
 \sum_{l\ne j}|u_l|\phi_l+
 2\sum_{l\ne j,\ u_l>0}d_lu_l-Au_i .
\end{equation}
We take $A=0$ if $j=i$. When $A<2e$ and there is no other
positive coefficient the inequality is strict. Every negative entry
then gives strict slack in the test since the weights are positive,
and in the pure $j$ case facet contact gives $\phi_j=\lambda$.

The designated misses are unique at each label, independently of
the incident edge. Indeed, for two distinct such points in the same
reflection maximize their absolute coordinate displacement divided
by the smaller scale in that bit, calling the maximum $M$.
The smaller coordinate in a maximizing bit $j$ belongs to a point
$p$ with the smaller scale there. Its test \eqref{r-eq:tr-allowance}
with $A=0$ gives nonnegative pairing with the displacement toward
the other point, since each adverse displacement in $l$ costs at
most $M\phi_l(p)$ per unit coefficient. Any positive coefficient
outside $j$ makes the pairing strictly positive, since an adverse
displacement there strictly decreases the scale at the other point.
With no such coefficient \eqref{r-eq:tr-allowance} itself is strict.
This contradiction gives one representative $p_w$.

Every depth of $p_w$ is at most $1/2$. Let $M$ be its largest depth,
and $v=\max(2/(2+\lambda),M/\lambda)<1$. Choose a maximizing bit $j$,
normalize its test to $u_j=1$, and use contact with the face $x_j=1$
in this reflection to get
\[
 d_j\le\sum_{l\ne j,\ u_l>0}(2-d_l)u_l+
       \sum_{l\ne j,\ u_l<0}d_l|u_l|.
\]
Mix the upper bound on $d_j$ in \eqref{r-eq:tr-support} with this
estimate, weighting \eqref{r-eq:tr-support} by $v$. The coefficients
off $j$ are at most $v b_l$ on positive terms and $-v b_l$ on
negative magnitudes, since $2-(2+\lambda)v\le0$ and $d_l\le\lambda v$.
Hence $M\le v(a_j+1+e-b_j)=2ev\le\lambda v$.
If $v=M/\lambda>2/(2+\lambda)$, every positive coefficient off $j$
gives strict improvement. With no such coefficient there is strict
slack in the test if there is a negative entry, and a pure $j$
support is impossible at positive depth. Thus $M<\lambda v$ in
this case, a contradiction. We conclude that
\begin{equation}\label{r-eq:tr-fixed}
 M\le 4e/(2+\lambda)\le 1/2 .
\end{equation}

\subsection{Choosing edges and bounding motion}

Fix $i$. Write $p_s^+,p_s^-$ for the representatives at the two ends
over outside signs $s$, now in original coordinates. Listing $i$ first,
put
\[
 p_s^+-p_s^-=(\ell_s,\Delta_s),\qquad
 D_s=2-\ell_s=d^++d^-,\qquad \|\Delta_s\|_\infty\le1/2,
\]
where $d^+,d^-$ are the two $i$ depths. We use the following limiting
reductions, writing $d$ for the $i$ depth at the end under consideration.
\begin{itemize}
\item For $D_s>e$ call the edge large and take $A=2e d/D_s$.
If one depth is zero take $.003e$ there and $2e-.003e$ at the other
end instead.
\item For $D_s\le e$ put $h_s=e-\max(d^+,d^-)$. If $h_s\le.15e$
call the edge near. Give the deeper end $A=2d-.003e$ and the shallower
end $A=2h_s+.003e\le.101$. The shallower depth is at most $h_s$.
\end{itemize}
All other edges need no trial. Each selected pair of reductions has
sum $2e$, with both entries in $[0,2e)$. On large edges
and at the deeper end of a near edge we have $A<2d$ whenever $d>0$.

Let $X_s$ be the compact set of limiting misses for these reductions.
For $x\in X_s$ use the reflection of its endpoint, with $p$ the
representative there. Write $H=p_i-x_i=d_i(x)-d$.
\begin{lemma}\label{r-lem:tr-motion}
For $H\ge0$ we have
\begin{equation}\label{r-eq:tr-in}
 |x_l-p_l|\le
 \frac{H\phi_l(p)}{\min(\lambda+d,\lambda-d+A)}\quad(l\ne i).
\end{equation}
For $H<0$ we must be at the shallower end of a near edge, and then
\begin{equation}\label{r-eq:tr-out}
 |x_l-p_l|\le\frac{(-H)\phi_l(p)}{\lambda+d-A}\quad(l\ne i).
\end{equation}
\end{lemma}

\begin{proof}
Define on outside bits only
\[
 F=\max_{l\ne i}\frac{(p_l-x_l)_+}{\phi_l(p)},\qquad
 P=\max_{l\ne i}\frac{(x_l-p_l)_+}{\phi_l(p)}.
\]
Here $F<1$ since the outside scales of $x$ are positive.
For $H<0$ put $b=-H>0$. The tests at $p$ imply
$\max(P,b/\phi_i(p))\le F$. Indeed if that maximum were larger,
take a maximizing bit and pair its witness against $x-p$.
Adverse negative coefficients cost at most the maximum times their
allowances in \eqref{r-eq:tr-allowance}, while other positive coefficients
cost at most $F$ times theirs. The strict gain from a positive
coefficient off the maximizing bit or from \eqref{r-eq:tr-allowance}
itself contradicts support.

Thus $F>0$. At a bit $j$ attaining $F$ put $U=1/F-1$. Then
$U(p_j-x_j)=\phi_j(x)$ and at every other outside bit
\[
 U|p_l-x_l|\le(1-F)\phi_l(p)\le\phi_l(x).
\]
Whenever $x_l>p_l$ the last inequality is strict. In
\eqref{r-eq:tr-allowance} at $x$ for the $j$ test, a negative $i$
coefficient is favorable with positive allowance. A positive $i$
coefficient has allowance $\lambda+d_i(x)-A$. Thus
\[
 Ub\ge\lambda+d_i(x)-A,\qquad b\ge F(\lambda+d-A).
\]
Otherwise the pairing with $U(p-x)$ would be strictly positive.
Indeed positive coefficients outside $i,j$ are either favorable,
on zero displacement with positive allowance, or covered strictly,
and \eqref{r-eq:tr-allowance} itself is strict in the absence of other
positive coefficients. Since $b\le F(\lambda-d)$, we need $A\ge2d$.
Also $d>0$, so this is possible only at the shallower end of a near
edge. We obtain \eqref{r-eq:tr-out}.

For $H\ge0$ the same test at $p$ gives
$P\le\max(F,H/(\lambda+d))$ since the $i$ term is adverse only for
a positive coefficient. Suppose $F>H/\min(\lambda+d,\lambda-d+A)$.
Then $P\le F$ and again use $U$ at a maximizing bit for $F$. Now
\[
 UH<\phi_i(p)+A-H=\phi_i(x)+A,
\]
including $H=0$. This covers every negative $i$ coefficient, while
a positive one is favorable with positive allowance. The other outside
comparisons above still hold. Thus $Uu\cdot(p-x)>0$, proving
\eqref{r-eq:tr-in}. No positivity of $\phi_i(x)$ is required here.
\end{proof}

\subsection{A smaller cube with a point of contact on a facet}

\begin{lemma}\label{r-lem:tr-depth}
In the endpoint reflection every $x\in X_s$ satisfies
$d_l(x)\le.52$ for $l\ne i$.
\end{lemma}
\begin{proof}
Suppose the greatest outside depth $M$ exceeds $.52$. Choose
approximating misses with the given endpoint and a fixed maximizing
outside bit $j$, passing to a subsequence. Denote their greatest
outside depths by $M_\epsilon$. Until we return to the limit, use
$x$ and $A$ for the perturbed point and reduction. Put
\[
 v=\max\{.78,(M_\epsilon-.2\epsilon)/\lambda\},\qquad t=vR .
\]
For small $\epsilon$ we have $.78\le v<1$ by \eqref{r-eq:tr-depth}.
In the endpoint reflection choose $y\in K$ with $y_j=1$. By convexity
the interior of $K$ contains the open cube of center
$c=(1-v)y+vz$ and radius $v\lambda$ in maximum norm.

In every coordinate other than $i$ the two $j$-neighbor directions
take $x$ strictly inside this cube at step $t$. In $j$ the new
coordinate is $x_j+t\mu(2e-a_j)$. It is below
$c_j+v\lambda=1-va_j$ since $M_\epsilon>v(2e+R\delta)$.
Indeed if $v=.78$ use $M>.52\ge.78\cdot2e$ and convergence.
Otherwise use $M_\epsilon=v\lambda+.2\epsilon$ and $2e\le\lambda$.
It is above $c_j-v\lambda=1-v(2\lambda+a_j)$ since
$M_\epsilon\le\lambda+\delta$. In each $l$ outside $i,j$ the new
coordinate minus $c_l$ is
\[
 (1-v)(1-y_l)+v\epsilon b_l-d_l(x).
\]
This exceeds $-v\lambda$ even at another maximizing bit since
$d_l(x)\le M_\epsilon\le v\lambda+.2\epsilon$ and $v b_l>.2$.
It is less than $v\lambda$ since $b_l\le2\lambda$ and
$2-v(2+\lambda-\epsilon\cdot2\lambda)<0$ for small $\epsilon$.

For $i$ put $k=b_i-A$ at this end and $k'=b_i'-A'$ at the opposite
end. The directions move by $-tk$ and $+tk'$ respectively.
The two open intervals of initial values of $x_i$ giving entry have
centers $c_i+tk$ and $c_i-tk'$, both of radius $v\lambda$. They
overlap since $R(k+k')=R(2\lambda+\epsilon)<2\lambda$. Their
leftmost endpoint satisfies
\[
 c_i-v\lambda-tk'\le e z_i+1-v-v\lambda+(v-e)e < e z_i\le x_i
\]
by the cell condition. Since both directions fail, we must have
$x_i\ge c_i+v\lambda+tk$. Using $y_i\ge-1$ gives
\[
 d_i(x)\le2-v(2+\lambda-\epsilon b_i-RA).
\]
Returning to the limiting point and reduction yields
\[
 d_i(x)\le2-.78(2+\lambda-A)=.78A-.34+.78e\le.78A-.08 .
\]
This is impossible at the shallower end of a near edge or when $d=0$
on a large edge, since then $A\le.101$. Otherwise $A<2d$ and
$H\ge0$ by Lemma~\ref{r-lem:tr-motion}. Since $d\ge A/2$, we obtain
\[
 \frac{H}{\min(\lambda+d,\lambda-d+A)}
 \le\frac{.78A-.34+.78e-d}{\lambda-d+A}
 \le\frac{.28A-.34+.78e}{\lambda+A/2}
 \le 1.34e-.34 .
\]
Indeed the first fraction on the right decreases in $d$, and after
taking $d=A/2$ it increases in $A$ up to $A=2e$. Thus
\eqref{r-eq:tr-in} gives
\[
 M\le d_j(p)+(1.34e-.34)(\lambda-d_j(p))
 \le .5+(1.34e-.34)(.5-e)<.52 ,
\]
since the last product is increasing up to $e=1/3$. This is a
contradiction.
\end{proof}

\subsection{Balanced supports and a trial row}

Return to original coordinates. At each large or near edge $s$
consider the compact set of Euclidean unit outward supports at points
of $X_s$. Its convex hull contains zero. Otherwise strict separation
would give a common illuminating direction. Absorb the positive weights
of a finite combination giving zero into the supports, writing them
as $(t_j,v_j)$ at points $x_j\in X_s$, with the $i$ coordinate first.
They cannot all have $t_j=0$, since then $v_j\cdot(s-z_{\rm out})>0$
for every $j$ by \eqref{r-eq:tr-support} and Lemma~\ref{r-lem:tr-depth}.
Here $\mathrm{out}$ denotes the coordinates other than $i$.
Rescale together to have
\[
 \sum_j(t_j,v_j)=0,\qquad
 \sum_{t_j>0}t_j=\sum_{t_j<0}|t_j|=1.
\]
Put $T_s=\sum_j\|v_j\|_1$, $L_s=\sum_j h_K((t_j,v_j))$ with $h_K$
the support function. Form $(1,q_s)$ by adding the positive-$t$
supports and half of each zero-$t$ support. The remaining sum is its
negative. Thus $2\|q_s\|_1\le T_s$, and the width of $(1,q_s)$ is at
most $L_s$ by subadditivity. We have
\begin{equation}\label{r-eq:tr-budget}
 L_s\ge\lambda(2+T_s)\quad\text{always},\qquad
 L_s\le\ell_s+.26T_s\quad\text{on large edges}.
\end{equation}
For the lower estimate the translation terms cancel. On a large edge
every $x_j$ lies between the two fixed $i$ coordinates by
Lemma~\ref{r-lem:tr-motion} and the cell condition, since the opposite
representative has magnitude at least $.5$ in $i$.
The outside parts lie within $.26$ of $.74s$ in maximum norm, and
the outside coefficients sum to zero.

Write $D=\max_s D_s$ and $\ell=2-D$. If each representative has
$i$ depth strictly less than $e$, use the unchanged coordinate.
Otherwise $D\ge e$. At $D=e$ some edge has depths $e$ and zero. This
is a near edge with $h_s=0$. At its shallower end $H<0$ is impossible,
so the upper bound in \eqref{r-eq:tr-budget} also applies to this edge.
Thus in all cases requiring a change, some edge with depth sum $D$
obeys both bounds.

Choose an index $*$ with \emph{least} $L_s$ among all large and near
edges and put $L=L_*$, $f=(1,q_*)$. Applying \eqref{r-eq:tr-budget}
at the indicated edge of depth sum $D$ gives $D\le2e$.
With $\xi=(D-e)/e\in[0,1]$ we have
\begin{equation}\label{r-eq:tr-trial}
 \begin{gathered}
 T=\frac{2e-D}{\lambda-.26}=\frac{e(1-\xi)}{\lambda-.26},
 \qquad \ell=2\lambda+(\lambda-.26)T,\\
 L\le\ell+.26T=2\lambda+\lambda T,\qquad
 2\|q_*\|_1\le T_*\le T<.82.
 \end{gathered}
\end{equation}
In particular $A\ge d$ at both ends of every selected edge. This
follows from the proportional choice for large edges and from
$d\le 3e/2$ by \eqref{r-eq:tr-fixed}
for their exceptional choice. For near edges use the explicit reductions
and the shallow depth bound.

On large edges $f$ projects every point of $X_s$ between $f\cdot p_s^-$
and $f\cdot p_s^+$. On near edges this remains true if we extend the
interval by $1.5h_s$ at the shallower end only. Indeed, in the reflection
on its own side, when $H\ge0$ the outside displacement costs at most
$.41H$ by \eqref{r-eq:tr-in} since the denominator is at least $\lambda$.
If $H<0$ we are on a shallow end. By \eqref{r-eq:tr-out} the total excess
is at most
\[
 (-H)\left(1+\frac{.41\lambda}{\lambda-.101}\right)\le1.5h_s.
\]
For the opposite end the $i$ gap is at least $.5-e^2$ by the cell
condition, while the outside cost is at most $.41\cdot.52$.

Put $Y_s=f\cdot(p_s^+-p_s^-)$ for every $s$. For each selected $s$ put
$J_s=\sum_j\|v_j-t_jq_*\|_1$ over its supports and set $E_s=0$ on
large edges, $E_s=1.5h_s$ on near ones. Then
\begin{equation}\label{r-eq:tr-cross}
 L_s\le Y_s+E_s+.26J_s,\qquad
 .75J_s\le L_s+L-2\ell+.25(T_s+T_*).
\end{equation}
For the first estimate decompose each support into $t_j f$ and the
remainder. The signed masses and projection bound give $Y_s+E_s$,
counting the one extended end only once. Apply
Lemma~\ref{r-lem:tr-depth} and the zero sum to the remainders.

For the second estimate add to each support the opposite form $-t_j f$
and bound the sum of their support values from below. Choose outside
signs matching $v_j-t_jq_*$ independently for each $j$, and test on
the fixed pair with those signs. When $t_j\ge0$ use the positive end
for the first form and the negative for the second. When $t_j<0$
reverse the ends. Their $i$ contribution is at least $|t_j|\ell$.
Both outside parts are within $.25$ of $.75$ times the chosen signs in
maximum norm. Hence the outside contribution is at least
\[
 .75\|v_j-t_j q_*\|_1-.25(\|v_j\|_1+|t_j|\,\|q_*\|_1).
\]
Sum and use the two signed masses, the width bound $L$ and
$2\|q_*\|_1\le T_*$.

Let $C=1-e/2$ and $\beta=.26/.75$. By
\eqref{r-eq:tr-budget}--\eqref{r-eq:tr-cross},
\begin{equation}\label{r-eq:tr-surplus}
 \begin{aligned}
 Y_s+E_s-CL
 &\ge (1-\beta)L_s-(\beta+C)L+2\beta\ell-.25\beta(T_s+T_*)\\
 &\ge (1-2\beta-C)L+2\beta\ell-.5\beta(L-2\lambda)/\lambda\\
 &\ge (1-C)(2\lambda+\lambda T)-2\beta(.26+.25)T\\
 &> e(.069+.59\xi).
 \end{aligned}
\end{equation}
Indeed $T_s\le(L_s-2\lambda)/\lambda$ and likewise for $*$. After
substitution the coefficient of $L_s$ is positive, so take $L_s\ge L$.
The combined coefficient of $L$ is negative, so use its upper bound.
For the last step divide the previous expression by $e$ to obtain
\[
 \lambda-\frac{.3536-\lambda(1-\lambda)/2}{\lambda-.26}(1-\xi).
\]
The fraction is below $.597$, since
$.3536-\lambda(1-\lambda)/2-.597(\lambda-.26)$ is convex and negative
at both $2/3$ and $1$. Now use $\lambda\ge2/3$ and $0\le\xi\le1$.

\subsection{Estimating the two endpoint errors separately}

Take $g=f+u e_i$ with $e_i$ the coordinate form and
\[
 u=\begin{cases}
     .58+.066/\xi &\text{if }\xi>0,\\
     4 &\text{if }\xi=0 .
   \end{cases}
\]
Write $W$ for the width of $g$, so $W\le L+2u$. On each large edge
$g$ separates the representatives by more than $CW$ since
\[
 Y_s+u\ell_s-C(L+2u)>e(.069+.59\xi-u\xi)>0 .
\]
Each endpoint is therefore at distance strictly less than $eW/2$
from its own extreme in $g$.

On every other edge, to bound the positive endpoint error it suffices
to show
\begin{equation}\label{r-eq:tr-individual}
 Y_s-CL+u(e-d^+-(e/2)d^-)>0 .
\end{equation}
Indeed the desired error bound is
$g\cdot p_s^+-C h_K(g)+(e/2)h_K(-g)>0$. Use
\[
 h_K(g)\le h_K(f)+u,\qquad h_K(f)\le L+f\cdot p_s^-,
 \qquad h_K(-g)\ge-g\cdot p_s^- .
\]
Substitution gives the left side of
\eqref{r-eq:tr-individual} as a lower bound. Interchange the two depths
for the negative endpoint. In either case the loss subtracted from $e$ in the
coefficient of $u$ is largest when the coefficient one stands at the larger depth,
which is $e-h_s$, and $e/2$ at the smaller one, which is at most $h_s$. So the
coefficient of $u$ is at least $h_s-(e/2)h_s=C h_s\ge (5/6)h_s$.

On near edges \eqref{r-eq:tr-surplus} thus bounds the left side
of \eqref{r-eq:tr-individual}, divided by $e$, from below by
\[
 .069+.59\xi+[(5/6)u-1.5]h_s/e>0 .
\]
This is immediate at $\xi=0$. For $\xi>0$ the expression is positive
at $h_s=0$, and at $h_s=.15e$ it equals
$-.0835+.59\xi+.00825/\xi>0$ by the arithmetic-geometric mean inequality.

On the remaining edges $h_s>.15e$. Here $Y_s\ge2-e-.25T$ by the fixed
depth bound and \eqref{r-eq:tr-trial}. Thus
\[
 \frac{Y_s-CL}{e}
 \ge C(1+\xi)-\frac{.25+.26C}{\lambda-.26}(1-\xi)>-.315+1.98\xi.
\]
Indeed $C=(1+\lambda)/2$ increases in $\lambda$ and the fraction
decreases, with value $70/61$ at $2/3$. Adding $u/8$ to the last bound
makes it positive. For $\xi=0$ this is immediate, and for $\xi>0$ use
$-.2425+1.98\xi+.00825/\xi>0$.
This proves both individual endpoint estimates.

\begin{proof}[Conclusion of the proof of Theorem~\ref{r-thm:translated}]
For each coordinate divide the chosen row by its diagonal before final
normalization. The resulting matrix is invertible by strict row diagonal
dominance. Normalize each output coordinate to range $[-1,1]$.
Every fixed representative is now at maximum-norm distance strictly
less than $e$ from its labeled vertex. Let $e'<e$ be the largest of
these finitely many distances. Testing every linear form at its
matching label shows by separation that the new body contains
$(1-e')Q$. This contradicts the optimality of $\lambda$.
Thus equality is possible only for parallelotopes, which require all
signs in their own cube coordinates. Dimension one is immediate.
\end{proof}

\section{A half cube enlarged by a crosspolytope}\label{r-sec:half}

We prove Theorem~\ref{r-thm:half}. The extra width supplied by $aB_1$
allows us to shorten one or two entries of an inward sign vector.
We first record how this works for general $a$, then use different
shortenings at the two ends of an edge when $a=.29$.

\subsection{Support estimates}

Suppose
\[
 \tfrac12 Q+aB_1\subseteq K\subseteq Q,\qquad 0<a\le\tfrac12 .
\]
Given a sign $w\in\{-1,1\}^n$, multiply each coordinate by its sign
in $w$, using the same letters for points and vectors after reflection.
Write $d_l=1-x_l$, $S(u)=\sum_l u_l$ and $N=\|u\|_\infty$.
We call $w$ nearest to $x$ if all coordinates of the reflected $x$
are nonnegative.

\begin{lemma}\label{r-lem:half-support}
In any reflection, every nonzero outward support $u$ at $x$ satisfies
\begin{equation}\label{r-eq:half-support}
 \sum_{u_l>0}(.5-d_l)u_l
   -\sum_{u_l<0}(1.5-d_l)|u_l|\ge aN .
\end{equation}
An added direction $-m$ illuminates $x$ if for some $R>0$,
\[
 \sum_l \operatorname{dist}\bigl(Rm_l,[.5-d_l,1.5-d_l]\bigr)<a .
\]
In a nearest reflection one also has
\begin{equation}\label{r-eq:half-nearest}
 .5 S(u)\ge aN+\sum_{u_l>0}d_l u_l .
\end{equation}
\end{lemma}

\begin{proof}
The support value of the inner body is $.5\|u\|_1+aN$ in every
reflection. Expanding $u\cdot x$ gives \eqref{r-eq:half-support}.
For each coordinate the minimum product of $u_l$ with an entry
in the indicated interval is the corresponding summand on the left.
Using $Rm_l$ instead can decrease this product by at most $N$ times
its distance from the interval. The stated condition therefore gives
$R m\cdot u>0$ for every support, as required. In a nearest reflection
the negative terms in \eqref{r-eq:half-support} are at most $.5u_l$,
giving \eqref{r-eq:half-nearest}.
\end{proof}

\subsection{An asymmetric list}

By \eqref{r-eq:half-nearest}, the ordinary inward signs $-w$ illuminate
$K$. To prove rigidity set $a=.29$, assume $n\ge2$ and suppose
$I(K)=2^n$. Choose an edge in coordinate $i$ and designate one of its
ends. Use a single direction in place of the two endpoint directions.
It points inward at the other end, with magnitude $.246$ in $i$ and
one elsewhere. At a label differing from an end in just one coordinate
$j\ne i$, called a $j$-neighbor, use that label's own inward sign
with magnitudes $b$ in $i$, $h$ in $j$ and one elsewhere.
The entries $b,h$ and the first multiplier $R$ for testing entry are
\[
 \begin{array}{c|ccc}
  \text{end}& b & h & R\\ \hline
  \text{designated}&1&.29&.7245\\
  \text{other}&.55&.4202&.5
 \end{array}
\]
All labels farther from the edge keep their ordinary signs.
The list has $2^n-1$ directions, so it misses some boundary point $x$.

\begin{lemma}\label{r-lem:half-list}
Every such miss has the designated end as its nearest sign.
In that reflection it satisfies
\[
 d_i\le .333,\qquad d_j\le .355\quad(j\ne i).
\]
For each coordinate $l$ there is a nonzero support $u$ at $x$, which
may depend on $l$, with $S(u)\le 1.29u_l$.
\end{lemma}

\begin{proof}
An ordinary label cannot be nearest. Suppose a $j$-neighbor is nearest.
Reflecting to this label, for each $l\ne i,j$ the ordinary sign obtained
by flipping $l$ fails. Hence $S(u)\le 2u_l$ for some support.
By \eqref{r-eq:half-nearest} we get $u_l>0$ and $d_l\le1-a=.71$.

We can choose one of the two $j$-neighbors so that in its reflection
\[
 .5+x_i>Rb.
\]
Indeed the two left sides sum to one and the two right sides sum to
$.7245+.275<1$. In the chosen reflection $x_i$ may be negative.
The other coordinates and the bounds just proved are unchanged.

If the chosen neighbor is at the designated end, the $i$ entry
$Rb=.7245$ belongs to $[x_i-.5,x_i+.5]$ by the choice and $x_i\le1$.
The entries outside $i,j$ belong to their respective intervals since
$1.5-.71>.7245$. In $j$ the entry $.7245\cdot .29=.210105$ is below
$.5$ and above $.21$, giving distance less than $.29$ to the interval.

If the chosen neighbor is at the other end and $x_i\le .775$, then
$x_i-.5\le .275=Rb<x_i+.5$. Off $i,j$ the entries $.5$ work,
and the $j$ entry $.5\cdot .4202=.2101$ again suffices.
If $x_i>.775$, test the \emph{same direction} at multiplier $.78$.
The entries off $i,j$ still lie between $.5$ and $1.5-.71$.
Those in $i,j$ are below $.5$ and hence below their respective upper
bounds, since $x_i,x_j\ge0$. Their combined distance to the intervals
is at most
\[
 1-.78(.55+.4202)<.29 .
\]
Thus in all cases Lemma~\ref{r-lem:half-support} supplies a direction
illuminating $x$, a contradiction.

Reflect now to a nearest endpoint. For each $j\ne i$ the failure of
its $j$-neighbor gives a support with
\[
 S(u)-(1-b)u_i\le(1+h)u_j .
\]
The left side is at least $(.58-.45)N>0$ by \eqref{r-eq:half-nearest}.
In particular $u_j>0$, and the same estimate gives
\[
 d_j u_j
 \le .5(1+h)u_j-\bigl(.29-.5(1-b)\bigr)N .
\]
Since $N\ge u_j$, this gives $d_j\le .355$ at the designated end and
$d_j\le .6451$ at the other end.

At the other end, test the shared direction with multiplier $.8548$.
Outside $i$ the entries are in the required intervals since
$1.5-.6451=.8549$. In $i$ the product $.8548\cdot .246$ is strictly
between $.21$ and $.5$. Lemma~\ref{r-lem:half-support} rules out this
end. At the designated end the shared direction therefore fails,
so $S(u)\le1.246u_i$ for some support. Equation~\eqref{r-eq:half-nearest}
gives $d_i\le .5\cdot1.246-.29=.333$. The tests for the remaining
coordinates were obtained above with $b=1$ and $h=.29$.
\end{proof}

\subsection{Identifying the points across edges}

Return briefly to general $a$ and put $\phi_l(x)=.5-d_l(x)$.
The next comparison also allows a change in the $i$ entry of a
neighbor direction.

\begin{lemma}\label{r-lem:half-compare}
Suppose a support $u$ at $x$ satisfies $u_j>0$ and
$S(u)\le(1+h)u_j+A u_i$. Then, writing $\phi_l=\phi_l(x)$,
\begin{equation}\label{r-eq:half-allowance}
 \phi_j u_j\ge
 \sum_{l\ne j}|u_l|\phi_l
 +2\sum_{\substack{l\ne j\\u_l>0}}d_l u_l
 +(a-h)u_j-Au_i .
\end{equation}
In any one reflection there is at most one point $x$ with all
$\phi_l(x)>0$ such that for each $j$ some support at $x$ satisfies
$S(u)\le(1+a)u_j$.
\end{lemma}

\begin{proof}
The first assertion follows by expanding
$.5\|u\|_1+\sum_l d_l u_l+aN\le S(u)$ and using $N\ge u_j$.
For the second suppose that $x,y$ are two distinct such points.
Choose a maximizing coordinate $j$ in
\[
 M=\max_l\frac{|x_l-y_l|}{\min\{\phi_l(x),\phi_l(y)\}}
\]
and interchange the points if needed so that $x_j<y_j$.
Then $y_j-x_j=M\phi_j(x)$ and $|y_l-x_l|\le M\phi_l(x)$ for every $l$.
The scales are positive, so the reflection is nearest and the given
test at $x$ in $j$ has $u_j>0$ by \eqref{r-eq:half-nearest}.
Using \eqref{r-eq:half-allowance} with $h=a$ and $A=0$ gives
$u\cdot(y-x)\ge0$.

If no other coefficient is positive, $S(u)\le u_j$ lets us take $h=0$
and gives strict inequality. If some $u_l>0$ for $l\ne j$, then
$u_l(y_l-x_l)>-M\phi_l(x)u_l$. Indeed this is immediate for
$y_l\ge x_l$, and otherwise $\phi_l(y)<\phi_l(x)$.
Thus $u\cdot(y-x)>0$ in either case, contradicting support.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{r-thm:half}]
For $a=.29$ and each sign $w$, designate $w$ on each incident edge
in turn. Lemmas~\ref{r-lem:half-list} and~\ref{r-lem:half-compare} give
the same point $p_w$ every time. The estimate in the edge coordinate
therefore gives $\|p_w-w\|_\infty\le .333$.
Testing each linear form at the point indexed by its maximizing sign
shows that the convex hull of the $p_w$ contains $.667 Q$.
Since $.667>2/3$, Corollary~\ref{r-thm:centered} forces $K$ to be a
parallelotope. Conversely, every parallelotope requires all $2^n$
inward signs in its own cube coordinates. In dimension one the result
holds for every nondegenerate interval.
\end{proof}

\section{How far can the half-size examples lie from the cube?}
\label{r-sec:distance}

The hypothesis $\tfrac12 Q\subseteq K\subseteq Q$ immediately gives
$\dBM(K,Q)\le2$. Even if $K$ has to contain the translated cubes of Theorem~\ref{r-thm:half}, there are examples
approaching this upper limit, including bodies without central symmetry.

\begin{proposition}\label{r-prop:asymptotic}
Suppose
\[
 \conv\bigl(\tfrac12 Q\cup B_1\bigr)
 \subseteq K\subseteq Q\cap(\tfrac12 Q+B_1).
\]
For every integer $1\le r\le n$,
\[
 \dBM(K,Q)^{-1}\le \tfrac12+2^r/n+2/r.
\]
In particular the distance tends to $2$ uniformly for this class
as $n\to\infty$.
\end{proposition}
\begin{proof}
Suppose $z+\mu Q\subseteq MK+c\subseteq Q$ with $\mu>0$ and
$M$ invertible, and put $N=M^{-1}$. By taking half-differences,
\[
 \mu NQ\subseteq(K-K)/2\subseteq Q\cap(\tfrac12Q+B_1).
\]
Also $M(\tfrac12 Q)$ and $MB_1$ are contained in $Q$ by symmetry
of these two subsets of $K$. Thus each row of $M$ has sum norm at
most two and every entry has magnitude at most one. Each row of $N$
has sum norm at most $1/\mu$.

Let $\sigma$ be uniform on the signs. For each $i$ let $J_i$ be a set
of indices of $r$ largest absolute entries in row $i$ of $N$ and put
$L_i=\sum_{j\in J_i}|N_{ij}|$. Then
\[
 \sum_i(\mu|(N\sigma)_i|-\tfrac12)_+\le1.
\]
For each row separately condition on the $r$ signs in $J_i$ matching
the chosen coefficient signs, with a fixed choice at zeros. This event
has probability $2^{-r}$ and the conditional mean of $(N\sigma)_i$
is $L_i$. By convexity and nonnegativity the unconditional expectation
of its summand is at least $2^{-r}(\mu L_i-\tfrac12)_+$.
Thus $\mu\sum_i L_i\le n/2+2^r$.

For $j\notin J_i$ we have $|N_{ij}|\le1/(r\mu)$.
Since $\sum_{i,j}|M_{ji}|\le2n$, the trace gives
\[
 \mu n=\mu\sum_{i,j}N_{ij}M_{ji}
 \le\mu\sum_i L_i+\frac1r\sum_{i,j}|M_{ji}|
 \le n/2+2^r+2n/r .
\]
Take the supremum of $\mu$ and use $r=\lfloor(\log_2 n)/2\rfloor$
for large $n$.
\end{proof}

For instance, take
\[
 K_0=\conv\bigl((\tfrac12 Q+.316 B_1)\cup B_1\bigr),\qquad
 K_1=\conv\bigl(K_0\cup\{e_1+\tfrac14 e_2\}\bigr)
 \quad(n\ge2).
\]
Both bodies satisfy the hypotheses of the proposition and of Theorem~\ref{r-thm:half}, the latter even with
$.316$ in place of $.29$, as in Theorem~\ref{r-thm:cross-stability} below.
The added point belongs to $\tfrac12 Q+B_1$ since its distance from
$\tfrac12Q$ in sum norm is $1/2$. The coordinate ranges force any
center of symmetry to be the origin. The face of $K_1$ at $x_1=-1$
is the single point $-e_1$, whereas the face at $x_1=1$ contains
a nondegenerate segment. Thus $K_1$ is not centrally symmetric.
So the bodies covered by Theorem~\ref{r-thm:half} do not all lie within a distance from the cube that is
less than $2$ and independent of $n$.

\part{Small deficits}\label{part:deficit}

\section{What a small illumination deficit forces}\label{s-sec:open}

In this part $n\ge2$, and we study the deficit $k=2^n-I(K)$ of a convex body $K$ near the cube
$Q=[-1,1]^n$. Our conclusions concern both the geometry at a given deficit and the cost, in
directions saved, of moving a prescribed distance away from the cube. At most $k$ disjoint local
savings are possible. Away from the corresponding patches a first list of directions determines
points of the body independently of the chosen edge. A second list and a fixed point argument put
many of these points on common supporting planes. This produces a parallelotope, and we then count
how many directions can be saved in its coordinates.

\subsection{The neighborhood and the enclosing parallelotope}
Write $\lambda=1/\sqrt{2}$ and define
\[
 b(K)=\sup\{a>0:aQ\subseteq G(K)\subseteq Q\},\qquad
 \dBM(K,Q)^{-1}=\sup\{a>0:z+aQ\subseteq G(K)\subseteq Q\}.
\]
Both suprema allow any invertible affine $G$, and the second also allows any $z\in\R^n$. Thus
$b(K)\le\dBM(K,Q)^{-1}$. Our standing neighborhood is
\begin{equation}\label{s-eq:near}
 \lambda Q\subseteq G(K)\subseteq Q\quad\text{for some invertible affine }G.
\end{equation}
For centrally symmetric bodies this is exactly $\dBM(K,Q)\le\sqrt{2}$. For general bodies we require
the concentric inclusion explicitly.

Put $V(m,r)=\sum_{j=0}^{\min(m,r)}\binom mj$ for nonnegative integers $m,r$. For $m\ge1$ put
\[
 \rho_m=\lceil .15m\rceil-1,\qquad L_m=\frac1m\binom m{\rho_m}.
\]

\begin{theorem}[A common affine map]\label{s-thm:structure}
Assume \eqref{s-eq:near}. Then $k\ge0$. If $2kV(n,5)<L_{n-1}$,
there is an invertible affine map taking $K$ into $Q$ and missing
at most $2kV(n,6)$ of its vertices. In particular $k=0$ if and only
if $K$ is a parallelotope. For all sufficiently large $n$, the condition
holds whenever $k\le2^{.605n}$, and the number of missed vertices in
this conclusion is then at most $2^{.606n}$.
\end{theorem}

Here a vertex of $Q$ is \emph{missed} if it does not lie in the image of $K$.

\begin{theorem}[Intrinsic vertex stability]\label{s-thm:frame}
For all sufficiently large $n$, assume \eqref{s-eq:near} and
$k\le2^{.605n}$. There is a unique minimum-volume parallelotope $P$
containing $K$. Let $h$ be the number of vertices of $P$ outside $K$,
and $\alpha$ the largest size of a subset of these vertices containing
no edge of $P$. Then
\[
 k\le h\le 2\alpha\le8k .
\]
Every invertible affine map carrying $K$ onto itself preserves $P$.
\end{theorem}

For $\log(k+1)=o(n)$ the upper bound improves to $(2+o(1))k$.
For $k\le n-2$ and sufficiently large $n$ it improves to $2k$, which is best possible, and the exact
transition at $k=n-1$ is given in Theorem~\ref{s-thm:sharp-transition}.

The same conclusion holds under the half-size condition of Theorem~\ref{r-thm:half} with $.316$ in place of
$.29$, and there also for larger deficits, with a larger constant.

\begin{theorem}[Vertex stability from half-size cubes]\label{r-thm:cross-stability}
Suppose $\tfrac12 Q+.316 B_1\subseteq K\subseteq Q$, where $B_1=\{x:\|x\|_1\le1\}$.
Put $r=\lceil .20(n-1)\rceil-1$. If
\[
  2kV(n,5)<\frac{1}{n-1}\binom{n-1}{r},
\]
then some invertible affine image of $K$ lies in $Q$ and contains
all but at most $2kV(n,6)$ of its vertices.
For all sufficiently large $n$, if $k\le2^{.72n}$, the parallelotope
of least volume containing $K$ is unique, and its number $h$ of vertices
outside $K$ satisfies
\[
 k\le h\le32k,\qquad h\le8k\quad\text{if }k\le2^{.605n}.
\]
\end{theorem}

Neither of the two hypotheses contains the other. The proof of Theorem~\ref{r-thm:cross-stability}
is in Section~\ref{r-sec:cross}, at the end of this part.

\subsection{The price of distance}
For $0<p\le(1-\lambda)/2$, let $D_n(p)$ be the minimum of $k$
over centrally symmetric bodies with $\dBM(K,Q)=1/(1-2p)$.
We also consider two other minima, each over bodies satisfying
\eqref{s-eq:near}, without any symmetry assumption. In the first
we impose $\dBM(K,Q)\ge1/(1-2p)$, and in the second $b(K)\le1-2p$.
Write
\[
 C(n,p)=\min_{\substack{w_i\ge0\\\sum_i w_i=1}}
  \#\left\{A\subseteq\{1,\ldots,n\}:\ \sum_{i\in A}w_i<p\right\}.
\]
This number counts vertices of the cube in a cap. Indeed, starting at a maximizing sign for a nonzero
linear functional $u$, flipping coordinates in $A$ decreases its value by
$2\sum_{i\in A}|u_i|$. Thus $C(n,p)$ is the least number of vertices of $Q$ in
a cap $u\cdot x>(1-2p)\|u\|_1$.

\begin{theorem}[Deficit and caps]\label{s-thm:caps}
For all sufficiently large $n$, uniformly for $0<p\le(1-\lambda)/2$,
all three classes are nonempty and
\[
 \tfrac18 C(n,p)\le D_n(p)\le 8 C(n,p).
\]
The same bounds hold for each of the other two minima.
\end{theorem}

Put $r=\lceil np\rceil-1$ and $\delta=np-r\in(0,1]$. If $np$ is an integer, then $r=np-1$ and
$\delta=1$. For $r=0$ the cap count is one. For $r\ge1$
Theorem~\ref{s-thm:cap-formula} estimates it up to absolute factors by
\[
 V(n,r)\min\left\{1,\ p+\delta
       \min\left(r,\frac{\ln(e/p)}{\ln(e/\delta)}\right)\right\}.
\]
In particular for fixed $p$ the deficit has order
$n^{-1/2}2^{nH(p)}$ with constants depending on $p$, where
$H(p)=-p\log_2 p-(1-p)\log_2(1-p)$. Equal weights $w_i=1/n$ give $V(n,r)$ vertices. As $p$ varies
with $n$, this can exceed the minimum over all weights by an unbounded factor.

\subsection{Attainment and symmetry}
Both scale suprema above are attained, by the compactness argument after
Theorem~\ref{r-thm:translated}, with $z_j=0$ throughout in the concentric problem. If $K$ is centrally
symmetric, move its center to zero. Averaging a sandwich
$z+aQ\subseteq MK+c\subseteq Q$ with its negative yields
$aQ\subseteq MK\subseteq Q$ by convexity. Thus in this case
$b(K)=\dBM(K,Q)^{-1}$, attained by a linear map in centered coordinates.

\section{From local failures to common supporting planes}\label{s-sec:local}

We prove Theorem~\ref{s-thm:structure}. Illumination is unchanged under
invertible affine maps, since the linear part transports the directions.
Work with $\lambda Q\subseteq K\subseteq Q$ and write
\[
 \epsilon=1-\lambda,\qquad \theta_0=\epsilon/\lambda=2\lambda-1 .
\]

\subsection{Disjoint savings}
Call a sign $w\in\{-1,1\}^n$ nearest to $x$ if $w_l x_l\ge0$ for all
$l$. After reflecting this orthant to the positive one, use the same
letters for the transformed point and supports. Set $d_l=1-x_l$.
Every support satisfies
\begin{equation}\label{s-eq:support}
 \sum_{u_l>0}(\epsilon-d_l)u_l
 \ \ge\ \sum_{u_l<0}(1+\lambda-d_l)|u_l|,
\end{equation}
since $u\cdot x\ge\lambda\|u\|_1$. There is positive mass on the
left in the sense that some $u_l>0$. Every vector with entries $-a_l$,
$\theta_0<a_l\le1$, illuminates $x$. Indeed $\lambda a_l>\epsilon$
and $\lambda a_l\le\lambda\le1+\lambda-d_l$.
In particular using $-w$ at every label suffices, proving $k\ge0$.
Conversely distinct vertices of the cube require different directions
by the strict inward coordinate signs.

The patch of a cube edge consists of the labels at Hamming distance
at most two from the nearer endpoint. Call the patch successful if
the boundary points having a nearest label in it can all be illuminated
using fewer directions than its cardinality. In a maximal disjoint
collection of successful patches the savings add, using the ordinary
signs on all remaining labels. There are at most $k$ patches in the
collection. Every successful patch meets one in the collection.
Consequently each of its endpoints is within distance $1+2+2=5$
of some chosen endpoint. Let $S$ consist of labels farther than five
from all chosen endpoints. Then
\[
 |S^c|\le2kV(n,5),\qquad
 \text{every edge incident with } S \text{ has a failed patch}.
\]
For a fixed coordinate $i$, list it first and put
$R_i=\{s:(+,s),(-,s)\in S\}$. At most $2kV(n,5)$ outside signs are
absent from $R_i$. Assume from now on $2kV(n,5)<L_{n-1}$. Then
\begin{equation}\label{s-eq:norming}
 \forall a\in\R^{n-1}\quad\exists s\in R_i\quad
 a\cdot s\ge .70\|a\|_1 .
\end{equation}
To see this, in $m=n-1$ coordinates start at a maximizing sign and
flip $\rho_m$ successive positions in a uniformly random cyclic ordering.
Averaging over the $m$ starts in each ordering gives value
$(1-2\rho_m/m)\|a\|_1\ge .70\|a\|_1$, so at least one start works.
Each start gives a uniform subset of size $\rho_m$. Thus at least
$L_m$ signs work, including when $\rho_m=0$.

\subsection{A representative independent of the edge}

For a failed edge in bit $i$ keep ordinary signs at distance two from
the edge. At each label one step away, differing from the nearer end
in outside bit $j$, use the inward sign at that label with magnitudes
$\theta$ in $j$, $1-A$ in $i$, and one elsewhere. This leaves room
for one free direction in a list saving one light. Whatever that
direction, some boundary point in the patch is missed.

First use $A=0$ and $\theta>\theta_0$ tending down to $\theta_0$,
with $\theta\le1$. Every miss has a nearest endpoint, by
\eqref{s-eq:support}. With the free direction fixed, compactness and
openness give a miss for the limiting list still having a nearest
endpoint. Reflect that end to positive. Write $S(u)=\sum_l u_l$.
Failure of its $j$-neighbor supplies a support with
\begin{equation}\label{s-eq:weak}
 S(u)\le(1+\theta_0)u_j .
\end{equation}
As $S(u)>0$ by the ordinary sign test, $u_j>0$. More generally a test
$S(u)\le(1+\theta)u_j$ implies $d_j\le\epsilon(1+\theta)$.
Indeed $0\le u\cdot x-\lambda\|u\|_1\le\epsilon S(u)-d_j u_j$,
using $1+\lambda-d_l\ge\epsilon$ on negative entries. Thus at the
limiting miss $d_j\le\theta_0$ outside $i$.

Designate one endpoint and take the free inward sign at the other,
with magnitude $.228$ in bit $i$. A limiting miss cannot be nearest
that other end. Multiplying the magnitudes by $1.29$ places the
$i$ entry strictly between $\epsilon$ and $\lambda$ and the others
strictly between $\epsilon$ and $1+\lambda-\theta_0$. Apply
\eqref{s-eq:support}. At the designated end the free direction's failure
therefore gives $S(u)\le1.228u_i$ for some support and $d_i\le1.228\epsilon$.

To compare misses let $\phi_l=\lambda-d_l$ and suppose $u_j>0$ with
$S(u)\le(1+\theta)u_j+A u_i$. Expanding
$\lambda\|u\|_1+\sum_l d_l u_l\le S(u)$ gives
\begin{equation}\label{s-eq:allowance}
 \phi_j u_j\ge
 \sum_{l\ne j}|u_l|\phi_l+
 2\sum_{l\ne j,\ u_l>0}d_lu_l+(\theta_0-\theta)u_j-Au_i.
\end{equation}

\begin{lemma}\label{s-lem:compare}
Let $x,y\in K$ be distinct points in the same reflected orthant,
with all scales $\phi_l$ positive at both. If $x_j<y_j$ and
\[
 M=\max_l\frac{|y_l-x_l|}{\min(\phi_l(x),\phi_l(y))}
    =\frac{y_j-x_j}{\phi_j(x)},
\]
then $x$ has no support satisfying \eqref{s-eq:weak} in bit $j$.
\end{lemma}
\begin{proof}
Such a support would give $u\cdot(y-x)\ge0$ by \eqref{s-eq:allowance}
with $\theta=\theta_0,A=0$, since $|y_l-x_l|\le M\phi_l(x)$.
If no other coefficient is positive, the stronger $S(u)\le u_j$
makes the bound strict by taking $\theta=0$. If some other $u_l>0$,
its contribution is strictly greater than $-M\phi_l(x)u_l$.
This is immediate for $y_l\ge x_l$, and otherwise follows from
$\phi_l(y)<\phi_l(x)$. Both cases contradict support.
\end{proof}

The designated misses have positive scales and satisfy
\eqref{s-eq:weak} in every bit, with a possibly different witness in
each. Lemma~\ref{s-lem:compare} makes them identical for any one label.
At every $w\in S$ we may use every incident edge in turn.
Thus, for each coordinate $l$, the same point $p_w$ satisfies in its own orthant
\begin{equation}\label{s-eq:strong}
 d_l(p_w)\le1.228\epsilon<\gamma=.360,\qquad
 \exists u^{(l)}\text{ supporting at }p_w:\
 S(u^{(l)})\le1.228u^{(l)}_l .
\end{equation}
The extra margin in \eqref{s-eq:allowance} is
$\theta_0-.228>.186$.

\subsection{Control of the points left by the second list}

Fix $s\in R_i$ and use the same patch with
\[
 \theta=.34,\qquad A=.18,\qquad a_i=1-A=.82 .
\]
Before choosing the free direction let $X_s$ be the set of boundary
points in the patch orthants missed by all the other directions.
It is compact, nonempty, and no one direction illuminates it all.

Every point of $X_s$ has a nearest endpoint. Indeed, distance-two
labels are served by ordinary signs. Suppose a $j$-neighbor is nearest
and reflect it to positive. For each $l\ne i,j$ its ordinary $l$-flip
is at distance two. Failure of this sign gives $S(u)\le2u_l$, hence
$d_l\le2\epsilon$ by the argument after \eqref{s-eq:weak}. Now multiply
the nearest neighbor's magnitudes by a number just larger than
$\epsilon/.34$. The product in $i$ is below $\lambda$ since
$.82\epsilon<.34\lambda$. In $j$ it is just above $\epsilon$ and
below $\lambda$. Elsewhere it is below $1<1+\lambda-2\epsilon$.
All entries exceed $\epsilon$, contradicting \eqref{s-eq:support} for
a missed point.

At $x\in X_s$ reflect a nearest endpoint $w$ to positive, and write
$p=p_w$ in those coordinates. For each outside $j$ a witness satisfies
\begin{equation}\label{s-eq:moving}
 S(u)-A u_i\le(1+\theta)u_j .
\end{equation}
The left side is positive by the ordinary orthant criterion with
$i$ magnitude $.82$. In particular $u_j>0$. Put
$c=\max\{\epsilon,(\epsilon-d_i(x))/.82\}<\lambda$. Keeping the
$j$ term, bound the others in $u\cdot x-\lambda\|u\|_1$ by $c u_l$
for $l\ne i,j$ and $.82c u_i$ for $i$. This is valid even for negative
coefficients since $1+\lambda-d_l\ge\lambda$. It follows that
\begin{equation}\label{s-eq:outside}
 d_j(x)\le\epsilon+.34c<.415\qquad(j\ne i).
\end{equation}

\begin{lemma}\label{s-lem:motion}
In these reflected coordinates, $b=p_i-x_i\ge0$ and
\[
 \|x_{\rm out}-p_{\rm out}\|_\infty\le1.35b,\qquad
 d_j(x)\le\eta=.393\quad(j\ne i),
\]
where $\mathrm{out}$ denotes the coordinates other than $i$.
\end{lemma}
\begin{proof}
Suppose $x_i>p_i$. All scales at both points are positive. Form $M$
as in Lemma~\ref{s-lem:compare}. By \eqref{s-eq:strong} and that lemma
$p$ cannot be smaller in a maximizing coordinate. Thus some outside
$j$ maximizes with $x_j<p_j$. At $p$ use the strong test in $i$.
Support bounds $u_i(x_i-p_i)$ by the sum of
$|u_l|\,|x_l-p_l|$ over $l\ne i$. By \eqref{s-eq:allowance} this gives
\[
 x_i-p_i\le M(\phi_i(p)-.186).
\]
At $x$ take the witness \eqref{s-eq:moving} in $j$. In
\eqref{s-eq:allowance}, if $u_i>0$, the coefficient of $|u_i|$ is
$\lambda+d_i(x)-A\ge\phi_i(p)-.18$. This covers the adverse
$i$ displacement divided by $M$. If $u_i<0$ the displacement is
favorable and the coefficient $\phi_i(x)+A$ is positive.
The other displacements outside $j$ cost at most $M\phi_l(x)$ per
unit mass. Since $p_j-x_j=M\phi_j(x)$ the strict margin
$\theta_0-\theta$ implies $u\cdot(p-x)>0$, a contradiction.

We now have $b\ge0$. For the outside displacements put
\[
 F=\max_{l\ne i}\frac{(p_l-x_l)_+}{\phi_l(p)},\qquad
 P=\max_{l\ne i}\frac{(x_l-p_l)_+}{\phi_l(p)},\qquad
 B=\frac b{\min\{\lambda+d_i(p),\phi_i(p)+A\}} .
\]
Here $F<1$ by \eqref{s-eq:outside}. We show $\max(F,P)\le B$.
For $P>0$ take a maximizing bit and its strong witness at $p$.
In \eqref{s-eq:allowance} the adverse $i$ term occurs for $u_i>0$
with allowance $(\lambda+d_i(p))u_i$. The other positive coefficients
cost at most $F$ times their allowances, the negative ones at most $P$
times theirs. Thus $P>\max\{F,b/(\lambda+d_i(p))\}$ would give
$u\cdot(x-p)>0$ by the strict margin. Consequently
$P\le\max\{F,b/(\lambda+d_i(p))\}$.

If $F>B$, then $P\le F$. Take $j$ attaining $F$ and put $H_0=1/F-1>0$.
Then $H_0(p_j-x_j)=\phi_j(x)$, and for every other outside coordinate
\[
 H_0|p_l-x_l|\le(1-F)\phi_l(p)\le\phi_l(x).
\]
Also $H_0 b<\phi_i(p)+A-b=\phi_i(x)+A$, including for $b=0$.
In \eqref{s-eq:allowance} at $x$ for the witness in $j$ this last
estimate covers every negative $i$ coefficient. Positive $i$ coefficients
are favorable with positive allowance $\lambda+d_i(x)-A$.
Thus $H_0 u\cdot(p-x)>0$, again impossible. This proves the desired
bound without assuming $\phi_i(x)>0$ in this case.

The denominator of $B$ is at least $\lambda-.18$ by \eqref{s-eq:strong},
so the outside motion is at most $\lambda b/(\lambda-.18)\le1.35b$.
If $d_i(x)\ge.054$, then $A\epsilon<.054$ gives $c=\epsilon$ in
\eqref{s-eq:outside}, and $1.34\epsilon<.393$. Otherwise
$d_i(p)\le d_i(x)<.054$ and the denominator of $B$ is at least
$\lambda$. Hence for every outside coordinate
\[
 d_j(x)\le d_j(p)+\frac{.054}{\lambda}(\lambda-d_j(p))
 \le\gamma+\frac{.054}{\lambda}(\lambda-\gamma)<.393 .
\]
\end{proof}

Return to the original coordinates and denote the two representatives
by $p_s^+,p_s^-$. For any row $f=(1,q)$ with $\|q\|_1\le.575$,
\begin{equation}\label{s-eq:between}
 f\cdot p_s^-\le f\cdot x\le f\cdot p_s^+\qquad(x\in X_s).
\end{equation}
On the side of the nearest end the outside cost is at most
$.575\cdot1.35b\le b$. For the opposite end the $i$ gap is at least
$1-\gamma$ and the outside cost is at most $.575\eta$.

\subsection{Balanced supports and a common row}
For each $s\in R_i$, consider all Euclidean unit supports at points
of $X_s$. This set is compact by closedness of the support relation.
Its convex hull contains zero, since otherwise strict separation
provides one direction illuminating all of $X_s$. Absorb the positive
weights of a finite combination giving zero into the supports. Write
them as $(t_j,v_j)$ at points $x_j\in X_s$, with $t_j$ the $i$ entry.
They cannot all have $t_j=0$. Indeed in this case each $v_j\cdot s>0$
by the ordinary inward sign test. Rescale together so that
\[
 \sum_j(t_j,v_j)=0,\qquad
 \sum_{t_j>0}t_j=\sum_{t_j<0}|t_j|=1 .
\]
Let $L_s=\sum_j h_K((t_j,v_j))$, $T_s=\sum_j\|v_j\|_1$ and
$W(f)=h_K(f)+h_K(-f)$. Form $g_s=(1,q_s)$ by summing the positive-$t$
supports and half of each zero-$t$ support. The complementary sum
is $-g_s$, giving $2\|q_s\|_1\le T_s$ by the triangle inequality and
$W(g_s)\le L_s$ by subadditivity. The inner cube gives a lower bound
on $L_s$. For the upper bound sum the products at $x_j$, subtracting
the common outside vector $(1-\eta/2)s$ since $\sum_jv_j=0$.
By Lemma~\ref{s-lem:motion},
\[
 \lambda(2+T_s)\le L_s\le2+\tfrac\eta2 T_s,\qquad
 \|q_s\|_1\le\frac{\epsilon}{\lambda-\eta/2}<.575 .
\]

Define $\ell_s(f)=f\cdot(p_s^+-p_s^-)$ and
$m(f)=\min_{s\in R_i}\ell_s(f)$. There is a convex combination
$f=\sum_s\pi_s g_s$ using only labels with $\ell_s(f)=m(f)$.
Indeed for each probability vector $\pi$ form $f$ by this formula,
put $\bar\ell=\sum_s\pi_s\ell_s(f)$ and let
$c_s=(\bar\ell-\ell_s(f))_+$. The continuous simplex map
$\pi\mapsto(\pi+c)/(1+\sum_s c_s)$ has a fixed point by Brouwer's
theorem. At a fixed point $c_s=\pi_s\sum_t c_t$. A positive sum would
put every positive-weight value strictly below its own weighted mean.
Thus the sum vanishes, proving the assertion.

\subsection{Full width on every retained pair}
Write $f=(1,q)$ for this row. Its outside norm is below $.575$.
Let $D=W(f)-m(f)\ge0$. For each $s$ with $\pi_s>0$, take the supports
above and put $r_j=v_j-t_j q$, $J_s=\sum_j\|r_j\|_1$.
Then $\sum_j r_j=0$. By \eqref{s-eq:between} and the normalization of
both signed masses we have $\sum_j t_j f\cdot x_j\le m(f)$.
Subtracting $(1-\eta/2)s$ for the remaining terms gives
\begin{equation}\label{s-eq:width-upper}
 L_s\le m(f)+(\eta/2)J_s .
\end{equation}

Conversely, for each $j$ separately choose $a\in R_i$ with
$r_j\cdot a\ge .70\|r_j\|_1$ by \eqref{s-eq:norming}.
The outside parts of both $p_a^\pm$ lie within $\gamma/2$ in maximum
norm of $(1-\gamma/2)a$ by \eqref{s-eq:strong}. For $t_j\ge0$ test the
support value at $p_a^+$ and $h_K(-f)$ at $p_a^-$. This gives
\[
 h_K((t_j,v_j))+t_j h_K(-f)
 \ge t_j\ell_a(f)+r_j\cdot(p_a^+)_{\rm out}
 \ge t_j m(f)+c_0\|r_j\|_1 ,
 \quad c_0=.70(1-\gamma/2)-\gamma/2=.394 .
\]
For $t_j<0$ test at $p_a^-$ and add $|t_j|h_K(f)$ tested at $p_a^+$.
This gives the same last bound with $|t_j|$. Summing and using
\eqref{s-eq:width-upper} yields
\[
 L_s+W(f)\ge2m(f)+c_0 J_s,\qquad D\ge(c_0-\eta/2)J_s .
\]
On the other hand, convexity of width gives
$W(f)\le\sum_s\pi_s W(g_s)\le\sum_s\pi_s L_s$. Consequently
\[
 (c_0-\eta/2)\sum_s\pi_s J_s\le D
 \le(\eta/2)\sum_s\pi_s J_s .
\]
Since $.394=c_0>\eta=.393$, we obtain $D=0$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{s-thm:structure}]
Every pair over $R_i$ now attains the full width, since its separation
lies between $m(f)$ and $W(f)$. Thus the two points attain the two
supporting planes in their respective order. Choose such a row for
each $i$. The matrix has diagonal one and off-diagonal absolute
row sums below $.575$, so is invertible by strict diagonal dominance.
Rescale and translate each output coordinate to have range $[-1,1]$.
Every $w\in S$ with all neighbors in $S$ is now the image of its
representative $p_w$. All other labels lie within distance six of a
chosen endpoint, so there are at most $2kV(n,6)$ of them.

If $k=0$ the hypothesis holds and the image contains the entire cube
by convexity. The converse follows from the sign test at the vertices.
Finally Stirling's formula gives
$\log_2 L_{n-1}=nH(.15)+O(\log n)$ with $H(.15)>.609$.
Since $V(n,5)$ and $V(n,6)$ grow polynomially, for $k\le2^{.605n}$
and all large $n$ the hypothesis holds and $2kV(n,6)\le2^{.606n}$.
\end{proof}

\section{The minimum-volume enclosing parallelotope and its missing vertices}
\label{s-sec:frame}

We first identify the outer parallelotope intrinsically. We then
count how many directions can be saved by omitting a selection of its
missing vertices. Throughout this section, adjacency of cube vertices
means that they differ in exactly one coordinate.

\subsection{Uniqueness from a dense set of vertices}

\begin{lemma}\label{s-lem:frame-volume}
If a convex body $F\subseteq Q=[-1,1]^n$ contains all but strictly
fewer than $2^n/324$ vertices of $Q$, then $Q$ is the unique
minimum-volume parallelotope containing $F$.
\end{lemma}

\begin{proof}
Let $X$ be uniform on $\{-1,1\}^n$. We use an elementary
fourth-moment estimate. For a multilinear polynomial
$Z=\sum_S c_S\prod_{j\in S}X_j$ we have
\[
   (\E Z^4)^{1/2}\le \sum_S 3^{|S|}c_S^2 .
\]
Indeed, induct on $n$, starting with constants. Write
$Z=A+X_n B$, where $A,B$ depend only on the first $n-1$ signs.
For $a_0=(\E A^4)^{1/2}$ and $b_0=(\E B^4)^{1/2}$,
\[
  \E Z^4=\E(A^4+6A^2 B^2+B^4)
     \le a_0^2+6a_0 b_0+b_0^2\le (a_0+3b_0)^2.
\]
Apply the induction hypothesis separately to $A$ and $B$.

Thus for a mean-zero polynomial $Y$ of degree at most two,
orthogonality gives $\E Y^4\le 81(\E Y^2)^2$. If $\E Y^2>0$,
H\"older's inequality gives
\[
   \E|Y|\ge\frac{(\E Y^2)^{3/2}}{(\E Y^4)^{1/2}}
       \ge \frac{(\E Y^2)^{1/2}}{9}.
\]
Since $\E\max(Y,0)=\E|Y|/2$, Cauchy--Schwarz gives
$\Prob(Y>0)\ge 1/324$.

Let $x\mapsto Mx+b$ carry $F$ into $Q$, and consider one row
$a$ of $M$ with corresponding translation $t$. Apply the estimate to
\[
   Y=(a\cdot X+t)^2-(\|a\|_2^2+t^2),
\]
using $X_j^2=1$. If $\|a\|_2^2+t^2\ge 1$, positivity of $Y$
requires a missing vertex. The hypothesis forces $Y$ to vanish
identically. Since some vertex is present, the constant square is
then exactly one. Its linear and quadratic coefficients give
$t a_i=0$ for every $i$ and $a_i a_j=0$ for distinct $i,j$.
Thus $\|a\|_2^2+t^2\le 1$ in all cases, and if $\|a\|_2=1$ then
$t=0$ and $a$ is a signed coordinate vector.

Every enclosing parallelotope has the form
$\{x:Mx+b\in Q\}$ for such a map with $M$ invertible. Its volume
is $2^n/|\det M|$. Hadamard's determinant inequality gives
$|\det M|\le 1$, with equality only if every row has norm one.
Then $M$ is a signed permutation matrix and $b=0$, giving $Q$
itself.
\end{proof}

\subsection{Saving directions at missing vertices}

For the counting arguments we change coordinates from $Q$ to
$[0,1]^n$. Write $F$ for the body in these coordinates, $S$ for
its set of missing cube vertices, $h=|S|$, and $\alpha$ for the
independence number of the graph on $S$ induced by cube adjacency.
Write $v^{(i)}$ for $v$ with bit $i$ flipped. For a nonzero
linear form $u$ let
\[
   L(u)=h_{[0,1]^n}(u)-h_F(u)
\]
be its loss in support value. For an integer $m$ with $1\le m\le n$
consider the condition
\begin{equation}\label{s-eq:frame-loss}
  \sum_{i\notin J}|u_i|>4L(u)
  \qquad\text{whenever }L(u)>0\text{ and }|J|\le n-m .
\end{equation}

\begin{lemma}\label{s-lem:frame-service}
Assume \eqref{s-eq:frame-loss}. At any label $w\in\{0,1\}^n$
use its inward sign, with magnitude $\delta\in(0,1)$ in a set
$J$ of at most $n-m$ bits and magnitude one elsewhere.
For $x\in\bd F$, let $v$ be a nearest rounding, choosing a nearest
endpoint in each coordinate. This direction illuminates $x$ if
$w$ is obtained from $v$ by flipping a subset of $J$ in which
every flipped bit $i$ satisfies $|x_i-v_i|>\delta/2$.

In particular, if $A\subseteq S$ is independent and every label
outside $A$ has at most $n-m$ neighbors in $A$, then
$k=2^n-I(F)\ge |A|$.
\end{lemma}

\begin{proof}
For a nonzero outward support $u$ at $x$, call an index with
$u_i\ne 0$ a mismatch if the endpoint maximizing $u_i y_i$ differs
from $v_i$. Write $X$ for the sum of $|u_i|$ over these indices.
The loss $L=L(u)$ is the sum of the weighted distances from $x_i$
to the maximizing endpoints. Each mismatch costs at least half its
weight, so $X\le 2L$.

For $L>0$ the favorable mass outside $J$ is greater than
$4L-X\ge 2L$. If $T$ consists of the flipped nonzero indices that
were aligned with $v$, the adverse contribution is at most
\[
   X+\delta\sum_{i\in T}|u_i|
     \le X+2\sum_{i\in T}|x_i-v_i|\,|u_i| \le 2L .
\]
Thus the pairing is strictly negative. For $L=0$ all nonzero
coefficients are on aligned endpoint coordinates, none of which
was flipped. This proves strictness for every support.

Call labels outside $A$ retained, and put
$J(w)=\{i:w^{(i)}\in A\}$ for each retained $w$.
Give $w$ the indicated direction with $J=J(w)$. Use $w=v$ for
a retained rounding. Otherwise flip a bit of maximum distance
$|x_i-v_i|$. The resulting label $w$ is retained by independence
and $i\in J(w)$. For nonempty $A$ choose $\delta$ below twice
the minimum of the maximum-norm distances from the omitted vertices
to $F$, positive by compactness. This ensures the required strict
inequality at the flipped bit. The $2^n-|A|$ directions suffice.
\end{proof}

\begin{lemma}\label{s-lem:frame-four}
For all sufficiently large $n$, if $h\le 2^{0.606n}$, then
\[
     k\le h\le 2\alpha\le 8k .
\]
\end{lemma}

\begin{proof}
Each present vertex requires its own inward sign, so $k\le h$.
One parity contains at least $h/2$ missing vertices, giving
$h\le 2\alpha$.

We prove \eqref{s-eq:frame-loss} for $m=n-\lceil n/4\rceil$.
Otherwise, starting at a maximizing cube vertex for $u$, flip a
uniform subset of $\lfloor 0.249d\rfloor$ of the $d=n-|J|$
coordinates outside $J$. The expected loss from the maximum is at
most $0.996L(u)$. By Markov's inequality at least a fraction
$0.004$ have loss strictly below $L(u)$, and these vertices are
all absent. Their number exceeds $2^{0.606n}$ for large $n$.
Indeed $d\ge 0.75n-1$ and
\[
  \log_2\binom{d}{\lfloor 0.249d\rfloor}
      =d H(0.249)+O(\log d),\qquad 0.75 H(0.249)>0.607 ,
\]
where $H$ denotes binary entropy. This proves the condition.

Distribute the $n$ coordinate labels as evenly as possible among
the four elements of $\F_2^2$. Color each cube vertex by the sum
in this group of the labels of its $1$ bits. The colors of its
neighbors are a common translate of the coordinate labels.
In a maximum independent subset of $S$ choose a largest color
class $A$. Then $|A|\ge\alpha/4$ and no label has more than
$\lceil n/4\rceil$ neighbors in $A$. Lemma~\ref{s-lem:frame-service}
gives $k\ge\alpha/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{s-thm:frame}]
For $k\le 2^{0.605n}$ and all sufficiently large $n$,
Theorem~\ref{s-thm:structure} gives an affine frame inside $Q$
with at most $2^{0.606n}$ missing vertices. This is strictly
less than $2^n/324$ for large $n$. Lemma~\ref{s-lem:frame-volume}
identifies the pullback of $Q$ as the unique minimum-volume
enclosing parallelotope, since an invertible affine map scales
all volumes by the same factor. Lemma~\ref{s-lem:frame-four} now
gives the asserted inequalities in this frame. Any affine
automorphism of the body also preserves this parallelotope, by
uniqueness and invariance of volume under that automorphism.
\end{proof}

\subsection{Subexponential deficits and the first failure of the factor two}

For the rest of the section work in $[0,1]^n$, assume
$h\le 2^{0.606n}$, and take $n$ sufficiently large.
If $k\ge 1$, set
\begin{equation}\label{s-eq:frame-m}
  r_0=\lceil\log_2(8k+1)\rceil,\qquad m=4r_0+1 .
\end{equation}
Whenever $m\le n$, \eqref{s-eq:frame-loss} holds for this $m$.
Indeed, if it failed, the $r_0$ lightest coordinates outside $J$
would have total weight at most $4r_0 L(u)/m<L(u)$. Flipping
arbitrary subsets of them from a maximizing label gives at least
$2^{r_0}>8k\ge h$ absent vertices, a contradiction.

\begin{corollary}\label{s-cor:frame-subexp}
Along any sequence with $\log_2(k+1)=o(n)$,
\[
   h\le 2\alpha\le
   \left(2+O\left(\frac{\log(k+1)}{n}\right)\right)k .
\]
\end{corollary}
\begin{proof}
The case $k=0$ follows from Lemma~\ref{s-lem:frame-four}. Otherwise
$m=o(n)$. Let $d$ be the largest power of two at most $n/m$.
As in Lemma~\ref{s-lem:frame-four}, use binary vector labels, now in
a group of size $d$, assigning each element to at least $m$
coordinates. Discard a least frequent color from a maximum
independent missing family to obtain $A$. Every vertex has at least
$m$ neighbors in the discarded color. Hence
$k\ge |A|\ge(1-1/d)\alpha$ by Lemma~\ref{s-lem:frame-service}.
Since $1/d<2m/n$, this gives the claim.
\end{proof}

\begin{theorem}[Sharp small-deficit transition]\label{s-thm:sharp-transition}
For all sufficiently large $n$, among convex bodies
$F\subseteq[0,1]^n$ missing $h\le 2^{0.606n}$ cube vertices,
the maximum of $h$ at a prescribed integer deficit $k$ in
$0\le k\le n-1$ is
\[
   \begin{cases}
     2k &\text{if }0\le k\le n-2,\\
     2n &\text{if }k=n-1.
   \end{cases}
\]
The same maxima hold for the convex bodies that satisfy \eqref{s-eq:near}, if $h$ is the number of
vertices missing from their unique enclosing parallelotope of least volume.
\end{theorem}

We will use a refinement of Lemma~\ref{s-lem:frame-service} at a
single exceptional label. Denote the origin by $0$ and the coordinate
unit vectors by $e_i$.

\begin{lemma}\label{s-lem:frame-exception}
Assume \eqref{s-eq:frame-loss}, and let $A\subseteq S$ be independent.
Suppose $0$ is retained and every other retained label has at most
$n-m-1$ neighbors in $A$. Put $I=\{i:e_i\in A\}$.
If some $j\notin I$ satisfies
\begin{equation}\label{s-eq:frame-clear}
     e_j\in F,\qquad e_i+e_j\in F\quad(i\in I),
\end{equation}
then $k\ge |A|$.
\end{lemma}

\begin{proof}
If $I$ is empty use Lemma~\ref{s-lem:frame-service}. Otherwise
give the origin the direction $e_j+\varepsilon\mathbf{1}$, where
$\mathbf{1}$ is the all-ones vector. For sufficiently small fixed
$\varepsilon>0$ it illuminates the compact set
\[
   E=\bd F\cap\bigcup_{i\in I}[0,e_i].
\]
To see this, take $x=t e_i\in E$ with $0\le t<1$, since $e_i$
is absent. We have $x+e_j\in F$ by \eqref{s-eq:frame-clear}, so
any outward support $u$ satisfies $u_j\le 0$. At a tie $u_j=0$
and $t>0$, the support is attained at the strict convex combination
$x+e_j$ of $e_j$ and $e_i+e_j$, hence at both points. This gives
$u_i=0$. Thus in every tie, including $t=0$, $x$ is zero on every
coordinate of nonzero weight. For $L(u)>0$, the sum of positive
coefficients is then $L(u)$, while \eqref{s-eq:frame-loss} with
$J=\varnothing$ gives $\|u\|_1>4L(u)$. For $L(u)=0$ all nonzero
coefficients are negative. In both cases $u\cdot\mathbf{1}<0$.
Compactness of the pairs of points in $E$ and their unit supports
now gives a common $\varepsilon$. Otherwise a sequence of failed
tests as $\varepsilon\downarrow 0$ would limit to a tie with
$u\cdot\mathbf{1}\ge 0$. This direction serves a relative
neighborhood of $E$ as well.

At every other retained label $w$ use the direction of
Lemma~\ref{s-lem:frame-service} with shortened set $J(w)$,
adding bit $l$ when $w=e_l$ is retained. These sets still have
size at most $n-m$. If misses persisted as $\delta\downarrow 0$,
pass to a converging subsequence with a fixed nearest rounding $v$
and limit $x$. A retained $v\ne 0$ works directly. At an omitted
$v$ other than a singleton $e_i$ with $i\in I$, a farthest flip
leads to a retained label other than the origin and works for
small $\delta$.

If $v=e_i$ with $i\in I$ and $x_l>0$ for some $l\ne i$, flip
$l$ to reach $e_i+e_l$. It is retained by independence and
shortens $l$, so Lemma~\ref{s-lem:frame-service} applies eventually.
Otherwise $x\in E$. If $v=0$ and $x_l>0$ for some $l\notin I$,
flip $l$ to reach $e_l$, which shortens $l$. If instead
$x_i,x_l>0$ for distinct $i,l\in I$, flip both to reach
$e_i+e_l$, retained and shortened on both bits. In all remaining
cases $x$ lies in $E$. The fixed direction at the origin works
eventually in these cases, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{s-thm:sharp-transition}]
By Lemma~\ref{s-lem:frame-four} the case $k=0$ is immediate.
Assume $1\le k\le n-1$, put $a=k+1\le n$ and take $m$ from
\eqref{s-eq:frame-m}, so $m=O(\log n)$. To prove the upper bounds
it suffices to consider $h\ge 2k+1=2a-1$. Then $\alpha\ge a$ by
parity. Every independent $a$-subset of $S$ must contain more than
$n-m$ neighbors of some vertex, or Lemma~\ref{s-lem:frame-service}
would give $k\ge a$. In particular $a\ge n-m+1$.

\paragraph{Concentration around one vertex.}
Take a maximum independent family $B\subseteq S$ and choose such
a vertex using an $a$-subset of $B$. Reflect coordinates so the
vertex becomes $0$. Call the singletons $e_i$ leaves and put
$M=|B\setminus\{e_1,\ldots,e_n\}|$. Then $M<m$. Indeed, if
$M\ge m$, choose $m$ nonleaves and $a-m$ leaves of $B$. At
the origin there are at most $n-m$ chosen neighbors. At any other
vertex there are at most $m+2$, since two distinct vertices have
at most two common neighbors. This contradicts the preceding
necessary condition.

We claim that $\alpha=a$. Suppose to the contrary that
$\alpha\ge a+1$. At most $2M$ missing labels have distance at
least three from $0$, since either parity of them may join all
the leaves of $B$ in an independent family. Thus at least
$n-O(m)$ labels with exactly two ones are missing, using
$h\ge 2a-1$ and $a\ge n-m+1$. Regard each such label
$e_i+e_j$ as an edge on the coordinate indices. Delete the at most $M$
edges whose labels already belong to $B$. Also delete edges whose
labels are adjacent to nonleaves in $B$. Only labels of
weight three in $B$ can remove edges in this way, at most three
per label. We still have at least $n-O(m)$ edges.

This graph contains either a tree of $m$ edges or a collection of
vertex-disjoint cycles of total length between $m$ and $2m$.
Indeed a component with at least $m+1$ vertices supplies the tree.
Otherwise select one cycle from each cyclic component, stopping when
the length reaches $m$. If the total is less than $m$, the cyclic
components have fewer than $m^2$ vertices and at most $m^3$ edges
altogether. The remaining forest has at least $(n-m^2)/m$
components, so the whole graph has at most
$n-(n-m^2)/m+m^3$ edges. This contradicts the lower bound for
large $n$, uniformly since $m=O(\log n)$.

Remove from $B$ all leaves indexed by vertices of this tree or
these cycles and insert the labels of the chosen edges. The inserted
labels are mutually independent and have no conflicts with the
remaining members. At most one more label was removed than inserted,
so at least $a$ remain. At most $n-m$ leaves remain, and at each
other vertex at most $2+M+2m$ neighbors are selected. Taking any
$a$ of the resulting labels contradicts the necessary condition.
This proves $\alpha=a$. For $k=n-1$ we already have $h\le 2n$.

\paragraph{An exchange when $a\le n-1$.}
Keep the same origin. Among maximum independent families with more
than $n-m$ leaves, choose $B$ with as many nonleaves as possible.
Write $I=\{i:e_i\in B\}$ and $J=\{1,\ldots,n\}\setminus I$.
Here $M=a-|I|<m$ and
\[
   |J|=n-a+M\ge M+1.
\]
The number of indices $j\in J$ with $e_j$ missing is at most the
number of weight-two members of $B$. Otherwise replacing all those
members by the missing singletons indexed by $J$ would increase
cardinality. Indeed their only other possible neighbor is $0$,
excluded by the leaves in $B$.

For each $j\in J$ with $e_j$ present but \eqref{s-eq:frame-clear}
failing, choose one missing pair $e_i+e_j$ with $i\in I$. Group
these pairs by $i$. A chosen pair has as neighbors in $B$ only
$e_i$ and possibly some triples. No triple blocks pairs from two
different groups, since two such pairs have distinct indices in
$I$ and distinct indices in $J$ and hence use four coordinates.

Each nonempty group must have at least as many blocking triples in
$B$ as pairs. Otherwise remove these triples and the leaf $e_i$,
and insert the group. The resulting family is independent, and
an increase in cardinality is impossible. At equal cardinality we
have one more nonleaf. If the number of leaves is still above
$n-m$ this contradicts our choice of $B$. If it has fallen to
$n-m$, every other vertex has at most $2+M+1$ neighbors in the
family. Lemma~\ref{s-lem:frame-service} now gives $k\ge a$, again
impossible.

Thus the number of failing indices $j$ with $e_j$ present is at
most the number of triples in $B$. Together with the missing
singletons, this excludes at most $M$ indices in $J$. Some $j$
satisfies \eqref{s-eq:frame-clear}. Every retained label other than
$0$ has at most $2+M\le n-m-1$ neighbors in $B$.
Lemma~\ref{s-lem:frame-exception} with $A=B$ yields $k\ge a$.
This contradiction proves $h\le 2k$ for $k\le n-2$.

\paragraph{Examples with $h=2k$.}
For $k=0$ take the cube. For $1\le k\le n-2$ take $k$ disjoint
cube edges and intersect the cube with the conditions
$\sum_l|x_l-v_l|\ge 1/2$ at their $2k$ endpoints $v$.
These inequalities are affine on the cube. They remove exactly
those vertices and preserve all edge midpoints.

Assign each direction a label according to its inward signs,
breaking any zero-coordinate ties consistently for that direction.
A present vertex requires its own label, and an edge midpoint can
use only one of its endpoint labels, by strict entry in all fixed
coordinates. Thus at least $2^n-k$ directions are needed.
Conversely, omit the odd endpoint of each chosen edge, retaining
all other ordinary inward signs. Each vertex of the cut polytope
lies on a cube edge. Indeed two active cuts force their centers
to be adjacent by the triangle inequality, with equality forcing
the point onto the edge between them. With at most one active cut,
two interior coordinates would allow a nonzero two-sided displacement
preserving that cut. At a nonvertex point of a cube edge, take
the direction of a retained endpoint. All fixed coordinates move
strictly inward, and any active cut is centered at an endpoint,
with its distance sum increasing at rate at least $n-2>0$.
Present cube vertices use their own directions. Lighting all
vertices suffices for a polytope since a direction lighting a vertex
of a face lights its relative interior. This proves the asserted
deficit.

\paragraph{The obstruction at $k=n-1$.}
Take the two adjacent centers $0,e_1$ and remove exactly the labels
in the union of their open graph neighborhoods. This set of $2n$
labels consists of the centers and the pairs $e_i,e_1+e_i$ for
$i>1$. Each removed label $v$ is adjacent to precisely one of
the centers. If $i$ is the differing bit, impose the affine cut
\[
    \sum_l\frac{|x_l-v_l|}{r_{v,l}}\ge 1,
    \qquad r_{v,i}=\frac{1}{4n},\qquad
    r_{v,l}=\frac14\quad(l\ne i).
\]
All uncut vertices and all edge midpoints remain. To save $n-1$
directions, choose one omission from each pair $e_i,e_1+e_i$ for
$i>1$, with the two types as balanced as possible. They form an
independent family. Each center has at most $\lceil(n-1)/2\rceil$
chosen neighbors and every other vertex at most four, by the
common-neighbor bound. Since $h=2n$, the lightest-bit argument
preceding Corollary~\ref{s-cor:frame-subexp} gives
\eqref{s-eq:frame-loss} with $m=4\lceil\log_2(2n+1)\rceil+1$.
Lemma~\ref{s-lem:frame-service} gives the saving.

Conversely, the unassigned labels of any illuminating list are
missing and independent by the midpoint argument. Pairing the
centers with each other and the $n-1$ other pairs as above shows
that at most $n$ labels can be unassigned. A list of at most
$2^n-n$ directions would therefore leave exactly one label
unassigned in each pair and use every assigned label just once.
Exactly one center $c$ is assigned. All its neighbors must be
unassigned, since the other center is unassigned and its neighbors
are necessarily assigned.

At each neighbor $v$ of $c$, the point of $[c,v]$ at distance
$1/(4n)$ from $v$ lies in the polytope and has the cut of $v$
tight. Indeed every other cube vertex has sum distance at least
$1-1/(4n)$ from it and all radii are at most $1/4$. Only the
direction assigned to $c$ can serve this point. Its absolute
magnitudes $w_l$ must therefore satisfy
\[
    n w_i < \sum_{l\ne i} w_l
\]
for each differing bit $i$, by strict increase of the left side
of the cut at $v$. Summing contradicts these inequalities. The
deficit is exactly $n-1$.

Both constructions contain the concentric cube of scale $1/\sqrt{2}$
for large $n$, since its points have sum distance at least
$n(1-1/\sqrt{2})/2$ from every cube vertex. Their outer cube
is the unique enclosing parallelotope of minimum volume by
Lemma~\ref{s-lem:frame-volume}. This gives the stated maxima in
both settings.
\end{proof}

\section{From illumination deficits to weighted cube caps}\label{s-sec:caps}

Throughout this section and the next let
\[
  0<p\le (1-1/\sqrt{2})/2,\qquad b=1-2p,\qquad r=\lceil np\rceil-1.
\]
For a vector of nonnegative weights $w$ with $\sum_i w_i=1$, let
\[
  C_w(p)=\#\Bigl\{A\subseteq\{1,\ldots,n\}:\sum_{i\in A}w_i<p\Bigr\}.
\]
The minimum $C(n,p)=\min_w C_w(p)$ exists because the count is integer valued. Equal weights give
$C(n,p)\le V(n,r)$.

\subsection{The lower bound}

Suppose $b(K)\le b$ and $K$ admits the centered sandwich of
Theorem~\ref{s-thm:structure}. If $k\le 2^{.605n}$, then for all sufficiently
large $n$, Theorems~\ref{s-thm:structure} and~\ref{s-thm:frame} give a frame
$F\subseteq Q$ with at most $8k$ missing vertices. For some nonzero $u$,
\[
  h_F(u)\le b\|u\|_1.
\]
Otherwise compactness on the unit sphere and separation would give a
concentric cube of scale larger than $b$ inside $F$. The resulting strict
cap consists entirely of missing vertices, so $C(n,p)\le 8k$. For
$k>2^{.605n}$ the same conclusion follows from
\[
 V(n,r)\le 2^{n H(r/n)}\le 2^{nH((1-1/\sqrt{2})/2)}<2^{.605n},
\]
where $H(0)=0$. The first inequality follows by summing the probabilities
of the first $r+1$ layers for independent bits of mean $r/n$, with $r=0$
immediate. These estimates apply to each class of bodies in
Theorem~\ref{s-thm:caps}.

\subsection{An exact distance construction}

A single slab can remove very few vertices, but the optimal affine frame
may change after the cut. We use a fixed number of slabs and control
all changes of frame at once.

\begin{lemma}\label{s-lem:cap-slabs}
If $\max_i w_i\le 1/4000$, there exists a centrally symmetric body
$F$ with $bQ\subseteq F\subseteq Q$, $\dBM(F,Q)=1/b$, and at most
$8 C_w(p)$ missing vertices.
\end{lemma}

\begin{proof}
Put $m=4$. Choose an $m$ by $n$ sign matrix $S$ so that
$S\operatorname{diag}(w)S^{\mathsf T}$ has all off-diagonal entries
of magnitude at most $.01$. To do this, partition the weights into $m$
groups by adding each weight in turn to a group of least total weight.
The largest and smallest totals differ by at most $1/4000$ throughout.
Index the groups by $d\in\F_2^2$. For every index $i$ in group $d$, give
column $s_i$ of $S$ the entries $(-1)^{a\cdot d}$, $a\in\F_2^2$.
With equal group totals, the off-diagonal entries vanish by orthogonality.
The error is at most $4/4000$ since each group total differs from $1/4$
by at most $1/4000$.

Set $T=S\operatorname{diag}(w)$ and
\[
 F=\{x\in Q:\|Tx\|_\infty\le b\}.
\]
Each row of $T$ has sum norm one, so $bQ\subseteq F$. Each of the $2m$
strict caps removes $C_w(p)$ vertices.

By symmetry it suffices to exclude a linear sandwich
$\mu Q\subseteq MF\subseteq Q$ with $\mu>b$. Suppose it exists.
The polar of $F$ is the convex hull of the signed coordinate forms and
the signed rows of $T/b$, by separation. Each row of $M$ belongs to this
polar. Thus for matrices $R$ and $X$ of sizes $n$ by $n$ and $n$ by $m$,
respectively, we have
\[
 M=R+XT/b,\qquad x_i=\sum_{\ell=1}^m |X_{i\ell}|,\qquad
 \sum_{j=1}^n |R_{ij}|+x_i\le1.
\]
The rows of $M^{-1}$ have sum norms at most $1/\mu$, since
$\mu M^{-1}Q\subseteq F\subseteq Q$. The diagonal of $M^{-1}M$ shows
that every column of $M$ has an entry of magnitude at least $\mu$.
The corresponding entry of $R$ has magnitude at least
$\mu-1/(4000b)>.706$. No two such entries from different columns can
share a row. Applying a signed row permutation to $M,R,X$ gives
\begin{equation}\label{s-eq:cap-diagonal}
 R_{ii}\ge .706,\qquad x_i\le .294.
\end{equation}

Write $P=TM^{-1}$ with columns $p_i\in\R^m$. The slab inequalities on
$\mu M^{-1}Q$ give each row of $P$ sum norm at most $b/\mu<1$. Hence
$\sum_i\|p_i\|_1<m$. Define the nonnegative quantities
\[
 D=\sum_i x_i\|p_i\|_1,\qquad
 E=\sum_{j,i}|R_{ji}|
   \bigl(\|p_j\|_1-\operatorname{sgn}(R_{ji})\,p_j\cdot s_i\bigr).
\]
We use the identity
\begin{equation}\label{s-eq:cap-split}
 T=PR+Z,\qquad Z=PXT/b
\end{equation}
in two ways. First take the entrywise inner product with $S$. The
left side gives $m$, and the contribution of $PR$ is at most
$\sum_i(1-x_i)\|p_i\|_1-E<m-D-E$. For the remaining term,
\[
 \langle Z,S\rangle
 =\frac1b\sum_{i,\ell} X_{i\ell}\bigl(TS^{\mathsf T}p_i\bigr)_\ell
 \le\frac1b\sum_i x_i\bigl(\|p_i\|_\infty+.01\|p_i\|_1\bigr)
\]
by the choice of $S$ and the unit diagonal of $TS^{\mathsf T}$. Thus
\begin{equation}\label{s-eq:cap-pair}
 D+E<\frac1b\sum_i x_i\bigl(\|p_i\|_\infty+.01\|p_i\|_1\bigr).
\end{equation}

Second, measure how far the absolute entries of each column of $P$
are from a constant. For $y\in\R^m$ and a sign vector $s$ put
\[
 Y(y)=\min_{a\ge0}\sum_\ell\bigl||y_\ell|-a\bigr|,\qquad
 d_s(y)=\inf_{a\in\R}\|y-as\|_1.
\]
Then
\[
 Y(y)\le d_s(y)\le Y(y)+\|y\|_1-s\cdot y.
\]
The first bound follows by taking absolute values. For the second,
replace $y_\ell$ by $s_\ell|y_\ell|$ at total cost $\|y\|_1-s\cdot y$.
The function $d_s$ is a seminorm and $d_s=d_{-s}$.

Column $i$ of $T$ lies on the line of $s_i$, even if $w_i=0$.
Apply $d_{s_i}$ to \eqref{s-eq:cap-split} after isolating $R_{ii}p_i$.
Writing $Z_i$ for column $i$ of $Z$ gives
\[
 R_{ii}Y(p_i)
 \le \sum_{j\ne i}|R_{ji}|
 \bigl(Y(p_j)+\|p_j\|_1-\operatorname{sgn}(R_{ji})\,p_j\cdot s_i\bigr)
 +\|Z_i\|_1 .
\]
Summing over columns produces the off-diagonal \emph{row} sums of $R$.
Since every row of $T$ has sum norm one, we obtain
\[
 \sum_i\Bigl(R_{ii}-\sum_{j\ne i}|R_{ij}|\Bigr)Y(p_i)
 \le E+\sum_i\|Z_i\|_1\le E+D/b .
\]
By \eqref{s-eq:cap-diagonal} the coefficient on $Y(p_i)$ is at least
$.412+x_i$, and $x_i/(.412+x_i)\le .294/.706<.417$. Consequently
$\sum_i x_iY(p_i)\le .417(E+D/b)$. The range of the four absolute entries of $p_i$ is at most $Y(p_i)$.
Their maximum exceeds their mean by at most three quarters of this
range, since one of the four entries attains the maximum. Thus
\[
 \|p_i\|_\infty\le \tfrac14\|p_i\|_1+\tfrac34 Y(p_i).
\]
Substituting into \eqref{s-eq:cap-pair} yields
\[
 D+E<
 \left(\frac{.26}{b}+\frac{3\cdot .417}{4b^2}\right)D
 +\frac{3\cdot .417}{4b}E.
\]
Since $b\ge1/\sqrt{2}$, the first coefficient is at most
$.26\sqrt{2}+.6255<1$ and the second is also below one.
This contradicts $D,E\ge0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{s-thm:caps}]
Each surviving cube vertex requires a distinct direction, so the deficit
in Lemma~\ref{s-lem:cap-slabs} is at most its count of missing vertices.
It remains to show that for all sufficiently large $n$ there is a minimizing
choice of weights whose largest entry is at most $\gamma=1/4000$.

For $p\le\gamma$, truncate a minimizing vector at $\gamma$ and distribute
the removed weight among the other entries without exceeding $\gamma$.
This is possible for $n\gamma\ge1$. Every subset meeting a truncated
index still has weight at least $p$, and all other subset weights can
only increase. Thus the new vector is also minimizing, and its entries are at most $\gamma$.

For $p>\gamma$, suppose a minimizing vector has an entry exceeding
$\gamma$. Exclude that index and take a uniform subset of size
$s=\lfloor(1+\gamma/4)pn\rfloor$ of the other $n-1$ indices.
Its expected weight is at most
\[
 \frac{s(1-\gamma)}{n-1}\le p(1-\gamma/2)
\]
for all sufficiently large $n$. By Markov's inequality at least a
fraction $\gamma/2$ of this layer have weight strictly below $p$.
But $s<.16n$ and $s-r\ge\gamma^2n/4-1$. Consecutive binomial
coefficients of order $n-1$ grow by a factor of at least four
up to layer $s$ for large $n$, while
$\binom{n-1}r\ge.85\binom nr$ and $V(n,r)\le1.25\binom nr$.
Consequently
\[
 C(n,p)\ge(\gamma/2)\binom{n-1}s>V(n,r)
\]
uniformly for large $n$, contradicting the equal-weight bound.
Applying Lemma~\ref{s-lem:cap-slabs} to the resulting minimizing weights
gives the upper bound $8 C(n,p)$ for all three minima at once.
\end{proof}

\section{A uniform formula for the cap count}\label{s-sec:cap-formula}

The location of $np$ between two consecutive integers matters when $p$
is small. Write
\[
 \delta=np-r\in(0,1],\qquad L(t)=\ln(e/t),\qquad
 T=\min\{r,L(p)/L(\delta)\},
\]
where $e$ is the base of the natural logarithm. We use $\asymp$
for comparison up to absolute positive factors and $\asymp_p$ when
the factors may depend on $p$.

\begin{theorem}\label{s-thm:cap-formula}
Uniformly for $0<p\le (1-1/\sqrt{2})/2$ and all sufficiently large $n$,
\[
 C(n,p)\asymp V(n,r)\min\{1,p+\delta T\}\qquad (r\ge1).
\]
For $r=0$ we have $C(n,p)=1$. The same orders hold for each of the
minimum deficits in Theorem~\ref{s-thm:caps}.
\end{theorem}

For example, if $r\ge1$ and $\delta\le p$, the order is $pV(n,r)$.
At $p=(1+1/(2n))/n$ the minimum deficit stays bounded even though
$V(n,r)=n+1$. If $\delta$ is bounded below, the order is $V(n,r)$.
The logarithm in the intermediate regime comes from the next layer.
Weights that leave few $r$-subsets below the threshold can put many
$(r+1)$-subsets below it.

In the proof we scale the weights to have mean one, so the strict
threshold is $r+\delta$. Assume $r\ge1$ and set
\[
 u=r/n,\qquad B=\binom nr .
\]
Then $p/2\le u<p<.15$, $B\asymp V(n,r)$ and
$V(n,r-1)\le 2uB$ by the ratios of successive layers.

\subsection{A sampling estimate}

\begin{lemma}\label{s-lem:cap-moments}
Let $a_1,\ldots,a_N$ have mean zero and $|a_i|\le M$. Let $X$ be their
sum on a uniformly chosen subset of size $s$, where $N\ge4$ and
$1\le s\le N/2$. Write $\sigma^2=\E X^2$. For an absolute $c>0$
and every $a>0$,
\begin{align}
 \Prob(X<a)&\ge c\min\{1,a/M\},\label{s-eq:cap-range}\\
 \Prob(X\le0)&\ge c\,\sigma^2/(M^2+\sigma^2)
     \quad\text{if }\sigma>0,\label{s-eq:cap-var}\\
 \Prob(X\le0)&\ge s/(304N).\label{s-eq:cap-fraction}
\end{align}
When $M=0$ the minimum in \eqref{s-eq:cap-range} is taken to be one.
\end{lemma}

\begin{proof}
Assume $\sigma>0$, since otherwise the claims are immediate.
Let $A=\sum_i a_i^2$, $B_4=\sum_i a_i^4$, and let $q_j$ denote the
probability that $j$ specified distinct indices are selected. Then
\begin{align*}
 \sigma^2&=(q_1-q_2)A,\\
 \E X^4&=(q_1-7q_2+12q_3-6q_4)B_4
          +3(q_2-2q_3+q_4)A^2 .
\end{align*}
Indeed the terms of the fourth power with one or two distinct indices
give $B_4$ and $3A^2-7B_4$ before multiplication by their inclusion
probabilities, using $\sum_{i\ne j}a_i^3a_j=-B_4$. For three distinct
indices, fix the repeated index $i$. The ordered products on two
distinct other indices sum to $2a_i^2-A$, giving $12B_4-6A^2$
after summing with weights $6a_i^2$. The fourth contribution follows
by subtraction from $(\sum_i a_i)^4=0$.

Since $q_1-q_2\ge q_1/2$, $B_4\le M^2 A$ and $q_j\le q_1^j$,
\[
 \E X^4\le 26 M^2\sigma^2+24\sigma^4.
\]
Dropping negative terms and using $B_4\le A^2$ also gives
$\E X^4\le 19 q_1 A^2$. By H\"older's inequality,
$\E|X|\ge \sigma^3/(\E X^4)^{1/2}$. The negative part has mean
$\E|X|/2$, so Cauchy--Schwarz yields
\[
 \Prob(X\le0)\ge \frac{\sigma^4}{4\E X^4}.
\]
The two fourth moment estimates give \eqref{s-eq:cap-var} and
\eqref{s-eq:cap-fraction}, respectively. Finally
$\Prob(X<a)\ge a^2/(a^2+\sigma^2)$ by applying Markov's inequality to
$(X+\sigma^2/a)^2$ on $\{X\ge a\}$. Use this when $\sigma^2\le aM$
and \eqref{s-eq:cap-var} otherwise to obtain \eqref{s-eq:cap-range}.
\end{proof}

\subsection{The lightest weights when the cap is small}

Fix arbitrary nonnegative weights $w_i$ of mean one. Write $q$ for
the number of subsets of \emph{all} sizes with weight strictly below
$r+\delta$, divided by $B$. By \eqref{s-eq:cap-fraction} at layer $r$,
\begin{equation}\label{s-eq:cap-baseline}
 q\ge u/304.
\end{equation}
For the lower bound in Theorem~\ref{s-thm:cap-formula} we may assume $q$
is smaller than a sufficiently small absolute constant. All constants
in the following bounds are absolute unless a dependence is specified.

Order the weights, breaking ties arbitrarily. Remove
$m=\lfloor 1/(8u)\rfloor$ of the largest. We have $1/16\le mu\le1/8$
by \eqref{s-eq:cap-baseline} and smallness of $q$. A uniform $r$-subset
avoids the removed group with probability at least $7/8$ by a union
bound. Write $\mu_0$ for the remaining mean and $d_0=r(1-\mu_0)\ge0$.
Since the removed mean is at least the largest remaining weight,
\[
 d_0\ge mu\bigl(\max_{\text{remaining }i}w_i-\mu_0\bigr).
\]
The centered remaining entries have magnitude at most $1+16d_0$.
Conditional on avoidance, the cap event for the centered sample sum
is $X<\delta+d_0$, of probability at most $2q$. Hence
\begin{equation}\label{s-eq:cap-truncation}
 \delta+d_0=O(q),\qquad \sigma_0^2=O(q),
\end{equation}
where $\sigma_0^2$ is the variance of the remaining $r$-sample sum.
Indeed \eqref{s-eq:cap-range} first gives
$\delta+d_0\le Cq(1+16d_0)$, so we can absorb the last term. Now
\eqref{s-eq:cap-var} bounds the variance.

Fix a sufficiently large absolute constant $K_0\ge304$ and also remove
the $\ell=\lceil K_0q/u\rceil$ lightest entries. Taking $q$ sufficiently
small in terms of $K_0$, we have by \eqref{s-eq:cap-baseline}
\[
 K_0q\le \ell u\le2K_0q\le1/16.
\]
The middle population has $N=n-m-\ell\ge3n/4$ entries, so the sampling
lemma applies to both remaining populations. Let $\mu$ be the middle
mean and put $d=r(1-\mu)$. We claim that
\begin{equation}\label{s-eq:cap-light}
 U:=u\sum_{\text{light }i}(1-w_i)>\delta/4.
\end{equation}

Suppose instead $U\le\delta/4$. The identity
\[
 (N/n)d=(1-m/n)d_0-U
\]
gives $d\ge-\delta/3$. With $a=\delta+d$ we obtain $a\ge2\delta/3$,
$|d|\le a$ and $d_0\le2a$. The largest middle weight is at most
$1+16d_0$. The smallest is at least the light group mean
$1-U/(\ell u)\ge1-\delta/(4K_0q)$. Thus the absolute centered
middle entries are bounded by
\[
 M=33a+\delta/(4K_0q)\le33a+3a/(8K_0q).
\]
A uniform $r$-subset avoids both removed groups with probability at
least $1-u(m+\ell)>1/2$. Conditional on avoidance, $X<a$ has
probability at most $2q$. By \eqref{s-eq:cap-range}, $a\le CqM$
with $C$ independent of $K_0$. This implies
$1\le33Cq+3C/(8K_0)$, impossible on choosing $K_0$ sufficiently large
and then $q$ sufficiently small. This proves \eqref{s-eq:cap-light}.

We will also use that $|d|=O_{K_0}(q)$, by the identity above,
\eqref{s-eq:cap-truncation} and $0<U\le \ell u$. Every middle sample
of size at most $r$ has sum variance $O(q)$. Indeed the centered sum
of squares of the middle population is at most that of the first
remaining population, by minimizing over the centering constant.
The variance formula in Lemma~\ref{s-lem:cap-moments} now gives the
claim, since $N\ge 3n/4$ and the original variance factor after
the first removal is at least $u/2$.

\subsection{The contribution of the next layer}

If $\delta\le200p$, then $L(p)\le L(\delta)+\ln 200$, so $T$ is bounded
and \eqref{s-eq:cap-baseline} suffices. Assume $\delta>200p$.
We may also assume $q<r\delta/(256K_0)$, since otherwise $T\le r$
already gives the lower bound. Set
\[
 j=\lceil64K_0q/\delta\rceil .
\]
We choose $K_0$ large enough that $64K_0 q/\delta\ge1$, using
\eqref{s-eq:cap-truncation}, whose constants precede this choice.
Then $j\le128K_0 q/\delta\le r/2$ and $j\le\ell$ since
$\delta>200u$.

A uniform $(r+1)$-subset has exactly $j$ light entries and all other
entries in the middle with probability at least
\begin{equation}\label{s-eq:cap-event}
 \tfrac12\binom{\ell}{j}(u/2)^j\ge \tfrac12(\delta/256)^j .
\end{equation}
In fact any specified $j$ light entries are included with probability
at least $(u/2)^j$ because $j\le r/2$. Given their inclusion, the
probability of hitting another removed entry is at most
\[
 \frac{(r+1)(m+\ell)}{n-j}
 \le\frac{2(3/16)}{1-u/2}<\frac12 .
\]
The events with exactly the specified light entries and no heavy
entries are disjoint. Use $\binom{\ell}{j}\ge(\ell/j)^j$ and
$\ell u\ge K_0 q$ for the last inequality in \eqref{s-eq:cap-event}.

Conditional on the group sizes, the light and middle samples are
independent and uniform. The sum of $1-w_i$ over the sampled light
entries has mean $jU/(\ell u)\ge8$ by \eqref{s-eq:cap-light}, and is
at most $j$. Hence it is at least four with probability at least $4/j$.
The middle sample has size $r+1-j\le r$, so its sum has mean within
$O_{K_0}(q)$ of its size and variance $O(q)$. By Chebyshev's inequality
its sum exceeds its size by at most one with probability at least
$1/2$ for small $q$. When both events occur, the total weight is at
most $r-2$.

Thus at least a fraction $(\delta/256)^j/j$ of the $(r+1)$-subsets
belong to the cap. By its total size this fraction is at most
\[
 q\,\frac{\binom nr}{\binom n{r+1}}
   =q\,\frac{r+1}{n-r}\le 3pq .
\]
Taking logarithms and using $q<1$ gives
$L(p)\le C j L(\delta)\le C'(q/\delta)L(\delta)$.
Together with \eqref{s-eq:cap-baseline} and the cases set aside earlier,
this proves the required lower bound.

\subsection{Two weight levels attain the bound}

Equal weights suffice if $p+\delta T$ is bounded below by a fixed
positive constant. Suppose this sum is sufficiently small.
When $\delta\le p$, take one weight zero and all other weights
$n/(n-1)$. Since $p(n-1)\le r$, the count is at most
$2V(n-1,r-1)=O(pB)$.

It remains to treat $\delta>p$, so $T\ge1$. Set
\[
 a=\frac{.01}{T},\qquad
 \ell=\left\lceil\frac{n\delta}{ar+\delta}\right\rceil,\qquad
 \beta=\ell/n,\qquad c=\frac{a\beta}{1-\beta}.
\]
Give $\ell$ entries weight $1-a$ and the rest weight $1+c$.
The mean is one and $rc\ge\delta$. Also
$\beta\le\delta/(ar)+1/n\le2\delta/(ar)$, so $\beta$ is small
and $a+c\le2a$. A cap subset on layer $r$ must hit the light group,
of probability at most $r\beta\le2\delta/a$. The lower layers together
cost at most $2uB$.

On layer $r+j$ with $j\ge1$, the number $Z$ of selected light entries
must satisfy
\[
 (a+c)Z>j-\delta+(r+j)c\ge j .
\]
Hence $Z>j/(2a)$. This is impossible when $T=r$ since $50rj>r+j$.
Otherwise let $s=\lceil j/(2a)\rceil$. If $s\le r+j$, a union bound
over $s$ sample positions gives
\[
 \Prob(Z\ge s)
 \le\binom{r+j}{s}\beta^s
 \le\left(\frac{e(r+j)\beta}{s}\right)^s
 \le(8e\delta)^s
 \le\exp\left(-\frac{jL(\delta)}{4a}\right).
\]
Here $(r+j)/(rj)\le2$ and $\ln(1/(8e\delta))\ge L(\delta)/2$ for
sufficiently small $\delta$, as guaranteed by smallness of $\delta T$.
With $T=L(p)/L(\delta)$ the last bound is $\exp(-25jL(p))$.
The layer size divided by $B$ is at most $(2/p)^j$, so summing over
these layers costs $O(pB)$. This proves the upper bound. All choices
of constants were absolute. For $r=0$ the empty subset and the
example with equal weights give the answer immediately.
Theorem~\ref{s-thm:caps} transfers the estimate to illumination,
completing the proof of Theorem~\ref{s-thm:cap-formula}.

\begin{corollary}\label{s-cor:cap-fixed}
For every fixed $p\in(0,(1-1/\sqrt{2})/2]$ we have
\[
 D_n(p)\asymp_p V(n,r)\asymp_p n^{-1/2}2^{nH(p)}.
\]
The same estimate holds for both other minima in Theorem~\ref{s-thm:caps}.
\end{corollary}
\begin{proof}
The factor in Theorem~\ref{s-thm:cap-formula} lies between $p$ and one.
Use $V(n,r)\asymp\binom nr$, $r=np+O(1)$ and Stirling's formula.
\end{proof}

\section{Vertex stability from half-size cubes}\label{r-sec:cross}

We prove Theorem~\ref{r-thm:cross-stability}. Take $a=.316$ in Section~\ref{r-sec:half}, and put
$\lambda=.5$ throughout this section. The argument is parallel to that of Section~\ref{s-sec:local}, with
other magnitudes. Write $k=2^n-I(K)$, which is nonnegative
by Lemma~\ref{r-lem:half-support}. We will use two different lists at
the same edge. The first distinguishes a point for each of many
labels. The second forces pairs of these points to realize the
full widths of appropriate linear forms.

\subsection{Selecting edges}
The patch of an edge consists of both ends and all labels of
Hamming distance at most two from one of them. A patch succeeds
if all boundary points having a nearest sign there can be illuminated
with fewer directions than the cardinality of the patch.
Choose a maximal disjoint collection of successful patches.
Using the reduced lists together and ordinary signs at every other
label shows that the collection has at most $k$ members.
Every successful patch meets one of the chosen patches. Each of its
ends is then within distance $1+2+2=5$ of a chosen end.

Keep the set $S$ of signs farther than five from all chosen ends.
Thus $|S^c|\le2kV(n,5)$ and all edges incident with $S$ have failed
patches. Fix bit $i$, list it first, and write
$R_i=\{s:(+,s),(-,s)\in S\}$. Take $m=n-1$ and $r=\lceil .20m\rceil-1$.
The hypothesis of Theorem~\ref{r-thm:cross-stability} implies that for
each $i$ fewer than $\binom mr/m$ outside signs are missing from $R_i$.
Consequently
\begin{equation}\label{r-eq:norming}
 \forall y\in\R^{n-1}\quad\exists s\in R_i\quad
 y\cdot s\ge .60\|y\|_1 .
\end{equation}
In fact start with a maximizing sign and flip $r$ consecutive bits
in a uniformly random cyclic ordering. In each ordering the average
value over the $m$ starts is $(1-2r/m)\|y\|_1$, so some start works.
Each start gives a uniform $r$-subset. Thus at least $\binom mr/m$
distinct signs work, also for $r=0$.

\subsection{Two lists and their witnesses}
At a failed patch use ordinary signs at distance two. At each
$j$-neighbor use its own inward sign with magnitudes $b$ in $i$,
$h$ in $j$ and one elsewhere. This leaves room for one free direction
while still saving one light. A point is called residual if it has a
nearest label in the patch and is missed before adding this direction.
We will use the following magnitudes and initial test multipliers.
\[
 \begin{array}{c|ccc}
  &b&h&R\\\hline
  \text{First list, designated end}&1&.316&.583\\
  \text{First list, other end}&.77&.341&.54\\
  \text{Second list, either end}&.853&.315&.585
 \end{array}
\]

Suppose a residual point is nearest a $j$-neighbor. As in
Lemma~\ref{r-lem:half-list}, the ordinary $l$-flip gives $d_l\le1-a=.684$
outside $i,j$. Choose one of the two $j$-neighbors such that in its
reflection $.5+x_i>Rb$. This is possible since
$.583+.77\cdot.54<1$ and $2\cdot.853\cdot.585<1$.
If $Rb<x_i-.5$, increase $R$ to $.5/b$. In this case $x_i>0$,
so the new $i$ entry lies in $[x_i-.5,x_i+.5]$ as well.
In every case $.5\le R\le.65$, hence the entries outside $i,j$
are in their intervals. Further $.184<Rh<.5$, since even the smallest
initial product is $.18414$. Only the $j$ entry may fall short,
by less than $.316$. Lemma~\ref{r-lem:half-support} contradicts the miss.
Thus only endpoint orthants can contain residual points.

Reflect a nearest endpoint to positive. For each $j\ne i$, failure of its
$j$-neighbor supplies a support satisfying
\begin{equation}\label{r-eq:moving}
 S(u)-(1-b)u_i\le(1+h)u_j\qquad(j\ne i).
\end{equation}
Here $u_j>0$ since $S(u)\ge .632N$ by \eqref{r-eq:half-nearest}.
At most one outside coordinate can have depth above $.842$.
Indeed if $j,l$ were two, failure of the ordinary double flip would
give $S(u)\le2(u_j+u_l)$ for some support. At least one entry is
positive, and \eqref{r-eq:half-nearest} would give
$.316N<.158((u_j)_++(u_l)_+)\le.316N$.

Test that possible exceptional bit first, or any outside bit if none
is exceptional. In \eqref{r-eq:half-support} all terms other than the
$j$ term are bounded above by $.5/b$ times the signed entries
weighted by $b$ in $i$ and one elsewhere. For negative entries
outside $i,j$ use $1.5-.842=.658>.5/.77$. Hence
$.316 u_j\le(.5-d_j)u_j+(.5/b)h u_j$, giving
\begin{equation}\label{r-eq:outside}
 d_j\le .184+.5h/b .
\end{equation}
This bound is below $.842$, so all other outside bits can be treated
in the same way. The three bounds in table order are $.342$,
less than $.406$, and less than $.369$.

For the first list take the free inward sign at the other end with
$i$ magnitude $.169$. In the other endpoint orthant multiply by
$1.094$. This works by Lemma~\ref{r-lem:half-support} because
$1.5-.406=1.094$ and $.184<1.094\cdot.169<.5$.
Thus a miss at the designated end satisfies $S(u)\le1.169u_i$
for some support, giving $d_i\le.2685$ by \eqref{r-eq:half-nearest}.
All scales $\phi_l=.5-d_l$ are positive and every bit has a witness
with $S(u)\le1.316u_l$. By Lemma~\ref{r-lem:half-compare} the point
is unique for each such label. Designating $w\in S$ at every incident
edge gives a single representative $p_w$ with, for each $l$ separately,
\begin{equation}\label{r-eq:strong}
 d_l(p_w)\le .2685<\gamma=.269,\qquad
 \exists u^{(l)}\text{ supporting at }p_w\quad
 S(u^{(l)})\le 1.169u^{(l)}_l .
\end{equation}

\subsection{Where the second list can fail}
For $s\in R_i$ let $X_s$ consist of all residual points of the second
list. It is compact by openness of illumination. It is nonempty and
cannot be illuminated by one direction, since the patch failed.
Take $x\in X_s$, reflect a nearest endpoint $w$ to positive and put
$p=p_w$. In \eqref{r-eq:half-allowance} the test at $p$ has margin
$.316-.169=.147$. At $x$ in every outside bit the margin is $.001$
and the reduction is $A=.147$. In what follows $b$ denotes a
displacement.

\begin{lemma}\label{r-lem:motion}
In these reflected coordinates, $b=p_i-x_i\ge0$ and
\[
 \|x_{\rm out}-p_{\rm out}\|_\infty\le1.33b,\qquad
 d_j(x)\le\eta=.369\quad(j\ne i),
\]
where $\mathrm{out}$ denotes the coordinates other than $i$.
\end{lemma}
\begin{proof}
Suppose $x_i>p_i$. All scales at both points are positive. Form $M$
as in the proof of Lemma~\ref{r-lem:half-compare}. By the same
comparison using \eqref{r-eq:strong},
$p$ cannot be smaller in a maximizing coordinate. Thus some outside
$j$ maximizes with $x_j<p_j$. At $p$ use the strong test in $i$.
Support bounds $u_i(x_i-p_i)$ by the sum of
$|u_l|\,|x_l-p_l|$ over $l\ne i$. By \eqref{r-eq:half-allowance} this gives
\[
 x_i-p_i\le M(\phi_i(p)-.147).
\]
At $x$ take the witness \eqref{r-eq:moving} in $j$. In
\eqref{r-eq:half-allowance}, if $u_i>0$, the coefficient of $|u_i|$ is
$\lambda+d_i(x)-A\ge\phi_i(p)-.147$. This covers the adverse
$i$ displacement divided by $M$. If $u_i<0$ the displacement is
favorable and the coefficient $\phi_i(x)+A$ is positive.
The other displacements outside $j$ cost at most $M\phi_l(x)$ per
unit mass. Since $p_j-x_j=M\phi_j(x)$ the strict margin
$.001$ implies $u\cdot(p-x)>0$, a contradiction.

We now have $b\ge0$. For the outside displacements put
\[
 F=\max_{l\ne i}\frac{(p_l-x_l)_+}{\phi_l(p)},\qquad
 P=\max_{l\ne i}\frac{(x_l-p_l)_+}{\phi_l(p)},\qquad
 B=\frac b{\min\{\lambda+d_i(p),\phi_i(p)+A\}} .
\]
Here $F<1$ by \eqref{r-eq:outside}. We show $\max(F,P)\le B$.
For $P>0$ take a maximizing bit and its strong witness at $p$.
In \eqref{r-eq:half-allowance} the adverse $i$ term occurs for $u_i>0$
with allowance $(\lambda+d_i(p))u_i$. The other positive coefficients
cost at most $F$ times their allowances, the negative ones at most $P$
times theirs. Thus $P>\max\{F,b/(\lambda+d_i(p))\}$ would give
$u\cdot(x-p)>0$ by the strict margin. Consequently
$P\le\max\{F,b/(\lambda+d_i(p))\}$.

If $F>B$, then $P\le F$. Take $j$ attaining $F$ and put $H_0=1/F-1>0$.
Then $H_0(p_j-x_j)=\phi_j(x)$, and for every other outside coordinate
\[
 H_0|p_l-x_l|\le(1-F)\phi_l(p)\le\phi_l(x).
\]
Also $H_0 b<\phi_i(p)+A-b=\phi_i(x)+A$, including for $b=0$.
In \eqref{r-eq:half-allowance} at $x$ for the witness in $j$ this last
estimate covers every negative $i$ coefficient. Positive $i$ coefficients
are favorable with positive allowance $\lambda+d_i(x)-A$.
Thus $H_0 u\cdot(p-x)>0$, again impossible. This proves the desired
bound without assuming $\phi_i(x)>0$ in this case.

The denominator of $B$ is at least $.5-.269+.147=.378$ by
\eqref{r-eq:strong}. Thus the motion is at most $.5b/.378\le1.33b$.
The depth bound was proved in \eqref{r-eq:outside}.
\end{proof}

Return to the original coordinates and denote the two representatives
by $p_s^+,p_s^-$. For any row $f=(1,q)$ with $\|q\|_1\le.584$,
\begin{equation}\label{r-eq:between}
 f\cdot p_s^-\le f\cdot x\le f\cdot p_s^+\qquad(x\in X_s).
\end{equation}
On the side of the nearest end the outside cost is at most
$.584\cdot1.33b\le b$. For the opposite end the $i$ gap is at least
$1-\gamma$ and the outside cost is at most $.584\eta$.

\subsection{Balanced supports and a common row}
For each $s\in R_i$, consider all Euclidean unit supports at points
of $X_s$. This set is compact by closedness of the support relation.
Its convex hull contains zero, since otherwise strict separation
provides one direction illuminating all of $X_s$. Absorb the positive
weights of a finite combination giving zero into the supports. Write
them as $(t_j,v_j)$ at points $x_j\in X_s$, with $t_j$ the $i$ entry.
They cannot all have $t_j=0$. Indeed in this case each $v_j\cdot s>0$
by the ordinary inward sign test. Rescale together so that
\[
 \sum_j(t_j,v_j)=0,\qquad
 \sum_{t_j>0}t_j=\sum_{t_j<0}|t_j|=1 .
\]
Let $L_s=\sum_j h_K((t_j,v_j))$, $T_s=\sum_j\|v_j\|_1$ and
$W(f)=h_K(f)+h_K(-f)$. Form $g_s=(1,q_s)$ by summing the positive-$t$
supports and half of each zero-$t$ support. The complementary sum
is $-g_s$, giving $2\|q_s\|_1\le T_s$ by the triangle inequality and
$W(g_s)\le L_s$ by subadditivity. The inner region gives a lower bound
on $L_s$ by retaining $a|t_j|$ from the crosspolytope term of each support. For the upper bound sum the products at $x_j$, subtracting
the common outside vector $(1-\eta/2)s$ since $\sum_jv_j=0$.
By Lemma~\ref{r-lem:motion},
\[
 \lambda(2+T_s)+2a\le L_s\le2+\tfrac\eta2 T_s,\qquad
 \|q_s\|_1\le\frac{.5-a}{\lambda-\eta/2}<.584 .
\]

Define $\ell_s(f)=f\cdot(p_s^+-p_s^-)$ and
$m(f)=\min_{s\in R_i}\ell_s(f)$. There is a convex combination
$f=\sum_s\pi_s g_s$ using only labels with $\ell_s(f)=m(f)$.
Indeed for each probability vector $\pi$ form $f$ by this formula,
put $\bar\ell=\sum_s\pi_s\ell_s(f)$ and let
$c_s=(\bar\ell-\ell_s(f))_+$. The continuous simplex map
$\pi\mapsto(\pi+c)/(1+\sum_s c_s)$ has a fixed point by Brouwer's
theorem. At a fixed point $c_s=\pi_s\sum_t c_t$. A positive sum would
put every positive-weight value strictly below its own weighted mean.
Thus the sum vanishes, proving the assertion.

\subsection{Full width on every retained pair}
Write $f=(1,q)$ for this row. Its outside norm is below $.584$.
Let $D=W(f)-m(f)\ge0$. For each $s$ with $\pi_s>0$, take the supports
above and put $r_j=v_j-t_j q$, $J_s=\sum_j\|r_j\|_1$.
Then $\sum_j r_j=0$. By \eqref{r-eq:between} and the normalization of
both signed masses we have $\sum_j t_j f\cdot x_j\le m(f)$.
Subtracting $(1-\eta/2)s$ for the remaining terms gives
\begin{equation}\label{r-eq:width-upper}
 L_s\le m(f)+(\eta/2)J_s .
\end{equation}

Conversely, for each $j$ separately choose $w\in R_i$ with
$r_j\cdot w\ge .60\|r_j\|_1$ by \eqref{r-eq:norming}.
The outside parts of both $p_w^\pm$ lie within $\gamma/2$ in maximum
norm of $(1-\gamma/2)w$ by \eqref{r-eq:strong}. For $t_j\ge0$ test the
support value at $p_w^+$ and $h_K(-f)$ at $p_w^-$. This gives
\[
 h_K((t_j,v_j))+t_j h_K(-f)
 \ge t_j\ell_w(f)+r_j\cdot(p_w^+)_{\rm out}
 \ge t_j m(f)+c_0\|r_j\|_1 ,
 \quad c_0=.60(1-\gamma/2)-\gamma/2=.3848 .
\]
For $t_j<0$ test at $p_w^-$ and add $|t_j|h_K(f)$ tested at $p_w^+$.
This gives the same last bound with $|t_j|$. Summing and using
\eqref{r-eq:width-upper} yields
\[
 L_s+W(f)\ge2m(f)+c_0 J_s,\qquad D\ge(c_0-\eta/2)J_s .
\]
On the other hand, convexity of width gives
$W(f)\le\sum_s\pi_s W(g_s)\le\sum_s\pi_s L_s$. Consequently
\[
 (c_0-\eta/2)\sum_s\pi_s J_s\le D
 \le(\eta/2)\sum_s\pi_s J_s .
\]
Since $.3848=c_0>\eta=.369$, we obtain $D=0$.

\begin{proof}[Proof of the finite assertion in Theorem~\ref{r-thm:cross-stability}]
Every pair over $R_i$ now attains the full width, since its separation
lies between $m(f)$ and $W(f)$. Thus the two points attain the two
supporting planes in their respective order. Choose such a row for
each $i$. The matrix has diagonal one and off-diagonal absolute
row sums below $.584$, so is invertible by strict diagonal dominance.
Rescale and translate each output coordinate to have range $[-1,1]$.
Every $w\in S$ with all neighbors in $S$ is now the image of its
representative $p_w$. All other labels lie within distance six of a
chosen endpoint, so there are at most $2kV(n,6)$ of them.
\end{proof}

\subsection{Counting missing vertices}
It remains to compare the deficit with the number of missing vertices in the recovered frame. For this we
use Lemmas~\ref{s-lem:frame-volume} and~\ref{s-lem:frame-service}.

\begin{proof}[Completion of the proof of Theorem~\ref{r-thm:cross-stability}]
Let $H(t)=-t\log_2 t-(1-t)\log_2(1-t)$ be binary entropy.
Stirling's formula gives
$\log_2\binom{n-1}{r}=nH(.20)+O(\log n)$ with $H(.20)>.721$.
Since $V(n,5)$ and $V(n,6)$ grow polynomially, for large $n$ and
$k\le2^{.72n}$ the finite assertion applies and gives a frame with
$h\le2^{.721n}$. If $k\le2^{.605n}$ we have $h\le2^{.606n}$.
In both cases $h<2^n/324$ for large $n$, so the frame is the unique
enclosing parallelotope of minimum volume by
Lemma~\ref{s-lem:frame-volume} and affine invariance of volume ratios.

Use $q=16$ colors in the first case and $q=4$ in the second.
Work in $[0,1]^n$, with the notation of Section~\ref{s-sec:frame}. Every present vertex requires its own direction,
giving $k\le h$. One parity contains at least $h/2$ missing vertices,
so $h\le2\alpha$. We check \eqref{s-eq:frame-loss} with
$m=n-\lceil n/q\rceil$. Otherwise start at a maximizing sign for $u$
and flip a uniform $\lfloor .249d\rfloor$-subset of the $d=n-|J|$
bits outside $J$. The expected loss from the cube maximum is at most
$.996L(u)$. By Markov's inequality a fraction at least $.004$ have
loss strictly less than $L(u)$, hence are absent. This is impossible
since $d\ge(1-1/q)n-1$ and
\[
 \log_2\binom d{\lfloor.249d\rfloor}=dH(.249)+O(\log d),\qquad
 \tfrac{15}{16}H(.249)>.75,\qquad \tfrac34 H(.249)>.607 .
\]
Distribute the $n$ coordinate labels as evenly as possible among the
elements of a binary vector space of cardinality $q$. Color a vertex
by the sum of the labels on its one bits. The colors of its neighbors
are a translate of the coordinate labels, so each color occurs at most
$\lceil n/q\rceil$ times. The largest color class in a maximum
independent missing family thus saves at least $\alpha/q$ directions
by Lemma~\ref{s-lem:frame-service}. Hence $h\le2qk$, as claimed.
\end{proof}

\part{Truncated cubes in high dimensions}\label{part:truncated}

\section{Universal lists and rigidity for truncated cubes}\label{t-sec:open}

In this part we study another class of bodies in high dimensions. They lie inside
$Q_m=[-1,1]^m$, or in a product of $Q_m$ with a parallelotope $B$, and their inner core is not a
scaled cube but the $\ell_1$-truncated cube
\[
C(\alpha) := \Bigl\{x\in Q_m : \sum_{i=1}^m |x_i| \le \alpha m\Bigr\}
\qquad (0<\alpha<1).
\]
Notice that $C(\alpha)$ contains $\alpha Q_m$ and has exponentially
smaller volume than $Q_m$ when $\alpha$ is small. To measure how many
fixed directions suffice universally for all convex bodies $F$ with
$C(\alpha)\subseteq F\subseteq Q_m$, let $N_m(\alpha)$ denote the
minimum cardinality of a finite list $\mathcal{L}\subset\R^m\setminus\{0\}$
that illuminates every compact convex body $F$ satisfying
$C(\alpha)\subseteq F\subseteq Q_m$. Define
\[
Z(\lambda) := \frac{2-e^{-\lambda}}{2(1+\lambda)} \quad (\lambda\ge 0),
\qquad
R(\alpha) := \max_{\lambda\ge 0} \frac{e^{-\lambda\alpha}}{Z(\lambda)},
\qquad
\alpha^* := \sup_{\lambda>0}\frac{1}{\lambda}\ln\frac{1+\lambda}{2-e^{-\lambda}}.
\]
As we prove in Section~\ref{t-sec:tilt}, the threshold $\alpha^*$ obeys
$0.20 < \alpha^* < 1/4$.

\begin{theorem}[Exact exponential rate for universal lists]\label{t-thm:rate}
Fix $0<\alpha<1$.
\begin{enumerate}
\item[\textup{(a)}] There exist positive constants $c_\alpha, C_\alpha$
depending only on $\alpha$ such that for all sufficiently large $m$,
\[
c_\alpha\,\frac{R(\alpha)^m}{m} \;\le\; N_m(\alpha) \;\le\; C_\alpha\, m^3(\ln m)\, R(\alpha)^m.
\]
In particular, $\lim_{m\to\infty} N_m(\alpha)^{1/m} = R(\alpha)$, and
$R(\alpha)=2$ if and only if $\alpha\ge \alpha^*$.
\item[\textup{(b)}] For every $\alpha\in(\alpha^*,1)$ (in particular
$\alpha=1/4$), there exists a constant $c=c(\alpha)>0$ such that for all
sufficiently large $m$,
\[
N_m(\alpha) \;\le\; 2^m\bigl(1 + e^{-cm}\bigr).
\]
Consequently, for every compact convex body $B\subset\R^d$ ($d\ge 1$)
and every compact convex body $K\subset\R^{d+m}$ satisfying
$B\times C(\alpha)\subseteq K\subseteq B\times Q_m$,
\[
I(K) \;\le\; I(B)\,2^m\bigl(1 + e^{-cm}\bigr).
\]
In particular, whenever $I(B)\le 2^d-1$ and $d\ln 2\le cm$, one has
strict inequality $I(K)<2^{d+m}$.
\end{enumerate}
\end{theorem}

At $\alpha>\alpha^*$, universal lists have exponential rate $2$ with
exponentially small relative overhead, yet cannot in general drop down
to $2^m$ (as shown in Remark~\ref{t-rem:no-2m}, at $\alpha=1/4$ no
universal list of $2^m$ directions suffices for any $m\ge 5$). By
allowing the direction list to depend on the missing vertices of each
vertex fiber, we remove the exponential overhead completely and
establish explicit savings and exact parallelotope rigidity for every
$\alpha>\alpha^*$.

\begin{theorem}[Sharp bound and rigidity for $B\times C(\alpha)$]\label{t-thm:exactcore}
Fix $\alpha\in(\alpha^*,1)$. There exists $m_0=m_0(\alpha)$ such that
for all $m\ge m_0$, every $d$-dimensional parallelotope $B$ ($d\ge 0$,
where $d=0$ denotes a point), and every compact convex body
$K\subset\R^{d+m}$ satisfying
\[
B\times C(\alpha) \subseteq K \subseteq B\times Q_m,
\]
writing $N_{\mathrm{nf}}$ for the number of base vertices $b\in\ext B$
whose fiber $K_b=\{x\in Q_m:(b,x)\in K\}$ is a proper subset of $Q_m$,
we have
\[
I(K) \;\le\; 2^{d+m} - \Bigl\lceil \frac{N_{\mathrm{nf}}}{2}\Bigr\rceil.
\]
In particular, $I(K)\le 2^{d+m}$, with equality if and only if
$K=B\times Q_m$.
\end{theorem}

Observe that $C(\alpha)$ meets the facets of $Q_m$ (for instance at
points with one coordinate $\pm 1$ and all others $0$ whenever
$\alpha m\ge 1$). Our final
theorem of this part eliminates even this contact hypothesis by shrinking $C(\alpha)$
uniformly by a factor $1-\delta$ strictly inside the interior of $Q_m$,
and combines bounded-step sign extrapolation with
Corollary~\ref{r-thm:centered} to obtain the exact parallelotope rigidity
characterization.

\begin{theorem}[Robust gap theorem and parallelotope rigidity]\label{t-thm:robust}
Fix $\alpha\in(\alpha^*,1)$ (for instance $\alpha=1/4$). There exist
constants $0<\delta<T<1$ and $m_0$, depending only on $\alpha$, with the
following property. For all $m\ge m_0$, every $d$-dimensional
parallelotope $B$ ($d\ge 0$, including a point base), and every compact
convex body $K\subset\R^{d+m}$ satisfying
\[
B\times (1-\delta)C(\alpha) \subseteq K \subseteq B\times Q_m,
\]
writing $N_T$ for the number of base vertices $b\in\ext B$ whose fiber
$K_b$ has $\max_{v\in\{\pm 1\}^m}\dist_\infty(v,K_b)\ge T$, one has
\[
I(K) \;\le\; 2^{d+m} - \Bigl\lceil \frac{N_T}{2}\Bigr\rceil.
\]
In particular, $I(K)\le 2^{d+m}$, with equality $I(K)=2^{d+m}$ if and
only if $K$ is a $(d+m)$-dimensional parallelotope.
\end{theorem}

Notice that in Theorem~\ref{t-thm:robust}, equality $I(K)=2^{d+m}$ does
not force $K=B\times Q_m$ because any slightly smaller parallelotope
$K\subsetneq B\times Q_m$ containing $B\times (1-\delta)C(\alpha)$ also
attains $I(K)=2^{d+m}$; the theorem identifies parallelotopes as the
exact equality class.

\paragraph{Convention.}
In this part it is more natural to specify a direction $v\in\R^m$ by \emph{subtraction}: it
illuminates $x$ if $x-tv\in\intr K$ for some $t>0$. So a point $x\in Q_m$ moves away from a matching
sign $w\in\{\pm 1\}^m$ by subtracting $tw$.

\section{The constant-integral tilted law and the threshold \texorpdfstring{$\alpha^*$}{alpha*}}\label{t-sec:tilt}

We work in $Q_m=[-1,1]^m$. Recall that in this part a direction $v\in\R^m\setminus\{0\}$ illuminates
$x\in\bd F$ if $x-sv\in\intr F$ for some $s>0$.

For each $\lambda>0$, define the symmetric probability measure $\mu_\lambda$
on $[-1,1]$ consisting of point masses of weight $\frac{1}{2(1+\lambda)}$
at each endpoint $\pm 1$ together with constant Lebesgue density
$\frac{\lambda}{2(1+\lambda)}$ on $(-1,1)$. Its total mass is
$\frac{1}{1+\lambda} + \frac{2\lambda}{2(1+\lambda)} = 1$.

For a target coordinate $x\in[-1,1]$, define the \emph{eligible set}
$E(x)\subseteq[-1,1]$ as follows:
\begin{itemize}
\item if $x\in(0,1]$, set $E(x) := (x-1,1]$ (including the atom $+1$ and
  excluding the atom $-1$);
\item if $x\in[-1,0)$, set $E(x) := [-1,x+1)$ (including the atom $-1$
  and excluding the atom $+1$);
\item if $x=0$, set $E_+(0) := (-1,1]$ and $E_-(0) := [-1,1)$; we use
  $E(0):=E_+(0)$ in Section~\ref{t-sec:rate}, and an independent fair
  choice between $E_+(0)$ and $E_-(0)$ in
  Sections~\ref{t-sec:exactcore}--\ref{t-sec:robust}.
\end{itemize}
We also write $E_{\pm}(u):=E(u)$ for $u\ne0$ and $E_{\pm}(0):=E_+(0)\cup E_-(0)=[-1,1]$.

\begin{lemma}[Constant exponential integral and tilted moments]\label{t-lem:constint}
Let $\lambda>0$ and $Z(\lambda) := \frac{2-e^{-\lambda}}{2(1+\lambda)}$.
\begin{enumerate}
\item[\textup{(a)}] For every $x\in[-1,1]$ (and for both $E_+(0)$ and
  $E_-(0)$ at $x=0$),
  \[
  \int_{E(x)} e^{-\lambda|x-v|}\,d\mu_\lambda(v) \;=\; Z(\lambda).
  \]
  More generally, for every $y\in\R$,
  \begin{equation}\label{t-eq:lower-int}
  \int_{|x-y|<1} e^{-\lambda|x-y|}\,d\mu_\lambda(x) \;\le\; Z(\lambda),
  \end{equation}
  and at $y=0$ the bound~\eqref{t-eq:lower-int} remains valid (with
  equality) when either one of the two endpoint atoms $\pm 1$ is
  adjoined to $(-1,1)$.
\item[\textup{(b)}] Let $\nu_{\lambda,x}$ be the probability measure on
  $E(x)$ with density $Z(\lambda)^{-1} e^{-\lambda|x-v|}\,d\mu_\lambda(v)$,
  and let $A(\lambda,x) := \int |x-v|\,d\nu_{\lambda,x}(v)$ be its mean
  error. Then $A(\lambda,x)$ depends only on $(\lambda,|x|)$, is
  continuous on $(0,\infty)\times[-1,1]$, satisfies
  $\lim_{\lambda\to 0^+} A(\lambda,x) = 1-|x|$ uniformly in $x\in[-1,1]$,
  and satisfies $\lim_{\lambda\to\infty} A(\lambda,x) = 0$ uniformly in
  $x\in[-1,1]$.
\item[\textup{(c)}] For $u\in(0,1]$, the probability that
  $V\sim\nu_{\lambda,u}$ is negative is
  \[
  p_-(\lambda,u) \;=\; \frac{e^{-\lambda u}-e^{-\lambda}}{2-e^{-\lambda}},
  \]
  \[
  m(\lambda,u) := \E[\sgn(V)] = 1 - 2p_-(\lambda,u)
  \]
  satisfies $m(\lambda,1)=1$, $\lim_{u\to 0^+} m(\lambda,u) =
  e^{-\lambda}/(2-e^{-\lambda}) > 0$, and
  \begin{equation}\label{t-eq:chord}
  m(\lambda,u) \;\ge\; u + \frac{e^{-\lambda}}{2-e^{-\lambda}}(1-u)
  \qquad \text{for all } u\in(0,1].
  \end{equation}
  At $u=0$, choosing $E_+(0)$ or $E_-(0)$ with equal probability $1/2$
  gives $\E[\sgn(V)]=0$ without altering the distribution of $|V|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By symmetry assume $x\in[0,1]$ and $E(x)=(x-1,1]$. Integrating directly,
\begin{align*}
\int_{(x-1,1]} e^{-\lambda|x-v|}\,d\mu_\lambda(v)
&= \frac{1}{2(1+\lambda)} e^{-\lambda(1-x)}
  + \frac{\lambda}{2(1+\lambda)}\int_{x-1}^x e^{-\lambda(x-v)}\,dv
  + \frac{\lambda}{2(1+\lambda)}\int_x^1 e^{-\lambda(v-x)}\,dv \\
&= \frac{e^{-\lambda(1-x)} + (1-e^{-\lambda}) + (1-e^{-\lambda(1-x)})}{2(1+\lambda)}
= \frac{2-e^{-\lambda}}{2(1+\lambda)} = Z(\lambda).
\end{align*}
For~\eqref{t-eq:lower-int}, by symmetry assume $y\ge 0$. If $0<y\le 1$,
the set $\{x\in[-1,1]:|x-y|<1\}$ is precisely $(y-1,1]$, giving equality
with $Z(\lambda)$. If $y=0$, $\{x:|x|<1\}=(-1,1)$, and adjoining the
single atom $+1$ gives $E_+(0)$ and hence exact value $Z(\lambda)$. If
$y>1$, then $\{x\in[-1,1]:|x-y|<1\} = (y-1,1]\subseteq(0,1]$ (empty when $y\ge2$) and
$|x-y|=y-x > 1-x = |x-1|$ for all $x\in(y-1,1]$, so the integral is
strictly smaller than its value $Z(\lambda)$ at $y=1$.

(b) Symmetry in $x$ is immediate, and continuity on $(0,\infty)\times[-1,1]$
follows from the explicit elementary integral for $A(\lambda,x)$. As
$\lambda\to 0^+$, the continuous density has total weight
$\lambda/(1+\lambda)\to 0$ and the eligible atom (of weight
$1/(2(1+\lambda))$) has error $1-|x|$ while $Z(\lambda)\to 1/2$, so
$A(\lambda,x)\to 1-|x|$ uniformly in $x\in[-1,1]$. For large $\lambda$,
using $\int_0^\infty y e^{-\lambda y}\,dy = \lambda^{-2}$ and
$\sup_{y\ge 0} y e^{-\lambda y} = (e\lambda)^{-1}$,
\[
A(\lambda,x)
\;\le\; \frac{1}{2(1+\lambda)Z(\lambda)}
\Bigl(\frac{1}{e\lambda} + 2\lambda\cdot\frac{1}{\lambda^2}\Bigr)
\;=\; \frac{2+e^{-1}}{\lambda(2-e^{-\lambda})}
\;\longrightarrow\; 0
\]
uniformly in $x\in[-1,1]$.

(c) For $u\in(0,1]$, the negative part of $E(u)$ is $(u-1,0)$, which
contains no atom, so
\[
p_-(\lambda,u)
= \frac{1}{Z(\lambda)}\frac{\lambda}{2(1+\lambda)}\int_{u-1}^0 e^{-\lambda(u-v)}\,dv
= \frac{e^{-\lambda u}-e^{-\lambda}}{2-e^{-\lambda}}.
\]
Hence $m(\lambda,u) = \frac{2+e^{-\lambda}-2e^{-\lambda u}}{2-e^{-\lambda}}$.
This gives $m(\lambda,1)=1$, $\lim_{u\to 0^+}m(\lambda,u) =
e^{-\lambda}/(2-e^{-\lambda}) > 0$, and
$\partial_u^2 m(\lambda,u) = -2\lambda^2 e^{-\lambda u}/(2-e^{-\lambda}) < 0$.
Extend this formula continuously to $u=0$ by its limit there. The extended function is concave
on $[0,1]$, which yields the chord bound~\eqref{t-eq:chord}. The limit is positive and must not be
confused with the sign mean of the fair choice at $u=0$. Finally, at $u=0$, $E_-(0)=-E_+(0)$ so a fair
choice between them produces a symmetric law with sign mean $0$ and the
same distribution of $|V|$.
\end{proof}

\begin{lemma}[Bounds on $\alpha^*$ and properties of $R(\alpha)$]\label{t-lem:alphastar}
Recall $\alpha^* = \sup_{\lambda>0} L(\lambda)$, where
$L(\lambda) := -\lambda^{-1}\ln(2Z(\lambda)) =
\lambda^{-1}\ln\frac{1+\lambda}{2-e^{-\lambda}}$. Then:
\begin{enumerate}
\item[\textup{(a)}] $\lim_{\lambda\to 0^+} L(\lambda) = 0$ and
  $\lim_{\lambda\to\infty} L(\lambda) = 0$.
\item[\textup{(b)}] $0.20 < \alpha^* < \frac{1}{4}$.
\item[\textup{(c)}] For every $\alpha\in(0,1)$, the maximum defining
  $R(\alpha)=\max_{\lambda\ge 0} e^{-\lambda\alpha}/Z(\lambda)$ is
  attained, satisfies $R(\alpha)\ge 2$, and equals $2$ if and only if
  $\alpha\ge\alpha^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\lambda\to 0^+$, $2-e^{-\lambda} = 1+\lambda-\lambda^2/2+O(\lambda^3)$,
so $\frac{1+\lambda}{2-e^{-\lambda}} = 1+\lambda^2/2+O(\lambda^3)$ and
$L(\lambda)=\lambda/2+O(\lambda^2)\to 0$. As $\lambda\to\infty$,
$L(\lambda)\le \lambda^{-1}\ln(1+\lambda)\to 0$.

(b) For the lower bound, take $\lambda=2$. We have
$2-e^{-2}<2$, and since $e^{0.4} < 1+0.4+0.08+0.011+0.002 = 1.493 < 3/2$,
we have $\ln(3/2)>0.4$, whence
$\alpha^* \ge L(2) > \frac{1}{2}\ln(3/2) > 0.20$.

For the upper bound, we show $e^{\lambda/4}(2-e^{-\lambda}) > 1+\lambda$
for all $\lambda>0$, i.e., $2e^u - 1 - 4u > e^{-3u}$ for all $u:=\lambda/4>0$.
If $0<u\le 1/2$, then by Taylor's series $2e^u > 2+2u+u^2$, so
$2e^u-1-4u > (1-u)^2$. By concavity of $\ln(1-u)$ on $[0,1/2]$,
$\ln(1-u)\ge -(2\ln 2)u$, and since $2\ln 2 < 1.4 < 3/2$ (as
$e^{0.7} > 1+0.7+0.245+0.057 = 2.002 > 2$), we obtain
$(1-u)^2 \ge e^{-(4\ln 2)u} > e^{-3u}$. If $u\ge 1/2$, the convex
function $f(u)=2e^u-1-4u$ achieves its global minimum at $u=\ln 2$,
where $f(\ln 2)=3-4\ln 2$. Using $e^{0.6935} > 1+0.6935+\frac{0.6935^2}{2}
+\frac{0.6935^3}{6}+\frac{0.6935^4}{24}+\frac{0.6935^5}{120} > 2.0005 > 2$
gives $\ln 2 < 0.6935$ and thus $3-4\ln 2 > 0.226$. Meanwhile,
$e^{3/2} > 1 + \frac{3}{2} + \frac{9}{8} + \frac{9}{16} + \frac{27}{128}
+ \frac{81}{1280} = \frac{5711}{1280} > 4.46$, so
$e^{-3u}\le e^{-3/2} < \frac{1}{4.46} < 0.225 < 0.226 < 3-4\ln 2$.
Thus $L(\lambda)<1/4$ for all $\lambda>0$; by~(a) and continuity,
$\alpha^*=\max_{\lambda>0} L(\lambda) < 1/4$.

(c) Write $e^{-\lambda\alpha}/Z(\lambda) = 2\exp(\lambda(L(\lambda)-\alpha))$
for $\lambda>0$, and $1/Z(0)=2$ at $\lambda=0$. Since
$L(\lambda)\to 0<\alpha$ as $\lambda\to\infty$, the continuous function
$\lambda\mapsto e^{-\lambda\alpha}/Z(\lambda)$ tends to $0$ as
$\lambda\to\infty$, so its maximum $R(\alpha)$ is attained on
$[0,\infty)$. Clearly $R(\alpha)\ge 1/Z(0)=2$, with $R(\alpha)=2$ iff
$L(\lambda)\le\alpha$ for all $\lambda>0$, i.e., iff $\alpha\ge\alpha^*$.
\end{proof}

\section{Exact exponential rate for universal lists: proof of Theorem~\ref{t-thm:rate}}\label{t-sec:rate}

We begin by characterizing universal lists for the class
$\{F\subseteq Q_m \text{ compact convex} : C(\alpha)\subseteq F\}$
purely in terms of stepping into $\intr C(\alpha)$.

\begin{lemma}[Universal list equivalence]\label{t-lem:univ-equiv}
A finite set $\mathcal{L}\subset\R^m\setminus\{0\}$ illuminates every
compact convex body $F$ with $C(\alpha)\subseteq F\subseteq Q_m$ if and
only if for every $x\in Q_m$, there exist $v\in\mathcal{L}$ and $s>0$
such that $x-sv\in\intr C(\alpha)$.
\end{lemma}

\begin{proof}
Sufficiency is immediate since $\intr C(\alpha)\subseteq\intr F$.
For necessity, fix $x\in Q_m$ and consider $F:=\conv(\{x\}\cup C(\alpha))$.
If $x\in\intr C(\alpha)$, any $v\in\mathcal{L}$ with sufficiently small
$s>0$ works. Otherwise $x\in\bd F$, so some $v\in\mathcal{L}$ and $s>0$
satisfy $y:=x-sv\in\intr F$. Since $0\in\intr C(\alpha)\subseteq\intr F$,
there exists $\varepsilon>0$ such that $y':=(1+\varepsilon)y\in F$.
Write $y'=(1-\theta)x+\theta c$ with $\theta\in[0,1]$ and $c\in C(\alpha)$.
Then
\[
y = \frac{1}{1+\varepsilon}y' + \frac{\varepsilon}{1+\varepsilon}\cdot 0
  = \frac{1-\theta}{1+\varepsilon}x
    + \frac{\theta+\varepsilon}{1+\varepsilon}\, c',
\qquad
c' := \frac{\theta}{\theta+\varepsilon}c
    + \frac{\varepsilon}{\theta+\varepsilon}\cdot 0.
\]
Since $c\in C(\alpha)$, $0\in\intr C(\alpha)$, and
$\varepsilon/(\theta+\varepsilon)>0$, we have $c'\in\intr C(\alpha)$.
Setting $\gamma:=(\theta+\varepsilon)/(1+\varepsilon)>0$, we obtain
$c' = x - (s/\gamma)v\in\intr C(\alpha)$ with $s':=s/\gamma>0$.
\end{proof}

\begin{remark}[No universal list of size $2^m$ at $\alpha=1/4$]\label{t-rem:no-2m}
For every $m\ge 5$, no list $\mathcal{L}$ of $2^m$ directions illuminates
every compact convex body $F$ with $C(1/4)\subseteq F\subseteq Q_m$.
Indeed, if $|\mathcal{L}|=2^m$ were universal, then illuminating $Q_m$
would force each $w\in\{\pm 1\}^m$ to be illuminated by a unique
$v\in\mathcal{L}$ of matching strict sign. By Lemma~\ref{t-lem:univ-equiv},
rescaling each $v\in\mathcal{L}$ so that $w-v\in\intr C(1/4)$ yields
$\sum_{i=1}^m |1-|v_i|| = \|w-v\|_1 < m/4$. Now test the point
$x\in Q_m$ having $k:=\lfloor m/2\rfloor$ coordinates equal to $1$ and
$m-k$ coordinates equal to $0$. For every $v\in\mathcal{L}$ (rescaled as
above) and every $t>0$, since $|1-tv_i|\ge |1-t|v_i||\ge |1-t|-t|1-|v_i||$
and $t|v_i|\ge t-t|1-|v_i||$, summing over all coordinates yields
\[
\|x-tv\|_1
\;>\; k|1-t| + (m-k)t - \frac{tm}{4}.
\]
Because $m\ge 5$, we have $m-2k\le 1 < m/4$, so the right-hand side is
strictly decreasing on $(0,1]$ and strictly increasing on $[1,\infty)$.
Its minimum at $t=1$ is $m-k-m/4 = \lceil m/2\rceil - m/4 \ge m/4$,
whence $x-tv\notin\intr C(1/4)$ for all $v\in\mathcal{L}$ and $t>0$,
contradicting Lemma~\ref{t-lem:univ-equiv}.
\end{remark}

\subsection{Lower bound in Theorem~\ref{t-thm:rate}(a)}

Let $\lambda^*\ge 0$ attain the maximum defining $R(\alpha)$. If
$\lambda^*=0$, then $R(\alpha)=2$, and $N_m(\alpha)\ge 2^m$ already
holds because illuminating $F=Q_m$ requires at least $2^m$ directions
(one for each strict sign pattern). Assume now that $\lambda^*>0$, and
equip $Q_m$ with the product probability measure $\mu_{\lambda^*}^m$.

Let $\mathcal{L}$ be any universal list, and fix $v\in\mathcal{L}$
normalized by $\|v\|_\infty=1$. Suppose $x\in Q_m$ satisfies
$x-sv\in\intr C(\alpha)$ for some $s>0$. Choose $k$ with $|v_k|=1$;
since $|x_k|\le 1$ and $|x_k-sv_k|<1$, we must have $0<s<2$. Set
$j:=\lfloor ms\rfloor\in\{0,1,\dots,2m-1\}$ and $s_j:=j/m$. Then
$0\le s-s_j<1/m$ and $\|v\|_1\le m$, so
\[
\|x-s_j v\|_1 \;\le\; \|x-sv\|_1 + (s-s_j)\|v\|_1 \;<\; \alpha m + 1.
\]
If $j\ge 1$, then $x-s_j v = (1-s_j/s)x + (s_j/s)(x-sv)\in(-1,1)^m$, so
$|x_i-s_j v_i|<1$ for every $i$. By Markov's inequality and
Lemma~\ref{t-lem:constint}(a),
\begin{align*}
\mu_{\lambda^*}^m\bigl(\{x\in Q_m : x-s_j v\in(-1,1)^m,\;\|x-s_j v\|_1<\alpha m+1\}\bigr) & \\
&\hspace{-6.5cm}\le\; e^{\lambda^*(\alpha m+1)}
  \prod_{i=1}^m \int_{|x_i-s_j v_i|<1} e^{-\lambda^*|x_i-s_j v_i|}\,d\mu_{\lambda^*}(x_i)
\;\le\; e^{\lambda^*(\alpha m+1)} Z(\lambda^*)^m.
\end{align*}
If $j=0$, then $x-sv\in(-1,1)^m$ implies that whenever $x_i=\pm 1$ one
must have $x_i v_i>0$; thus at most one of the two endpoint atoms $\pm 1$
can occur in each coordinate $i$. By the $y=0$ clause of
Lemma~\ref{t-lem:constint}(a), the $\mu_{\lambda^*}^m$-measure of the
$j=0$ event is likewise at most $e^{\lambda^*(\alpha m+1)} Z(\lambda^*)^m$.

Summing over $j=0,1,\dots,2m-1$ and over all $v\in\mathcal{L}$ yields
\[
1 \;\le\; |\mathcal{L}|\cdot 2m\, e^{\lambda^*(\alpha m+1)} Z(\lambda^*)^m
  \;=\; |\mathcal{L}|\cdot 2m e^{\lambda^*} R(\alpha)^{-m},
\]
so $N_m(\alpha)\ge \frac{1}{2e^{\lambda^*}}\frac{R(\alpha)^m}{m}$.

\subsection{Upper bound in Theorem~\ref{t-thm:rate}(a)}

Fix $\alpha\in(0,1)$ and take $m$ large enough that $T:=\alpha m-1>1$.
Let $G_m\subset Q_m$ be the grid of points whose coordinates are integer
multiples of $\frac{1}{4m}$; then $|G_m|=(8m+1)^m$. We include all $2^m$
ordinary sign vectors $\{\pm 1\}^m$ in $\mathcal{L}$ (note $2\le R(\alpha)$).
If $x\in G_m$ satisfies $\sum_{i=1}^m(1-|x_i|)\le T$, then choosing $v_i=\sgn(x_i)$
(and $v_i=+1$ if $x_i=0$) gives $v_i\in E(x_i)$ for all $i$ and
$\sum_{i=1}^m|x_i-v_i|\le T$.

Consider now any grid point $x\in G_m$ with $\sum_{i=1}^m(1-|x_i|)>T$.
For each $\lambda>0$, let $V=(V_1,\dots,V_m)$ have the independent
tilted product law $\prod_{i=1}^m \nu_{\lambda,x_i}$ (using $E_+(0)$ at
zero coordinates), and write $S:=\sum_{i=1}^m |x_i-V_i|$. By
Lemma~\ref{t-lem:constint}(b), there exists $L=L(\alpha)>0$ independent of
$m$ and $x$ such that $A(L,u)\le \alpha/4$ for all $u\in[-1,1]$, whence
by Markov's inequality $\Prob_L(S\le T)\ge 1 - \frac{\alpha m/4}{\alpha m-1}>1/2$
for large $m$. On the other hand, as $\lambda\to 0^+$, $V_i$ selects the
eligible endpoint atom with probability tending to $1$ in every
coordinate, so $S\to \sum_{i=1}^m(1-|x_i|)>T$ in probability and hence
$\Prob_\lambda(S\le T)\to 0$. Since $\lambda\mapsto\Prob_\lambda(S\le T)$
is continuous on $(0,\infty)$ (by dominated convergence against the
fixed base measure consisting of Lebesgue measure plus both endpoint
atoms in each coordinate), there exists $\lambda=\lambda(x)\in(0,L]$
such that $\Prob_\lambda(S\le T)=1/2$.

Draw two independent copies $V^{(0)},V^{(m)}$ from this tilted product
law at $\lambda=\lambda(x)$. With probability $\frac{1}{2}\cdot\frac{1}{2}=\frac{1}{4}$,
we have $S(V^{(0)})\le T$ and $S(V^{(m)})>T$. For $k=1,\dots,m-1$, let
$V^{(k)}$ agree with $V^{(m)}$ on the first $k$ coordinates and with
$V^{(0)}$ on the remaining $m-k$ coordinates. Each $V^{(k)}$ has the
same tilted product law, and $|S(V^{(k+1)})-S(V^{(k)})|\le 1$ because
changing one coordinate changes $|x_i-v_i|\in[0,1]$ by at most $1$. On
the event $\{S(V^{(0)})\le T < S(V^{(m)})\}$, the last index $k$ with
$S(V^{(k)})\le T$ satisfies $T-1 < S(V^{(k)})\le T$. By the union bound
over $k=0,\dots,m-1$,
\[
\Prob_\lambda(T-1 < S \le T) \;\ge\; \frac{1}{4m}.
\]
Undoing the exponential tilt $e^{-\lambda S}/Z(\lambda)^m$, the
probability under $\mu_\lambda^m$ that $V_i\in E(x_i)$ for all $i$ and
$S\le T$ is at least
\begin{equation}\label{t-eq:rate-untilt}
\frac{1}{4m}\,Z(\lambda)^m\, e^{\lambda(T-1)}
\;=\; \frac{e^{-2\lambda}}{4m}\,Z(\lambda)^m e^{\lambda\alpha m}
\;\ge\; \frac{e^{-2L}}{4m}\, R(\alpha)^{-m}.
\end{equation}

We now construct a single $\lambda$-free sampler $\Pi$ on $[-1,1]^m$:
choose an integer $j$ uniformly from $\{0,1,\dots,m\}$, choose a uniform
$j$-subset $J\subseteq\{1,\dots,m\}$, draw $V_i$ independently and
uniformly on $(-1,1)$ for $i\in J$, and draw $V_i$ independently and
uniformly from $\{-1,+1\}$ for $i\notin J$. Under $\mu_\lambda^m$, the
conditional distribution of $V$ given that exactly $j$ coordinates lie
in $(-1,1)$ is identical to this prescription. Since the probability of
each count $j$ is at most $1$, the law $\Pi$ dominates
$\frac{1}{m+1}\mu_\lambda^m$ simultaneously for every $\lambda>0$.
Hence by~\eqref{t-eq:rate-untilt}, for every $x\in G_m$ not already
handled by $\{\pm 1\}^m$, a single draw $V\sim\Pi$ satisfies
$V_i\in E(x_i)$ ($\forall i$) and $\|x-V\|_1\le T$ with probability at
least $p_m := \frac{e^{-2L}}{4m(m+1)}R(\alpha)^{-m}$.

Draw $M := \lceil 2m(\ln(8m+1)) / p_m \rceil = O_\alpha(m^3(\ln m)R(\alpha)^m)$
independent samples from $\Pi$. Almost surely every sampled coordinate
is nonzero. For each $x\in G_m$, the probability that all $M$ samples
fail is at most $(1-p_m)^M \le \exp(-2m\ln(8m+1)) = (8m+1)^{-2m}$. By
the union bound over $|G_m|=(8m+1)^m$, with positive probability there
exists a realization of $M$ vectors which, together with $\{\pm 1\}^m$,
covers every $x\in G_m$ with $v_i\in E(x_i)$ ($\forall i$) and
$\|x-v\|_1\le T=\alpha m-1$.

To cover an arbitrary point $x\in Q_m$, round each magnitude $|x_i|$
\emph{upward} to the nearest multiple of $\frac{1}{4m}$, preserving
signs (and keeping zeros at $0$), obtaining $x'\in G_m$ with
$\|x'-x\|_\infty\le \frac{1}{4m}$. Let $v$ be the selected vector for
$x'$, and take step $s := 1-\frac{1}{4m}$. Then
\[
\|x - sv\|_1
\;\le\; \|x'-v\|_1 + \|x-x'\|_1 + (1-s)\|v\|_1
\;\le\; (\alpha m - 1) + \frac{1}{4} + \frac{1}{4} \;<\; \alpha m.
\]
It remains to check $|x_i - s v_i|<1$ for every $i$. By reflection
assume $x_i\ge 0$, so $0\le x_i\le x'_i\le 1$. If $v_i>0$, then since
$0<v_i\le 1$ and $0<s<1$, we have $-1 < -s \le x_i - s v_i < x_i \le 1$.
If $v_i<0$, then eligibility $v_i\in E(x'_i)$ implies $x'_i-v_i\le 1$
and $v_i\in(-1,0)$, so
$-1 < x_i < x_i - s v_i < x'_i - v_i \le 1$.
Thus $x-sv\in\intr C(\alpha)$, completing the proof of
Theorem~\ref{t-thm:rate}(a).

\subsection{Exponentially small overhead and box lift: proof of Theorem~\ref{t-thm:rate}(b)}

Fix $\alpha\in(\alpha^*,1)$ and choose constants
$\alpha^* < b_0 < b_1 < b_2 < \alpha$. By Lemma~\ref{t-lem:constint}(b),
there exist $0 < \lambda_{\min} < \lambda_{\max} < \infty$ depending
only on $(b_0,b_1,b_2)$ such that whenever $x\in Q_m$ satisfies
$\frac{1}{m}\sum_{i=1}^m(1-|x_i|)\ge b_2$, the continuous function
$\lambda\mapsto \frac{1}{m}\sum_{i=1}^m A(\lambda,x_i)$ attains
$(b_0+b_1)/2$ on $[\lambda_{\min},\lambda_{\max}]$. By uniform continuity
of $A$ on $[\lambda_{\min},\lambda_{\max}]\times[-1,1]$, a fixed
\emph{finite} subset $\Lambda\subset[\lambda_{\min},\lambda_{\max}]$,
independent of $m$ and $x$, suffices so that for every such $x$ some
$\lambda\in\Lambda$ places the average tilted error
$\bar A := \frac{1}{m}\sum_{i=1}^m A(\lambda,x_i)$ in the middle half of
$[b_0,b_1]$.

Under the tilted product law at this $\lambda\in\Lambda$, the
independent errors $|x_i-V_i|\in[0,1]$ have variance at most $1/4$, so
by Chebyshev's inequality $\Prob_\lambda(b_0 m \le S \le b_1 m) \ge 1/2$
for all sufficiently large $m$. Undoing the tilt gives
\[
\mu_\lambda^m\bigl(V_i\in E(x_i)\;\forall i,\; S\le b_1 m\bigr)
\;\ge\; \frac{1}{2} Z(\lambda)^m e^{\lambda b_0 m}
\;=\; \frac{1}{2}\, 2^{-m} \exp\bigl(\lambda(b_0 - L(\lambda))m\bigr)
\;\ge\; 2^{-m} e^{\gamma m}
\]
for all large $m$, where
$\gamma := \frac{1}{2}\lambda_{\min}(b_0-\alpha^*) \in (0,\ln 2)$ is
independent of $m$ and $x$ (replacing $\gamma$ by $\min(\gamma,\frac{1}{2}\ln 2)$
if needed).

Fix an integer $N$ and step reduction $\eta_0\in(0,1)$ with
$\frac{1}{N}+\eta_0 < \alpha - b_2$, and form the fixed-mesh grid
$G_N\subset Q_m$ of multiples of $1/N$, which has size
$|G_N|=(2N+1)^m$. For each $\lambda\in\Lambda$, draw
$\lceil 2^m e^{-\gamma m/2}\rceil$ independent samples from
$\mu_\lambda^m$. Every $x\in G_N$ with $\frac{1}{m}\sum(1-|x_i|)<b_2$ is
covered by $\{\pm 1\}^m$; every other $x\in G_N$ fails all samples for
its chosen $\lambda\in\Lambda$ with probability at most
$(1-2^{-m}e^{\gamma m})^{2^m e^{-\gamma m/2}} \le \exp(-e^{\gamma m/2})$.
Since $|\Lambda|$ is fixed and $|G_N|=(2N+1)^m$, the union bound
$(2N+1)^m \exp(-e^{\gamma m/2}) < 1$ holds for large $m$, yielding a
realization of at most $2^m + |\Lambda|\lceil 2^m e^{-\gamma m/2}\rceil
\le 2^m(1+e^{-cm})$ vectors (with $c:=\gamma/3$) covering $G_N$ at
average error $\le b_2$. Rounding an arbitrary $x\in Q_m$ upward in
magnitude to $G_N$ and taking step $1-\eta_0$ gives average error at
most $b_2+\frac{1}{N}+\eta_0<\alpha$ and strict coordinate bounds in
$(-1,1)^m$ by the same check as in part~(a). Thus
$N_m(\alpha)\le 2^m(1+e^{-cm})$.

Finally, let $B\subset\R^d$ be any compact convex body, let
$\mathcal{H}=\{h_1,\dots,h_{I(B)}\}$ illuminate $B$ (by subtraction),
and let $\mathcal{L}$ be the above universal list of size at most
$2^m(1+e^{-cm})$ for $Q_m$. We claim that for sufficiently small
$\varepsilon_0>0$, the product list
$\{(\varepsilon_0 h, v) : h\in\mathcal{H},\, v\in\mathcal{L}\}$
illuminates $K$ (by subtraction) whenever
$B\times C(\alpha)\subseteq K\subseteq B\times Q_m$. Indeed, for each
$(b,x)\in\bd K$, pick $h\in\mathcal{H}$ and $\tau>0$ with
$b-\tau h\in\intr B$, and pick $v\in\mathcal{L}$ and $s>0$ with
$x-sv\in\intr C(\alpha)$. Choose open neighborhoods $U\subset\intr B$
of $b-\tau h$ and $V\subset\intr C(\alpha)$ of $x-sv$. Then for all
$(b_1,x_1)\in\bd K$ sufficiently close to $(b,x)$ and every
$\varepsilon_0\in(0,\tau/(2s)]$, we have $x_1 - sv \in V\subset\intr C(\alpha)$
and
\[
b_1 - (s\varepsilon_0)h
= \Bigl(1-\frac{s\varepsilon_0}{\tau}\Bigr)b_1
  + \frac{s\varepsilon_0}{\tau}(b_1-\tau h) \;\in\; \intr B,
\]
because $b_1\in B$, $b_1-\tau h\in U\subset\intr B$, and
$s\varepsilon_0/\tau\in(0,1/2]$. Hence
$(b_1,x_1) - s(\varepsilon_0 h, v)\in\intr(B\times C(\alpha))\subseteq\intr K$.
Thus for each $(b,x)\in\bd K$ there exist an open neighborhood
$N(b,x)$ and a threshold $\varepsilon(b,x)>0$ such that
$\{(\varepsilon_0 h, v)\}$ illuminates $N(b,x)\cap\bd K$ for every
$\varepsilon_0\in(0,\varepsilon(b,x)]$. By compactness of $\bd K$,
finitely many neighborhoods $N(b_k,x_k)$ cover $\bd K$, and taking
$\varepsilon_0 := \min_k \varepsilon(b_k,x_k) > 0$ proves
$I(K)\le I(B)\,2^m(1+e^{-cm})$.
When $I(B)\le 2^d-1$ and $d\ln 2\le cm$, we have
$(1-2^{-d})(1+e^{-cm}) \le (1-2^{-d})(1+2^{-d}) = 1-2^{-2d} < 1$,
giving $I(K)<2^{d+m}$. \qed

\section{Sharp bound and rigidity for \texorpdfstring{$B\times C(\alpha)$}{B x C(alpha)}: proof of Theorem~\ref{t-thm:exactcore}}\label{t-sec:exactcore}

Fix $\alpha\in(\alpha^*,1)$. We establish Theorem~\ref{t-thm:exactcore}
for all sufficiently large $m\ge m_0(\alpha)$. Choose constants
$\alpha^* < b < a < \alpha$, set $\tau := \alpha/8$, and fix
$r\in\bigl(0,\min(\alpha/16, (\alpha-a)/4)\bigr)$.

\subsection{Grid, active coordinates, and tilted sign laws}

For $x\in Q_m$, call a coordinate $i$ \emph{active} if $|x_i|\le 1-r$,
and denote the set of active coordinates by $H=H(x)$. Construct a
finite grid $\mathcal{G}\subset Q_m$ by rounding every inactive
coordinate ($|x_i|>1-r$) outward to its nearest endpoint $\sgn(x_i)\in\{\pm 1\}$
and rounding every active magnitude $|x_i|\in[0,1-r]$ \emph{upward} to a
fixed finite mesh in $[0,1-r]$ of step at most $r$ that includes both
$0$ and $1-r$, preserving signs and keeping $0$ at $0$. Let $y=y(x)\in\mathcal{G}$
be the resulting grid point. Then $y_i=0\iff x_i=0$, $H(y)=H(x)$, and
$|y_i-x_i|\le r$ for all $i$.

Consider any grid point $y\in\mathcal{G}$ with $|H(y)|\ge \tau m$.
Then $\frac{1}{m}\sum_{i=1}^m(1-|y_i|) \ge \tau r$. By
Lemma~\ref{t-lem:constint}(b) and Lemma~\ref{t-lem:alphastar}(a), we may fix
$\lambda_0>0$ (depending only on $\alpha,b,r,\tau$) so small that
$L(\lambda_0)<\tau r/4$ and $\frac{1}{m}\sum_{i=1}^m A(\lambda_0,y_i)
\ge \tau r/2$ for every such $y$, and fix $\lambda_{\max}>\lambda_0$
large enough that $A(\lambda_{\max},u)<b$ for all $u\in[-1,1]$. Now
assign one parameter $\lambda=\lambda(y)\in[\lambda_0,\lambda_{\max}]$
to each $y\in\mathcal{G}$ with $|H(y)|\ge\tau m$, independently of all
fibers: if $\frac{1}{m}\sum A(\lambda_0,y_i)\le b$, set
$\lambda(y):=\lambda_0$; otherwise choose $\lambda(y)\in(\lambda_0,\lambda_{\max}]$
so that $\frac{1}{m}\sum A(\lambda(y),y_i) = b$.

Write $\bar A(y) := \frac{1}{m}\sum_{i=1}^m A(\lambda(y),y_i)$. Then
$\bar A(y)\le b$ and
\[
\bar A(y) - L(\lambda(y))
\;\ge\; \min\Bigl(\frac{\tau r}{4},\; b - \alpha^*\Bigr) \;>\; 0
\]
uniformly over all $y\in\mathcal{G}$ with $|H(y)|\ge\tau m$. Fix
$h>0$ so small that $b+h < a$ and
$\bar A(y) - h - L(\lambda(y)) \ge \eta_1 > 0$ uniformly.

Let $P_y$ denote the product law of $W=(\sgn(V_1),\dots,\sgn(V_m))\in\{\pm 1\}^m$,
where $V_i\sim\nu_{\lambda(y),y_i}$ independently (using the fair coin
between $E_+(0)$ and $E_-(0)$ whenever $y_i=0$), and let
$z=z(y):=\E_{P_y}[W]\in Q_m$ be its mean vector. By
Lemma~\ref{t-lem:constint}(c) and upward rounding:
\begin{enumerate}
\item[(P1)] For every $i\notin H(y)$, $W_i=y_i=\sgn(x_i)$ almost surely
  (so $P_y$ is supported on the cube face with free coordinates $H(y)$
  and fixed coordinates $y_{H(y)^c}$), and $z_i=y_i$.
\item[(P2)] If $x_i=0$ then $z_i=0$; if $0<|x_i|<1$ then
  $\sgn(z_i)=\sgn(x_i)$ and $|z_i|>|x_i|$ (indeed, if $i\notin H(y)$
  then $|z_i|=1>|x_i|$, while if $i\in H(y)$ then
  $|z_i|=m(\lambda(y),|y_i|) > |y_i|\ge|x_i|$).
\item[(P3)] Because $\lambda(y)\in[\lambda_0,\lambda_{\max}]$ and
  $|y_i|\le 1-r$ for $i\in H(y)$, there is a uniform constant $\rho>0$
  (depending only on $\alpha,b,r,\tau$) such that $\operatorname{Var}(W_i)
  = 1-z_i^2 \ge \rho$ (hence $|z_i|\le\sqrt{1-\rho}$) for every
  $i\in H(y)$.
\end{enumerate}

\subsection{Fiber dichotomy and separated center lists}

Fix a compact convex fiber $F$ with $C(\alpha)\subseteq F\subseteq Q_m$,
a parity $P\in\{+1,-1\}$ of cube vertices (meaning $\prod_{i=1}^m w_i = P$),
and let $S := \{w\in\{\pm 1\}^m : \prod w_i = P,\; w\notin F\}$ be the
set of vertices of parity $P$ absent from $F$.

\begin{lemma}[Parity dichotomy]\label{t-lem:dichotomy}
There exist constants $c=\rho/100>0$ and $c_1>0$ depending only on the
fixed parameters such that for all sufficiently large $m$ and every grid
point $y\in\mathcal{G}$ with $|H(y)|\ge\tau m$:
\begin{enumerate}
\item[\textup{(a)}] \emph{Small missing probability:} If $P_y(S) < c/m$,
  then $F$ contains a relative neighborhood of $z(y)$ inside the cube
  face $\Phi_y := \{u\in Q_m : u_i = y_i \text{ for all } i\notin H(y)\}$.
\item[\textup{(b)}] \emph{Large missing probability:} If $P_y(S) \ge c/m$,
  then under the $\lambda$-free uniform-count sampler $\Pi$ of
  Section~\ref{t-sec:rate}, a draw $V\sim\Pi$ satisfies
  $\sgn(V)\in S$, $V_i\in E(y_i)$ for all $i$ (where at $y_i=0$ either
  endpoint atom is allowed), and $\|y-V\|_1\le am$ with probability at
  least $2^{-m}e^{c_1 m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $W\sim P_y$, and set $\chi := \prod_{i=1}^m W_i\in\{\pm 1\}$ and
$J := \frac{1+P\chi}{2} = \mathbf{1}_{\{\prod W_i = P\}}$. By~(P1), $W$
lies in $\Phi_y$ almost surely. Fix any unit vector $g\in\R^{H(y)}$
($\|g\|_2=1$) and set $X := g\cdot(W_{H(y)}-z_{H(y)})$. Then $\E[X]=0$,
$\E[X^2]=\sum_{i\in H(y)} g_i^2\operatorname{Var}(W_i)\ge\rho$ by~(P3),
and $|X|\le \|g\|_1\|W_{H(y)}-z_{H(y)}\|_\infty \le 2\sqrt{m}$.

Expanding $\chi X^j$ ($j\in\{0,1,2\}$) as a sum of products of
independent coordinates $W_i$, every monomial leaves at least
$|H(y)|-2\ge\tau m-2$ active factors untouched, each having mean at most
$\sqrt{1-\rho}$ in magnitude by~(P3). Since there are at most $O(m^2)$
terms of size $O(1)$, we have
$|\E[\chi X^j]| = O\bigl(m^2(1-\rho)^{(\tau m-2)/2}\bigr)$ uniformly
for $j=0,1,2$. For all sufficiently large $m$, this gives
$\E[JX^2] = \frac{1}{2}\E[X^2]+\frac{P}{2}\E[\chi X^2]\ge\rho/3$ and
$|\E[JX]| = \frac{1}{2}|\E[\chi X]|\le \frac{\rho}{100\sqrt{m}}$.
Since $X^2\le 2\sqrt{m}|X|=2\sqrt{m}(X_+ + X_-)$, we obtain
$\E[J(X_+ + X_-)] \ge \frac{\rho}{6\sqrt{m}}$, and adding
$\E[J(X_+ - X_-)] = \E[JX]\ge -\frac{\rho}{100\sqrt{m}}$ yields
$\E[JX_+] \ge \frac{\rho}{16\sqrt{m}}$. Because
$JX_+\le 2\sqrt{m}\,\mathbf{1}_{\{J=1,\,X>0\}}$, it follows that
\[
\Prob(J=1,\; X>0) \;\ge\; \frac{\rho}{32m} \;>\; \frac{\rho}{100m} \;>\; P_y(S).
\]
Consequently, there exists a vertex $w\in\Phi_y$ of parity $P$ with
$w\notin S$ (hence $w\in F$) and $g\cdot w_{H(y)} > g\cdot z_{H(y)}$.
Since this holds for every unit vector $g\in\R^{H(y)}$, the finite
convex hull $\conv(F\cap\{\pm 1\}^m\cap\Phi_y)\subseteq F\cap\Phi_y$
contains $z(y)$ in its relative interior in $\Phi_y$ by Hahn--Banach
separation.

(b) Under the tilted product law $V\sim\prod\nu_{\lambda(y),y_i}$ (with
fair coin at $y_i=0$), the centered errors $Y_i := |y_i-V_i| - A(\lambda(y),y_i)$
are independent, mean-zero, and bounded in $[-1,1]$. Expanding
$\E\bigl[(\sum_{i=1}^m Y_i)^4\bigr]$, every nonzero term has either one
fourth power or two pairs of squares, so
$\E\bigl[(\sum Y_i)^4\bigr] \le m + 3m(m-1) \le 3m^2$. By Markov's
inequality,
\[
\Prob\Bigl(\Bigl|\sum_{i=1}^m |y_i-V_i| - m\bar A(y)\Bigr| > hm\Bigr)
\;\le\; \frac{3m^2}{h^4 m^4} \;=\; \frac{3}{h^4 m^2} \;<\; \frac{c}{2m}
\]
for large $m$. Hence the joint event
$\{\sgn(V)\in S,\; |\sum|y_i-V_i| - m\bar A(y)|\le hm\}$ has tilted
probability at least $P_y(S) - \frac{c}{2m} \ge \frac{c}{2m}$. Undoing
the tilt $e^{-\lambda(y)\sum|y_i-V_i|}/Z(\lambda(y))^m$ (and dropping
the auxiliary coin restriction at zero coordinates, which can only
enlarge the event) gives
\begin{align*}
\mu_{\lambda(y)}^m\bigl(\sgn(V)\in S,\; V_i\in E_{\pm}(y_i)\;\forall i,\; \|y-V\|_1\le am\bigr)
&\ge \frac{c}{2m}\,Z(\lambda(y))^m e^{\lambda(y)(\bar A(y)-h)m} \\
&\ge \frac{c}{2m}\,2^{-m} e^{\lambda_0\eta_1 m}.
\end{align*}
Because the $\lambda$-free sampler $\Pi$ dominates
$\frac{1}{m+1}\mu_\lambda^m$ for every $\lambda>0$, the desired
probability under $\Pi$ is at least
$\frac{c}{2m(m+1)} 2^{-m} e^{\lambda_0\eta_1 m} \ge 2^{-m} e^{c_1 m}$
with $c_1 := \frac{1}{2}\lambda_0\eta_1 > 0$ for all large $m$.
\end{proof}

We now construct the fiber-adapted direction list $\mathcal{L}(F,P)$ of
size $2^m - \mathbf{1}_{\{S\ne\emptyset\}}$. If $S=\emptyset$, set
$D:=\emptyset$, omit no vertex, and take $\mathcal{L}(F,P):=\{\pm 1\}^m$.
If $S\ne\emptyset$, designate one vertex $v_0\in S$ to be omitted and
select a random subset $D\subseteq S$ of \emph{centers} whose elements
have pairwise Hamming distance at least $5$, with $v_0\in D$:
\begin{itemize}
\item Assign i.i.d.\ $\mathrm{Uniform}[0,1]$ priorities $\xi_v$ to all
  $v\in\{\pm 1\}^m$. Put $v\in D$ if $v=v_0$ or if
  $v\in S\setminus B_4(v_0)$ and $\xi_v < \xi_u$ for every other
  $u\in (S\setminus B_4(v_0))\cap B_4(v)$, where $B_k(v)$ denotes the
  closed Hamming ball of radius $k$ around $v$. Clearly every two
  distinct elements of $D$ have Hamming distance at least $5$.
\item Independently of the priorities and independently across vertices,
  at each $v\in\{\pm 1\}^m$ draw a magnitude vector $M_v\in(0,1]^m$ from
  the conditional distribution of $|V|$ under $\Pi$ (recall that under
  $\Pi$, $\sgn(V)$ is uniform on $\{\pm 1\}^m$ and independent of $|V|$;
  almost surely all entries of $M_v$ are strictly positive).
\end{itemize}
Given a fixed small parameter $\delta\in(0,r)$ (chosen below), assign a
direction $d(v)$ to each $v\in\{\pm 1\}^m\setminus\{v_0\}$ as follows:
\begin{itemize}
\item If $v\in D\setminus\{v_0\}$, set $d(v)_i := v_i (M_v)_i$.
\item If $v$ is at Hamming distance $1$ from some (necessarily unique)
  center $u\in D$, say differing in bit $k$, set $d(v)_k := \delta v_k$
  and $d(v)_i := v_i$ for $i\ne k$.
\item Otherwise (call such $v$ a \emph{plain sign}), set $d(v) := v$.
\end{itemize}

\begin{lemma}[Simultaneous center success and plain signs]\label{t-lem:centers}
For all sufficiently large $m$, there exists a deterministic choice of
centers $D\subseteq S$ (pairwise at Hamming distance $\ge 5$, containing
$v_0$ if $S\ne\emptyset$) and nonzero center directions
$\{d(v):v\in D\setminus\{v_0\}\}$ such that:
\begin{enumerate}
\item[\textup{(a)}] For every $y\in\mathcal{G}$ with $|H(y)|\ge\tau m$
  and $P_y(S)\ge c/m$, there exists $v\in D\setminus\{v_0\}$ whose
  direction $d(v)$ satisfies $d(v)_i\in E_{\pm}(y_i)$ for all $i$ and
  $\|y-d(v)\|_1\le am$. Consequently, for every $x\in Q_m$ rounding to
  $y$, we have $x-(1-r)d(v)\in\intr C(\alpha)$.
\item[\textup{(b)}] In every cube face $\Phi$ of dimension
  $\ell\ge\tau m$, at most a fraction $2/\ell$ of the vertices of $\Phi$
  are non-plain; in particular, $\Phi$ contains a plain sign.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $y\in\mathcal{G}$ with $|H(y)|\ge\tau m$ and $P_y(S)\ge c/m$.
For each $v\in S$, let $q_v$ be the conditional probability under $\Pi$
that $V$ satisfies $V_i\in E_{\pm}(y_i)$ ($\forall i$) and
$\|y-V\|_1\le am$ given $\sgn(V)=v$. Since $\sgn(V)$ is uniform on
$\{\pm 1\}^m$, Lemma~\ref{t-lem:dichotomy}(b) gives
$\sum_{v\in S} q_v \ge e^{c_1 m}$. Removing $B_4(v_0)$ discards at most
$|B_4(v_0)|\le m^4$ vertices (each with $q_v\le 1$). For each remaining
$v\in S':=S\setminus B_4(v_0)$, the event $A_v := \{v\in D \text{ and } d(v)\text{ succeeds for } y\}$
has probability
\[
p_v := \Prob(A_v) \;\ge\; \frac{q_v}{|B_4(v)|} \;\ge\; \frac{q_v}{m^4},
\]
so $\sum_{v\in S'} p_v \ge m^{-4}(e^{c_1 m}-m^4) \ge e^{c_1 m/2}$ for
large $m$.

Consider the graph on $\{\pm 1\}^m$ joining vertices at Hamming distance
between $1$ and $8$. Its maximum degree is at most $\sum_{j=1}^8\binom{m}{j}\le m^8$,
so it admits a proper coloring with at most $m^8+1$ colors. For vertices
within a single color class, their radius-$4$ balls are pairwise
disjoint, so the events $\{A_v\}$ are mutually independent within each
color class. Some color class $C_k$ satisfies
$\sum_{v\in S'\cap C_k} p_v \ge (m^8+1)^{-1} e^{c_1 m/2} \ge e^{c_2 m}$
(with $c_2 := c_1/3$) for large $m$. Thus
\[
\Prob\Bigl(\bigcap_{v\in S'} A_v^c\Bigr)
\;\le\; \prod_{v\in S'\cap C_k} (1-p_v)
\;\le\; \exp\Bigl(-\sum_{v\in S'\cap C_k} p_v\Bigr)
\;\le\; \exp\bigl(-e^{c_2 m}\bigr).
\]
Since $|\mathcal{G}| = \exp(O(m))$, the union bound over all relevant
$y\in\mathcal{G}$ is $\exp(O(m)-e^{c_2 m}) < 1$ for large $m$, proving
existence of the desired realization.

Now let $x\in Q_m$ round to $y$ and take step $1-r$ along $d:=d(v)$.
Then
\[
\|x-(1-r)d\|_1
\;\le\; \|y-d\|_1 + \|x-y\|_1 + r\|d\|_1
\;\le\; am + rm + rm \;=\; (a+2r)m \;<\; \alpha m.
\]
To check strict coordinate bounds in $(-1,1)$, reflect so $x_i\ge 0$,
whence $0\le x_i\le y_i\le 1$. If $d_i>0$, then $0<d_i\le 1$ gives
$-1 < -(1-r) \le x_i-(1-r)d_i < x_i\le 1$. If $d_i<0$, then
$d_i\in E_{\pm}(y_i)$ implies $d_i\in[-1,0)$ and $y_i-d_i\le 1$. If
$y_i=0$ then $x_i=0$ and $0<-(1-r)d_i\le 1-r<1$; if $y_i>0$ then
$d_i\in(-1,0)$ and $-1 < x_i < x_i-(1-r)d_i < y_i-d_i\le 1$. Thus
$x-(1-r)d\in\intr C(\alpha)$.

(b) Because centers $u\in D$ are pairwise at Hamming distance $\ge 5$,
their closed radius-$2$ balls $B_2(u)$ are pairwise disjoint. A vertex
of $\Phi$ is non-plain iff it lies in $B_1(u)\cap\Phi$ for some $u\in D$.
If $B_1(u)\cap\Phi\ne\emptyset$, then the Hamming distance from $u$ to
$\Phi$ is either $0$ (giving $|B_1(u)\cap\Phi| = 1+\ell$ and
$|B_2(u)\cap\Phi| = 1+\ell+\binom{\ell}{2}$, ratio $\le 2/\ell$) or $1$
(giving $|B_1(u)\cap\Phi|=1$ and $|B_2(u)\cap\Phi|=1+\ell$, ratio
$<2/\ell$). Summing over disjoint subsets $B_2(u)\cap\Phi\subseteq\Phi$
shows that at most a fraction $2/\ell$ of the vertices of $\Phi$ are
non-plain.
\end{proof}

\subsection{Small active sets, coordinate-zeroing extrapolation, and box lifting}

Let $B$ be a $d$-dimensional parallelotope ($d\ge 0$). If $d=0$ then $K$
is a single fiber $F$ with $C(\alpha)\subseteq F\subseteq Q_m$. If
$d\ge 1$, transform $B$ affinely to $[0,1]^d$. Choose one of the two
global parity assignments on $\{0,1\}^d$: assign each base vertex
$b\in\{0,1\}^d$ a cube parity $P_b\in\{+1,-1\}$ so that adjacent base
vertices receive opposite parities. For each $b\in\{0,1\}^d$, let
$F_b:=K_b$ be its fiber, $S_b$ its absent vertices of parity $P_b$, and
construct the list $\mathcal{L}_b := \mathcal{L}(F_b, P_b)$ via
Lemma~\ref{t-lem:centers} using a single common small parameter
$\delta\in(0,r)$ satisfying
\[
\delta \;<\; \min\Bigl\{\dist_\infty(w,F_b) : b\in\{0,1\}^d,\; w\in S_b\Bigr\}
\]
(if no $S_b$ is nonempty, every $\mathcal{L}_b$ is just $\{\pm 1\}^m$
and $\delta$ is unused).

\begin{lemma}[Combined fiber illumination]\label{t-lem:exact-comb}
Let $J\subseteq\{0,1\}^d$ be the vertex set of a nonempty face of
$[0,1]^d$ (if $d=0$, take $J$ to be the single point), and let
$G\subseteq Q_m$ be a compact convex body containing a convex
combination $\sum_{b\in J}\lambda_b F_b$ ($\lambda_b\ge 0$,
$\sum_{b\in J}\lambda_b=1$), with $G=F_b$ when $J=\{b\}$ is a singleton.
Then $\bigcup_{b\in J}\mathcal{L}_b$ illuminates every point of $G$ (by
subtraction into $\intr G$).
\end{lemma}

\begin{proof}
Fix $x\in G$. We consider two cases according to the active set
$H=H(x)$.

\emph{Case 1: $|H|<\tau m$.} Choose a nearest sign vertex
$w\in\{\pm 1\}^m$ to $x$. If $J$ is not a singleton, then $J$ contains
adjacent base vertices of opposite parities, so some $b\in J$ has
$P_b\ne\prod w_i$; for that $b$, $w\notin D_b$, so $d:=d_b(w)\in\mathcal{L}_b$.
If $J=\{b\}$ is a singleton and $w\notin D_b$, again take
$d:=d_b(w)\in\mathcal{L}_b$. In either situation, $d$ is either $w$ or
differs from $w$ in a single bit $k$ shortened to $\delta w_k$. Taking
step $1-\delta$ gives $x':=x-(1-\delta)d$. On every non-shortened bit
$j$, since $w_j x_j\in[0,1]$, we have $w_j x'_j\in[-(1-\delta),\delta]\subset(-1,1)$,
and if $j\notin H$ then $|x'_j|\le r+\delta$. On the at most one
shortened bit $k$, $w_k x'_k = w_k x_k - (1-\delta)\delta \in [-\delta(1-\delta),1-\delta(1-\delta)]\subset(-1,1)$.
Thus $x'\in(-1,1)^m$ and
$\|x'\|_1 \le \tau m + (r+\delta)m + 1 < \bigl(\frac{\alpha}{8}+\frac{\alpha}{8}\bigr)m + 1 = \frac{\alpha}{4}m + 1 < \alpha m$
for large $m$, so $x'\in\intr C(\alpha)\subseteq\intr G$.

Suppose finally that $J=\{b\}$ and $w\in D_b\subseteq S_b$. Since
$x\in G=F_b$, the choice of $\delta$ gives $\|x-w\|_\infty > \delta$.
Pick a coordinate $k$ maximizing $1-w_k x_k > \delta$, and let $w^{(k)}$
be the neighbor of $w$ differing in bit $k$. Because centers have
Hamming distance $\ge 5$, $w^{(k)}$ is not a center and has only bit $k$
shortened (to $-\delta w_k$), so $d:=d_b(w^{(k)})\in\mathcal{L}_b$ moves
bit $k$ outward by $(1-\delta)\delta < 1-w_k x_k$ and all other bits
inward by $1-\delta$. Hence $x':=x-(1-\delta)d\in(-1,1)^m$ and
$\|x'\|_1\le (\tau+r+\delta)m+1 < \alpha m$, so $x'\in\intr C(\alpha)\subseteq\intr G$.

\emph{Case 2: $|H|\ge\tau m$.} We prove by induction on
$k(x) := |\{i : 0 < |x_i| < 1\}|$ that for \emph{every} $x\in Q_m$ with
$|H(x)|\ge\tau m$, some $d\in\bigcup_{b\in J}\mathcal{L}_b$ and $s>0$
satisfy $x-sd\in\intr G$.

Let $y=y(x)\in\mathcal{G}$ be the grid point of $x$, with common sign
law $P_y$ and mean $z=z(y)$ (independent of $b$). If $P_y(S_b)\ge c/m$
for some $b\in J$, then Lemma~\ref{t-lem:centers}(a) produces
$d\in\mathcal{L}_b$ with $x-(1-r)d\in\intr C(\alpha)\subseteq\intr G$.
Assume therefore that $P_y(S_b) < c/m$ for every $b\in J$. By
Lemma~\ref{t-lem:dichotomy}(a), each $F_b$ ($b\in J$) contains a relative
neighborhood of $z$ in the cube face $\Phi_y$. Since
$\sum_{b\in J}\lambda_b F_b\subseteq G$, $G$ also contains a relative
neighborhood of $z$ in $\Phi_y$.

If $k(x)=0$, then every coordinate of $x$ is $0$ or $\pm 1$, so by~(P1)
and~(P2) we have $z=x$ and $\Phi_y$ is the minimal cube face of $x$, of
dimension $|H(x)|\ge\tau m$. Pick any $b\in J$; by
Lemma~\ref{t-lem:centers}(b), $\Phi_y$ contains a plain sign
$v\in\mathcal{L}_b$ agreeing with $x$ on all fixed coordinates
$i\notin H(x)$. For small $s\in(0,1)$, the point
$u(s) := \frac{x-sv}{1-s}$ satisfies $u(s)_i = x_i$ for $i\notin H(x)$
and $u(s)_i = \frac{-s v_i}{1-s}\to 0 = x_i$ for $i\in H(x)$, so
$u(s)\in G\cap\Phi_y$. Since $0\in\intr C(\alpha)\subseteq\intr G$, it
follows that $x-sv = (1-s)u(s) + s\cdot 0 \in\intr G$.

If $k(x)\ge 1$, then by~(P2), $z_i=x_i$ whenever $x_i\in\{0,\pm 1\}$,
while $|z_i|>|x_i|$ with $\sgn(z_i)=\sgn(x_i)$ whenever $0<|x_i|<1$.
Consider the ray $x(t) := x + t(x-z)$ ($t>0$) extending from $z$ through
$x$. As $t$ increases from $0$, every coordinate with $x_i\in\{0,\pm 1\}$
stays fixed, while every coordinate with $0<|x_i|<1$ strictly decreases
in magnitude toward $0$ at rate $|z_i|-|x_i|>0$. Let $t^*>0$ be the
smallest $t>0$ at which some such coordinate hits $0$, and set
$x' := x(t^*)\in Q_m$. Then $|H(x')|\ge |H(x)|\ge\tau m$ and
$k(x')\le k(x)-1$. By the induction hypothesis, some
$d\in\bigcup_{b\in J}\mathcal{L}_b$ and $s'>0$ satisfy
$x'-s'd\in\intr G$. Since $x = \frac{t^*}{1+t^*}z + \frac{1}{1+t^*}x'$
and $z\in G$, setting $s := \frac{s'}{1+t^*}>0$ yields
$x-sd = \frac{t^*}{1+t^*}z + \frac{1}{1+t^*}(x'-s'd)\in\intr G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t-thm:exactcore}]
If $d=0$, Lemma~\ref{t-lem:exact-comb} immediately gives illumination of
$K=F$ by $\mathcal{L}(F,P)$, saving $1$ direction if $F$ misses a vertex
of parity $P$; choosing the parity $P$ missed by $F$ (when $F\subsetneq Q_m$)
gives $I(K)\le 2^m - 1$.

For $d\ge 1$, let $B=[0,1]^d$, and at each base vertex $b\in\{0,1\}^d$
let $h_b := 2b - (1,\dots,1)\in\{\pm 1\}^d$ be its outward sign vector
(so $-h_b$ points inward into $[0,1]^d$ from $b$, i.e., subtracting
$h_b$ moves into $\intr B$ from every point $p\in B$ whose minimal face
contains $b$). For $\varepsilon_0>0$,
consider the direction list
\[
\mathcal{L}(\varepsilon_0)
\;:=\; \bigl\{(\varepsilon_0 h_b,\, d) : b\in\{0,1\}^d,\; d\in\mathcal{L}_b\bigr\},
\]
whose cardinality is $2^{d+m} - |\{b\in\{0,1\}^d : S_b\ne\emptyset\}|$.

We claim that $\mathcal{L}(\varepsilon_0)$ illuminates $K$ for all
sufficiently small $\varepsilon_0>0$. Suppose for contradiction that
there exist $\varepsilon_j\to 0^+$ and boundary points
$(p_j,x_j)\in\bd K$ not illuminated by $\mathcal{L}(\varepsilon_j)$.
Passing to a subsequence, assume $(p_j,x_j)\to(p,x)\in\bd K$ and the
compact fibers $K_{p_j}$ converge in the Hausdorff metric to a compact
convex body $G\subseteq Q_m$. Clearly $x\in G\subseteq K_p$ and
$C(\alpha)\subseteq G$. For any $q\in[0,1]^d$, define the continuous
product weights $\lambda_b(q) := \prod_{l=1}^d (q_l\text{ if }b_l=1,\text{ else }1-q_l)$,
which satisfy $\lambda_b(q)\ge 0$, $\sum_b\lambda_b(q)=1$, and
$\sum_b\lambda_b(q)b = q$. By convexity of $K$,
$\sum_b\lambda_b(p_j)F_b\subseteq K_{p_j}$ for every $j$; taking
$j\to\infty$ gives $\sum_{b\in J}\lambda_b(p)F_b\subseteq G$, where
$J=\{b\in\{0,1\}^d:\lambda_b(p)>0\}$ is the vertex set of the minimal
face of $[0,1]^d$ containing $p$. Moreover, if $p=b$ is a vertex
($J=\{b\}$), then $F_b\subseteq G\subseteq K_b = F_b$, so $G=F_b$.

By Lemma~\ref{t-lem:exact-comb}, there exist $b\in J$ and
$d\in\mathcal{L}_b$ such that $d$ illuminates $x$ in $G$ (so $a\cdot d>0$
for every nonzero outward support $a$ of $G$ at $x$). Also, since $b\in J$,
subtracting $h_b$ enters $\intr[0,1]^d$ from $p$, so $g\cdot h_b > 0$
for every nonzero outward support $g$ of $[0,1]^d$ at $p$.

For each $j$, since $(\varepsilon_j h_b,d)$ fails to illuminate
$(p_j,x_j)$ in $K$, there is a unit outward support $(g_j,a_j)$ of $K$
at $(p_j,x_j)$ (with $\|g_j\|_2^2+\|a_j\|_2^2=1$) such that
\begin{equation}\label{t-eq:lift-fail}
\varepsilon_j\, g_j\cdot h_b + a_j\cdot d \;\le\; 0.
\end{equation}
Pass to a subsequence with $(g_j,a_j)\to(g,a)$ ($\|g\|_2^2+\|a\|_2^2=1$).
By Hausdorff convergence $K_{p_j}\to G$, for every $y\in G$ choosing
$y_j\in K_{p_j}$ with $y_j\to y$ gives
$a_j\cdot(x_j-y_j) = (g_j,a_j)\cdot((p_j,x_j)-(p_j,y_j))\ge 0$, so
$a\cdot(x-y)\ge 0$ in the limit. If $a\ne 0$, then $a$ is a nonzero
outward support of $G$ at $x$, whereas~\eqref{t-eq:lift-fail} gives
$a\cdot d\le 0$, a contradiction. Thus $a=0$, and $\|g\|_2=1$. Since
$K\subseteq[0,1]^d\times Q_m$ projects onto $[0,1]^d$, for every
$q\in[0,1]^d$ picking $y\in K_q$ gives
$g_j\cdot(p_j-q) + a_j\cdot(x_j-y)\ge 0$, so $g\cdot(p-q)\ge 0$ as
$j\to\infty$; hence $g$ is a nonzero outward support of $[0,1]^d$ at
$p$, forcing $g\cdot h_b>0$. For large $j$, $g_j\cdot h_b>0$, so
by~\eqref{t-eq:lift-fail} we must have $a_j\cdot d < 0$ (in particular
$a_j\ne 0$). Passing to a limit of the normalized vectors
$\hat a_j := a_j/\|a_j\|_2$ gives a unit outward support $\hat a$ of $G$
at $x$ with $\hat a\cdot d\le 0$, again contradicting that $d$
illuminates $x$ in $G$.

Hence $\mathcal{L}(\varepsilon_0)$ illuminates $K$ for small
$\varepsilon_0>0$. Every nonfull fiber $F_b\subsetneq Q_m$ misses at
least one cube vertex (since $F_b$ is convex and $Q_m=\conv\{\pm 1\}^m$).
Of the two opposite global parity assignments on $\{0,1\}^d$, each
nonfull fiber has $S_b\ne\emptyset$ in at least one of them, so the
better assignment saves at least $\lceil N_{\mathrm{nf}}/2\rceil$
directions. In particular $I(K)=2^{d+m}$ implies $N_{\mathrm{nf}}=0$,
hence $F_b=Q_m$ for all $b\in\{0,1\}^d$, hence $K=B\times Q_m$ by
convexity.
\end{proof}

\section{Robust gap theorem and parallelotope rigidity: proof of Theorem~\ref{t-thm:robust}}\label{t-sec:robust}

Fix $\alpha\in(\alpha^*,1)$ and constants $\alpha^* < b < a < \alpha$.
By Lemma~\ref{t-lem:alphastar}(b), $\alpha > \alpha^* > 0.20$. Set
\[
\tau := 0.05, \qquad 0 < r < \min\Bigl(0.005,\;\frac{\alpha-a}{10}\Bigr),
\qquad \rho_0 := \frac{r^2}{4}.
\]
The parameters $0<\delta<T<0.001$ will be fixed explicitly in terms of
$\alpha,b,a,r$ below, independently of $m$ and $d$. All constants of this section are chosen in the
following order, each depending only on earlier ones: first $\alpha$, then $b,a$, then $\tau,r$ and
$\rho_0$, then $\lambda_0,\lambda_{\max},h,\eta_1$ and $\rho$ as in Section~\ref{t-sec:exactcore}, then
$\gamma$, then $\zeta$, then $c_0,\sigma,\theta,M$ and $N$, then $T$, then $\delta$, and at the end
$m_0$. In particular, how large $m$ must be in Lemma~\ref{t-lem:rob-few} depends on $T$.

\subsection{Dual grids and exponential concentration}

For $x\in Q_m$, call coordinate $i$ \emph{high} if $|x_i|>1-r$,
\emph{low} if $|x_i|\le r/4$, and \emph{intermediate} if
$r/4 < |x_i| \le 1-r$. Call $i$ \emph{active} if $|x_i|\le 1-r$ (low or
intermediate), and write $H=H(x)$ for the active set. Whenever
$|H(x)|\ge\tau m$, form two grid points $y^{(1)}(x),y^{(2)}(x)$ on the
same finite alphabet $\mathcal{G}$ (with mesh at most $r$ on $[0,1-r]$,
including $0$ and $1-r$):
\begin{enumerate}
\item $y^{(1)}(x)$ rounds high coordinates to $\sgn(x_i)\in\{\pm 1\}$
  and rounds active magnitudes upward to the mesh, preserving signs and
  keeping $0$ at $0$.
\item $y^{(2)}(x)$ does the same except that every low coordinate
  ($|x_i|\le r/4$) is rounded to $0$.
\end{enumerate}
Both grids preserve the active set $H(x)$. Assign to each $y\in\mathcal{G}$
with $|H(y)|\ge\tau m$ the tilted parameter
$\lambda(y)\in[\lambda_0,\lambda_{\max}]$ and sign law $P_y$ exactly as
in Section~\ref{t-sec:exactcore} (using the same $b,a,r,\tau$,
independently of all fibers), with mean error $\bar A(y)\le b$ and
$\bar A(y)-h-L(\lambda(y))\ge\eta_1>0$, $b+h<a$.

Under the tilted product law at $y$, the independent centered errors
$Y_i = |y_i-V_i| - A(\lambda(y),y_i)\in[-1,1]$ satisfy
$\E[e^{sY_i}]\le\cosh s\le e^{s^2/2}\le e^{s^2}$ for all $s\in\R$, because $e^{sy}\le
\frac{1+y}2e^s+\frac{1-y}2e^{-s}$ for $|y|\le1$ and $\E[Y_i]=0$. Thus
by Markov's inequality, for $s=h/2$ on both signs,
\[
\Prob\Bigl(\Bigl|\sum_{i=1}^m Y_i\Bigr| > hm\Bigr) \;\le\; 2 e^{-h^2 m/4}.
\]
Fix $\gamma := \frac{1}{4}\min(h^2/4,\; \lambda_0\eta_1) > 0$.

Now let $B$ be a $d$-dimensional parallelotope ($d\ge 0$, transformed
affinely to $[0,1]^d$ when $d\ge 1$), and fix one of the two global
alternating parity assignments $b\mapsto P_b\in\{+1,-1\}$ on $\{0,1\}^d$
so that adjacent base vertices receive opposite parities (or a chosen
parity $P\in\{+1,-1\}$ when $d=0$). For each base vertex $b$, its fiber
$F_b:=K_b$ satisfies $(1-\delta)C(\alpha)\subseteq F_b\subseteq Q_m$.
Define
\[
S_b := \bigl\{w\in\{\pm 1\}^m : \prod_{i=1}^m w_i = P_b,\; \dist_\infty(w,F_b)\ge T\bigr\}.
\]
If $S_b=\emptyset$, take $D_b:=\emptyset$, omit no vertex, and set
$\mathcal{L}_b:=\{\pm 1\}^m$. If $S_b\ne\emptyset$, designate one
omitted vertex $v_0\in S_b$; whenever $P_y(S_b)\ge e^{-\gamma m}$, for
large $m$ we have
$\Prob(\sgn(V)\in S_b,\; |\sum Y_i|\le hm) \ge e^{-\gamma m}-2e^{-h^2 m/4} \ge \frac{1}{2}e^{-\gamma m}$,
so undoing the tilt and passing to the $\lambda$-free sampler $\Pi$ yields
\[
\Pi\bigl(\sgn(V)\in S_b,\; V_i\in E_{\pm}(y_i)\;\forall i,\; \|y-V\|_1\le am\bigr)
\;\ge\; \frac{1}{2(m+1)}\, 2^{-m} e^{(\lambda_0\eta_1-\gamma)m}
\;\ge\; 2^{-m} e^{c_1 m}
\]
with $c_1 := \frac{1}{2}\lambda_0\eta_1 > 0$. Hence the exact
distance-$5$ center selection and greedy coloring proof of
Lemma~\ref{t-lem:centers} produces a deterministic set of centers
$D_b\subseteq S_b$ (containing $v_0$) and center directions $d_b(v)$
($v\in D_b\setminus\{v_0\}$) succeeding simultaneously on \emph{every}
$y\in\mathcal{G}$ with $|H(y)|\ge\tau m$ and $P_y(S_b)\ge e^{-\gamma m}$.

We modify each sampled center direction $d_b(v)$ slightly by
\emph{clipping}: replace any coordinate with $|d_b(v)_i|<r$ by
$r\,\sgn(d_b(v)_i)$ (so $r\le |d_b(v)_i|\le 1$ everywhere). At every
non-center neighbor of a center $u\in D_b$, shorten the differing
coordinate to magnitude $T/3$; keep ordinary unit signs at all plain
vertices. Call the resulting list $\mathcal{L}_b$, of cardinality
$2^m - \mathbf{1}_{\{S_b\ne\emptyset\}}$.

Throughout Lemmas~\ref{t-lem:rob-center}--\ref{t-lem:rob-comb}, let
$J\subseteq\{0,1\}^d$ be the vertex set of a nonempty face of $[0,1]^d$
(or the single point if $d=0$), and let $G\subseteq Q_m$ be a compact
convex body containing a convex combination $\sum_{b\in J}\lambda_b F_b$
($\lambda_b\ge 0$, $\sum_{b\in J}\lambda_b=1$), with $G=F_b$ when
$J=\{b\}$ is a singleton. In particular, $(1-\delta)C(\alpha)\subseteq G$.

\begin{lemma}[Interior ball after a successful center step]\label{t-lem:rob-center}
Assume $\delta \le \rho_0 = r^2/4$. Let $x\in Q_m$ have $|H(x)|\ge\tau m$,
and suppose that for some $b\in J$ and some $q\in\{1,2\}$, the grid
point $y := y^{(q)}(x)$ satisfies $P_y(S_b)\ge e^{-\gamma m}$. Then the
clipped center direction $d:=d_b(v)\in\mathcal{L}_b$ selected for $y$
satisfies
\[
B_\infty\bigl(x-(1-r)d,\;\rho_0\bigr) \;\subseteq\; (1-\delta)C(\alpha),
\]
where $B_\infty(u,\rho_0) := \{w\in\R^m : \|w-u\|_\infty\le\rho_0\}$.
\end{lemma}

\begin{proof}
Let $\tilde d$ be the unclipped direction for $y$, so
$\|y-\tilde d\|_1\le am$ and $\|d-\tilde d\|_\infty\le r$. Since
$\|x-y\|_\infty\le r$ (on both grids), setting $u:=x-(1-r)d$ gives
\[
\|u\|_1
\;\le\; \|y-\tilde d\|_1 + \|x-y\|_1 + \|\tilde d - d\|_1 + r\|d\|_1
\;\le\; (a+3r)m.
\]
For any $w\in B_\infty(u,\rho_0)$,
$\|w\|_1 \le (a+3r+\rho_0)m < (a+4r)m < (1-\delta)\alpha m$ because
$r<(\alpha-a)/10$ and $\delta\le\rho_0=r^2/4 < r$.

It remains to verify $|u_i|\le 1-r^2/2$ for every $i$, since then
$|w_i|\le 1-r^2/2+\rho_0 = 1-\rho_0 \le 1-\delta$. By reflection assume
$x_i\ge 0$.
\begin{itemize}
\item If $d_i>0$, then $r\le d_i\le 1$, so
  $u_i = x_i-(1-r)d_i$ satisfies
  $u_i\le 1-(1-r)r < 1-r^2/2$ and $u_i\ge -(1-r) = -1+r > -1+r^2/2$.
\item If $d_i<0$, then $\tilde d_i<0$ as well (clipping preserves signs)
  and $\tilde d_i\in E_{\pm}(y_i)$. In particular $y_i\le 1-r$ (since
  $y_i=1$ allows only positive eligible values), so $i\in H(x)$. On the
  first grid ($q=1$), $y_i\ge x_i$ and $y_i-\tilde d_i\le 1$, so
  $|\tilde d_i|\le 1-y_i\le 1-x_i$. If $|\tilde d_i|\ge r$ then
  $d_i=\tilde d_i$, so
  $0\le u_i = x_i+(1-r)|\tilde d_i| \le x_i+(1-r)(1-x_i) = 1-r(1-x_i)\le 1-r^2$
  (using $x_i\le 1-r$); if $|\tilde d_i|<r$ then $|d_i|=r$, so
  $u_i = x_i+(1-r)r \le (1-r)+r-r^2 = 1-r^2$. On the second grid
  ($q=2$), the same calculation applies unless $x_i$ was rounded to
  $y_i=0$ (a low coordinate, $x_i\le r/4$), in which case
  $0\le u_i \le r/4 + (1-r) = 1 - 3r/4 < 1-r^2/2$.
\end{itemize}
Thus $B_\infty(u,\rho_0)\subseteq(1-\delta)C(\alpha)$.
\end{proof}

\subsection{Approximating the mean and handling few intermediate coordinates}

\begin{lemma}[Mean approximation and few-intermediate-coordinates test]\label{t-lem:rob-few}
Assume $0<T<0.001$ and $\delta\le\rho_0$. Let $x\in Q_m$ have
$|H(x)|\ge\tau m$, and suppose that for every $b\in J$ and both
$q\in\{1,2\}$, $P_{y^{(q)}(x)}(S_b) < e^{-\gamma m}$. For all
sufficiently large $m$:
\begin{enumerate}
\item[\textup{(a)}] Letting $z := \E_{P_{y^{(1)}(x)}}[W]$ be the exact
  sign mean on the first grid, there exists $q_*\in G$ with
  $\|q_* - z\|_\infty \le 2T$.
\item[\textup{(b)}] There exists a constant $\zeta\in(0,0.01)$ depending
  only on the fixed parameters $(\alpha,b,a,r,\gamma)$ such that if at
  most $\zeta m$ coordinates of $x$ are intermediate, then some plain
  sign $d\in\bigcup_{b\in J}\mathcal{L}_b$ satisfies
  \[
  B_\infty(x-0.48 d,\;\rho_0) \;\subseteq\; G.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $y:=y^{(1)}(x)$ and let $W\sim P_y$. For each $b\in J$,
condition $W$ on the parity event $\mathcal{E}_b := \{\prod_{i=1}^m W_i = P_b\}$.
By property~(P3) from Section~\ref{t-sec:exactcore},
$|\Prob(\mathcal{E}_b)-1/2| = \frac{1}{2}|\E[\chi]| \le \frac{1}{2}(1-\rho)^{\tau m/2}$,
and for every coordinate $k$,
$|\E[W_k\mid\mathcal{E}_b] - z_k| \le 2|\E[\chi W_k]| + 2|\E[\chi]| \le 4(1-\rho)^{(\tau m-1)/2} = o(1)$.
Moreover, $\Prob(W\in S_b\mid\mathcal{E}_b) \le 3 P_y(S_b) < 3 e^{-\gamma m}$.
For each vertex $w$ of parity $P_b$ outside $S_b$, pick $f_b(w)\in F_b$
with $\|f_b(w)-w\|_\infty < T$; for $w\in S_b$, set $f_b(w):=0\in F_b$.
Putting $q_b := \E[f_b(W)\mid\mathcal{E}_b]\in F_b$, every coordinate
satisfies
\[
|(q_b)_k - z_k|
\;\le\; |\E[W_k\mid\mathcal{E}_b]-z_k| + T + 2\Prob(W\in S_b\mid\mathcal{E}_b)
\;\le\; T + 6e^{-\gamma m} + o(1) \;\le\; 2T
\]
for large $m$. Setting $q_* := \sum_{b\in J}\lambda_b q_b\in G$ proves~(a).

(b) Now pass to the second grid $y := y^{(2)}(x)$. Under $P_y$, every
high coordinate is fixed to $\sgn(x_i)$, every low coordinate is an
independent uniform sign in $\{\pm 1\}$, and every intermediate coordinate
matches $\sgn(x_i)$ with probability at least $\kappa := \frac{1}{2} > 0$
(in fact $1-p_-(\lambda(y),|y_i|)>1/2$ by Lemma~\ref{t-lem:constint}(c)).
Choose $\zeta\in(0,0.01)$ small enough that $\kappa^{\zeta m} \ge e^{-\gamma m/2}$
(namely $\zeta := \min(0.009, \gamma/(2\ln 2))$). Let $L$ be the number
of low coordinates of $x$; then $L \ge (\tau-\zeta)m > 0.04m$.

Condition $P_y$ on the event $\mathcal{M}$ that all intermediate
coordinates of $W$ match $\sgn(x_i)$. Then $\Prob(\mathcal{M})\ge\kappa^{\zeta m}\ge e^{-\gamma m/2}$,
the conditional law of $W$ is the uniform distribution on the $L$-dimensional
low-bit face $\Psi := \{v\in\{\pm 1\}^m : v_i=\sgn(x_i)\text{ for all non-low }i\}$,
and every $b\in J$ satisfies
$\Prob(W\in S_b\mid\mathcal{M}) \le e^{-\gamma m}/e^{-\gamma m/2} = e^{-\gamma m/2}$.

For each $v\in\Psi$ and each $b\in J$, define a random vertex
$V_b(v)\in\Psi$ of parity $P_b$ as follows: if $\prod v_i = P_b$, set
$V_b(v):=v$; otherwise flip one uniformly chosen low coordinate of $v$.
When $v$ is chosen uniformly from $\Psi$, each vertex of parity $P_b$ in
$\Psi$ is hit with probability $2^{1-L}$ (either directly from itself,
or with probability $1/L$ from each of its $L$ opposite-parity neighbors
in $\Psi$), so $V_b(v)$ is uniform on the parity-$P_b$ half of $\Psi$.
Consequently,
\[
\E_{v\sim\mathrm{Unif}(\Psi)}\!\Bigl[\sum_{b\in J}\lambda_b\,\Prob\bigl(V_b(v)\in S_b\bigr)\Bigr]
\;\le\; 2 e^{-\gamma m/2}.
\]
By Markov's inequality, for large $m$ (so $4e^{-\gamma m/2}<T$), more
than half of all $v\in\Psi$ satisfy
$e(v) := \sum_{b\in J}\lambda_b\,\Prob(V_b(v)\in S_b) \le T$.

For each $v\in\Psi$, define the sign vector $d(v)\in\{\pm 1\}^m$ by
$d(v)_i := v_i$ if $|x_i|\ge 0.5$ and $d(v)_i := -v_i$ if $|x_i|<0.5$.
On every low coordinate, $|x_i|\le r/4 < 0.5$, so $d(v)_i = -v_i$, while
on all non-low coordinates $v_i$ and $d(v)_i$ are constant. Hence
$v\mapsto d(v)$ maps $\Psi$ bijectively onto an $L$-dimensional cube
face. Fix one $b_0\in J$; by the disjoint radius-$2$ ball calculation in the
proof of Lemma~\ref{t-lem:centers}(b) (which holds in every cube face of
positive dimension $L\ge 1$), at most a fraction $2/L = o(1) < 1/2$ of
the image signs fail to be plain in $\mathcal{L}_{b_0}$. Therefore there
exists $v\in\Psi$ such that $e(v)\le T$ and $d:=d(v)$ is a plain sign
in $\mathcal{L}_{b_0}$.

For each $b\in J$, approximate each outcome $V_b(v)\notin S_b$ by a
point of $F_b$ within $T$ in $\ell_\infty$-norm, replace outcomes in
$S_b$ by $0\in F_b$, take expectations, and form the weighted sum
$q\in\sum_{b\in J}\lambda_b F_b\subseteq G$. Since a single random
coordinate flip changes a given coordinate by $2$ with probability at
most $1/L$, we have for large $m$
\[
\|q - v\|_\infty \;\le\; T + 2e(v) + \frac{2}{L} \;\le\; 3T + \frac{2}{L} \;\le\; 4T.
\]

Now set $c_* := \frac{x - 0.48 d - 0.48 q}{0.52}$, so that
$x - 0.48 d = 0.48 q + 0.52 c_*$. Put
$c_0 := \frac{x - 0.48 d - 0.48 v}{0.52}$; then
$\|c_* - c_0\|_\infty \le \frac{0.48}{0.52}\cdot 4T < 3.7 T < 0.0037$.
We bound $|(c_0)_i|$ coordinatewise:
\begin{itemize}
\item On low coordinates ($|x_i|\le r/4<0.5$), $d_i=-v_i$, so
  $0.48 d_i + 0.48 v_i = 0$ and $|(c_0)_i| = |x_i|/0.52 \le r/(4\cdot 0.52) < 0.003$.
\item On high coordinates ($|x_i|>1-r>0.995>0.5$), $d_i=v_i=\sgn(x_i)$,
  so $|x_i - 0.96\sgn(x_i)|\le 0.04$ and $|(c_0)_i|\le 0.04/0.52 < 0.077$.
\item On intermediate coordinates ($r/4<|x_i|\le 1-r$), $v_i=\sgn(x_i)$;
  if $|x_i|\ge 0.5$ then $d_i=v_i$ gives $|x_i-0.96\sgn(x_i)|\le 0.46$,
  while if $|x_i|<0.5$ then $d_i=-v_i$ gives $|x_i|<0.5$. In both cases
  $|(c_0)_i|\le 0.5/0.52 < 0.962$.
\end{itemize}
Adding $0.0037$ shows $\|c_*\|_\infty < 0.966 < 0.97$. Moreover, since
at most $\zeta m < 0.01m$ coordinates are intermediate,
\[
\|c_*\|_1 \;\le\; (0.077 + 0.0037)m + (0.01 m)\cdot 0.97 \;<\; 0.091 m \;<\; 0.1 m.
\]
Since $2\rho_0 = r^2/2 < 0.000013$, $\delta\le\rho_0 < 0.001$, and
$\alpha > 0.20$, every $w\in B_\infty(c_*,2\rho_0)$ satisfies
$\|w\|_\infty < 0.971 < 1-\delta$ and
$\|w\|_1 < (0.1 + 2\rho_0)m < (1-\delta)\alpha m$. Thus
$B_\infty(c_*,2\rho_0)\subseteq (1-\delta)C(\alpha)\subseteq G$. By
convexity and $q\in G$, $x-0.48 d = 0.48 q + 0.52 c_*$ has
$B_\infty(x-0.48 d, 0.52\cdot 2\rho_0)\subseteq G$, and
$1.04\rho_0 > \rho_0$.
\end{proof}

\subsection{Bounded-step extrapolation, small active sets, and completion}

We now fix the constants $N,T,\delta$ (all depending only on
$\alpha,b,a,r$). By Lemma~\ref{t-lem:constint}(c) and compactness of
$[\lambda_0,\lambda_{\max}]$, set
\[
c_0 := \frac{e^{-\lambda_{\max}}}{2-e^{-\lambda_{\max}}} > 0,
\]
so that $m(\lambda(y),u)-u \ge c_0(1-u)$ for all $u\in(0,1]$ and all
$y\in\mathcal{G}$ with $|H(y)|\ge\tau m$. Define
\[
\sigma := \frac{r}{8}, \qquad
\theta := \frac{1}{1+\sigma}, \qquad
M := 1 + \Bigl\lceil \frac{1}{\sigma c_0 r}\Bigr\rceil, \qquad
N := 1 + \Bigl\lceil \frac{M}{\zeta}\Bigr\rceil,
\]
and choose
\[
0 < T < \min\!\Bigl(0.001,\; \frac{\rho_0\theta^N}{4}\Bigr),
\qquad
\delta := \frac{T}{20}.
\]
Notice that $\delta < T/4 < \rho_0 = r^2/4$ automatically.

\begin{lemma}[Combined illumination with uniform core gap]\label{t-lem:rob-comb}
For all sufficiently large $m$, let $J$ and $G$ be as in
Lemma~\ref{t-lem:rob-few}. Then $\bigcup_{b\in J}\mathcal{L}_b$
illuminates every $x\in G$ (by subtraction into $\intr G$).
\end{lemma}

\begin{proof}
Fix $x\in G$.

\emph{Case 1: $|H(x)|<\tau m$.} Take a nearest sign vertex
$w\in\{\pm 1\}^m$ to $x$. Exactly as in Case~1 of
Lemma~\ref{t-lem:exact-comb}, either we can choose $b\in J$ with
$w\notin D_b$ (using opposite parities if $|J|\ge 2$), or $J=\{b\}$ and
$w\in D_b\subseteq S_b$. In the first subcase take $d:=d_b(w)\in\mathcal{L}_b$
with step $1-r$; then every non-shortened bit has gap at least $r$ from
$\pm 1$ (and magnitude $\le r$ if inactive), while the at most one
shortened bit (magnitude $T/3$) moves inward by $(1-r)T/3 > T/4$ and
hence has gap at least $T/4$ from $\pm 1$. In the second subcase, since
$x\in G=F_b$ and $w\in S_b$, there is a bit $k$ with $1-w_k x_k\ge T$;
using the neighbor $w^{(k)}$ (whose only shortened bit is $k$, of
magnitude $T/3$ pointing outward) with step $1-r$ moves bit $k$ outward
by $(1-r)T/3 < T/3$, leaving gap at least $2T/3$ from $\pm 1$, and all
other bits inward leaving gap at least $r$. In both subcases, the
resulting point $x' = x-(1-r)d$ satisfies
$\|x'\|_\infty \le 1 - \min(r, T/4) < 1 - T/20 = 1-\delta$ and
$\|x'\|_1 \le (\tau+r)m + 1 < 0.06m < (1-\delta)\alpha m$, so
$x'\in\intr\bigl((1-\delta)C(\alpha)\bigr)\subseteq\intr G$.

\emph{Case 2: $|H(x)|\ge\tau m$.} Define a sequence $x^{(0)},x^{(1)},\dots\in Q_m$
starting at $x^{(0)}:=x$ as follows. Suppose $x^{(k)}\in Q_m$ has
$|H(x^{(k)})|\ge\tau m$.
\begin{itemize}
\item If for some $b\in J$ and $q\in\{1,2\}$ we have
  $P_{y^{(q)}(x^{(k)})}(S_b)\ge e^{-\gamma m}$, stop at step $j=k$:
  Lemma~\ref{t-lem:rob-center} yields $d\in\mathcal{L}_b$ and $s=1-r$ with
  $B_\infty(x^{(j)}-sd,\rho_0)\subseteq G$.
\item Otherwise, if at most $\zeta m$ coordinates of $x^{(k)}$ are
  intermediate, stop at step $j=k$; by Lemma~\ref{t-lem:rob-few}(b) there
  is $d\in\bigcup_{b\in J}\mathcal{L}_b$ with $s=0.48$ and
  $B_\infty(x^{(j)}-sd,\rho_0)\subseteq G$.
\item Otherwise, let $z^{(k)} := \E_{P_{y^{(1)}(x^{(k)})}}[W]$ be the
  exact first-grid sign mean, let $q^{(k)}\in G$ satisfy
  $\|q^{(k)}-z^{(k)}\|_\infty\le 2T$ by Lemma~\ref{t-lem:rob-few}(a), and
  set
  \[
  x^{(k+1)} := x^{(k)} + \sigma\bigl(x^{(k)} - z^{(k)}\bigr),
  \]
  so that $x^{(k)} = (1-\theta)z^{(k)} + \theta x^{(k+1)}$.
\end{itemize}

We claim that the iteration stays in $Q_m$, never decreases $|H(x^{(k)})|$,
and must terminate at some $j\le N$. Check each coordinate $i$ by
symmetry with $x^{(k)}_i\ge 0$:
\begin{itemize}
\item If $i$ is \emph{low} ($0\le x^{(k)}_i\le r/4$): if $x^{(k)}_i=0$
  then $z^{(k)}_i=0$ and $x^{(k+1)}_i=0$; if $x^{(k)}_i>0$ then
  $x^{(k)}_i < z^{(k)}_i \le 1$, so $0 < z^{(k)}_i - x^{(k)}_i < 1$ and
  hence $x^{(k+1)}_i \in (x^{(k)}_i-\sigma, x^{(k)}_i) \subset (-r/8, r/4]$.
  Thus a low coordinate stays low forever.
\item If $i$ is \emph{intermediate} ($r/4 < x^{(k)}_i \le 1-r$): then
  $y^{(1)}_i\in[x^{(k)}_i, 1-r]$, so by~\eqref{t-eq:chord}
  $z^{(k)}_i - x^{(k)}_i \ge m(\lambda,y^{(1)}_i) - y^{(1)}_i \ge c_0(1-y^{(1)}_i)\ge c_0 r$,
  and $z^{(k)}_i - x^{(k)}_i \le 1$. Thus
  $r/8 < x^{(k)}_i - \sigma \le x^{(k+1)}_i \le x^{(k)}_i - \sigma c_0 r$.
  Hence every intermediate coordinate preserves its sign, stays active,
  and decreases in magnitude by at least $\sigma c_0 r$ per step until
  it becomes low.
\item If $i$ is \emph{high} ($1-r < x^{(k)}_i \le 1$): then
  $y^{(1)}_i = z^{(k)}_i = 1$, so
  $x^{(k+1)}_i = x^{(k)}_i - \sigma(1-x^{(k)}_i) \in (1-r-r^2/8, x^{(k)}_i]$.
  Hence a high coordinate never increases in magnitude, remains in
  $[0,1]$, and once it leaves the high regime it can never return to it.
\end{itemize}
Consequently, $|H(x^{(k+1)})|\ge|H(x^{(k)})|\ge\tau m$ at every step,
and each coordinate $i\in\{1,\dots,m\}$ can be intermediate on at most
$M = 1+\lceil 1/(\sigma c_0 r)\rceil$ iterations. If the iteration did
not stop at any $k\in\{0,1,\dots,N\}$, then summing the number of
intermediate coordinates over those $N+1$ steps would exceed
$(N+1)\zeta m > Mm$, a contradiction.

Thus the process stops at some $j\le N$ with a listed direction
$d\in\bigcup_{b\in J}\mathcal{L}_b$ and $s>0$ such that
$B_\infty(x^{(j)}-sd,\rho_0)\subseteq G$. Unrolling the relation
$x^{(k)}=(1-\theta)z^{(k)}+\theta x^{(k+1)}$ gives
\[
x - \theta^j s d
\;=\; \sum_{k=0}^{j-1} \theta^k(1-\theta) z^{(k)} + \theta^j\bigl(x^{(j)}-sd\bigr).
\]
Set $u := \sum_{k=0}^{j-1}\theta^k(1-\theta)q^{(k)} + \theta^j(x^{(j)}-sd)$.
Since each $q^{(k)}\in G$ and $B_\infty(x^{(j)}-sd,\rho_0)\subseteq G$,
convexity yields $B_\infty(u,\theta^j\rho_0)\subseteq G$. Meanwhile,
\[
\bigl\|(x-\theta^j sd) - u\bigr\|_\infty
\;\le\; \sum_{k=0}^{j-1} \theta^k(1-\theta)\,\|z^{(k)}-q^{(k)}\|_\infty
\;<\; 2T \;<\; \frac{1}{2}\theta^N\rho_0 \;\le\; \frac{1}{2}\theta^j\rho_0.
\]
Hence $x-\theta^j sd \in \intr B_\infty(u,\theta^j\rho_0)\subseteq\intr G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t-thm:robust}]
Apply the compact Hausdorff box-lifting argument from the proof of
Theorem~\ref{t-thm:exactcore} without change, using Lemma~\ref{t-lem:rob-comb} in
place of Lemma~\ref{t-lem:exact-comb} and $(1-\delta)C(\alpha)$ in place
of $C(\alpha)$. Choosing the better of the two opposite global parity
assignments on $\{0,1\}^d$ (or the better single parity when $d=0$)
yields $I(K)\le 2^{d+m} - \lceil N_T/2\rceil$.

Suppose finally that $I(K)=2^{d+m}$. Then $N_T=0$, meaning that for
every base vertex $b\in\ext B$ and every cube vertex $v\in\{\pm 1\}^m$,
there exists $f_{b,v}\in F_b$ with $\|f_{b,v}-v\|_\infty < T$. For any
nonzero $a\in\R^m$, choosing $v\in\{\pm 1\}^m$ to match the signs of $a$
gives
\[
\supp_{F_b}(a) \;\ge\; a\cdot f_{b,v} \;\ge\; (1-T)\|a\|_1 \;=\; \supp_{(1-T)Q_m}(a),
\]
so $(1-T)Q_m\subseteq F_b$ for every $b\in\ext B$. By convexity,
$B\times(1-T)Q_m \subseteq K \subseteq B\times Q_m$. Applying an
invertible affine map sending $B$ onto $Q_d=[-1,1]^d$ (for $d\ge 1$; no
map is needed when $d=0$) transforms $K$ into a convex body $K'\subset\R^{d+m}$
satisfying
\[
\frac{2}{3}Q_{d+m} \;\subset\; (1-T)Q_{d+m} \;\subseteq\; Q_d\times(1-T)Q_m
\;\subseteq\; K' \;\subseteq\; Q_{d+m},
\]
since $T<0.001 < 1/3$. By Corollary~\ref{r-thm:centered} in dimension
$n=d+m$, $I(K')=2^{d+m}$ forces $K'$, and hence $K$, to be a
$(d+m)$-dimensional parallelotope. The converse is immediate.
\end{proof}

\part{Contacts with faces}\label{part:faces}

\section{Contacts with the faces of a cube}\label{f-sec:open}

In this part directions are added again, as in Section~\ref{sec:main-intro}. We consider a compact convex body
$K\subseteq B\times Q\subset\R^{n+m}$, where $B\subset\R^n$ ($n\ge 1$)
is an arbitrary compact convex body, the letter $Q$ denotes the unit cube $[0,1]^m$, and $K$ projects onto $B$ with prescribed cube face contacts.
For each $b\in B$ write $K_b:=\{z\in Q:(b,z)\in K\}$ for the fiber over
$b$, and for $1\le k<m$ write $\mathcal{F}_{m,k}$ for the family of all
compact convex subsets $F\subseteq Q$ that meet every $k$-dimensional
face of $Q$. As shown in Lemma~\ref{f-lem:equiv}, requiring
$K_b\in\mathcal{F}_{m,k}$ for every extreme point $b\in\ext B$ is
equivalent to requiring that every coordinate projection deleting $k$
cube coordinates maps $K$ onto $B\times[0,1]^{m-k}$. We impose neither
continuity of $b\mapsto K_b$ nor any restriction on where extreme points
of $K$ project in $B$.

A central tool is a \emph{universal local direction
list}: a single fixed set $\mathcal{L}\subset\R^m\setminus\{0\}$ of
$2^m$ directions that strictly illuminates every $F\in\mathcal{F}_{m,k}$
simultaneously (meaning that for every $F\in\mathcal{F}_{m,k}$ and every
$z\in\bd F$, some $d\in\mathcal{L}$ satisfies $z+td\in\intr F$ for some
$t>0$). By compact Hausdorff lifting (Lemma~\ref{f-lem:lift}), any
universal list immediately yields $I(K)\le 2^m I(B)$ for every base
$B\subset\R^n$.

The first theorem of this part settles the entire range $m\ge 3k$ via a short
product-projection argument.

\begin{theorem}[All-dimension cube $k$-face bound for $m\ge 3k$]\label{f-thm:3k}
Let $n\ge 1$, $k\ge 1$, and $m\ge 3k$ be integers. Let $B\subset\R^n$ be
a compact convex body and let $K\subseteq B\times[0,1]^m\subset\R^{n+m}$
be a compact convex body projecting onto $B$ such that $K_b\in\mathcal{F}_{m,k}$
for every $b\in\ext B$. Then
\[
  I(K)\le 2^m I(B).
\]
Moreover, if $m>3k$ ($k\ge 1$), the $2^m$ ordinary inward cube diagonals
$d_v=(1-2v_1,\dots,1-2v_m)$, $v\in\{0,1\}^m$, form a universal $2^m$-direction
list for $\mathcal{F}_{m,k}$; if $m=3k$ ($k\ge 2$), multiplying the
first coordinate of each $d_v$ by $1+\varepsilon$ if $\sum_jv_j$ is even
and by $1-\varepsilon$ if it is odd (for any sufficiently small
fixed $\varepsilon>0$) forms a universal $2^m$-direction list for
$\mathcal{F}_{m,k}$.
\end{theorem}

\begin{corollary}[Strict illumination over non-parallelogram planar bases]\label{f-cor:planar-strict}
Under the hypotheses of Theorem~\ref{f-thm:3k} with $n=2$, if $B\subset\R^2$
is any planar convex body other than a parallelogram, then
\[
  I(K)\le 3\cdot 2^m < 2^{m+2} = 2^{\dim K}.
\]
In particular, this gives strict illumination in every dimension
$d=m+2\ge 3k+2$ ($d\ge 5$ for $k=1$, $d\ge 8$ for $k=2$).
\end{corollary}

\begin{proof}
Levi's planar theorem~\cite{Lev} gives $I(B)\le 3$, and
Theorem~\ref{f-thm:3k} gives $I(K)\le 3\cdot 2^m<2^{m+2}$.
\end{proof}

The value $m=3k$ is not the asymptotic limit of universal
$2^m$-direction lists. Assigning each cube vertex an independent random
set of shortened coordinates breaks the $3k$ barrier down to below
$2.6k$. Define the perspective binary entropy
\[
  J(u,v):=(u+v)\ln(u+v)-u\ln u-v\ln v \qquad (u,v\ge 0,\ 0\ln 0:=0),
\]
and for $r\in[5/2,3]$ define
\begin{equation}\label{f-eq:Dr}
  D(r):=\frac{3}{2}\ln 2 + J\Bigl(r-\frac{5}{2},\,\frac{3}{2}\Bigr) - J(r-2,\,2).
\end{equation}
As proved in Section~\ref{f-sec:below3k}, $D$ is strictly increasing on
$(5/2,3]$ with $D(5/2)<0<D(13/5)$, so it has a unique root
$\rho\in(5/2,13/5)$ (numerically $\rho\approx 2.593\in(2.59,2.60)$).

\begin{theorem}[Universal direction lists below $3k$]\label{f-thm:below3k}
\begin{enumerate}
\item[\textup{(a)}] \emph{Finite sufficient condition:} Let $k\ge 1$ and
  $m>2k$ be integers, and let $s\ge 0$ be an integer with
  $q:=m-2k-s\ge 2$. Suppose that for every integer $h$ with
  $q\le h\le k$, putting $a:=\lfloor h/2\rfloor$,
  \begin{equation}\label{f-eq:Wh}
    W(h):=\frac{2^a\binom{h}{a}\binom{m-h}{s-a}}{\binom{m}{s}}
    \ge 8m\ln(128m)
  \end{equation}
  (with $\binom{n}{j}:=0$ for $j<0$ or $j>n$). Then there exists a
  universal list of $2^m$ directions in $\R^m$ strictly illuminating
  every $F\in\mathcal{F}_{m,k}$. Consequently $I(K)\le 2^m I(B)$ for
  every compact convex body $K\subseteq B\times[0,1]^m$ projecting onto
  a compact convex body $B\subset\R^n$ with $K_b\in\mathcal{F}_{m,k}$
  for all $b\in\ext B$.
\item[\textup{(b)}] \emph{Asymptotic threshold below $2.6k$:} Let
  $\rho\in(5/2,13/5)$ be the unique root of the function $D$ in~\eqref{f-eq:Dr}. For every
  fixed $r_0>\rho$, there exists $k_0(r_0)$ such that whenever
  $k\ge k_0(r_0)$ and $m\ge r_0 k$ (in particular, whenever
  $m\ge\frac{13}{5}k$ and $k$ is sufficiently large), a universal
  $2^m$-direction list for $\mathcal{F}_{m,k}$ exists and hence
  $I(K)\le 2^m I(B)$.
\end{enumerate}
\end{theorem}

On the negative side, universal $2^m$-direction lists cannot reach
$m\le 7k/3$, and for $k=2$ the exact threshold is $m=6$.

\begin{theorem}[Obstructions to universal direction lists and exact threshold for $k=2$]\label{f-thm:obstruction}
There is no fixed list of $2^m$ directions in $\R^m$ strictly
illuminating every $F\in\mathcal{F}_{m,k}$ (already a finite subfamily
of convex polytopes in $\mathcal{F}_{m,k}$ precludes any such list)
whenever either:
\begin{enumerate}
\item[\textup{(a)}] $k\ge 1$ and $2k<m\le 7k/3$; or
\item[\textup{(b)}] $k=2$ and $m=5$.
\end{enumerate}
In particular, combined with Theorem~\ref{f-thm:3k}, for square-face
contacts ($k=2$) the minimum cube dimension $m\ge 5$ admitting a
universal $2^m$-direction list is exactly $m=6$.
\end{theorem}

\begin{remark}[Scope and open gap]\label{f-rem:gap}
Theorem~\ref{f-thm:obstruction} obstructs only a \emph{fixed} list of
$2^m$ directions serving all $F\in\mathcal{F}_{m,k}$ simultaneously
(allowing arbitrary coordinate magnitudes in each orthant); it does not
refute $I(K)\le 2^m I(B)$ for individual bodies. For large $k$,
Theorems~\ref{f-thm:below3k} and~\ref{f-thm:obstruction} narrow the
universal-list threshold ratio $m/k$ to the interval $[7/3,\rho]\approx[2.333,2.593]$
(the exact asymptotic ratio remains open).
\end{remark}

The fourth theorem of this part establishes quantitative missing-vertex savings
and parallelotope rigidity in these positive regimes. It does not cover $m=3k$ with $2\le k\le30$, where
we have only the bound of Theorem~\ref{f-thm:3k}.
Write $d_H(u,v):=|\{i:u_i\neq v_i\}|$ for the Hamming distance on
$\{0,1\}^m$. A set $D\subseteq\{0,1\}^m$ is \emph{independent} if
$d_H(u,v)\ge 2$ for all distinct $u,v\in D$.

\begin{theorem}[Quantitative missing-vertex savings and parallelotope rigidity]\label{f-thm:rigidity}
Let $n\ge 1$, $k\ge 1$, $B\subset\R^n$ be a compact convex body, and
$K\subseteq B\times[0,1]^m\subset\R^{n+m}$ be a compact convex body
projecting onto $B$ with $K_x\in\mathcal{F}_{m,k}$ for all $x\in\ext B$.
\begin{enumerate}
\item[\textup{(a)}] \emph{Above $3k$ ($k\ge 1$, $m\ge 3k+1$, $b:=m-3k\ge 1$):}
  Let $G\subseteq B$ be a compact set illuminated by a single direction
  in $B$, and let $D\subseteq\{0,1\}^m$ be an independent set such that
  every vertex outside $D$ has at most $b$ Hamming neighbors in $D$
  (in particular, any set of pairwise Hamming distance at least $3$) and
  $D\cap K_x=\emptyset$ for all $x\in G$. Then the part of $\bd K$
  projecting into $G$ is illuminated by at most $2^m-|D|$ directions.
  If $B$ is an $n$-dimensional parallelotope (identified with $[0,1]^n$)
  and each base vertex $u\in\{0,1\}^n$ is assigned such a missing family
  $D_u\subseteq\{0,1\}^m\setminus K_u$ with $D_u\cap D_{u'}=\emptyset$
  for every adjacent pair of base vertices $u,u'$, then
  \begin{equation}\label{f-eq:full-sum}
    I(K)\le 2^{n+m}-\sum_{u\in\{0,1\}^n}|D_u|.
  \end{equation}
\item[\textup{(b)}] \emph{At and below $3k$:} Suppose either that
  $(m,k,s)$ satisfies the finite condition~\eqref{f-eq:Wh} of
  Theorem~\ref{f-thm:below3k}\textup{(a)} (in particular, $m\ge r_0 k$ for
  any fixed $r_0>\rho$ and $k\ge k_0(r_0)$, such as $m\ge\frac{13}{5}k$
  for large $k$), or that $m=3k$ and $k\ge 31$. Then the exact same
  local saving $2^m-|D|$ over a compact set $G$ as in~\textup{(a)} and full
  edge-disjoint parallelotope saving~\eqref{f-eq:full-sum} hold whenever
  each $D$ (resp.\ $D_u$) has pairwise Hamming distances at least $5$.
  For $m>3k$ this is contained in part~\textup{(a)}.
\item[\textup{(c)}] \emph{Parallelotope rigidity:} If $B$ is an
  $n$-dimensional parallelotope, then $I(K)\le 2^{n+m}$, with equality
  $I(K)=2^{n+m}$ if and only if $K=B\times[0,1]^m$ is an
  $(n+m)$-dimensional parallelotope, whenever any of the following
  holds: \textup{(i)}~$k=1$ and $m\ge 3$; \textup{(ii)}~$k\ge 2$ and
  $m\ge 3k+1$; \textup{(iii)}~$m=3k$ and $k\ge 31$; or
  \textup{(iv)}~condition~\eqref{f-eq:Wh} holds (in particular $m\ge r_0 k$
  for any fixed $r_0>\rho$ and $k\ge k_0(r_0)$).
\end{enumerate}
\end{theorem}

For $k=1$ the bound in~\textup{(c)}, and the fact that equality holds only if $K$ is a parallelotope, are
due to Davis~\cite{Dav}. Indeed, if every
fiber meets every edge of $[0,1]^m$, then deleting one cube coordinate maps $K$ onto
$B\times[0,1]^{m-1}$ by Lemma~\ref{f-lem:equiv}, and this is a parallelotope. The stronger conclusion that
$K$ is the whole product $B\times[0,1]^m$ needs the additional argument about the fibers at the end of
Section~\ref{f-sec:rigidity}, or the number of directions saved in~\textup{(a)}.

From outside this part we use only Levi's planar
theorem~\cite{Lev}, in Corollary~\ref{f-cor:planar-strict} and in the case $d=1$ of
Proposition~\ref{f-prop:cube-proj}. Section~\ref{f-sec:prelim} develops the core criterion, the
product-projection decomposition, and compact Hausdorff lifting. Sections~\ref{f-sec:3k},
\ref{f-sec:below3k}, \ref{f-sec:obstruction} and~\ref{f-sec:rigidity} prove
Theorems~\ref{f-thm:3k}, \ref{f-thm:below3k}, \ref{f-thm:obstruction} and~\ref{f-thm:rigidity}.

\section{Preliminaries: core, projection, and compact lifting}\label{f-sec:prelim}

For a compact convex set $C\subset\R^d$ and $a\in\R^d$, write
$\supp_C(a):=\max_{x\in C} a\cdot x$. A nonzero vector $\nu\in\R^d\setminus\{0\}$
is an \emph{outward support normal} of $C$ at $q\in C$ if
$\nu\cdot x\le\nu\cdot q$ for all $x\in C$ (equivalently
$\nu\cdot q=\supp_C(\nu)$).

\begin{lemma}[Dual illumination and weak-then-strict tilts]\label{f-lem:basics}
Let $K\subset\R^d$ be a compact convex body with nonempty interior.
\begin{enumerate}
\item[\textup{(a)}] A direction $v\in\R^d\setminus\{0\}$ illuminates
  $q\in\bd K$ if and only if $\nu\cdot v<0$ for every outward unit
  support normal $\nu$ of $K$ at $q$.
\item[\textup{(b)}] \emph{Weak-then-strict compact tilt:} Let
  $P\subseteq\bd K$ be compact and let $u,w\in\R^d$ satisfy
  $\nu\cdot u\le 0$ for every outward unit normal $\nu$ at every point
  of $P$, and $\nu\cdot w<0$ whenever $\nu\cdot u=0$. Then for all
  sufficiently small $\varepsilon>0$, $u+\varepsilon w$ illuminates
  every point of $P$.
\item[\textup{(c)}] \emph{Served starts:} Call $q\in\R^d$ \emph{served}
  by $v\in\R^d\setminus\{0\}$ if $q+tv\in\intr K$ for some $t>0$. The
  set of points served by $v$ is open and convex; if $v$ serves $q_1$
  and $q_2\in K$, then $v$ serves $\lambda q_1+(1-\lambda)q_2$ for all
  $\lambda\in(0,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is Hahn--Banach separation of the candidate direction $v$ from
the open convex cone $\{u\in\R^d:\exists t>0,\ q+tu\in\intr K\}$ when
$v$ fails to illuminate $q$ (the converse is immediate, since $\nu\cdot y<\nu\cdot q$ for all $y\in\intr K$, so $\nu\cdot v\ge0$
excludes $q+tv\in\intr K$).
For~(b), failure along $\varepsilon_j\downarrow 0$ yields $q_j\in P$ and
unit normals $\nu_j$ at $q_j$ with $\nu_j\cdot(u+\varepsilon_j w)\ge 0$.
Passing to a convergent subsequence $(q_j,\nu_j)\to(q,\nu)$ gives
$\nu\cdot u=0$, hence $\nu\cdot w<0$, so $\nu_j\cdot w<0$ for large $j$,
contradicting $\nu_j\cdot u+\varepsilon_j\nu_j\cdot w\ge 0$. Part~(c) is
immediate from convexity and openness of $\intr K$.
\end{proof}

\begin{lemma}[Equivalence of $k$-face contacts and Hausdorff closure]\label{f-lem:equiv}
Let $B\subset\R^n$ be a compact convex body, $Q=[0,1]^m$, and
$K\subseteq B\times Q$ a compact convex body projecting onto $B$. Fix
$1\le k<m$.
\begin{enumerate}
\item[\textup{(a)}] $K_b\in\mathcal{F}_{m,k}$ for all $b\in\ext B$ if
  and only if $K_b\in\mathcal{F}_{m,k}$ for all $b\in B$, if and only if
  every coordinate projection $\R^{n+m}\to\R^{n+m-k}$ retaining $B$ and
  deleting $k$ cube coordinates maps $K$ onto $B\times[0,1]^{m-k}$.
\item[\textup{(b)}] Assume that the equivalent contact conditions of
  part~\textup{(a)} hold. The family $\mathcal{F}_{m,k}$ is compact in the
  Hausdorff metric. For any compact $G\subseteq B$, the closure
  $\mathcal{D}(G)$ of $\{(b,z,K_b):b\in G,\ z\in K_b\}$ in
  $G\times Q\times\mathcal{F}_{m,k}$ is compact, and every
  $(b,z,F)\in\mathcal{D}(G)$ satisfies $z\in F\subseteq K_b$ and
  $F\in\mathcal{F}_{m,k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), expressing any $b\in B$ as a finite convex combination of
extreme points $e_j\in\ext B$ and taking the same convex combination of
contacts $z^{(j)}\in K_{e_j}\cap E$ on any $k$-face $E$ gives a contact
in $K_b\cap E$. Deleting the $k$ free coordinates of $E$ then hits every
vertex of $\{b\}\times[0,1]^{m-k}$, hence all of $B\times[0,1]^{m-k}$ by
convexity. The converse is immediate. For~(b), Blaschke's selection
theorem makes the space of nonempty compact convex subsets of $Q$
compact, meeting each of the finitely many closed $k$-faces is closed,
and compactness of $K$ forces $z\in F\subseteq K_b$ for every limit
$(b,z,F)$ of $(b_j,z_j,K_{b_j})$.
\end{proof}

For $a=(a_1,\dots,a_m)\in\R^m$, set $w_j:=|a_j|$ and let
$T(a):=\min_{|S|=k}\sum_{j\in S} w_j$ be the sum of the $k$ smallest
weights of $a$. For a maximizing cube vertex $v\in\{0,1\}^m$ of $a$
(meaning $a\cdot v=\supp_Q(a)$, with $v_j\in\{0,1\}$ arbitrary if
$a_j=0$), the \emph{loss} of $a$ at $u\in Q$ is
\[
  L_a(u):=\supp_Q(a)-a\cdot u = \sum_{j=1}^m w_j |v_j-u_j|.
\]
For $u\in[0,1]$, define the endpoint distance
\[
  r(u):=\min(u,\,1-u)\in\bigl[0,\tfrac12\bigr].
\]
Notice that $r$ is $1$-Lipschitz and concave on $[0,1]$.

\begin{lemma}[Support-loss bound and guaranteed core]\label{f-lem:core}
Let $m>2k\ge 2$ and $F\in\mathcal{F}_{m,k}$.
\begin{enumerate}
\item[\textup{(a)}] For every $a\in\R^m$, $\supp_F(a)\ge\supp_Q(a)-T(a)$;
  equivalently, every outward support normal $a$ of $F$ at $z\in F$
  satisfies $L_a(z)\le T(a)$ and $L_a(u)\ge L_a(z)$ for all $u\in F$.
  This needs only $1\le k<m$. Moreover, $F$ has nonempty interior in $\R^m$.
\item[\textup{(b)}] For every $a\in\R^m$ with $T(a)>0$, any $j\ge k$
  weights sum to at least $(j/k)T(a)$. If $2k$ weights sum to $2T(a)$,
  then all $2k$ equal $T(a)/k$ and every other weight is at least
  $T(a)/k$.
\item[\textup{(c)}] \emph{Core criterion:} Every point $c\in Q$ with
  $\sum_{j=1}^m r(c_j)\ge k$ belongs to $F$. If
  $\sum_{j=1}^m r(c_j)>k$, then every outward support normal $a$ of $F$
  at $c$ is supported solely on endpoint coordinates
  $E(c):=\{j:c_j\in\{0,1\}\}$ and points outward from $Q$ on $E(c)$
  (meaning $a_j\ge 0$ if $c_j=1$ and $a_j\le 0$ if $c_j=0$). In
  particular, if $c\in(0,1)^m$ and $\sum_{j=1}^m r(c_j)>k$, then
  $c\in\intr F$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $S$ be a $k$-element set achieving $T(a)$ and let $E$ be
the $k$-face through a preferred vertex $v$ varying $S$. Picking
$y\in F\cap E$ gives $L_a(y)\le\sum_{j\in S} w_j=T(a)$, so
$\supp_F(a)\ge a\cdot y\ge\supp_Q(a)-T(a)$. For $a\neq 0$, the width of
$F$ in direction $a$ is at least $\sum_{j=1}^m w_j-2T(a)>0$ (since
$m>2k$), so $\intr F\neq\emptyset$. Part~(b) follows because the average
of any $j\ge k$ weights is at least $T(a)/k$, and splitting $2k$ weights
into their $k$ smallest and $k$ largest forces equality on both halves.

For~(c), let $c\in Q$ satisfy $\sum_{j=1}^m r(c_j)\ge k$. For every
$a\in\R^m$ with preferred vertex $v$, since $|v_j-c_j|\ge r(c_j)$ and
$r(c_j)\in[0,1/2]\subset[0,1]$ with $\sum_{j=1}^m r(c_j)\ge k$, greedy
minimization over weights in $[0,1]$ with sum at least $k$ gives
\[
  L_a(c) = \sum_{j=1}^m w_j |v_j-c_j|
  \ge \sum_{j=1}^m w_j r(c_j)
  \ge T(a).
\]
Hence $a\cdot c=\supp_Q(a)-L_a(c)\le\supp_Q(a)-T(a)\le\supp_F(a)$ for
all $a\in\R^m$, so $c\in F$ by Hahn--Banach separation. If
$\sum_{j=1}^m r(c_j)>k$, then by continuity there is $\delta>0$ such
that every $u\in Q$ with $\|u-c\|_\infty<\delta$ still satisfies
$\sum_{j=1}^m r(u_j)>k$ and thus lies in $F$. Therefore any outward
support normal $a$ of $F$ at $c$ satisfies $a\cdot(u-c)\le 0$ for all
such $u\in Q$, forcing $a_j=0$ whenever $c_j\in(0,1)$, $a_j\ge 0$ when
$c_j=1$, and $a_j\le 0$ when $c_j=0$. When $c\in(0,1)^m$, $E(c)=\emptyset$
and $c$ has an open ball in $F$.
\end{proof}

We now state the product-projection decomposition that drives all of
Theorems~\ref{f-thm:3k}, \ref{f-thm:below3k}, and~\ref{f-thm:rigidity}.

\begin{lemma}[Product-projection decomposition]\label{f-lem:proj}
Let $1\le k<m$, $F\in\mathcal{F}_{m,k}$, and $z\in F$. Choose a
$k$-element set $H\subseteq\{1,\dots,m\}$ indexing $k$ largest values of
$r(z_j)$, let $O:=\{1,\dots,m\}\setminus H$, and set
$t:=\max_{j\in O} r(z_j)\in[0,\tfrac12]$. Then there exist $x\in F$ and
$y\in Q$ such that:
\begin{enumerate}
\item[\textup{(a)}] $z=tx+(1-t)y$;
\item[\textup{(b)}] for every $j\in O$, $y_j\in\{0,1\}$ is a nearest
  endpoint of $z_j$ (so $y_j=0$ if $z_j<1/2$ and $y_j=1$ if $z_j>1/2$);
\item[\textup{(c)}] for every outward support normal $a$ of $F$ at $z$,
  $a\cdot y\ge a\cdot z$, equivalently $L_a(y)\le L_a(z)\le T(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By reflecting coordinates of $Q$ so that $0\le z_j\le 1/2$ for every $j$,
we have $r(z_j)=z_j$, $H$ indexes $k$ largest entries of $z$, and
$t=\max_{j\in O} z_j\in[0,1/2]$. If $t=0$, then $z_j=0$ for all $j\in O$,
so $y:=z$ and any $x\in F$ satisfy~(a)--(c).

Assume $t>0$. For every vertex $u\in\{0,1\}^O$, the $k$-face of $Q$
fixing $O$ to $u$ meets $F$, so the coordinate projection of $F$ onto
$\R^O$ contains $\{0,1\}^O$ and hence equals $[0,1]^O$ by convexity.
Because $0\le z_j/t\le 1$ for all $j\in O$, there exists $x\in F$ with
$x_j=z_j/t$ for all $j\in O$. Since $1-t\ge 1/2>0$, define
$y:=(z-tx)/(1-t)$. Then~(a) holds and $y_j=0$ for all $j\in O$, giving~(b).
For $j\in H$, we have $t\le z_j\le 1/2$ and $0\le x_j\le 1$, so
$0=t-t\le z_j-tx_j\le 1/2\le 1-t$, whence $y_j\in[0,1]$ and $y\in Q$.
Finally, if $a$ supports $F$ at $z$, then $a\cdot x\le a\cdot z$ gives
$(1-t)a\cdot y=a\cdot z-t\,a\cdot x\ge(1-t)a\cdot z$, proving~(c).
\end{proof}

A compact subset of $B$ that is illuminated by one direction in $B$ is called a \emph{group} below.
Next we record compact Hausdorff lifting and the standard open-cover
shrinking that converts local group illumination into $I(K)\le 2^m I(B)$.

\begin{lemma}[Compact Hausdorff lifting]\label{f-lem:lift}
Let $K\subseteq B\times Q$ satisfy the hypotheses and the equivalent
contact conditions of Lemma~\ref{f-lem:equiv}\textup{(a)}, let $G\subseteq B$ be compact, and let
$h\in\R^n\setminus\{0\}$ illuminate every point of $G$ in $B$. Let
$\mathcal{D}_0\subseteq\mathcal{D}(G)$ be compact and let
$V\subset\R^m\setminus\{0\}$ be a finite set of cube directions. Suppose
that for every $(b,z,F)\in\mathcal{D}_0$, there exists $d\in V$ such
that $a\cdot d<0$ for every outward unit support normal $a$ of $F$ at
$z$ (vacuously true if $z\in\intr F$). Then:
\begin{enumerate}
\item[\textup{(a)}] There exist $\kappa>0$ and a finite cover of
  $\mathcal{D}_0$ by relatively open sets $U_d$ ($d\in V$) such that
  $a\cdot d\le -\kappa$ for every $(b,z,F)\in\overline{U_d}$ and every
  outward unit normal $a$ of $F$ at $z$. This bound persists with
  $\kappa/2$ under all sufficiently small perturbations of the vectors
  in $V$.
\item[\textup{(b)}] There exists $\varepsilon_0>0$ such that for any
  scales $\varepsilon_d\in(0,\varepsilon_0]$ ($d\in V$), the ambient
  directions $\{(\varepsilon_d h,d):d\in V\}$ illuminate every boundary
  point $(b,z)\in\bd K$ admitting a datum $(b,z,F)\in\mathcal{D}_0$.
\item[\textup{(c)}] In particular, if $V$ is a universal direction list
  for $\mathcal{F}_{m,k}$ of size $|V|=2^m$, then $I(K)\le 2^m I(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), fix $(b_0,z_0,F_0)\in\mathcal{D}_0$ and $d\in V$ pairing
strictly negatively with every unit normal of $F_0$ at $z_0$. By
compactness of $S^{m-1}$, there is $\kappa_0>0$ with
$a\cdot d\le -2\kappa_0$ for all such $a$. If $a\cdot d\le -\kappa_0$
failed on every neighborhood of $(b_0,z_0,F_0)$ in $\mathcal{D}_0$,
passing to a convergent subsequence $(b_j,z_j,F_j,a_j)\to(b_0,z_0,F_0,a)$
would yield a unit normal $a$ of $F_0$ at $z_0$ (via Hausdorff
convergence $\supp_{F_0}(a)=\lim\supp_{F_j}(a_j)=\lim a_j\cdot z_j=a\cdot z_0$)
with $a\cdot d\ge -\kappa_0$, contradiction. Extracting a finite open
subcover of the compact space $\mathcal{D}_0$ and shrinking each open
set slightly so the inequality holds on its closure yields~(a).

For~(b), suppose no $\varepsilon_0>0$ worked. Passing to a subsequence
with a fixed $d\in V$, data $(b_j,z_j,F_j)\in\overline{U_d}$, scales
$\varepsilon_j\downarrow 0$, and outward unit normals $(g_j,a_j)$ of $K$
at $(b_j,z_j)$ with $\varepsilon_j g_j\cdot h+a_j\cdot d\ge 0$: since
$z_j\in F_j\subseteq K_{b_j}$, $a_j$ supports $F_j$ at $z_j$ (when
$a_j\neq 0$), so~(a) gives $\kappa\|a_j\|\le -a_j\cdot d\le\varepsilon_j g_j\cdot h\to 0$,
forcing $a_j\to 0$. A cluster point $(b,z,g,0)$ has $b\in G$, $\|g\|=1$,
$g$ supporting $B$ at $b$, and $g\cdot h\ge 0$ (since
$g_j\cdot h\ge -a_j\cdot d/\varepsilon_j\ge 0$), contradicting that $h$
illuminates $G$ in $B$.

For~(c), let $h_1,\dots,h_{I(B)}$ illuminate $B$. By
Lemma~\ref{f-lem:basics}(c), the sets $W_\alpha\subseteq B$ illuminated by
$h_\alpha$ form an open cover of the compact Hausdorff space $B$. By the
shrinking lemma, there exist open sets $V_\alpha$ covering $B$ with
$G_\alpha:=\overline{V_\alpha}\subseteq W_\alpha$. Each $G_\alpha$ is
compact and illuminated by $h_\alpha$; applying~(b) to
$\mathcal{D}_0=\mathcal{D}(G_\alpha)$ yields $2^m$ directions over each
$G_\alpha$, hence $I(K)\le 2^m I(B)$.
\end{proof}

For $k=1,m=3$ in Theorem~\ref{f-thm:rigidity}(c) we need the following theorem of
Davis~\cite{Dav} on projections along a line onto a cube. A more general statement is
\cite[Theorem~1.1(a)]{GoelAF}. We include a proof that uses only Levi's planar
theorem~\cite{Lev} for $d=1$. It follows the argument of Davis with the largest slope and its
reversal. The parity count in it goes back to Pullagurla~\cite{Pul} and Schejter~\cite{Sch}.

\begin{proposition}[Davis~\cite{Dav}]\label{f-prop:cube-proj}
Let $d\ge 1$ and let $K\subset\R^{d+1}$ be a compact convex body whose
projection along the last coordinate onto $\R^d$ is the unit cube
$Q_d=[0,1]^d$. Then $I(K)\le 2^{d+1}$, with equality if and only if $K$
is a $(d+1)$-dimensional parallelotope.
\end{proposition}

\begin{proof}
A $(d+1)$-dimensional parallelotope has $2^{d+1}$ vertices separated
pairwise by parallel facet pairs, so $I(K)=2^{d+1}$. For the upper bound
and rigidity, $d=1$ is Levi's theorem~\cite{Lev}; assume $d\ge 2$. Write
$K=\{(q,z):q\in Q_d,\ f(q)\le z\le g(q)\}$, where $f$ is convex, $g$ is
concave, both are continuous on the polytope $Q_d$, and
$\ell(q):=g(q)-f(q)\ge 0$ is concave with maximum $L_{\max}>0$. Any
fiber of length $<L_{\max}$ is illuminated by one ambient light
(shrinking a longest vertical chord toward an interior point places a
translate of the short fiber inside $\intr K$).

Partition $V=\{0,1\}^d$ into $A=\{\ell(v)=L_{\max}\}$,
$S=\{0<\ell(v)<L_{\max}\}$, and $Z=\{\ell(v)=0\}$. For $v\in V$, let
$h_v\in\{\pm 1\}^d$ be the inward cube diagonal at $v$. For either
parity class $H\subset V$, fix one light illuminating the fiber at each
$v\in Z\cup(S\setminus H)$; by Lemma~\ref{f-lem:basics}(c), these lights
illuminate every collapsed face ($\ell\equiv 0$) and every vertex in
$Z\cup(S\setminus H)$, leaving a compact remainder $Q_{\mathrm{rem}}\subseteq\bd K$.
At every $(q,z)\in Q_{\mathrm{rem}}$, $\ell(q)>0$ and the minimal face
$F(q)$ of $Q_d$ containing $q$ meets $A\cup H$ (every positive-dimensional
face meets both parities). Assigning steep pairs $(h_v,\pm M)$ ($M>0$
large) at all $v\in A\cup H$ illuminates $Q_{\mathrm{rem}}$ for a single
large $M$: otherwise missed points $(q_j,z_j)\in Q_{\mathrm{rem}}$ along
$M_j\to\infty$ cluster at $(q,z)\in Q_{\mathrm{rem}}$; choosing
$v\in F(q)\cap(A\cup H)$ gives $h_v$ entering $Q_d$ strictly at $q$, and
since $\ell(q)>0$ either $z<g(q)$ or $z>f(q)$, forcing unit witnesses
$(c_j,\gamma_j)$ against the matching $(h_v,\pm M_j)$ to satisfy
$\gamma_j\to 0$ and yielding a limit outward normal $(c,0)$ of $Q_d$ at
$q$ with $c\cdot h_v\ge 0$, contradiction. Thus
$I(K)\le 2|A\cup H|+|Z|+|S\setminus H|$; averaging over both parities
gives $I(K)\le 2^{d+1}-\tfrac12|S|\le 2^{d+1}$.

Assume now $I(K)=2^{d+1}$, so $S=\emptyset$. Both parity counts are at least $2^{d+1}$ and their average
is $2^{d+1}$, so each of them equals $2^{d+1}$. Hence saving one light for either parity is a
contradiction. If $Z=\emptyset$, concavity
forces $\ell\equiv L_{\max}$, so $f$ is affine and $K$ is a
parallelotope. Assume $Z\neq\emptyset$. Call an edge $[v,w]$ of $Q_d$
\emph{active} if $v,w\in Z$ and $\ell>0$ on $(v,w)$. Every $v\in Z$ must
lie on an active edge (else taking $H\ni v$ and deleting $(h_v,\pm M)$
leaves all incident edges collapsed or ending in $A$, saving $2$). On
each oriented active edge parameterized by $t\in[0,1]$, subtract the
linear interpolation of the endpoint heights and write the fiber as
$[-a(t),b(t)]$. Let $D\in(0,\infty]$ be the supremum of $a(t)/t$ and
$b(t)/t$ over all oriented active edges and $t\in(0,1)$. By symmetry,
assume edge $[0,e_j]$ attains $\sup a(t)/t=D$; shear $z$ by an affine
function of $q$ so that $f(0)=0$ and $f(e_i)=0$ for all $e_i\in Z$, and
write $a_i,b_i$ on each active edge $[0,e_i]$ (with $a=a_j,b=b_j$).

If $D=\infty$, take $H\ni 0$ and fix singleton lights at all $e_i\in Z$:
on the compact remainder of $\{(0,0)\}$ and the upper graphs
$\{(te_i,b_i(t))\}$, every outward normal $(c,\gamma)$ satisfies
$\gamma\ge 0$ (at $0$ by $a(t)/t\to\infty$), with $\gamma=0$ forcing
$(c,0)$ to support at $(0,0)$. Perturbing $(0,-1)$ toward a light at
$(0,0)$ replaces the singleton light at $0$ and clears $\{(0,0)\}$ and
all upper graphs on active edges at $0$, letting us delete $(h_0,-M)$,
contradiction.

Thus $0<D<\infty$. Set $u=(e_j,-D)$. At $(0,0)$, every outward normal
$(c,\gamma)$ obeys $c_j-\gamma D\le 0$. At any open upper point
$(te_i,b_i(t))$, horizontal normals support at $(0,0)$ with $c_j\le 0$,
and nonhorizontal normals scale to $(c,1)$ with support value
$h=tc_i+b_i(t)$ satisfying $c_i,c_j\le h\le th+D(1-t)$, whence
$c_j\le h\le D$ with equality only if $c_i=c_j=h=D$ and $b_i(t)=D(1-t)$.
For each active $i\neq j$ admitting a nonhorizontal outward normal with
zero pairing on $u$ at an open upper point (which forces
$b_i(t)=D(1-t)$ for some $t\in(0,1)$), the contact set
$K_{i,\mathrm{tie}}=\{b_i(t)=D(1-t)\}$ is a closed segment ending at
$(e_i,0)$; evaluating such a normalized nonhorizontal normal $(c,1)$
(which has $c_i=c_j=h=D$) at any $(e_i+e_j,z)\in K$ gives $2D+z\le D$,
so $z\le -D$, and
$r_i=(e_j,z)$ pairs nonpositively with every outward normal on
$K_{i,\mathrm{tie}}\cup\{(e_i,0)\}$ with all ties supporting at
$(e_i,0)$, so perturbing $r_i$ toward a light at $(e_i,0)$ gives one
light at $e_i$ covering $K_{i,\mathrm{tie}}$. (At all remaining open
upper points on active edges $i\ne j$, every tie on $u$ is horizontal and hence supports at
$(0,0)$. The same holds on the edge $j$ wherever $b(t)<D(1-t)$.) If $b(t)<D(1-t)$ on
$(0,1)$ for edge $j$, perturbing $u$ toward a light at $(0,0)$ clears
$\{(0,0)\}$ and all remaining upper points on active edges at $0$,
deleting $(h_0,-M)$, contradiction.

Let $v:=(0,0)$ and $w:=(e_j,0)$ denote the two endpoints of the $j$-edge.
Let $t_0\in(0,1)$ be minimal with $b(t_0)=D(1-t_0)$ and set
$P=(t_0 e_j,D(1-t_0))$. By concavity, $[P,w]$ lies on the upper graph
and every outward normal on $(P,w)$ supports $K$ at $P$ with $u$-pairing
$0$. If one light illuminated both $P$ and $w$, it would cover $[P,w]$
and perturbing $u$ toward a light at $v$ would delete $(h_0,-M)$; if
one light $d_0$ illuminated both $P$ and $v$, perturbing $u$ toward
$d_0$ would cover $\{v\}\cup[P,w)$ and delete $(h_0,-M)$. Hence the
open cones of illuminating directions at $P$ and $v$ are disjoint, and
similarly at $P$ and $w$. Separating each pair of disjoint open cones
yields nonzero affine functionals $F_1$ (minimized at $v$, maximized at
$P$) and $F_2$ (minimized at $w$, maximized at $P$); neither restricts
to a constant on the $j$-edge plane because its extrema on $K$ differ.
Both have a positive coefficient of $z$ there. To see this, write $F_i=\beta z+Et$ on this plane, up to a
constant. For $F_1$, comparing the values at $P$ and $w$ gives $\beta D\ge E$. If $\beta\le0$, then
$E\le0$ and $F_1(P)-F_1(v)=\beta D(1-t_0)+Et_0\le0$, which is impossible. For $F_2$, comparing the values at
$w$ and $v$ gives $E\le0$, and comparing those at $P$ and $v$ gives $\beta D(1-t_0)\ge-Et_0\ge0$. So
$\beta\le0$ would force $\beta=E=0$, which is impossible, too.
Put $B_0=\sup a(t)/(1-t)>0$ and $C_0=\sup b(t)/t>0$. Scaling $F_1$ on
the $j$-edge plane to $z+E_1 t$ forces $E_1\ge\sup a(t)/t=D$ and
$E_1=F_1(w)\le F_1(P)=D(1-t_0)+E_1 t_0$, so $E_1=D$. Scaling $F_2$ to
$z-Et$ gives $B_0\le E\le b(t_0)/t_0\le C_0$. Reversing orientation
($t\mapsto 1-t$) and vertical sign ($z\mapsto -z$) swaps $B_0$ with
$C_0$ while preserving the global maximum $D$ (attained at $1-t_0$ along
$[P,w]$), yielding $C_0\le B_0$ and hence $B_0=C_0=E$. Thus
$b(t)=\min(B_0 t,D(1-t))$ and $a(t)=\min(Dt,B_0(1-t))$ by concavity.
Normalizing $F_1,-F_2$ to $[0,1]$ on $K$
yields affine coordinates $X,Y\in[0,1]$ restricting on the $j$-edge
plane to $X=t+z/D$ and $Y=t-z/B_0$, mapping that section onto
$R=[0,1]^2$. Moreover $\lambda=(DX+B_0 Y)/(D+B_0)$ equals $t$ on
$Q_d=[0,1]\times Q'$ (values $0,1$ on the $j$-edge force zero slope
along $Q'$), so $\ell\equiv 0$ on $\{0,1\}\times Q'$.

If for some vertex $q'\in\{0,1\}^{d-1}$ of $Q'$ the $(X,Y)$-image
$K_{q'}$ of the $j$-edge section over $q'$ missed a corner of $R$, by
reflecting $R$ assume it misses $(1,1)$ (avoiding $[1-\eta,1]^2$,
$0<\eta<\frac12$). Covering $K_{q'}$ by three closed subsets translated by
$(\varepsilon,\varepsilon)$, $(-\varepsilon,\varepsilon)$,
$(\varepsilon,-\varepsilon)$ ($0<\varepsilon<\eta/2$) into compact
subsets of $\intr R$ with positive margin, and interpolating with an
interior point over $Q'$ to pick a single nearby base point
$q_0\in\intr Q'$ near $0$ (where the section is all of $R$) whose fiber
contains all three translated pieces, yields three ambient directions
$(v_m,q_0-q')$ illuminating the $j$-edge section over $q'$.
Taking $H\ni(0,q')$ and replacing the steep pair at $(0,q')$ and the two
singleton lights at $(0,q'),(1,q')$ ($4$ lights) by these $3$ lights
saves $1$ (every other edge at $(0,q')$ lies in $\{t=0\}$ and is
collapsed, while every face of dimension $\ge 2$ at $(0,q')$ contains
another vertex of $H$). Contradiction. Hence every $j$-edge section over
$\{0,1\}^{d-1}$ maps onto $R$, so $K=R\times Q'$ is a $(d+1)$-dimensional
parallelotope.
\end{proof}

\section{Universal direction lists for \texorpdfstring{$m\ge 3k$}{m >= 3k} and the three-cube}\label{f-sec:3k}

For each vertex $v\in\{0,1\}^m$, define its \emph{ordinary inward sign}
$d_v\in\{\pm 1\}^m$ by $(d_v)_j:=1-2v_j$. Given $u\in Q$, a vertex
$v\in\{0,1\}^m$ is a \emph{nearest rounding} of $u$ (written $v\in R(u)$)
if $v_j=0$ whenever $u_j<1/2$ and $v_j=1$ whenever $u_j>1/2$ (arbitrary
if $u_j=1/2$). Observe that $u+\frac12 d_v\in Q$ for every $v\in R(u)$.

We first prove the universal-list assertion of Theorem~\ref{f-thm:3k} for
$m>3k$ and classify all ordinary-sign failures at $m=3k$ ($k\ge 2$).

\begin{lemma}[Strict ordinary signs for $m>3k$ and equality structure at $m=3k$]\label{f-lem:3k-class}
Let $k\ge 1$, $m\ge 3k$, $F\in\mathcal{F}_{m,k}$, and $z\in F$.
\begin{enumerate}
\item[\textup{(a)}] If $m>3k$, then some ordinary sign $d_v$
  ($v\in\{0,1\}^m$) satisfies $a\cdot d_v<0$ for every outward support
  normal $a\neq 0$ of $F$ at $z$.
\item[\textup{(b)}] If $m=3k$, $k\ge 2$, and \emph{every} ordinary sign
  $d_v$ admits a witness (an outward support normal $a\neq 0$ of $F$ at
  $z$ with $a\cdot d_v\ge 0$), then after a suitable coordinate
  reflection of $Q$ there is a $k$-element set $H\subseteq\{1,\dots,m\}$
  such that $z_j=1/2$ for all $j\in H$ and $z_j=0$ for all
  $j\in O:=\{1,\dots,m\}\setminus H$. Moreover, for every nearest
  rounding $v\in R(z)$ (equivalently, every sign $d$ with $d_j=+1$ on
  $O$), \emph{every} witness $a$ against $d$ (normalized so $T(a)=k$)
  satisfies $a_j=2d_j$ on $H$ and $a_j=-1$ on $O$.
\end{enumerate}
\end{lemma}

\begin{proof}
Reflect coordinates so that $0\le z_j\le 1/2$ for all $j$. Apply
Lemma~\ref{f-lem:proj} to obtain a $k$-set $H$, its complement $O$ of size
$m-k$, and $z=tx+(1-t)y$ with $x\in F$, $y\in Q$, $y_j=0$ on $O$, and
$L_a(y)\le L_a(z)\le T(a)$ for every outward support normal $a$ of $F$
at $z$.

Let $d=d_b$ be the ordinary sign of any nearest rounding $b\in R(y)$; in
particular $b_j=0$ and $d_j=+1$ on $O$. Put $c:=y+\frac12 d\in Q$, so
$c_j=1/2$ for all $j\in O$. Suppose $a\neq 0$ is a witness against $d$
at $(z,F)$, meaning $a\cdot d\ge 0$, with weights $w_j=|a_j|$, preferred
vertex $v$, and $T=T(a)$. Then
$L_a(c)=L_a(y)-\frac12 a\cdot d\le L_a(y)$, and therefore
\begin{equation}\label{f-eq:proj-chain}
  T \ge L_a(z) \ge L_a(y) \ge L_a(c)
  \ge \frac{1}{2}\sum_{j\in O} w_j
  \ge \frac{m-k}{2k}\,T,
\end{equation}
using Lemma~\ref{f-lem:core}(b) for the last inequality (valid since
$|O|=m-k\ge 2k>k$). If $T=0$, then~\eqref{f-eq:proj-chain} forces
$w_j=0$ for all $j\in O$ and $L_a(y)=0$, so every $j\in H$ with $w_j>0$
has $y_j=v_j\in\{0,1\}$ and hence $a_j d_j=-w_j<0$; since $a\neq 0$,
this gives $a\cdot d<0$, contradicting $a\cdot d\ge 0$. Thus $T>0$. When
$m>3k$, $(m-k)/(2k)>1$, so~\eqref{f-eq:proj-chain} gives $T>T$, proving~(a).

Now assume $m=3k$, $k\ge 2$, and every ordinary sign has a witness at
$(z,F)$. For every nearest sign $d$ at $y$ and every witness $a$ against
$d$, all inequalities in~\eqref{f-eq:proj-chain} are equalities. Thus
$\sum_{j\in O} w_j=2T$; by Lemma~\ref{f-lem:core}(b), scaling $T=k$ makes
$w_j=1$ for all $j\in O$ and $w_j\ge 1$ for all $j\in H$. Moreover,
$L_a(c)=\frac12\sum_{j\in O} w_j$ forces $c_j=v_j\in\{0,1\}$ for every
$j\in H$ (as $w_j\ge 1>0$). Since $c_j=y_j+\frac12 d_j\in[0,1]$ and
$d_j\in\{\pm 1\}$ is a nearest sign at $y_j$, having $c_j\in\{0,1\}$
forces $y_j=1/2$ and $v_j=(1+d_j)/2$ (so $a_j d_j=+w_j$) for all
$j\in H$. Consequently $y_j=1/2$ on all of $H$, and all $2^k$ choices of
$d_H\in\{\pm 1\}^H$ (with $d_O=+1$) are nearest signs at $y$.

Fix one witness $a^{(d)}$ (normalized to $T=k$) for each of these $2^k$
signs $d$, with preferred vertex $v^{(d)}$ and weights $w^{(d)}_j$. Let
$f(d):=|\{j\in O:v^{(d)}_j=1\}|$ be the number of outer mismatches.
Since $y_H=(1/2,\dots,1/2)$, $y_O=0$, and $w^{(d)}_O=1$, the equality
$L_{a^{(d)}}(y)=k$ reads
\[
  \frac{1}{2}\sum_{j\in H} w^{(d)}_j + f(d) = k,
\]
and because $w^{(d)}_j\ge 1$ on $H$, we have $f(d)\le k/2$.

Consider any two neighboring signs $d,d'$ in $\{\pm 1\}^H$ differing in
a single coordinate $i\in H$, with witnesses $a,a'$ and preferred
vertices $v,v'$. Then $v$ and $v'$ differ at $i$ and at $s\le f(d)+f(d')\le k$
coordinates of $O$:
\begin{itemize}
\item If $s=k$, then $f(d)=f(d')=k/2$, forcing $\sum_{j\in H} w_j=\sum_{j\in H} w'_j=k$
  and hence $w_j=w'_j=1$ for all $j\in\{1,\dots,m\}$. Choose a $k$-face
  $E$ through $v$ varying $k$ of the $k+1$ coordinates where $v$ and
  $v'$ differ, and pick $u\in F\cap E$. Because $L_a(u)\ge L_a(z)=k$ and
  all weights of $a$ equal $1$, $u$ must be opposite $v$ on all $k$ free
  coordinates; hence $u$ agrees with $v'$ on all $k$ free coordinates
  and differs from $v'$ only on the one remaining differing coordinate,
  giving $L_{a'}(u)=1<k=L_{a'}(z)$ (as $k\ge 2$), contradiction.
\item Thus $s\le k-1$. Choose a common $k$-face $E$ containing both $v$
  and $v'$ by freeing $i\in H$ together with $k-1$ coordinates of $O$
  that include all $s$ differing outer coordinates (available since
  $|O|=2k\ge k-1$). For any contact $u\in F\cap E$, all $k-1$ free
  outer coordinates have weight $1$ in both $a$ and $a'$, so
  $k=L_a(z)\le L_a(u)\le w_i|v_i-u_i|+(k-1)$ gives $|v_i-u_i|\ge 1/w_i$,
  and similarly $|v'_i-u_i|\ge 1/w'_i$. Since $v_i\neq v'_i$,
  \begin{equation}\label{f-eq:recip}
    \frac{1}{w_i} + \frac{1}{w'_i} \le 1.
  \end{equation}
\end{itemize}
Summing~\eqref{f-eq:recip} over all $k\cdot 2^{k-1}$ edges of the
$k$-dimensional sign cube $\{\pm 1\}^H$ gives at most $k\cdot 2^{k-1}$.
On the other hand, at each vertex $d\in\{\pm 1\}^H$, Cauchy--Schwarz and
$\sum_{j\in H} w^{(d)}_j=2k-2f(d)\le 2k$ yield
\[
  \sum_{j\in H}\frac{1}{w^{(d)}_j}
  \ge \frac{k^2}{\sum_{j\in H} w^{(d)}_j}
  = \frac{k^2}{2k-2f(d)}
  \ge \frac{k}{2}.
\]
Summing over all $2^k$ vertices yields at least $k\cdot 2^{k-1}$, so
equality holds at every vertex $d$: $f(d)=0$ and $w^{(d)}_j=2$ for all
$j\in H$. Because the choice of witness at each $d$ was arbitrary, every
witness $a$ against every $d$ (with $d_O=+1$) satisfies $a_j=2d_j$ on
$H$, $a_j=-1$ on $O$, and $L_a(z)=k$.

Finally, for any $i\in H$, comparing $L_a(z)=k$ for two neighboring
signs differing only at $i$ gives $2(1-z_i)=2z_i$, so $z_i=1/2$ for all
$i\in H$. Substituting back into $L_a(z)=k$ gives
$2\cdot k\cdot\frac12+\sum_{j\in O} z_j=k$, hence $z_j=0$ for all
$j\in O$.
\end{proof}

\begin{proposition}[Parity perturbation for $m=3k$, $k\ge 2$]\label{f-prop:3k-parity}
Let $k\ge 2$ and $m=3k$. For each $v\in\{0,1\}^m$, define its parity
$\pi(v):=(-1)^{\sum_{j=1}^m v_j}\in\{\pm 1\}$, and for $\varepsilon>0$
define $d_v^{(\varepsilon)}\in\R^m$ by multiplying the first component
of $d_v$ by $1+\varepsilon\pi(v)$ while leaving components
$2,\dots,m$ unchanged. Then for every sufficiently small fixed
$\varepsilon>0$, $\{d_v^{(\varepsilon)}:v\in\{0,1\}^m\}$ is a universal
$2^m$-direction list for $\mathcal{F}_{m,k}$.
\end{proposition}

\begin{proof}
Suppose for contradiction that along a sequence $\varepsilon_\ell\downarrow 0$
there exist $(z^{(\ell)},F^{(\ell)})$ with $F^{(\ell)}\in\mathcal{F}_{m,k}$
and $z^{(\ell)}\in F^{(\ell)}$ failing all $2^m$ directions
$d_v^{(\varepsilon_\ell)}$, witnessed by outward unit normals
$a_v^{(\ell)}$ of $F^{(\ell)}$ at $z^{(\ell)}$ with
$a_v^{(\ell)}\cdot d_v^{(\varepsilon_\ell)}\ge 0$. By compactness of
$Q\times\mathcal{F}_{m,k}\times(S^{m-1})^{2^m}$, pass to a convergent
subsequence $(z^{(\ell)},F^{(\ell)},\{a_v^{(\ell)}\})\to(z^*,F^*,\{a_v^*\})$.
Then $z^*\in F^*\in\mathcal{F}_{m,k}$, each $a_v^*$ is a unit outward
normal of $F^*$ at $z^*$, and $a_v^*\cdot d_v\ge 0$ for all $v$.

Apply Lemma~\ref{f-lem:3k-class}(b) to $(z^*,F^*)$ and reflect coordinates
by the fixed reflection $\rho$ placing $z^*_H=(1/2,\dots,1/2)$ and
$z^*_O=0$. Reflecting a fixed set of coordinates either preserves all
parities $\pi(v)$ or negates all of them, and preserves the scalar
factor $(1+\varepsilon\sigma_d)$ on coordinate $1$, where
$\sigma_d=\pi(\rho^{-1}(v))\in\{\pm 1\}$ is a parity function of
$d=d_v$. Keep only the $2^k$ signs $d$ with $d_O=+1$. Since each
limiting witness $a_d^*$ has nonzero entries of the exact signs $d_j$ on
$H$ and $-1$ on $O$, for all sufficiently large $\ell$ the renormalized
witness $a_d^{(\ell)}$ (scaled to $T(a_d^{(\ell)})=k$) has the same
coordinate signs, with weights $w_{d,j}\to 2$ on $H$ and $w_{d,j}\to 1$
on $O$ uniformly over the $2^k$ signs.

Suppress the index $\ell$ and write $\varepsilon=\varepsilon_\ell$,
$e_j:=\frac12-z_j$ for $j\in H$ (of either sign),
$P_d:=\sum_{j\in H} w_{d,j}$, $Q_d:=\sum_{j\in O} w_{d,j}$, and
$\gamma_d:=a_{d,1} d_1$, so $\gamma_d=+w_{d,1}\to +2$ if $1\in H$ and
$\gamma_d=-w_{d,1}\to -1$ if $1\in O$. The witness inequality
$a_d\cdot d^{(\varepsilon)}\ge 0$ and the loss bound $L_{a_d}(z)\le k\le Q_d/2$
(by Lemma~\ref{f-lem:core}(b) since $|O|=2k$) yield
\[
  Q_d - P_d \le \varepsilon\sigma_d\gamma_d,
  \qquad
  \frac{P_d}{2}+\sum_{j\in H} d_j e_j w_{d,j}+\sum_{j\in O} z_j w_{d,j}
  \le k \le \frac{Q_d}{2}.
\]
Combining the two displays gives
\begin{equation}\label{f-eq:parity-ineq}
  2\sum_{j\in H} d_j e_j w_{d,j} + 2\sum_{j\in O} z_j w_{d,j}
  \le \varepsilon\sigma_d\gamma_d.
\end{equation}
Choosing $d_H$ so that $d_j e_j=|e_j|$ for every $j\in H$ shows that
$\sum_{j\in H}|e_j|+\sum_{j\in O} z_j = O(\varepsilon)$, since the
weights are uniformly bounded away from $0$ and $\infty$.

Now average~\eqref{f-eq:parity-ineq} over the $2^{k-1}$ signs $d$ (with
$d_O=+1$) for which $\sigma_d\gamma_d<0$; these form a single parity
class in $\{\pm 1\}^H$. Because $k\ge 2$, flipping any coordinate
$j\in H$ together with another coordinate $l\in H\setminus\{j\}$
preserves this parity class and negates $d_j$, so the average of $d_j$
over this class vanishes for every $j\in H$. Writing
$w_{d,j}=2+(w_{d,j}-2)$ with $w_{d,j}-2=o(1)$ and $e_j=O(\varepsilon)$,
the average of $2\sum_{j\in H} d_j e_j w_{d,j}$ is $o(\varepsilon)$,
while the average of $2\sum_{j\in O} z_j w_{d,j}$ is nonnegative.
Dividing~\eqref{f-eq:parity-ineq} by $\varepsilon>0$ and letting
$\ell\to\infty$ gives $0\le -2$ (if $1\in H$) or $0\le -1$ (if
$1\in O$), a contradiction.
\end{proof}

To complete Theorem~\ref{f-thm:3k}, it remains to handle the three-cube
case $k=1,m=3$ (where $m=3k$ and $k=1$, so parity averaging does not
apply and a fiber-adapted perturbation of the $8$ cube diagonals is
used).

\begin{proposition}[The three-cube case $k=1,m=3$]\label{f-prop:3cube}
Under the hypotheses of Theorem~\ref{f-thm:3k} with $k=1$ and $m=3$,
$I(K)\le 8 I(B)$.
\end{proposition}

\begin{proof}
As in Lemma~\ref{f-lem:lift}(c), cover $B$ by $I(B)$ compact groups
$G_\alpha$, each illuminated by one base direction $h_\alpha$. Fix one
such compact group $G$ with inward direction $h$; we illuminate the part
of $\bd K$ over $G$ with $8$ directions.

First analyze ordinary-sign failures for any $F\in\mathcal{F}_{3,1}$
(meeting every edge of $Q=[0,1]^3$), $z\in F$, and $v\in R(z)$. Suppose
$a\neq 0$ supports $F$ at $z$ with $a\cdot d_v\ge 0$, weights
$w_j=|a_j|$, $T=T(a)=\min_j w_j$, and $J=\{j:a_j(d_v)_j>0\}$ of size
$r=|J|$. Let $v^*\in\{0,1\}^3$ be a vertex maximizing $a$ on $Q$: on
$J$, $a_j(1-2v_j)>0$ forces $v^*_j=1-v_j$, and since $v\in R(z)$ is a
nearest rounding of $z$, we have $|v^*_j-z_j|=1-|v_j-z_j|\ge 1/2$ for
every $j\in J$. Hence
$\sum_{j\notin J} w_j\le\sum_{j\in J} w_j\le 2L_a(z)\le 2T$, forcing
$T>0$ and $r,3-r\le 2$, so $r\in\{1,2\}$.
\begin{itemize}
\item If $r=2$, then $\sum_{j\in J} w_j=2T$ forces $w_j=T$ on $J$,
  $w_j\ge T$ on $J^c$, $L_a(z)=T$, $z_j=1/2$ on $J$, and $z_j=v_j$ off
  $J$ (so $z$ is the center of a square face of $Q$). If an adjacent
  rounding $v'\in R(z)$ differing from $v$ at $i\in J$ also had a
  witness $a'$ (with $T'=T(a')$), then the maximizing vertices $v^*$ and
  $(v')^*$ of $a,a'$ differ only at $i$; picking a contact $u\in F$ on
  the edge joining $v^*$ and $(v')^*$ would force
  $1=|u_i-v^*_i|+|u_i-(v')^*_i|\ge T/w_i+T'/w'_i=1+1=2$, which is impossible.
  Thus every datum with $z$ at one of the $6$ face centers admits a
  strict ordinary sign $d_v$.
\item If $r=1$, say $J=\{i\}$, then $2T\le\sum_{j\neq i} w_j\le w_i\le 2T$
  forces $w_i=2T$, $w_j=T$ for $j\neq i$, $L_a(z)=T$, $z_i=1/2$, and
  $z_j=v_j$ for $j\neq i$. Thus $z$ is the midpoint of the edge $vw$ in
  direction $i$ (where $w=v\oplus e_i$ is the unique maximizing vertex
  of $a$).
\end{itemize}

Call a vertex $w\in\{0,1\}^3$ \emph{exceptional for coordinate $i$} if
the midpoint of the edge incident to $w$ in direction $i$ lies in the
cube projection $\pi_Q(K)$ and the linear form $a$ maximized at $w$ with
weight $2$ on $i$ and weight $1$ on the other two coordinates satisfies
$\supp_{\pi_Q(K)}(a)=\supp_Q(a)-1$. Note two facts: (i)~if $w$ is
exceptional for $i$, then every fiber $K_b$ (and hence every limiting
fiber $F$ in $\mathcal{D}(G)$) contains both neighbors of $w$ in
coordinates $j\neq i$ (since $K_b$ meets the edge from $w$ in direction
$j\neq i$, where only the endpoint opposite $w$ loses at least $1$ for
$a$); (ii)~the exceptional index $i$ of $w$ is unique (the midpoint of
an edge at $w$ in direction $j\neq i$ loses only $1/2<1$ for $a$).

Let $M_{\mathrm{fc}}\subset Q$ be the $6$-element set of face centers
and $M_{\mathrm{em}}\subset Q$ the $12$-element set of edge midpoints.
By the $r=2$ check and Lemma~\ref{f-lem:lift}(a), every datum
$(b,z,F)\in\mathcal{D}(G)$ with $z\in M_{\mathrm{fc}}$ lies in a
relatively open set $\mathcal{W}\subseteq\mathcal{D}(G)$ on which some
ordinary sign $d_v$ achieves $a\cdot d_v\le -\kappa_1$ ($\kappa_1>0$).
The projection of the compact complement $\mathcal{D}(G)\setminus\mathcal{W}$
onto $Q$ is closed and disjoint from $M_{\mathrm{fc}}$, so we may choose
an open neighborhood $U_z\subset Q$ of $M_{\mathrm{fc}}$ whose closure
$\overline{U_z}$ is disjoint from both $M_{\mathrm{em}}$ and that
closed projection. Set $\mathcal{U}:=\{(b,z,F)\in\mathcal{D}(G):z\in U_z\}$
and $\mathcal{C}:=\mathcal{D}(G)\setminus\mathcal{U}$ (compact). Then
every datum in $\overline{\mathcal{U}}$ has an ordinary sign with margin
$\kappa_1$, persisting with margin $\kappa_1/2$ under all sufficiently
small perturbations of the $8$ signs.

For each exceptional vertex $w\in\{0,1\}^3$ (with unique exceptional
coordinate $i$), let $\mathcal{C}_w:=\{(b,z,F)\in\mathcal{C}:w\in R(z)\}$
(compact), and let $d_w(\delta)$ be obtained from $d_w$ by replacing
$(d_w)_i$ with $(1-\delta)(d_w)_i$ ($\delta>0$). For any
$(b,z,F)\in\mathcal{C}_w$ and any outward unit normal $a$ of $F$ at $z$,
the classification above gives $a\cdot d_w\le 0$ (since $M_{\mathrm{fc}}\subset U_z$).
If $a\cdot d_w=0$, then $z$ is the midpoint of an edge $wu$, and $a$ is
maximized at $u$ with weight $2T$ on the edge direction and $T$ on the
others. By~(i), $u$ cannot be either neighbor of $w$ in coordinates
$\neq i$ (as $u\in F$ would contradict $L_a(z)=T>0$), so $u=w\oplus e_i$,
giving $a_i(d_w)_i=2T>0$ and $a\cdot d_w(\delta)=-2T\delta<0$. By
compactness of $\mathcal{C}_w$, a single small $\delta>0$ gives strict
negative pairing on $\mathcal{C}_w$ for all exceptional $w$ while
preserving margin $\kappa_1/2$ on $\overline{\mathcal{U}}$.

By Lemma~\ref{f-lem:lift}(b), there exists $\varepsilon_1>0$ such that for
all scales $\varepsilon_w,\varepsilon_v\in(0,\varepsilon_1]$, the
exceptional lights $(\varepsilon_w h,d_w(\delta))$ illuminate every
$(b,z)\in\bd K$ having a datum in $\bigcup_{w\text{ exc.}}\mathcal{C}_w$,
and the full $8$-light list illuminates every $(b,z)\in\bd K$ with
$b\in G$ and $z\in\overline{U_z}$. Fix $\varepsilon_w\in(0,\varepsilon_1]$
for all exceptional $w$ first. Now define
\[
  P_{\mathrm{rem}}:=\{(b,z)\in\bd K : b\in G,\ z\in Q\setminus U_z,\
  (b,z)\text{ not illuminated by any exceptional light}\}.
\]
Because $U_z$ is open in $Q$ and the served set of the exceptional
lights is open in $\R^{n+3}$, $P_{\mathrm{rem}}$ is compact.
Moreover, every $(b,z)\in P_{\mathrm{rem}}$ has $(b,z,K_b)\in\mathcal{C}$
and admits a non-exceptional nearest rounding $v\in R(z)$ (as every
point with an exceptional $w\in R(z)$ and $(b,z,K_b)\in\mathcal{C}$ is
already illuminated). For each non-exceptional $v$, the set
$P_v:=\{(b,z)\in P_{\mathrm{rem}}:v\in R(z)\}$ is compact. On $P_v$, we
apply Lemma~\ref{f-lem:basics}(b) to $u=(0,d_v)$ and $w_{\mathrm{tilt}}=(h,0)$:
for any outward unit normal $(g,a)$ of $K$ at $(b,z)\in P_v$, if $a=0$
then $g$ supports $B$ at $b\in G$ so $(g,0)\cdot u=0$ and $g\cdot h<0$;
if $a\neq 0$, then $a$ supports $K_b$ at $z$ with $z\notin U_z$, so
$a\cdot d_v\le 0$. If $a\cdot d_v=0$, then $z$ is the midpoint of an
edge $vw$ in some direction $i$, with $a$ maximized at $w$ and
$a\cdot z=\supp_Q(a)-T$. By Lemma~\ref{f-lem:core}(a), every fiber
$K_{b'}$ ($b'\in B$) contains $z'\in K_{b'}$ with
$a\cdot z'\ge\supp_Q(a)-T=a\cdot z$, so $g\cdot b'+a\cdot z'\le g\cdot b+a\cdot z$
forces $g\cdot b'\le g\cdot b$ for all $b'\in B$. We cannot have $g=0$,
for then $\supp_{\pi_Q(K)}(a)=\supp_Q(a)-T$ would make $w$ exceptional
for $i$, so $(b,z)$ (having $w\in R(z)$ and $(b,z,K_b)\in\mathcal{C}_w$)
was already illuminated by the exceptional light at $w$, contradicting
$(b,z)\in P_{\mathrm{rem}}$.
Thus $g\neq 0$ supports $B$ at $b\in G$, giving $g\cdot h<0$. Choosing
$\varepsilon_v\in(0,\varepsilon_1]$ sufficiently small for each
non-exceptional $v$ illuminates $P_v$ while preserving coverage of
$\overline{\mathcal{U}}$ and the exceptional cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f-thm:3k}]
Combine Lemma~\ref{f-lem:3k-class}(a) ($m>3k$, $k\ge 1$),
Proposition~\ref{f-prop:3k-parity} ($m=3k$, $k\ge 2$), and
Lemma~\ref{f-lem:lift}(c), together with Proposition~\ref{f-prop:3cube} for
$k=1,m=3$.
\end{proof}

\section{Breaking the \texorpdfstring{$3k$}{3k} barrier: balanced random shortenings}\label{f-sec:below3k}

In this section we prove Theorem~\ref{f-thm:below3k}. The key idea is to
shorten a random $s$-subset of coordinates at each cube vertex and allow
vertex flips \emph{only} on shortened coordinates inside the nonendpoint
set $H$, so that every moved coordinate still follows a nearest sign
while the shortened coordinates contribute via a balanced subset sum.

\begin{proof}[Proof of Theorem~\ref{f-thm:below3k}\textup{(a)}]
Assume $m>2k\ge 2$, $s\ge 0$, $q:=m-2k-s\ge 2$, and~\eqref{f-eq:Wh} holds
for all $q\le h\le k$. Set $\eta:=1/(64m)$ and $\lambda:=\frac12-\eta>0$.
Independently for each vertex $v\in\{0,1\}^m$, select a uniformly random
$s$-element subset $A_v\subseteq\{1,\dots,m\}$. Define the direction
$d_v\in\R^m$ to have the inward signs of $v$ with coordinate magnitudes
$\eta$ on $A_v$ and $1$ outside $A_v$:
\[
  (d_v)_j := \begin{cases}
    \eta(1-2v_j) & \text{if }j\in A_v,\\
    1-2v_j & \text{if }j\notin A_v.
  \end{cases}
\]

By Lemma~\ref{f-lem:proj} and Lemma~\ref{f-lem:core}(c), to show that
$\{d_v:v\in\{0,1\}^m\}$ is a universal direction list for
$\mathcal{F}_{m,k}$, it suffices to prove that for every $y\in Q$ having
at most $k$ coordinates outside $\{0,1\}$, there exists $v\in\{0,1\}^m$
such that $c:=y+\lambda d_v$ satisfies
\begin{equation}\label{f-eq:strict-core}
  c\in(0,1)^m \qquad\text{and}\qquad \sum_{j=1}^m r(c_j) > k.
\end{equation}
Indeed, \eqref{f-eq:strict-core} places $c\in\intr F$ for every
$F\in\mathcal{F}_{m,k}$ by Lemma~\ref{f-lem:core}(c), and for any $z\in F$
with projection decomposition $z=tx+(1-t)y$ ($x\in F$, $t\in[0,1/2]$),
we obtain $z+(1-t)\lambda d_v=tx+(1-t)c\in\intr F$ since $1-t>0$.

Fix $y\in Q$ with at most $k$ nonendpoint coordinates, and fix a nearest
rounding $b\in R(y)$. Set $H:=\{j:r(y_j)\ge\eta\}$ and $h:=|H|\le k$.
Define a grid approximation $y^*\in Q$ of $y$ as follows: for
$j\notin H$, set $y^*_j:=b_j\in\{0,1\}$ (error $< \eta$); for $j\in H$,
round $e_j:=|y_j-\frac12|\in[0,\frac12]$ to a multiple
$u_j\in\{0,\eta,2\eta,\dots,32m\eta=\frac12\}$ with $|u_j-e_j|\le\eta$,
and set $y^*_j:=\frac12-(1-2b_j)u_j$ (on the same side of $\frac12$ as
$y_j$ according to $b$). Thus $|y^*_j-y_j|\le\eta$ for every $j$.

Consider first a temporary test at $y^*$ using step $1/2$ and setting
the shortened entries on $A_v$ to $0$ (call this vector $d_v^{(0)}$ and
$c^*:=y^*+\frac12 d_v^{(0)}$), permitting only vertices $v$ obtained by
flipping $b$ on a subset of $H\cap A_v$. Because $v$ agrees with $b$
outside $A_v$, every moved coordinate follows a nearest sign of $y^*$,
so $c^*\in Q$. Passing from $c^*$ to the actual point $c=y+\lambda d_v$
alters each coordinate by at most $\eta$ from $y^*\to y$, at most $\eta$
off $A_v$ from $\frac12\to\lambda$, and at most $\lambda\eta<\eta$ on
$A_v$; since $r$ is $1$-Lipschitz,
\[
  \sum_{j=1}^m r(c_j) \ge \sum_{j=1}^m r(c^*_j) - 3m\eta
  = \sum_{j=1}^m r(c^*_j) - \frac{3}{64}.
\]
Moreover, $c\in(0,1)^m$ automatically for every such $v$: each
unflipped coordinate ($v_j=b_j$) starts in the $b_j$-half of $[0,1]$ and
moves strictly inward by $\lambda\in(0,1/2)$ or $\lambda\eta\in(0,\eta/2)$,
landing strictly inside $(0,1)$; each flipped coordinate lies in
$H\cap A_v$, so $r(y_j)\ge\eta$ while it moves by $\lambda\eta<\eta/2$,
staying strictly inside $(0,1)$.

\emph{Case $h<q$:} Take $v=b$ (with any $A_b$). At least
$(m-h)-s\ge m-(q-1)-s=2k+1$ coordinates outside $H$ are unshortened and
each contributes $1/2$ to $\sum r(c^*_j)$, giving
$\sum r(c^*_j)\ge k+\frac12$ and hence
$\sum r(c_j)\ge k+\frac12-\frac{3}{64}>k$.

\emph{Case $q\le h\le k$:} Set $a:=\lfloor h/2\rfloor$. Call a vertex
$v$ (obtained by flipping $b$ on a subset of $H\cap A_v$) \emph{good}
for the grid specification $(b,H,u)$ if
\begin{equation}\label{f-eq:balanced}
  |A_v\cap H|=a
  \qquad\text{and}\qquad
  \sum_{j\in A_v\cap H} u_j \le \frac{1}{2}\sum_{j\in H} u_j.
\end{equation}
If $v$ is good, then in $c^*=y^*+\frac12 d_v^{(0)}$:
\begin{itemize}
\item the $(m-h)-(s-a)=m-h-s+a$ unshortened coordinates outside $H$
  each contribute $1/2$;
\item each of the $a$ shortened coordinates $j\in A_v\cap H$ stays at
  $y^*_j$ and contributes $r(y^*_j)=\frac12-u_j$;
\item each of the $h-a$ unshortened coordinates $j\in H\setminus A_v$
  is unflipped and moves by $1/2$ from $y^*_j$ toward $1-b_j$,
  contributing $u_j$.
\end{itemize}
Summing and applying~\eqref{f-eq:balanced} together with $2a\ge h-1$ and
$q\ge 2$ yields
\[
  \sum_{j=1}^m r(c^*_j)
  = \frac{m-h-s+2a}{2} + \sum_{j\in H\setminus A_v} u_j - \sum_{j\in A_v\cap H} u_j
  \ge \frac{m-s-1}{2} = k + \frac{q-1}{2} \ge k+\frac12,
\]
whence $\sum_{j=1}^m r(c_j)\ge k+\frac12-\frac{3}{64}>k$, establishing~\eqref{f-eq:strict-core}.

We now bound the failure probability for fixed grid data $(b,H,u)$ with
$q\le h\le k$. First, at least half of the $\binom{h}{a}$ subsets of $H$
of size $a$ satisfy $\sum_{j\in T} u_j\le\frac12\sum_{j\in H} u_j$:
indeed, since $2a\le h$, sampling an ordered pair $(T_1,T_2)$ of
disjoint $a$-subsets of $H$ uniformly gives two identically distributed
uniform $a$-subsets with $\sum_{T_1} u_j+\sum_{T_2} u_j\le\sum_H u_j$,
so at least one of them qualifies in every realization, forcing the
marginal probability to be at least $1/2$. Therefore at least
$\frac12\binom{h}{a}\binom{m-h}{s-a}$ choices of an $s$-subset
$A\subseteq\{1,\dots,m\}$ satisfy~\eqref{f-eq:balanced}.

For each such balanced $s$-subset $A$, there are $2^a$ distinct vertices
$v$ obtained by flipping $b$ on subsets of $A\cap H$. Let $\mathcal{P}$
be the collection of all such valid pairs $(v,A)$, so
$|\mathcal{P}|\ge\frac12 2^a\binom{h}{a}\binom{m-h}{s-a}$. For each
vertex $v\in\{0,1\}^m$, the events $\{A_v=A\}$ over all $A$ with
$(v,A)\in\mathcal{P}$ are pairwise disjoint, so the probability $p_v$
that $v$ is good equals $|\{A:(v,A)\in\mathcal{P}\}|/\binom{m}{s}$.
Across distinct vertices $v$, the sets $A_v$ are independent, hence
\begin{align*}
  \Pr\bigl(\text{no vertex is good for }(b,H,u)\bigr)
  &= \prod_{v\in\{0,1\}^m}(1-p_v)
   \le \exp\Bigl(-\sum_{v\in\{0,1\}^m} p_v\Bigr)\\
  &= \exp\Bigl(-\frac{|\mathcal{P}|}{\binom{m}{s}}\Bigr)
   \le \exp\Bigl(-\frac{W(h)}{2}\Bigr).
\end{align*}
By~\eqref{f-eq:Wh}, $W(h)/2\ge 4m\ln(128m)$. The number of grid
specifications $(b,H,u)$ is at most $2^m\cdot 2^m\cdot(32m+1)^m=(128m+4)^m$,
and since $m\ge 3$ we have $(128m+4)^m<(128m)^{2m}<\exp(4m\ln(128m))$.
By the union bound, with strictly positive probability some deterministic
choice of $\{A_v\}$ succeeds for every grid specification $(b,H,u)$,
giving a universal $2^m$-direction list. Lemma~\ref{f-lem:lift}(c) yields
$I(K)\le 2^m I(B)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f-thm:below3k}\textup{(b)}]
First check the properties of $D(r)$ in~\eqref{f-eq:Dr} on $[5/2,3]$.
Using $\frac{d}{du}J(u,c)=\ln\frac{u+c}{u}$, for $r\in(5/2,3]$ we have
\[
  D'(r)=\ln\frac{r-1}{r-5/2}-\ln\frac{r}{r-2}
  =\ln\frac{(r-1)(r-2)}{r(r-5/2)}>0,
\]
because $(r-1)(r-2)-r(r-5/2)=2-\frac12 r>0$ for all $r<4$. At $r=5/2$,
\[
  2D(5/2)=3\ln 2 - \bigl(5\ln\tfrac52 - \ln\tfrac12 - 4\ln 2\bigr)
  =\ln\frac{2^{11}}{5^5}=\ln\frac{2048}{3125}<0.
\]
At $r=13/5$, since $r-5/2=1/10$, $3/2=15/10$, $r-2=6/10$, and $2=20/10$,
\begin{align*}
  10D(13/5)
  &= 15\ln 2 + (16\ln 16 - 15\ln 15) - (26\ln 26 - 6\ln 6 - 20\ln 20)\\
  &= 99\ln 2 + 5\ln 5 - 9\ln 3 - 26\ln 13
   = \ln\frac{2^{99}\cdot 5^5}{3^9\cdot 13^{26}} > 0.
\end{align*}
(Indeed $2^{99}\cdot 5^5=2^{94}\cdot 10^5$, and comparing base-$10$
logarithms gives $99\log_{10} 2+5\log_{10} 5>33.296>33.257>9\log_{10} 3+26\log_{10} 13$.)
Hence $D$ has a unique root $\rho\in(5/2,13/5)$.

Now fix any $r_0>\rho$. By Theorem~\ref{f-thm:3k}, all $m\ge 3k$ are
already covered, so it suffices to check~\eqref{f-eq:Wh} uniformly for
$r_0 k\le m\le 3k$ and large $k$. Put $r:=m/k\in[r_0,3]$,
$q:=\lceil\sqrt{k}\rceil$, $s:=m-2k-q$, $\beta:=s/k=r-2-q/k$, and
$x:=h/k\in[q/k,1]$. For all sufficiently large $k$ (depending on $r_0$),
$q\ge 2$ and both
\[
  \beta-\frac{x}{2} \ge r_0-\frac{5}{2}-\frac{q}{k} \ge \frac{r_0-5/2}{2}>0,
  \qquad
  r-\beta-\frac{x}{2} = 2+\frac{q}{k}-\frac{x}{2} \ge \frac{3}{2}
\]
are uniformly bounded away from $0$. For any integers $0\le j\le n$,
the binomial probability $\binom{n}{j}(j/n)^j(1-j/n)^{n-j}=\binom{n}{j}e^{-J(j,n-j)}$
is the mode of $\operatorname{Bin}(n,j/n)$ and thus lies in
$[\frac{1}{n+1},1]$, giving the elementary bound
\[
  J(j,n-j)-\ln(n+1) \le \ln\binom{n}{j} \le J(j,n-j).
\]
Applying this to each binomial coefficient in~\eqref{f-eq:Wh} (using that
$a=\lfloor h/2\rfloor$ differs from $xk/2$ by at most $1/2$, which
changes $\ln\binom{m-h}{s-a}$ by $O(\ln k)$ because $s-a$ and
$(m-h)-(s-a)$ are bounded below by a positive constant times $k$, and
$\ln\binom{h}{a}=h\ln 2+O(\ln k)$), we obtain uniformly for
$r\in[r_0,3]$ and $q\le h\le k$:
\[
  \ln W(h) = k\Phi(x) + O(\ln k),
  \qquad
  \Phi(x):=\frac{3x}{2}\ln 2 + J\Bigl(\beta-\frac{x}{2},\,r-\beta-\frac{x}{2}\Bigr) - J(\beta,\,r-\beta).
\]
Since $J(u,v)=(u+v)H\bigl(\frac{u}{u+v}\bigr)$ is the perspective of the
concave binary entropy $H$, here with natural logarithms, $J$ is jointly concave on $\R_{\ge 0}^2$, so
$\Phi$ is concave on $[0,1]$. Clearly $\Phi(0)=0$, and as $k\to\infty$
we have $\beta=r-2+O(k^{-1/2})$, so $\Phi(1)=D(r)+o(1)$ uniformly on
$[r_0,3]$ (since $J$ is Lipschitz on the compact domain
$u\ge(r_0-5/2)/2$, $v\ge 3/2$, $u+v\le 3$). Because
$D(r)\ge D(r_0)>0$ on $[r_0,3]$, for all sufficiently large $k\ge k_0(r_0)$
we have $\Phi(1)\ge D(r_0)/2$. Concavity on $[0,1]$ then yields
$\Phi(x)\ge x\Phi(1)\ge x D(r_0)/2$, whence for every $q\le h\le k$,
\[
  \ln W(h) \ge \frac{D(r_0)}{2}\,h - O(\ln k)
  \ge \frac{D(r_0)}{2}\sqrt{k} - O(\ln k)
  \ge \ln\bigl(8m\ln(128m)\bigr)
\]
for all $k\ge k_0(r_0)$. Part~(a) therefore applies.
\end{proof}

\section{Obstructions to universal direction lists}\label{f-sec:obstruction}

We now prove Theorem~\ref{f-thm:obstruction}: first the general
obstruction for $2k<m\le 7k/3$, and then the sharp five-cube obstruction
for $k=2,m=5$.

\begin{proof}[Proof of Theorem~\ref{f-thm:obstruction}\textup{(a)}]
Fix integers $k,m$ with $2k<m\le 7k/3$, and suppose a list
$\mathcal{L}\subset\R^m\setminus\{0\}$ of $2^m$ directions strictly
illuminates every $F\in\mathcal{F}_{m,k}$. Include $Q=[0,1]^m$ itself:
illuminating all $2^m$ vertices of $Q$ forces $\mathcal{L}$ to contain
exactly one direction $d(v)$ pointing strictly into each of the $2^m$
open coordinate orthants.

Fix any vertex $v\in\{0,1\}^m$, reflect coordinates so that $v=0$, and
write $w_j:=|d(0)_j|>0$. For each $k$-element subset
$J\subseteq\{1,\dots,m\}$, include the convex polytope
\[
  P_J:=\Bigl\{x\in Q : \sum_{j\in J} x_j \le \sum_{j\notin J} x_j\Bigr\}.
\]
The cube center $(\tfrac12,\dots,\tfrac12)$ satisfies
$k/2<(m-k)/2$ (as $m>2k$), so $\intr P_J\neq\emptyset$. Moreover
$P_J\in\mathcal{F}_{m,k}$: on any $k$-face $E$ of $Q$ with $a$ free
coordinates in $J$ and $k-a$ outside $J$, setting the $a$ free
coordinates in $J$ to $0$ and the $k-a$ outside $J$ to $1$ produces
$x\in E$ with $\sum_{J} x_j\le k-a\le\sum_{J^c} x_j$. Since $0\in P_J$
and $d(0)$ is the unique direction of $\mathcal{L}$ entering $Q$ at $0$,
strict illumination of $0$ in $P_J$ forces $\sum_{j\in J} w_j<\sum_{j\notin J} w_j$.
Including all $P_J$ and their coordinate reflections makes this strict
inequality hold for every $k$-subset $J$ and every $d\in\mathcal{L}$.

Normalize any $d\in\mathcal{L}$ so that $\sum_{j=1}^m w_j=1$, and sort
its magnitudes $w_{(1)}\ge\dots\ge w_{(m)}>0$. Since
$S_{\mathrm{top}}:=\sum_{r=1}^k w_{(r)}<1/2$, every $r>k$ satisfies
$w_{(r)}\le w_{(k)}<\frac{1}{2k}$. Hence the $k$ smallest weights sum to
\[
  \sum_{r=m-k+1}^m w_{(r)}
  = 1 - S_{\mathrm{top}} - \sum_{r=k+1}^{m-k} w_{(r)}
  > 1 - \frac{1}{2} - \frac{m-2k}{2k}
  = \frac{3k-m}{2k}
  \ge \frac{1}{3},
\]
because $m\le 7k/3$. Thus $\sum_{j\in H}|d_j|>1/3$ for every
$d\in\mathcal{L}$ (normalized to $\ell_1$-norm $1$) and every
$k$-subset $H$.

Finally, fix any $k$-subset $H$ and include the convex polytope
\[
  R_H:=\Bigl\{x\in Q : \sum_{j\notin H} x_j \ge 2\sum_{j\in H}\Bigl|x_j-\frac12\Bigr|\Bigr\}.
\]
The cube center lies in $\intr R_H$, and $R_H\in\mathcal{F}_{m,k}$: on
any $k$-face $E$ with $h$ free coordinates in $H$ and $k-h$ outside $H$,
setting the $h$ free coordinates in $H$ to $1/2$ and the $k-h$ outside
$H$ to $1$ gives $\sum_{H^c} x_j\ge k-h=2(k-h)\cdot\frac12=\mathrm{RHS}$.
At the boundary point $z\in R_H$ with $z_H=\frac12$ and $z_{H^c}=0$,
strict illumination by $d\in\mathcal{L}$ ($\sum|d_j|=1$) requires
\[
  1 - \sum_{j\in H}|d_j| = \sum_{j\notin H}|d_j| \ge \sum_{j\notin H} d_j
  > 2\sum_{j\in H}|d_j|,
\]
forcing $\sum_{j\in H}|d_j|<1/3$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f-thm:obstruction}\textup{(b)}]
Fix $k=2$, $m=5$, and suppose a list $\mathcal{L}$ of $32$ directions
illuminates every polytope in $\mathcal{F}_{5,2}$. Include $Q=[0,1]^5$
and all reflected vertex cuts $P_J$ from part~(a) ($m=5,k=2$). Then
$\mathcal{L}$ assigns one inward direction $d(v)$ to each vertex
$v\in\{0,1\}^5$; normalizing $\sum_{j=1}^5 |d(v)_j|=1$, every pair of
magnitudes at every vertex sums strictly below $1/2$.

For each of the $80$ square faces of $Q$, reflect its three fixed
coordinates to $0$ and write $i,j$ for its two free coordinates. For
$t\in(0,1)$ define the convex piecewise-linear function
$f_t(x):=\max\bigl(\frac{x-t}{1-t},\frac{t-x}{t}\bigr)$ on $[0,1]$ (so
$f_t(t)=0$, $f_t(0)=f_t(1)=1$). Include the five convex polytopes
\[
  S_{i,j;s,t}:=\Bigl\{x\in Q : \sum_{l\notin\{i,j\}} x_l \ge f_s(x_i)+f_t(x_j)\Bigr\}
\]
for $(s,t)\in\{\frac13,\frac23\}^2\cup\{(\frac12,\frac12)\}$ (and all
reflections for the $80$ square faces). Each $S_{i,j;s,t}$ has interior
(take $x_i=s,x_j=t,x_l=\frac12$) and lies in $\mathcal{F}_{5,2}$: on
any square face $E$ with $h\in\{0,1,2\}$ free coordinates in $\{i,j\}$,
setting those $h$ coordinates to their target ($s$ or $t$) and the $2-h$
free outside coordinates to $1$ makes the left-hand side at least $2-h$
while the $2-h$ fixed coordinates in $\{i,j\}$ contribute exactly $2-h$
on the right.

Test the boundary point $z$ on the square face with $z_i=s$, $z_j=t$,
and $z_l=0$ for $l\notin\{i,j\}$. Because $z_l=0$ for $l\notin\{i,j\}$,
only the four directions assigned to the four vertices of this square
face can illuminate $z$. For such a direction with magnitudes $u=|d_i|$,
$v=|d_j|$ (and outside sum $1-u-v$), strict entry into $S_{i,j;s,t}$ at
$z$ holds if and only if $1-u-v>u/D_i+v/D_j$, i.e.\
\[
  u\Bigl(1+\frac{1}{D_i}\Bigr) + v\Bigl(1+\frac{1}{D_j}\Bigr) < 1,
\]
where $D_i$ (resp.\ $D_j$) is the distance from $s$ (resp.\ $t$) to the
endpoint toward which the direction points in coordinate $i$ (resp.\ $j$).
Thus, for the four \emph{shifted tests} $(s,t)\in\{\frac13,\frac23\}^2$,
the coefficient $1+1/D$ equals $5/2$ when the test coordinate is
\emph{near} the direction's assigned vertex ($D=2/3$) and $4$ when
\emph{far} ($D=1/3$); at the \emph{center test} $(s,t)=(\frac12,\frac12)$,
both coefficients equal $3$.

\emph{Local count at a vertex.} Fix a vertex $v\in\{0,1\}^5$ and write
its five normalized magnitudes in increasing order
$a\le b\le c\le d\le e$, also using $a,b,c,d,e$ to label their
coordinate indices. By the pair cut, $d+e<1/2$, hence $a+b+c>1/2$ and
$d<1/4$. In particular $c+d+e<3/4$, so $a+b>1/4$, which rules out any
doubly far test ($4(u+v)<1$).

Let $T$ be the number of \emph{doubly near} tests served by $v$ (pairs
with $\frac52(u+v)<1$, i.e.\ $u+v<2/5$). For \emph{mixed} tests
($4u+\frac52 v<1$, far in $u$, near in $v$), observe that
$4b+\frac52 c>4b+\frac52(\frac12-2b)=\frac54-b>1$ (since $a\le b$ gives
$c>\frac12-2b$, and $b\le d<\frac14$), and
$4c+\frac52 a>4(\frac12-a)/2+\frac52 a=1+\frac12 a>1$ (since $b\le c$
gives $2c>\frac12-a$). Hence every mixed test served by $v$ is either
far in $a$ and near in some $w\in\{b,c,d,e\}$ (let $U\in\{0,1,2,3,4\}$
count these) or far in $b$ and near in $a$ (let $V\in\{0,1\}$ indicate
$4b+\frac52 a<1$). The total number of shifted tests served by $v$ is
$T+U+V$. We show $T+U+V\le 10$, with unique equality structure:
\begin{itemize}
\item If $c+d<2/5$, then $b\le c<1/5$, so $b+c+d<3/5$ and $a+e>2/5$,
  eliminating all four pairs involving $e$ and giving $T\le 6$.
  Otherwise $c+d\ge 2/5$, eliminating $cd,ce,de$ and giving $T\le 7$.
  Equality $T=7$ requires $b+e<2/5$; since $e\ge(1-a-b)/3$, this forces
  $2b-a<1/5$. Yet $U\ge 2$ means $4a+\frac52 c<1$, so $c<\frac25-\frac85 a$
  and $b>\frac12-a-c>\frac{1}{10}+\frac35 a$, giving
  $2b-a>\frac15+\frac15 a>\frac15$, contradiction. Thus $T=7$ forces
  $U\le 1$ and $T+U+V\le 9$.
\item If $U=4$, then $4a+\frac52 e<1$, so $e<\frac25-\frac85 a$. If also
  $T\ge 5$, at least one pair not containing $a$ is $<2/5$, so
  $b+c<2/5$; then $a>\frac12-\frac25=\frac{1}{10}$ and
  $e\ge(d+e)/2>\frac{3}{10}-\frac12 a$, contradicting
  $e<\frac25-\frac85 a$ (which requires $a<\frac{1}{11}$). Thus $U=4$
  forces $T\le 4$ and $T+U+V\le 9$.
\item Consequently $T+U+V\le 10$, with equality forcing $T=6$, $U=3$,
  $V=1$. In this equality case, $U=3$ gives $b>\frac{1}{10}+\frac35 a$
  and $V=1$ gives $b<\frac14-\frac58 a$, forcing $a<\frac{6}{49}$ and
  hence $c>\frac12-a-b>\frac14-\frac38 a>\frac15$. Thus $cd,ce,de\ge 2/5$;
  among pairs without $a$ only pairs with $b$ can lie below $2/5$, and
  if $be<2/5$ then all four pairs with $a$ and all three with $b$ would
  work ($T=7$, impossible). Therefore the six doubly near pairs served
  by $v$ are $ab,ac,ad,ae,bc,bd$, the four \emph{unserved} doubly near
  pairs at $v$ are $be,cd,ce,de$, the three mixed tests with $U=3$ are
  far in $a$ and near in $b,c,d$, and $V=1$ is far in $b$ and near in
  $a$. Moreover $a<b<c\le d<e$ in this case, by the bounds just given and since $b+d<\frac25\le b+e$. So
  the indices $a$, $b$ and $e$ are determined by the direction.
\end{itemize}

\emph{Global counting and center contradiction.} There are
$80\times 4=320$ shifted tests in total and $32$ vertices, each serving
at most $10$ shifted tests. Therefore every vertex serves \emph{exactly}
$10$ shifted tests (so $T=6,U=3,V=1$ everywhere), with no shifted test
served twice. Fix any vertex $v$. Each vertex $u$ uses its $U=3$ mixed
tests (far in $a_u$, near in $b_u,c_u,d_u$) to serve three doubly near
tests at the neighbor $u\oplus e_{a_u}$ sharing the common index $a_u$.
No vertex can receive two such triples (its four unserved doubly near
tests cannot contain two disjoint triples). Since $32$ triples are sent
among $32$ vertices, every vertex receives exactly one triple.

Among the four unserved doubly near pairs $\{be,cd,ce,de\}$ at $v$, the
only index appearing three times is $e$, forming the triple
$\{be,ce,de\}$ with the sole excluded index $a$. Hence the triple
received by $v$ must come from the neighbor $u=v\oplus e_e$, and at $u$
the smallest index is $a_u=e_v$ while the sole excluded (largest) index
is $e_u=a_v$. Applying the same reasoning to the neighbor
$w=v\oplus e_a$ that receives $v$'s triple gives $e_w=a_v$ and
$a_w=e_v$. Thus flipping either $a_v$ or $e_v$ swaps the labels of the
smallest and largest magnitudes.

Consequently, on the square face spanned by coordinates $\{a_v,e_v\}$
at $v$, all four vertices have $\{a_v,e_v\}$ as their smallest and
largest magnitudes. At each of those four vertices, $b+c<2/5$ implies
$a>\frac12-\frac25=\frac{1}{10}$ and $e\ge(d+e)/2>\frac{3}{10}-\frac12 a$,
whence
\[
  a+e > \frac{3}{10} + \frac{a}{2} > \frac{7}{20} > \frac{1}{3}.
\]
Therefore $3(a+e)>1$ at all four vertices of this square face, so no
direction in $\mathcal{L}$ illuminates its center $(s,t)=(\frac12,\frac12)$,
contradiction.
\end{proof}

\section{Missing-vertex savings and parallelotope rigidity}\label{f-sec:rigidity}

We now prove Theorem~\ref{f-thm:rigidity} in three stages: first
part~(a) ($m\ge 3k+1$, $k\ge 1$), then part~(b) (the balanced-label
regime~\eqref{f-eq:Wh} and the grid-free complementary-flip proof at
$m=3k,k\ge 31$), and finally part~(c).

\begin{proof}[Proof of Theorem~\ref{f-thm:rigidity}\textup{(a)}]
Fix $k\ge 1$, $m\ge 3k+1$, and $b:=m-3k\ge 1$. Let $D\subseteq\{0,1\}^m$
be an independent set such that every vertex $w\notin D$ has at most $b$
Hamming neighbors in $D$. For each retained vertex $w\notin D$, let
$J(w):=\{j:w\oplus e_j\in D\}$ (so $|J(w)|\le b$), and for $\delta\in(0,1)$
define its reduced inward sign $d_w^{(\delta)}$ by
\[
  (d_w^{(\delta)})_j := \begin{cases}
    \delta(1-2w_j) & \text{if }j\in J(w),\\
    1-2w_j & \text{if }j\notin J(w).
  \end{cases}
\]

\emph{Claim 1 (Retained signs work on arbitrary fibers).} Let
$F\in\mathcal{F}_{m,k}$ be \emph{arbitrary} (no missing vertices
assumed), $z\in F$, and let $z=tx+(1-t)y$ be a projection decomposition
from Lemma~\ref{f-lem:proj} with $k$-set $H$. If $w\notin D$ is a nearest
rounding of $y$, then for \emph{every} $\delta\in(0,1)$,
$a\cdot d_w^{(\delta)}<0$ for every outward support normal $a\neq 0$ of
$F$ at $z$.

\emph{Proof of Claim 1.} Set $c:=y+\frac12 d_w^{(\delta)}\in Q$. For
every $j\in J(w)$, $c_j$ moves from $y_j$ inward from its nearest
endpoint $w_j$ by $\delta/2\in(0,1/2)$; since $|y_j-w_j|\in[0,1/2]$,
the distance $r(c_j)$ from $\{0,1\}$ is at least
$\min(\delta,1-\delta)/2>0$, so $c_j\in(0,1)$ (and for
$j\in J(w)\setminus H$, where $y_j=w_j$, we have $r(c_j)=\delta/2>0$
exactly). Outside $H$, there are
$m-k=2k+b$ coordinates, of which at most $|J(w)|\le b$ lie in $J(w)$ and
at least $2k$ lie outside $J(w)$ (each with $c_j=1/2$, $r(c_j)=1/2$).
If $|J(w)\setminus H|<b$, then at least $2k+1$ outside coordinates have
$r(c_j)=1/2$; if $|J(w)\setminus H|=b$, then $2k$ outside coordinates
contribute $1/2$ and $b\ge 1$ outside coordinates contribute $\delta/2$.
In either case $\sum_{j=1}^m r(c_j)>k$.

By Lemma~\ref{f-lem:core}(c), $c\in F$, so any outward support normal
$a\neq 0$ of $F$ at $z$ satisfies $a\cdot c\le a\cdot z\le a\cdot y$
(by Lemma~\ref{f-lem:proj}(c)), hence $a\cdot d_w^{(\delta)}\le 0$. If
$a\cdot d_w^{(\delta)}=0$, then $a\cdot c=a\cdot z$ means $a$ supports
$F$ at $c$. By Lemma~\ref{f-lem:core}(c), $a$ is supported solely on
$E(c)=\{j:c_j\in\{0,1\}\}$ and points outward from $Q$ on $E(c)$. Since
$c_j\in(0,1)$ for all $j\in J(w)$ and all $j\notin H$, any $j\in E(c)$
must satisfy $j\notin J(w)$ and $c_j=y_j+\frac12(1-2w_j)\in\{0,1\}$, so
$d_{w,j}^{(\delta)}=1-2w_j$ also points strictly outward from $Q$ at
$c_j$. Thus $a_j d_{w,j}^{(\delta)}=|a_j|\ge 0$ for all $j\in E(c)$,
making $0=a\cdot d_w^{(\delta)}=\sum_{j\in E(c)}|a_j|$ and forcing
$a=0$, contradiction. This proves Claim~1.

\emph{Claim 2 (Omitted vertices over a compact group $G$).} Now suppose
$D\cap K_x=\emptyset$ for all $x\in G$ (with $G\subseteq B$ compact and
illuminated by $h$). Then there exists $\delta\in(0,1)$ such that for
every datum $(x,z,F)\in\mathcal{D}(G)$, some $w\notin D$ satisfies
$a\cdot d_w^{(\delta)}<0$ for every outward unit normal $a$ of $F$ at
$z$.

\emph{Proof of Claim 2.} Because $K$ and $G$ are compact and
$(G\times D)\cap K=\emptyset$, there is a uniform distance $\rho_0>0$
between $z$ and $D$ for all $(x,z,F)\in\mathcal{D}(G)$. Consider the
compact space $\widetilde{\mathcal{D}}$ of all expanded tuples
$(x,z,F,H,t,x_0,y,v,i)$ where $(x,z,F)\in\mathcal{D}(G)$, $H$ is a
$k$-set of largest $r(z_j)$, $t=\max_{j\notin H} r(z_j)$, $x_0\in F$,
$y\in Q$ satisfy Lemma~\ref{f-lem:proj}(a)--(b), $v\in R(y)\cap D$, and
$i$ maximizes $\lambda_j|z_j-v_j|$ over $j\in\{1,\dots,m\}$, where
$\lambda_j:=3$ for $j\in H$ and $\lambda_j:=1$ for $j\notin H$. Every
datum $(x,z,F)\in\mathcal{D}(G)$ not already served by a retained
nearest rounding $w\in R(y)\setminus D$ (via Claim~1) lifts to at least
one tuple in $\widetilde{\mathcal{D}}$.

Fix any tuple in $\widetilde{\mathcal{D}}$. Since $z\neq v$, the maximum
$\lambda_i|z_i-v_i|$ is strictly positive. Set $w:=v\oplus e_i$; since
$D$ is independent, $w\notin D$ and $i\in J(w)$. Temporarily set
$\delta=0$ on all of $J(w)$, giving $d_w^{(0)}$, and put
$c:=y+\frac12 d_w^{(0)}$. For $j\notin J(w)$, $w_j=v_j$ agrees with a
nearest rounding of $y$, so $c\in Q$. We check $\sum_{j=1}^m r(c_j)>k$:
outside $H$ there are $2k+b$ coordinates, at most $|J(w)|\le b$ of which
are in $J(w)$, so $\sum_{j\notin H} r(c_j)\ge k$, with strict inequality
unless $|J(w)|=b$ and $J(w)\subseteq O$ (in particular $i\notin H$). In
that equality case, $H\cap J(w)=\emptyset$, so $r(c_j)=|y_j-\frac12|$
for all $j\in H$, which can all vanish only if $y_j=1/2$ for all
$j\in H$. Yet if $y_j=1/2$ on $H$, then $z=tx_0+(1-t)y$ with $t\le 1/2$
forces $|z_j-v_j|\ge(1-t)\cdot\frac12\ge\frac14$ on $H$, so
$\lambda_j|z_j-v_j|\ge\frac34$ on $H$, whereas for $l\notin H$ we have
$v_l=y_l$ (the nearest endpoint of $z_l$) so
$\lambda_l|z_l-v_l|=r(z_l)\le\frac12<\frac34$; this contradicts
$i\notin H$. Hence $\sum_{j=1}^m r(c_j)>k$ in all cases.

By Lemma~\ref{f-lem:core}(c), $c\in F$, so every outward unit normal $a$
of $F$ at $z$ obeys $a\cdot d_w^{(0)}\le 0$. Suppose $a\cdot d_w^{(0)}=0$;
then $a\cdot c=a\cdot y=a\cdot z$, so $a$ supports $F$ at $c$ and is
supported on $E(c)$, pointing outward from $Q$ there. As in Claim~1,
every $j\in E(c)\setminus J(w)$ has $a_j d_{w,j}^{(0)}=|a_j|$, so
$a\cdot d_w^{(0)}=0$ forces $a_j=0$ for all $j\notin J(w)$. For every
$j\in J(w)$ with $a_j\neq 0$, since $c_j=y_j\in\{0,1\}$ and $a_j$ points
outward from $Q$ at $y_j$, $y$ maximizes $a_j u_j$ on $[0,1]$ for every
$j\in J(w)$; hence $a\cdot z=a\cdot y$ forces $z_j=y_j$ for every $j$
with $a_j\neq 0$. Moreover, $v\in R(y)$ and $y_j\in\{0,1\}$ force
$v_j=y_j=z_j$. This cannot occur at $j=i$ because $|z_i-v_i|>0$, so
$a_i=0$. At every $j\in J(w)\setminus\{i\}$ with $a_j\neq 0$, we have
$w_j=v_j=y_j$ and $a_j$ points outward from $Q$ at $w_j$, so
$a_j(1-2w_j)=-|a_j|<0$. Thus, writing $d_w^{(\delta)}=d_w^{(0)}+\delta u_w$,
every tie $a\cdot d_w^{(0)}=0$ satisfies $a\cdot u_w=-\sum_{j\in J(w)}|a_j|<0$.

For each of the finitely many pairs $(v,i)$, the corresponding slice of
$\widetilde{\mathcal{D}}$ is compact, so the weak-then-strict compactness
argument of Lemma~\ref{f-lem:basics}(b) yields a single $\delta\in(0,1)$
making $a\cdot d_w^{(\delta)}<0$ for all $(v,i)$ simultaneously. Since
Claim~1 holds for every $\delta\in(0,1)$, Claim~2 follows, and
Lemma~\ref{f-lem:lift}(b) illuminates $\bd K$ over $G$ with $2^m-|D|$
directions.

\emph{Global parallelotope saving~\eqref{f-eq:full-sum}.} Identify
$B=[0,1]^n$. For each base vertex $u\in\{0,1\}^n$ (with inward base
diagonal $h_u$), since $D_u\cap K_u=\emptyset$ and $K$ is compact, there
is an open neighborhood $W_u$ of $u$ in $B$ whose closure $\overline{W_u}$
is illuminated by $h_u$ in $B$ and satisfies $D_u\cap K_x=\emptyset$ for
all $x\in\overline{W_u}$. Apply Claim~2 to each compact neighborhood
$G_u:=\overline{W_u}$ to obtain a common small $\delta\in(0,1)$ and lists
$V_u:=\{d_{u,w}^{(\delta)}:w\notin D_u\}$ ($|V_u|=2^m-|D_u|$).

The remaining set $B_{\mathrm{rem}}:=B\setminus\bigcup_u W_u$ is
compact and avoids all vertices of $[0,1]^n$. Every $x\in B_{\mathrm{rem}}$
lies in the relative interior of a positive-dimensional face of $[0,1]^n$,
which contains a base edge $uu'$; both $h_u$ and $h_{u'}$ illuminate $x$
in $B$. Shrinking a finite open cover of $B_{\mathrm{rem}}$ gives
finitely many compact groups $G_\alpha\subseteq B_{\mathrm{rem}}$, each
associated with an edge $u_\alpha u'_\alpha$ whose two base diagonals
$h_{u_\alpha},h_{u'_\alpha}$ both illuminate $G_\alpha$ in $B$.

We claim that for a single sufficiently small scale $\varepsilon>0$, the
ambient union
$\bigcup_{u\in\{0,1\}^n}\{(\varepsilon h_u,d):d\in V_u\}$
(of cardinality $2^{n+m}-\sum_u|D_u|$) illuminates all of $\bd K$.
Over each $G_u$, Lemma~\ref{f-lem:lift}(b) yields $\varepsilon_u>0$ such
that $\{(\varepsilon h_u,d):d\in V_u\}$ illuminates $\bd K$ over $G_u$
for all $\varepsilon\in(0,\varepsilon_u]$. Over each edge group
$G_\alpha$ (edge $u_\alpha u'_\alpha$), for any datum
$(x,z,F)\in\mathcal{D}(G_\alpha)$ and any nearest rounding $w\in R(y)$
of its projection point $y$, disjointness $D_{u_\alpha}\cap D_{u'_\alpha}=\emptyset$
ensures that either $w\notin D_{u_\alpha}$ or $w\notin D_{u'_\alpha}$,
so by Claim~1 the corresponding vector in $V_{u_\alpha}\cup V_{u'_\alpha}$
strictly pairs with every unit normal of $F$ at $z$ (no missing-vertex
hypothesis is needed here). Since both $h_{u_\alpha}$ and $h_{u'_\alpha}$
illuminate $G_\alpha$ in $B$, the exact same compactness argument as
Lemma~\ref{f-lem:lift}(b) shows that $\{(\varepsilon h_{u_\alpha},d):d\in V_{u_\alpha}\}\cup\{(\varepsilon h_{u'_\alpha},d):d\in V_{u'_\alpha}\}$
illuminates $\bd K$ over $G_\alpha$ for all sufficiently small
$\varepsilon>0$. Taking $\varepsilon$ smaller than all finitely many
thresholds proves~\eqref{f-eq:full-sum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f-thm:rigidity}\textup{(b)}]
We treat the two regimes in turn, using the same reserved-neighbor
architecture and the edge-disjoint parallelotope lifting at the end.

In both regimes, given a missing family $D\subseteq\{0,1\}^m$ with
pairwise Hamming distances at least $5$, delete the signs indexed by $D$
and reserve each Hamming neighbor $w=v\oplus e_i$ ($v\in D$, unique
parent $v$ since $d_H\ge 5$), giving $w$ its inward sign with only
component $i$ shortened to a small $\delta\in(0,1)$ chosen below. Assign
independent random labels only to the remaining (unreserved, non-omitted)
vertices. Because $d_H\ge 5$, the closed Hamming balls $B_2(v)$ of
radius $2$ around $v\in D$ are pairwise disjoint.

In any subcube $C_r$ of dimension $r\ge 1$, every $v\in D$ satisfies
$|C_r\cap B_1(v)|\le \alpha(r)\,|C_r\cap B_2(v)|$, where
\begin{equation}\label{f-eq:ball-frac}
  \alpha(r):=\frac{1+r}{1+r+\binom{r}{2}}.
\end{equation}
Indeed, if $v\in C_r$ then $|C_r\cap B_1(v)|=1+r$ and
$|C_r\cap B_2(v)|=1+r+\binom{r}{2}$; if $v$ differs from the fixed bits
of $C_r$ in exactly one coordinate then $|C_r\cap B_1(v)|=1$ and
$|C_r\cap B_2(v)|=1+r$ (with $1/(1+r)\le\alpha(r)$); and if $v$ differs
in two or more fixed coordinates then $|C_r\cap B_1(v)|=0$. Since the
balls $B_2(v)$ ($v\in D$) are pairwise disjoint, summing over $v\in D$
shows that the total fraction of vertices of $C_r$ lying in
$\bigcup_{v\in D} B_1(v)$ (omitted or reserved) is at most $\alpha(r)$.

\emph{Regime 1: Finite condition~\eqref{f-eq:Wh} of Theorem~\ref{f-thm:below3k}\textup{(a)}.}
If $q>k$, then $m=2k+s+q\ge 3k+1$, which is already covered by part~(a).
Assume $q\le k$. Since $\binom{h}{a}\binom{m-h}{s-a}\le\binom{m}{s}$
(Vandermonde), condition~\eqref{f-eq:Wh} forces $s\ge 1$ and, for every
$q\le h\le k$,
\[
  2^a \ge W(h) \ge 8m\ln(128m) > 128,
\]
whence $a\ge 8$. Assign each unreserved, non-omitted vertex an
independent uniform $s$-subset $A_v$ with shortened magnitude
$\eta=1/(64m)$ as in Section~\ref{f-sec:below3k}.

For fixed grid data $(b,H,u)$ with $q\le h\le k$ and any balanced
$s$-subset $A$ satisfying~\eqref{f-eq:balanced}, its $2^a$ candidate
vertices form an $a$-dimensional subcube $C_a$. By~\eqref{f-eq:ball-frac},
at most $\alpha(a)\le\alpha(8)=9/37<1/4$ of $C_a$ is omitted or
reserved, leaving more than $\frac34 2^a$ unreserved, non-omitted
candidates per balanced $A$. Thus the expected number of good unreserved
vertices exceeds $\frac34\cdot\frac12 W(h)=\frac38 W(h)\ge 3m\ln(128m)$.
By disjointness within each vertex and independence across vertices, the
failure probability is at most $\exp(-3m\ln(128m))$, which beats the
grid count $(128m+4)^m<(128m)^{2m}$ in the union bound. Hence a single
deterministic assignment succeeds for all $(b,H,u)$ with $q\le h\le k$
on \emph{arbitrary} fibers $F\in\mathcal{F}_{m,k}$.

For the remaining regime $h<q$, note that every such $y$ satisfies the
\emph{closed} condition that at least $m-q+1=2k+s+1$ coordinates have
$r(y_j)\le\eta$. If a nearest rounding $w\in R(y)$ is retained (either
unreserved with $s$ shortenings, or reserved with $1\le s$ shortening
and any restored $\delta\in(0,1)$), rounding those $\ge 2k+s+1$
coordinates to endpoints costs at most $m\eta$ in distance sum while
leaving at least $2k+1$ unshortened outside coordinates contributing
$1/2$ each; thus $c=y+(\frac12-\eta)d_w$ lies in $(0,1)^m$ with
$\sum r(c_j)\ge k+\frac12-3m\eta>k$, working on \emph{arbitrary} fibers.
If $y$ rounds to an omitted $v\in D$ (on a group $G$ where $D$ is
missing), pick $i$ maximizing $|z_i-v_i|>0$ and take the reserved
neighbor $w=v\oplus e_i$ with component $i$ temporarily zeroed ($d_w^{(0)}$).
At $c=y+\frac12 d_w^{(0)}\in Q$, at least $(2k+s+1)-1=2k+s\ge 2k+1$
near-endpoint coordinates are unshortened, so
$\sum r(c_j)\ge k+\frac12-m\eta>k$. By Lemma~\ref{f-lem:core}(c), any
nonzero support normal $a$ of $F$ at $z$ with $a\cdot d_w^{(0)}=0$ must
be pure in coordinate $i$ and force $v_i=y_i=z_i$, contradicting
$|z_i-v_i|>0$. Thus $d_w^{(0)}$ is already strict on the compact space
of expanded data (with the closed condition $\ge m-q+1$ coordinates
having $r(y_j)\le\eta$); choosing a common small $\delta\in(0,1)$
preserves strictness everywhere over $G$.

\emph{Regime 2: $m=3k$ and $k\ge 31$ (grid-free complementary flips).}
Set $q:=\lfloor(k-3)/2\rfloor\ge 14$ and $\eta:=1/(64m^2)$. Independently
at each unreserved, non-omitted vertex $w$, pick one uniform coordinate
$j_w\in\{1,\dots,m\}$ and shorten it to magnitude $\eta$ (leaving all
other coordinates at magnitude $1$).

We claim that with positive probability, every $q$-dimensional
coordinate face $C_q$ of $Q$ contains an opposite pair $\{w,\bar w\}$ of
vertices in $C_q$, both unreserved and non-omitted, whose shortened
coordinates $j_w,j_{\bar w}$ both belong to the $q$ free coordinates of
$C_q$. Indeed, $q\ge 14$ gives $\alpha(q)\le\alpha(14)=15/106$. Each
omitted or reserved vertex in $C_q$ ruins at most one of the $2^{q-1}$
disjoint opposite pairs in $C_q$, leaving at least
\[
  \Bigl(\frac{1}{2}-\frac{15}{106}\Bigr)2^q = \frac{19}{53}\,2^q > \frac{7}{20}\,2^q
\]
surviving disjoint opposite pairs. Moreover, $q/m$ is minimized over
$k\ge 31$ at $k=32$ ($q=14,m=96$), where $q/m=7/48$ (for $k=31$,
$14/93>7/48$; for $k\ge 33$, $(k-4)/(6k)$ is increasing and exceeds
$7/48$). Each surviving opposite pair succeeds independently with
probability $(q/m)^2\ge(7/48)^2$, so a fixed $q$-face fails with
probability at most $\exp\bigl(-\frac{7}{20}(\frac{7}{48})^2 2^q\bigr)$.
The number of $q$-faces is $\binom{m}{q}2^{m-q}\le 2^m(em/q)^q$; since
$m/q\le 48/7<7$ and $q<k/2$, its natural logarithm is at most
\[
  3k\ln 2 + \frac{k}{2}\ln(7e) < 3.6k.
\]
Yet $\frac{7}{20}(\frac{7}{48})^2\cdot 2^{14}>121.9>115.2=3.6\cdot 32$,
and increasing $k$ by $2$ doubles the left-hand side while multiplying
$3.6k$ by at most $33/31<2$, so $\frac{7}{20}(\frac{7}{48})^2 2^q>3.6k$
for all $k\ge 31$. The union bound yields a deterministic assignment
satisfying the claim.

Now test any $F\in\mathcal{F}_{3k,k}$, $z\in F$, and projection point
$y$ (with $k$-set $H$, $e_j:=|y_j-\frac12|$ on $H$, and
$E:=\sum_{j\in H} e_j$).
\begin{itemize}
\item If $E\ge\frac12+\eta$: whenever a nearest rounding $w\in R(y)$ is
  retained (unreserved or reserved, with any $\delta\in(0,1)$), at step
  $1/2$ before its single shortening we have $\sum r=k+E\ge k+\frac12+\eta$,
  and one shortening loses at most $1/2$, leaving $>k$; a slightly
  smaller step places $c\in(0,1)^m$ with $\sum r(c_j)>k$ (working on
  arbitrary fibers). If $y$ rounds to an omitted $v\in D$ over $G$, pick
  $i$ maximizing $|z_i-v_i|>0$ and take $w=v\oplus e_i$ with $i$ zeroed:
  at $c=y+\frac12 d_w^{(0)}$, $\sum r(c_j)\ge k+E-\frac12\ge k+\eta>k$,
  ruling out ties exactly as above and yielding a common small
  $\delta\in(0,1)$ by compactness of the closed condition
  $E\ge\frac12+\eta$.
\item If $E<\frac12+\eta$: let $S\subseteq H$ index $q$ smallest values
  of $e_j$ on $H$, and set $\delta_0:=\max_{j\in S} e_j$. Since $k-q+1$
  indices in $H$ have $e_j\ge\delta_0$, we have
  $\delta_0\le\frac{\frac12+\eta}{k-q+1}<\frac{1}{10}$. Consider the
  $q$-face $C_q$ through a nearest rounding $b\in R(y)$ with $S$ free,
  and take its guaranteed opposite pair $\{w,\bar w\}$. Their flip sets
  relative to $b$ partition $S$, so one of them, say $w$, with flip set
  $R\subseteq S$ and shortened coordinate $j_w\in S$, satisfies
  $\sum_{j\in R} e_j\le\sum_{j\in S\setminus R} e_j$. Test $w$ first at
  step $\frac12-\delta_0$ with $j_w$ zeroed: outside $H$, the $2k$
  coordinates contribute $2k(\frac12-\delta_0)=k-2k\delta_0$; on $S$
  before zeroing $j_w$, coordinates contribute $\delta_0+e_j$ off $R$
  and $\delta_0-e_j$ on $R$, totaling at least $q\delta_0$; on
  $H\setminus S$ ($k-q$ coordinates, unflipped, $\delta_0\le e_j\le 1/2$,
  $\delta_0<1/10$), each coordinate contributes
  $\min(e_j+\delta_0,1-e_j-\delta_0)\ge 2\delta_0$, totaling at least
  $(2k-2q)\delta_0$; finally zeroing $j_w\in S$ replaces an actual
  contribution $\le 2\delta_0$ by $\frac12-e_{j_w}\ge\frac12-\delta_0$,
  gaining at least $\frac12-3\delta_0$. Summing and using
  $2q\le k-3$ (so $k-2q-2\ge 1$) yields
  \[
    \sum_{j=1}^m r(c^*_j)
    \ge k+\frac{1}{2}-(q+3)\delta_0
    \ge k+\frac{\frac12-(q+3)\eta}{k-q+1}
    > k+\frac{1}{4k}.
  \]
  Passing to actual step $\frac12-\delta_0-\eta$ and magnitude $\eta$ on
  $j_w$ costs at most $2m\eta=\frac{1}{32m}=\frac{1}{96k}<\frac{1}{4k}$
  and puts every coordinate strictly inside $(0,1)$ (flipped coordinates
  in $R$ start within $\delta_0$ of $1/2$ and move by
  $\frac12-\delta_0-\eta$ or $\eta(\frac12-\delta_0-\eta)$, staying at
  distance at least $\eta$ from both endpoints even if $\delta_0=0$).
  Thus $c\in\intr F$ on \emph{arbitrary} fibers.
\end{itemize}

\emph{Base-edge combination in both regimes.} Exactly as in the proof of
part~(a), at each base vertex $u\in\{0,1\}^n$ build the list $V_u$ of
size $2^m-|D_u|$ over a compact neighborhood $G_u$ where $D_u$ is
missing. On each compact edge group $G_\alpha\subseteq B_{\mathrm{rem}}$
(incident edge $u_\alpha u'_\alpha$), the random regime ($q\le h\le k$
in Regime~1; $E<\frac12+\eta$ in Regime~2) is covered on arbitrary
fibers by $V_{u_\alpha}$ alone, while in the complementary deterministic
regime every nearest rounding $w\in R(y)$ avoids either $D_{u_\alpha}$
or $D_{u'_\alpha}$ by disjointness $D_{u_\alpha}\cap D_{u'_\alpha}=\emptyset$,
giving a strict test on arbitrary fibers from that endpoint's list. A
common small base scale $\varepsilon>0$ proves~\eqref{f-eq:full-sum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f-thm:rigidity}\textup{(c)}]
The bound $I(K)\le 2^{n+m}$ holds in all four cases by
Theorems~\ref{f-thm:3k} and~\ref{f-thm:below3k}, and $I(B\times Q)=2^{n+m}$
for the $(n+m)$-dimensional parallelotope $B\times Q$. Suppose
$K\subsetneq B\times Q$.
\begin{itemize}
\item In cases~(ii), (iii), (iv), and case~(i) with $m\ge 4$: by
  convexity, $K$ misses at least one product vertex
  $(u,v)\in\{0,1\}^n\times\{0,1\}^m$. Taking $D_u=\{v\}$ and
  $D_{u'}=\emptyset$ for all $u'\neq u$ (trivially satisfying all
  separation and edge-disjointness conditions), part~(a) or~(b) yields
  $I(K)\le 2^{n+m}-1<2^{n+m}$.
\item In case~(i) with $k=1,m=3$: by Lemma~\ref{f-lem:equiv}(a), deleting
  the last cube coordinate maps $K$ onto the $(n+2)$-dimensional cube
  $B\times[0,1]^2$. Applying Proposition~\ref{f-prop:cube-proj} with
  $d=n+2$ gives $I(K)=2^{n+3}$ only if $K$ is an $(n+3)$-dimensional
  parallelotope. Every vertex fiber $K_u$ ($u\in\{0,1\}^n$) is an
  exposed face of $K$ (exposed by a supporting functional of $B$ at $u$)
  and hence a parallelotope in $[0,1]^3$ whose three coordinate
  projections onto $[0,1]^2$ are all equal to $[0,1]^2$. Writing
  $K_u=p_0+\sum_{r=1}^3[0,1]e^{(r)}\subseteq[0,1]^3$, full coordinate
  ranges give $\sum_{r=1}^3|e^{(r)}_j|=1$ for each $j\in\{1,2,3\}$.
  Moreover, $\operatorname{vol}_2(\pi_1(K_u))=1$ gives
  \[
    1 = \sum_{1\le r<s\le 3}\bigl|e^{(r)}_2 e^{(s)}_3 - e^{(r)}_3 e^{(s)}_2\bigr|
    \le \Bigl(\sum_{r=1}^3|e^{(r)}_2|\Bigr)\Bigl(\sum_{r=1}^3|e^{(r)}_3|\Bigr)
        - \sum_{r=1}^3|e^{(r)}_2|\,|e^{(r)}_3|
    = 1 - \sum_{r=1}^3|e^{(r)}_2|\,|e^{(r)}_3|,
  \]
  forcing $e^{(r)}_2 e^{(r)}_3=0$ for every $r$, and by symmetry
  $e^{(r)}_i e^{(r)}_j=0$ for all $i\neq j$ and all $r$. Thus each edge
  vector $e^{(r)}$ has at most one nonzero coordinate, forcing
  $K_u=[0,1]^3$ for every $u\in\{0,1\}^n$ and hence $K=B\times[0,1]^3$. \qedhere
\end{itemize}
\end{proof}

\part{Contacts with open edges}\label{part:edges}

\section{Contacts with the open edges of a cube}\label{e-sec:open}

In this part we study how far the illumination number drops below the value for
parallelotopes, for convex bodies inside the unit cube $Q_D = [0,1]^D$ ($D\ge 3$)
that meet the relative interior of every edge of $Q_D$, as well as
their box-fibered extensions $K\subseteq B\times Q_D$ and unequal
flat-cut cube polytopes. Call the relative interior of a $1$-dimensional
face of $Q_D$ an \emph{open edge}. We write $V := \{0,1\}^D$ for the
vertex set of $Q_D$, $N := 2^{D-1}$, and $v^i$ for the vertex obtained
from $v\in V$ by flipping coordinate $i\in\{1,\dots,D\}$. For a compact
convex body $F\subseteq Q_D$ meeting every open edge, let
$S := V\setminus F$ be its set of absent cube vertices, $h := |S|$,
and $a := \alpha(S)$ be the independence number of $S$ in the $D$-cube
graph.

Every such body $F$ satisfies the universal lower bound
$I(F) \ge 2^D - a = 2N - a$: every present vertex $v\in V\setminus S$
requires a direction pointing strictly inward from $v$, and every edge
of $Q_D$ carries a contact point requiring a direction pointing strictly
inward on all $D-1$ fixed coordinates, so any illuminating list (after
tiny perturbation to nonzero coordinates) leaves unused only an
independent subset of $S$. Equal-slope corner cuts attain $2N-a$ for
every $S$. However, unequal edge contact positions can force strictly
more than $2N-a$ directions. We bound the maximal excess at fixed $h$ and
$a$ from both sides in terms of binary error-correcting codes. The bounds
agree in many cases. Together with a separate argument for small $a$, they
determine the maximal excess asymptotically as $D\to\infty$, uniformly in
$h$ and $a$.

Recall that in the binary Hamming cube $\{0,1\}^m$, $A(m,3)$ denotes
the maximum cardinality of a set of words at pairwise Hamming distance
at least $3$ (equivalently, the maximum number of disjoint closed
radius-$1$ Hamming balls), and $K(m,1)$ denotes the minimum cardinality
of a set of closed radius-$1$ Hamming balls covering $\{0,1\}^m$.

\begin{theorem}[Arbitrary open-edge contacts and box lifting]\label{e-thm:open-lift}
Let $D\ge 3$, let $B$ be an $n$-dimensional parallelotope ($n\ge 0$,
where $n=0$ denotes a point), and let $K\subseteq B\times Q_D$ be a
compact convex body such that for every base vertex $b\in\ext B$, the
fiber $F_b := \{x\in Q_D : (b,x)\in K\}$ meets the relative interior of
every edge of $Q_D$ (possibly at a single arbitrary point). Let $S$ be
the set of product vertices of $B\times Q_D$ absent from $K$, and let
$A\subseteq S$ be an independent set in the $(n+D)$-cube graph (where $B$ is identified with $[0,1]^n$ by an affine map) such
that in every base vertex fiber $b$, every retained label
$v\in V\setminus A_b$ has at least one cube neighbor in $V\setminus A_b$
(where $A_b := \{v\in V : (b,v)\in A\}$). Then
\[
I(K) \;\le\; 2^{n+D} - |A|.
\]
\end{theorem}

\begin{theorem}[Coding sandwich, exact regimes, and uniform asymptotics]\label{e-thm:coding}
Let $D\ge 3$ and $N=2^{D-1}$. The admissible pairs $(h,a)=(|S|,\alpha(S))$
for subsets $S\subseteq V$ are precisely the integer pairs with
$0\le a\le N$ and $a\le h\le 2a$. Let $M_D(h,a)$ denote the maximum of
$I(F)$ over all compact convex bodies $F\subseteq Q_D$ meeting every
open edge with $|S|=h$ and $\alpha(S)=a$, and put $f := \lfloor a/D\rfloor$.
\begin{enumerate}
\item[\textup{(a)}] For every admissible pair $(h,a)$,
  \begin{equation}\label{e-eq:coding-sandwich}
  \min\bigl(f,\, A(D-1,3)\bigr)
  \;\le\; M_D(h,a) - (2N-a)
  \;\le\; \Bigl\lfloor \frac{a\,K(D-1,1)}{N}\Bigr\rfloor.
  \end{equation}
\item[\textup{(b)}] Exact equality
  \[
  M_D(h,a) \;=\; 2N - a + \Bigl\lfloor \frac{a}{D}\Bigr\rfloor
  \]
  holds whenever $D$ is a power of two or $a < \lfloor (D+1)^2/4\rfloor$.
  In particular, $M_D(h,a) = 2N-a$ whenever $a < D$.
\item[\textup{(c)}] Uniformly over all admissible pairs $(h,a)$ as
  $D\to\infty$,
  \[
  M_D(h,a) \;=\; 2N - a + (1+o(1))\Bigl\lfloor \frac{a}{D}\Bigr\rfloor.
  \]
\item[\textup{(d)}] For prescribed $a$ alone, the same bounds and
  exact/asymptotic formulas hold unchanged; for prescribed $h$ alone,
  they hold with $a$ replaced by $\lceil h/2\rceil$. In particular,
  when all cube vertices are absent (or when precisely one full parity
  is absent), the maximum illumination number is $N + (1+o(1))N/D$, and
  equals $N + N/D$ whenever $D$ is a power of two. All lower-bound
  examples can be chosen to contain every edge midpoint and meet every
  edge in a segment of positive length.
\end{enumerate}
\end{theorem}

The uniform asymptotic in Theorem~\ref{e-thm:coding}(c) uses the binary
unit-sphere density limits $A(m,3)\sim 2^m/(m+1)$ and
$K(m,1)\sim 2^m/(m+1)$ due to Kabatiansky and Panchenko~\cite{KP}; in
Section~\ref{e-sec:coding} we include an
elementary proof of both limits.

\begin{theorem}[Perfect codes and exact open-edge maxima in dimensions $3$ and $7$]\label{e-thm:perfect}
Let $D = 2^k - 1$ ($k\ge 2$), $N = 2^{D-1}$, and $m := D+1 = 2^k$. Let
$F\subseteq Q_D$ be a compact convex body meeting every open edge of
$Q_D$ such that every odd-parity cube vertex is absent from $F$ (even
vertices may be present or absent). Then
\[
I(F) \;\le\; N + \frac{N}{m} + \Bigl\lfloor \frac{2N}{m^2}\Bigr\rfloor,
\]
and if every even vertex belongs to $F$, the last term improves to
$\lfloor N/m^2\rfloor$. In dimensions $D=3$ and $D=7$, the quadratic
error term vanishes completely:
\[
I(F) \;\le\; 5 \quad (D=3),
\qquad\qquad
I(F) \;\le\; 72 \quad (D=7),
\]
and both bounds are sharp (attained both when all cube vertices are
absent and when precisely the odd vertices are absent, even with
positive-length contacts containing every edge midpoint).

Moreover, let $B$ be an $n$-dimensional parallelotope with $n\ge1$, and let $K\subseteq B\times Q_D$ be a
compact convex body with the following property. The fiber over every vertex of $B$ meets every open
edge of $Q_D$. Moreover, one can choose a parity at each vertex of $B$ so that the fiber over it misses all cube
vertices of this parity, and so that the parities chosen at the two ends of each edge of $B$ are opposite.
Then $I(K)$ is at most $2^n$ times the general bound above, and at most
$5\cdot2^n$ for $D=3$ and $72\cdot2^n$ for $D=7$. The last two bounds are sharp. The improved last
term $\lfloor N/m^2\rfloor$ is available here if each of these fibers also contains all cube vertices of the
parity that was not chosen.
\end{theorem}

Finally, we obtain an exact finite analysis for unequal flat corner
cuts of $Q_D$. For an arbitrary subset $S\subseteq V$ and radii
$r_{v,i}\in(0,1]$ ($v\in S$, $i\in\{1,\dots,D\}$) satisfying
$r_{v,i}+r_{v^i,i}\le 1$ whenever $v,v^i\in S$, define the flat-cut
polytope
\[
P \;:=\; \Bigl\{x\in Q_D : \sum_{i=1}^D \frac{|x_i - v_i|}{r_{v,i}} \ge 1
  \text{ for all } v\in S\Bigr\}.
\]
At each vertex $v\in V$ all of whose $D$ neighbors lie in $S$, consider
the strict linear system in positive unknowns $w_1,\dots,w_D > 0$:
\begin{equation}\label{e-eq:local-sys}
\frac{w_i}{r_{v^i,i}} \;<\; \sum_{j\ne i} \frac{w_j}{r_{v^i,j}}
\qquad \text{for all } i\in\{1,\dots,D\}.
\end{equation}
Let $T\subseteq V$ be the set of vertices having all $D$ neighbors in
$S$ for which~\eqref{e-eq:local-sys} is infeasible, and write
$T = T_0\sqcup T_1$ for its even- and odd-parity subsets. For any
independent set $A\subseteq S$, define for each $v\in T\setminus A$ the
set $J_v := \{i\in\{1,\dots,D\} : v^i\notin A \text{ and } r_{v^i,i}<1\}$,
and let $p(A)$ be the sum of the number of $v\in T\setminus A$ with
$J_v=\emptyset$ plus the number of unordered adjacent pairs
$\{v,w\}\subseteq T\setminus A$ ($w=v^i$) satisfying
$v,w\in S$, $r_{v,i}+r_{w,i}=1$, and $J_v=J_w=\{i\}$.

\begin{theorem}[Exact illumination count for unequal flat corner cuts]\label{e-thm:cuts}
Let $D\ge 3$ and let $P\subseteq Q_D$ be a flat-cut polytope as above.
\begin{enumerate}
\item[\textup{(a)}] For arbitrary $S\subseteq V$ and admissible radii
  $r_{v,i}\in(0,1]$,
  \begin{equation}\label{e-eq:cuts-gen}
  I(P) \;=\; 2^D - \max_{\substack{A\subseteq S\\ A \text{ independent}}}\bigl(|A| - p(A)\bigr).
  \end{equation}
  In particular, if $S$ itself is independent in $Q_D$, then
  $I(P) = 2^D - |S| + |T|$.
\item[\textup{(b)}] If $S = V$ and $0 < r_{v,i} < 1/2$ for all $v\in V$
  and $i\in\{1,\dots,D\}$, then
  \begin{equation}\label{e-eq:cuts-all}
  I(P) \;=\; N + \min(|T_0|,|T_1|).
  \end{equation}
  Over all such choices of radii, $I(P)$ takes every integer value in
  $[N,\, N + A(D-1,3)]$ and no others.
\end{enumerate}
\end{theorem}

The rest of this part proves these four theorems:
Section~\ref{e-sec:open-lift} establishes the support geometry, the
two-coordinate star-square lemma, and Theorem~\ref{e-thm:open-lift};
Section~\ref{e-sec:cuts} proves Theorem~\ref{e-thm:cuts} (whose local
infeasibility test also supplies the lower-bound examples for
Theorems~\ref{e-thm:coding} and~\ref{e-thm:perfect});
Section~\ref{e-sec:coding} proves Theorem~\ref{e-thm:coding} together with
a proof of the two binary density limits of Kabatiansky and Panchenko; and
Section~\ref{e-sec:perfect} proves Theorem~\ref{e-thm:perfect}.

\section{Open-edge contacts, isolated stars, and box lifting (Theorem~\ref{e-thm:open-lift})}\label{e-sec:open-lift}

\subsection{Support geometry in a single open-edge fiber}

Throughout this subsection, let $D\ge 3$ and let $F\subseteq Q_D=[0,1]^D$
be a compact convex set meeting the relative interior of every edge of
$Q_D$. For any absent vertex $t\in S = V\setminus F$ and any
$k\in\{1,\dots,D\}$, compactness of $F$ and the open-edge hypothesis
ensure that the nearest point of $F$ to $t$ along the $k$-edge from $t$
lies at a distance $r_{t,k}\in(0,1)$.

For any nonzero outward supporting functional $a\in\R^D\setminus\{0\}$
of $F$ at $z\in\bd F$, define its \emph{loss} from $Q_D$ by
\[
L(a) \;:=\; \supp_{Q_D}(a) - a\cdot z \;=\; \supp_{Q_D}(a) - \supp_F(a) \;\ge\; 0.
\]

\begin{lemma}[Full dimension and support structure]\label{e-lem:support}
Let $F\subseteq Q_D$ ($D\ge 3$) be compact convex and meet every open
edge of $Q_D$.
\begin{enumerate}
\item[\textup{(a)}] $F$ has nonempty interior in $\R^D$.
\item[\textup{(b)}] If an outward support $a\ne 0$ at $z\in\bd F$ has
  $L(a)=0$, then every coordinate $k$ with $a_k>0$ has $z_k=1$ and
  every coordinate $k$ with $a_k<0$ has $z_k=0$.
\item[\textup{(c)}] If $L(a)>0$, then every coordinate $a_k$ is nonzero,
  so $a$ has a unique maximizing vertex $t\in V$ on $Q_D$ (called its
  \emph{preference}), necessarily belonging to $S=V\setminus F$.
  Normalizing $a$ so that $L(a)=1$ and setting $p_k := |a_k| > 0$, one
  has
  \begin{equation}\label{e-eq:supp-norm}
  \sum_{k=1}^D p_k |z_k - t_k| \;=\; 1,
  \qquad\qquad
  p_k \;\ge\; \frac{1}{r_{t,k}} \;>\; 1 \quad (\forall k\in\{1,\dots,D\}).
  \end{equation}
  In particular, $\|z-t\|_1 < 1$, and every endpoint coordinate
  $z_k\in\{0,1\}$ satisfies $z_k = t_k$.
\item[\textup{(d)}] A point $z\in\bd F$ has at most two distinct
  positive-loss preferences. If two distinct preferences $t,t'$ occur
  at $z$, then $t'=t^i$ for some $i\in\{1,\dots,D\}$, $z$ lies on the
  open $i$-edge joining $t$ and $t'$, and $F$ meets that edge
  precisely in the singleton $\{z\}$ (with $|z_i-t_i|=r_{t,i}$,
  $|z_i-t'_i|=r_{t',i}$, and $r_{t,i}+r_{t',i}=1$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) To show $\intr F\ne\emptyset$, it suffices to verify that no
nonzero $a\in\R^D$ is constant on $F$. If $a$ has only one nonzero
coordinate $a_k\ne 0$, then since $D\ge 3$ both opposite facets
$\{x_k=0\}$ and $\{x_k=1\}$ contain open edges meeting $F$, so
$a\cdot x$ varies by $|a_k|>0$ on $F$. If $a$ has at least two nonzero
coordinates, let $m := \min\{|a_j| : a_j\ne 0\} > 0$ be attained at
coordinate $k$, and let $v^+,v^-\in V$ maximize and minimize $a\cdot x$
on $Q_D$. Contacts $p^+,p^-\in F$ on the open $k$-edges incident to
$v^+,v^-$ satisfy $a\cdot p^+ > \supp_{Q_D}(a) - m$ and
$a\cdot p^- < \min_{Q_D} a + m$. Since
$\supp_{Q_D}(a) - \min_{Q_D} a = \|a\|_1 \ge 2m$, we obtain
$a\cdot p^+ > a\cdot p^-$.

(b) If $L(a)=0$, then $a\cdot z = \supp_{Q_D}(a) = \sum_{a_k>0} a_k$.
Since $z_k\in[0,1]$, equality forces $z_k=1$ whenever $a_k>0$ and
$z_k=0$ whenever $a_k<0$.

(c) Suppose $L(a)>0$ and $a_k=0$ for some $k$. Pick $v\in V$ maximizing
$a\cdot x$ on $Q_D$; then $v^k$ also maximizes $a\cdot x$ on $Q_D$, so
every point on the open $k$-edge between $v$ and $v^k$ achieves
$a\cdot x = \supp_{Q_D}(a)$. Since $F$ meets this open edge,
$\supp_F(a) = \supp_{Q_D}(a)$, contradicting $L(a)>0$. Thus all
$a_k\ne 0$, giving a unique maximizing vertex $t\in V$ ($t_k=1$ if
$a_k>0$, $t_k=0$ if $a_k<0$). Clearly $t\notin F$, else $L(a)=0$. For
every $y\in Q_D$, $\supp_{Q_D}(a) - a\cdot y = \sum_{k=1}^D |a_k|\,|y_k-t_k|$.
Rescaling $a$ so $L(a)=1$ yields $\sum_k p_k |z_k-t_k| = 1$ and
$\sum_k p_k |y_k-t_k| \ge 1$ for all $y\in F$. Testing the nearest
contact $y\in F$ along the $k$-edge from $t$ (where $|y_k-t_k|=r_{t,k}$
and $y_l=t_l$ for $l\ne k$) gives $p_k r_{t,k}\ge 1$, i.e.,
$p_k\ge 1/r_{t,k} > 1$. Hence
$\|z-t\|_1 = \sum_k |z_k-t_k| < \sum_k p_k |z_k-t_k| = 1$, which forces
$z_k=t_k$ whenever $z_k\in\{0,1\}$.

(d) If $t\ne t'$ are two positive-loss preferences at $z$, then
$\|t-t'\|_1 \le \|t-z\|_1 + \|z-t'\|_1 < 2$, so $t'=t^i$ for a single
bit $i$. For any contact $q\in F$ on the open edge $tt'$, we have
$r_{t,i} \le |q_i-t_i|$ and $r_{t',i}\le |q_i-t'_i|$, so
$r_{t,i}+r_{t',i} \le |q_i-t_i|+|q_i-t'_i| = 1$. On the other hand,
\eqref{e-eq:supp-norm} for $t$ gives $|z_i-t_i|\le 1/p_i \le r_{t,i}$,
and similarly $|z_i-t'_i|\le r_{t',i}$. Since
$|z_i-t_i|+|z_i-t'_i| = 1$, equality holds everywhere:
$|z_i-t_i|=r_{t,i}$, $|z_i-t'_i|=r_{t',i}$, $r_{t,i}+r_{t',i}=1$, and
$p_i|z_i-t_i| = 1$. The last equality forces $z_k=t_k=t'_k$ for all
$k\ne i$, so $z$ lies on the open edge $tt'$ and is the unique point of
$F$ on that edge. Since the $D$-cube graph contains no triangle, at
most two distinct preferences can occur at $z$.
\end{proof}

We index each illumination direction by a cube vertex $v\in V$, taking
it to point strictly inward from $v$ with positive magnitudes
$w=(w_1,\dots,w_D)\in(0,\infty)^D$, meaning its $k$-th entry is
$(1-2v_k)w_k$. By Lemma~\ref{e-lem:support}(b)--(c):
\begin{itemize}
\item An inward direction indexed by $t$ illuminates every support with
  preference $t$ directly (all terms negative).
\item An inward direction indexed by $t^k$ with positive magnitudes $w$
  strictly illuminates a normalized support $a$ with preference $t$
  (and absolute entries $p_l=|a_l|$) if and only if
  \begin{equation}\label{e-eq:neighbor-test}
  w_k p_k \;<\; \sum_{l\ne k} w_l p_l.
  \end{equation}
\item If $z_k\in(0,1)$ is strictly interior and every endpoint
  coordinate of $z$ agrees with $t$, then the direction at $t^k$ also
  illuminates every zero-loss support at $z$ (since by
  Lemma~\ref{e-lem:support}(b) a zero-loss support uses only endpoint
  coordinates, where $t^k$ agrees with $t$ and points strictly inward).
\end{itemize}

\subsection{Component classification and isolated star resolution}

Let $A\subseteq S$ be an independent set in $Q_D$ such that every
retained vertex in $V\setminus A$ has at least one neighbor in
$V\setminus A$. Let $G := Q_D - A$ be the subgraph induced by the
retained vertices.

\begin{lemma}[Component classification]\label{e-lem:components}
Every connected component $C$ of $G = Q_D - A$ either contains a cycle
or is an isolated full $D$-star consisting of a center $v\in V\setminus A$
and all $D$ of its neighbors $v^1,\dots,v^D$ (each a leaf of $G$).
Moreover, the centers of any two distinct star components lie at
Hamming distance at least $4$.
\end{lemma}

\begin{proof}
Suppose a component $C$ of $G$ is a tree. Take any edge $uv$ of $C$,
differing in bit $i$. For every $j\ne i$, the vertices $u^j$ and $v^j$
are adjacent in $Q_D$. Since $A$ is independent, at least one of
$u^j,v^j$ lies in $V\setminus A$ (hence in $C$); both cannot lie in
$C$, else $u-v-v^j-u^j-u$ would form a $4$-cycle in $C$. Summing over
$j\ne i$ and including the edge $uv$ gives
$\deg_C(u) + \deg_C(v) = (D-1) + 2 = D + 1$. Because $G$ has minimum
degree at least $1$, the finite tree $C$ has at least two vertices and
hence a leaf $w$ with $\deg_C(w)=1$. Its unique neighbor $v$ has
$\deg_C(v) = D$, and applying the degree-sum identity to every edge
$vw'$ incident to $v$ shows $\deg_C(w') = 1$ for all $w'$. Thus $C$ is
a $D$-star centered at $v$.

Finally, two distinct star centers $v,v'$ cannot lie at Hamming
distance $1$ or $2$ (they would be adjacent or share a leaf, putting
them in the same component) nor at distance $3$ (some leaf of $v$ would
be adjacent to a leaf of $v'$, again joining their components).
\end{proof}

\begin{lemma}[Star-square resolution]\label{e-lem:stars}
Let $F\subseteq Q_D$ ($D\ge 3$) meet every open edge, and let
$A\subseteq S$ be independent with $G = Q_D - A$ of minimum degree at
least $1$. Assume that at every retained vertex outside the star
components of $G$, the chosen inward direction has magnitude $1$ in at
least one coordinate toward a retained neighbor, magnitude $\delta>0$
in every coordinate toward an omitted neighbor in $A$, and arbitrary
positive magnitudes elsewhere. Then one can choose inward directions on
all star components, fixed at the exceptional leaves named in the proof and depending on $\delta$
elsewhere, so that for every sufficiently small $\delta>0$,
the combined list illuminates every point $z\in\bd F$ having either a
positive-loss preference in $A$ or a positive-loss preference in a star
component.
\end{lemma}

\begin{proof}
Fix a constant $\rho > 0$ strictly smaller than $1$ and strictly
smaller than $\min_{t\in A}\dist_\infty(t,F)$ (vacuous if $A=\emptyset$).
We assign directions on each star component (center $v$, leaves
$v^1,\dots,v^D$) as follows:
\begin{itemize}
\item If $v\in F$ (so no positive-loss support prefers $v$), give $v$
  unit magnitudes $(1,\dots,1)$, and give every leaf $v^k$ magnitude $1$
  in bit $k$ (toward $v$) and $\delta$ in all other bits.
\item If $v\notin F$, fix the \emph{same} two coordinates $1,2$ for
  every star, and set $y := v^{1,2}$. Both common neighbors $v^1,v^2$
  of $v$ and $y$ are leaves of the star, so $y\in A$ (as every neighbor
  of a leaf other than $v$ is omitted). Order $\{1,2\} = \{i,j\}$ so
  that
  \[
  r_{v,i}\, r_{y,j} \;\ge\; r_{v,j}\, r_{y,i},
  \]
  and designate $u := v^i = y^j$ as the \emph{exceptional leaf} of the
  star. At $u$, choose fixed positive magnitudes $w_i,w_j$ with
  $\min(w_i,w_j)=1$ and
  \[
  \frac{r_{y,i}}{r_{y,j}} \;\le\; \frac{w_i}{w_j} \;\le\; \frac{r_{v,i}}{r_{v,j}},
  \]
  and set $w_l := \rho/2$ for all $l\notin\{i,j\}$ (independently of
  $\delta$). At the center $v$, take magnitude $1$ in bit $i$ and
  $\delta$ in all other bits. At every remaining (ordinary) leaf
  $v^k$ ($k\ne i$), take magnitude $1$ in bit $k$ and $\delta$
  elsewhere.
\end{itemize}

We first check that at any star with $v\notin F$, the fixed direction
at its exceptional leaf $u = v^i = y^j$ illuminates \emph{every} point
of $F$ on both edges $uv$ and $uy$. On the edge $uv$, the only possible
positive-loss preferences are $u$ and $v$ (by Lemma~\ref{e-lem:support}(c),
endpoint coordinates agree with the preference); preference $u$ is
served directly, while any normalized support preferring $v$ has
$p_i = 1/r_{v,i}$ (as $|z_i-v_i|\ge r_{v,i}$ and $p_i|z_i-v_i|=1$) and
$p_j\ge 1/r_{v,j}$, whence
\[
w_i p_i \;=\; \frac{w_i}{r_{v,i}} \;\le\; \frac{w_j}{r_{v,j}} \;\le\; w_j p_j
\;<\; \sum_{l\ne i} w_l p_l
\]
because $D\ge 3$ supplies at least one further positive term
$(\rho/2)p_l > 0$. Similarly, on the edge $uy$, preference $u$ is
served directly and any normalized support preferring $y$ has
$p_j = 1/r_{y,j}$ and $p_i\ge 1/r_{y,i}$, giving
$w_j p_j = w_j/r_{y,j} \le w_i/r_{y,i} \le w_i p_i < \sum_{l\ne j} w_l p_l$.
Zero-loss supports at any point of $F\cap(uv\cup uy)$ are also served,
since $v,y\notin F$ and at $u$ (if $u\in F$) the direction points
strictly inward on all bits.

Now consider any $z\in\bd F$.

\emph{Case 1: $z$ has a positive-loss preference in a star component,
and no omitted preference.} If $z$ has a unique positive-loss
preference, its own retained direction illuminates $z$ (and also serves
all zero-loss supports since endpoint coordinates agree with the
preference). If $z$ has two retained preferences in a star, they are
the center $v$ and a leaf $v^k$, so $v\notin F$ and $F$ meets the edge
$v v^k$ in the singleton $\{z\}$. If $k=i$ (the exceptional leaf $u$),
we just verified that $u$'s direction illuminates $z$. If $k\ne i$, the
center $v$ has magnitude $\delta$ in bit $k$ and magnitude $1$ in bit
$i$; at $z$, preference $v$ is served directly, while any normalized
support preferring $v^k$ has $p_k = 1/r_{v^k,k}$ and $p_i > 1$, so
\eqref{e-eq:neighbor-test} holds whenever $\delta < r_{v^k,k}$. Taking
$\delta$ smaller than all finitely many such $r_{v^k,k}$ handles this
case.

\emph{Case 2: $z$ has an omitted preference $t\in A$ that is not a
selected $y = v^{1,2}$ of any star with $v\notin F$.} Choose
$k\in\{1,\dots,D\}$ maximizing $|z_k - t_k|$. Then
$\rho < |z_k - t_k| < 1$ (since $\|z-t\|_\infty > \rho$ and
$\|z-t\|_1 < 1$), so bit $k$ is strictly interior at $z$. Because $A$
is independent, $t^k$ is retained. We claim $t^k$ has magnitude at most
$\rho/2$ in bit $k$ (for $\delta < \rho/2$) and some magnitude at least
$1$ in another bit. Indeed, if $t^k$ is not an exceptional leaf, it has
magnitude $\delta < \rho/2$ toward the omitted vertex $t$ and a unit
bit toward a retained neighbor; if $t^k$ is an exceptional leaf $u = v^i$
of some star, its neighbors in the distinguished bits $1,2$ are $v$
(retained) and $y = v^{1,2}$ (excluded by assumption $t\ne y$), so
$k\notin\{1,2\}$ and $u$ has magnitude $w_k = \rho/2$ in bit $k$ and
$\min(w_1,w_2)=1$. For every normalized support at $z$ preferring $t$,
$p_k \le 1/|z_k-t_k| < 1/\rho$, while every other $p_l > 1$, so
\[
w_k p_k \;<\; \frac{\rho}{2}\cdot\frac{1}{\rho} \;=\; \frac{1}{2}
\;<\; 1 \;<\; \sum_{l\ne k} w_l p_l,
\]
verifying~\eqref{e-eq:neighbor-test}. Since bit $k$ is interior at $z$,
$t^k$ illuminates all zero-loss supports at $z$; if $z$ has a second
positive-loss preference, by Lemma~\ref{e-lem:support}(d) the only
interior bit is the edge bit, so the second preference must be $t^k$
itself, which is served directly.

\emph{Case 3: $z$ has a preference $y = v^{1,2}\in A$ selected by a
star with center $v\notin F$ and exceptional leaf $u = v^i = y^j$.}
We claim that no other exceptional leaf $u'$ of any other star center
$v'\ne v$ is adjacent to $y$. Indeed, $u'$ is $(v')^1$ or $(v')^2$, so
the Hamming distance between $u'$ and $y = v^{1,2}$ equals the Hamming
distance between $v'$ and $v^b$ (where $b\in\{1,2\}$ is the other
distinguished bit). By Lemma~\ref{e-lem:components}, $d(v',v)\ge 4$, so
$d(u',y) = d(v',v^b) \ge 3 > 1$.

Consequently, for every $k\ne j$, the retained neighbor $y^k$ has
magnitude $\delta$ in bit $k$ and some magnitude $1$ in another bit.
If $|z_k - y_k| > \delta$ for some $k\ne j$, then every support
preferring $y$ has $p_k \le 1/|z_k-y_k| < 1/\delta$, so
$\delta p_k < 1 < \sum_{l\ne k} w_l p_l$, and $y^k$ illuminates $z$
(handling zero-loss supports and a possible second preference $y^k$
just as in Case~2). On the remaining region
$K_\delta := \{z\in\bd F : |z_k - y_k|\le \delta \text{ for all } k\ne j\}$,
recall that the fixed direction at $u$ illuminates every point of the
compact edge contact $F\cap uy$. Because strict illumination by a fixed
direction is an open condition in $\bd F$, there exists $\delta_y > 0$
such that for all $\delta\in(0,\delta_y]$, $u$ illuminates all of
$K_\delta$ (otherwise a sequence $z^{(m)}\in K_{\delta_m}$ with
$\delta_m\to 0$ not illuminated by $u$ would have a subsequence
converging in $F$ to a point of $F\cap uy$, a contradiction). Taking
$\delta$ smaller than $\rho/2$, all singleton distances in Case~1, and
all finitely many $\delta_y$ completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{e-thm:open-lift}}

\begin{proof}[Proof of Theorem~\ref{e-thm:open-lift}]
First consider a single fiber $F = F_b\subseteq Q_D$ ($n=0$) with
omission set $A_b\subseteq S_b$. On each non-star component $C$ of
$G_b = Q_D - A_b$, Lemma~\ref{e-lem:components} guarantees a simple cycle
$\Gamma\subseteq C$. Direct the edges of $\Gamma$ cyclically, and at
every vertex of $C\setminus\Gamma$ direct one edge toward a neighbor
strictly closer to $\Gamma$ in $C$. This assigns to every vertex
$v\in C$ a retained neighbor $\pi(v)\in C$ with no mutual choices
($\pi(\pi(v))\ne v$ for all $v\in C$). At $v$, define the inward
direction to have magnitude $1$ in the bit leading to $\pi(v)$ and
magnitude $\delta > 0$ in all other bits. On the star components of
$G_b$, choose directions as in Lemma~\ref{e-lem:stars}.

For any $z\in\bd F$, if $z$ has no positive-loss support at all, let
$\Phi\subseteq Q_D$ be the minimal cube face containing $z$. If
$\dim\Phi=0$ then $z\in V\cap F$ is retained and illuminates itself; if
$\dim\Phi\ge 1$, then $\Phi$ contains an edge of $Q_D$, so by
independence of $A_b$ at least one vertex of $\Phi$ is retained, and
its inward direction illuminates all zero-loss supports at $z$ by
Lemma~\ref{e-lem:support}(b). If $z$ has a preference in $A_b$ or in a
star component, Lemma~\ref{e-lem:stars} illuminates $z$ for all small
$\delta>0$. If $z$ has a unique positive-loss preference lying in a
non-star component, its own direction illuminates $z$. Finally, if $z$
has two positive-loss preferences $u,v$ in the same non-star component
(no edges join distinct components), then $v = u^k$ and $F$ meets the
edge $uv$ in the singleton $\{z\}$. Since there are no mutual choices,
one endpoint, say $u$, does not select $v$ ($\pi(u)\ne v$), so $u$'s
direction has magnitude $\delta$ in bit $k$ and magnitude $1$ in the
bit toward $\pi(u)$. Against any normalized support preferring $v$,
$p_k = 1/r_{v,k}$ and all other $p_l > 1$, so $\delta p_k < 1$ whenever
$\delta < r_{v,k}$. Choosing $\delta$ smaller than all finitely many
such singleton distances and small enough for Lemma~\ref{e-lem:stars}
produces an illuminating list $\mathcal{L}_b$ of size $2^D - |A_b|$ for
$F_b$. This proves Theorem~\ref{e-thm:open-lift} for $n=0$.

Now let $n\ge 1$, and transform the parallelotope $B$ affinely to
$[0,1]^n$. For each base vertex $b\in\{0,1\}^n$, construct the list
$\mathcal{L}_b$ of size $2^D - |A_b|$ for $F_b$ as above, using
strictly positive magnitudes everywhere. Let
$h_b := (1,\dots,1) - 2b\in\{\pm 1\}^n$ be the inward base sign vector
from $b$ into $[0,1]^n$. For $\varepsilon > 0$, define the combined
list
\[
\mathcal{L}(\varepsilon)
\;:=\; \bigl\{(\varepsilon h_b,\, d) : b\in\{0,1\}^n,\; d\in\mathcal{L}_b\bigr\},
\]
whose cardinality is $\sum_{b\in\{0,1\}^n}(2^D - |A_b|) = 2^{n+D} - |A|$.

We claim that $\mathcal{L}(\varepsilon)$ illuminates $K$ for all
sufficiently small $\varepsilon > 0$. Let $x\in[0,1]^n$, let
$J := \{b\in\{0,1\}^n : \lambda_b(x) > 0\}$ be the vertex set of the
minimal face of $[0,1]^n$ containing $x$, where
$\lambda_b(x) := \prod_{r=1}^n (x_r\text{ if }b_r=1,\text{ else }1-x_r) \ge 0$
(strictly positive for $b\in J$)
satisfy $\sum_{b\in J}\lambda_b(x) = 1$ and $\sum_{b\in J}\lambda_b(x)b = x$.
Let $G\subseteq Q_D$ be any compact convex body containing
$\sum_{b\in J}\lambda_b(x) F_b$, with $G = F_b$ when $J=\{b\}$.
We first verify that $\bigcup_{b\in J}\mathcal{L}_b$ illuminates every
$z\in\bd G$:
\begin{itemize}
\item By convex combination of edge contacts, $G$ meets every open edge
  of $Q_D$, so Lemma~\ref{e-lem:support} applies to $G$.
\item If $J=\{b\}$, then $G=F_b$ is illuminated by $\mathcal{L}_b$.
\item Assume $|J|\ge 2$, so $J$ contains at least one base edge $b b'$.
  By independence of $A$ in the $(n+D)$-cube graph, for every cube
  label $v\in V$, at least one of $b,b'$ retains $v$ ($v\notin A_b$ or
  $v\notin A_{b'}$), so $\bigcup_{b\in J}\mathcal{L}_b$ contains a
  strictly positive inward direction for \emph{every} $v\in V$. Hence
  any $z\in\bd G$ with zero positive-loss preferences, or with a single
  positive-loss preference $v$, is immediately illuminated.
\item Suppose $z\in\bd G$ has two positive-loss preferences $t,t^i$. By
  Lemma~\ref{e-lem:support}(d), $G$ meets the edge $tt^i$ precisely in
  $\{z\}$. Pick any contact $z_b\in F_b$ on the open edge $tt^i$ for
  each $b\in J$. Then $\sum_{b\in J}\lambda_b(x) z_b\in G\cap tt^i$,
  forcing $\sum_{b\in J}\lambda_b(x) z_b = z$. For any outward support
  $a$ of $G$ at $z$ and any $b_0\in J$, fixing $z_b$ for $b\ne b_0$ and
  varying $y\in F_{b_0}$ gives
  $a\cdot\bigl(\lambda_{b_0}(x)y + \sum_{b\ne b_0}\lambda_b(x)z_b\bigr) \le a\cdot z$,
  whence $a\cdot y \le a\cdot z_{b_0}$ since $\lambda_{b_0}(x) > 0$.
  Thus the entire normal cone of $G$ at $z$ is contained in the normal
  cone of $F_{b_0}$ at $z_{b_0}$. Any direction in $\mathcal{L}_{b_0}$
  illuminating $z_{b_0}$ in $F_{b_0}$ therefore illuminates $z$ in $G$.
\end{itemize}

Finally, suppose for contradiction that there exist $\varepsilon_m\to 0^+$
and boundary points $(x_m,z_m)\in\bd K$ not illuminated by
$\mathcal{L}(\varepsilon_m)$. Passing to a subsequence, assume
$(x_m,z_m)\to (x,z)\in\bd K$ and the fibers $K_{x_m}$ converge in the
Hausdorff metric to a compact convex set $G\subseteq Q_D$. Clearly
$z\in G\subseteq K_x$, and by convexity
$\sum_{b\in J}\lambda_b(x)F_b = \lim_{m\to\infty}\sum_b \lambda_b(x_m)F_b \subseteq G$,
with $G = F_b$ when $J=\{b\}$ (since $F_b\subseteq G\subseteq K_b=F_b$).
By the preceding paragraph, there exist $b\in J$ and $d\in\mathcal{L}_b$
illuminating $z$ in $G$ (if $z\in\intr G$, every direction illuminates $z$
in $G$ and $G$ admits no nonzero outward support at $z$; if $z\in\bd G$,
then $a\cdot d < 0$ for every nonzero outward support $a$ of $G$ at $z$). Moreover, because $b\in J$, $h_b$ points
strictly into $[0,1]^n$ from $x$, so $g\cdot h_b < 0$ for every nonzero
outward support $g$ of $[0,1]^n$ at $x$.

For each $m$, failure of $(\varepsilon_m h_b,d)$ at $(x_m,z_m)$ gives a
unit outward support $(g_m,a_m)$ of $K$ at $(x_m,z_m)$
($\|g_m\|_2^2+\|a_m\|_2^2=1$) with
\begin{equation}\label{e-eq:lift-fail}
\varepsilon_m\, g_m\cdot h_b + a_m\cdot d \;\ge\; 0.
\end{equation}
Pass to a subsequence $(g_m,a_m)\to(g,a)$. By Hausdorff convergence
$K_{x_m}\to G$, $a$ supports $G$ at $z$. If $a\ne 0$, then
$a\cdot d < 0$ contradicts~\eqref{e-eq:lift-fail} in the limit. Hence
$a=0$ and $\|g\|_2=1$. Since $K\subseteq [0,1]^n\times Q_D$ projects
onto $[0,1]^n$, $g$ is a nonzero outward support of $[0,1]^n$ at $x$,
forcing $g\cdot h_b < 0$. For large $m$, $g_m\cdot h_b < 0$, so
by~\eqref{e-eq:lift-fail} we must have $a_m\cdot d > 0$ (hence
$a_m\ne 0$). Any limit point $\hat a$ of $a_m/\|a_m\|_2$ is a unit
outward support of $G$ at $z$ with $\hat a\cdot d\ge 0$, again
contradicting that $d$ illuminates $z$ in $G$.
\end{proof}

\section{Unequal flat corner cuts: proof of Theorem~\ref{e-thm:cuts}}\label{e-sec:cuts}

Let $D\ge 3$, $S\subseteq V$, and $r_{v,i}\in(0,1]$ ($v\in S$,
$i\in\{1,\dots,D\}$) satisfy $r_{v,i}+r_{v^i,i}\le 1$ whenever
$v,v^i\in S$. Let $P$ be the flat-cut polytope
$P = \{x\in Q_D : \sum_{i=1}^D |x_i-v_i|/r_{v,i}\ge 1 \text{ for all } v\in S\}$,
and let $T = T_0\sqcup T_1$ be the set of vertices with all $D$
neighbors in $S$ where the strict system~\eqref{e-eq:local-sys} is
infeasible.

\begin{lemma}[Vertices of $P$, targets, and separation of $T$]\label{e-lem:cuts-geom}
\leavevmode
\begin{enumerate}
\item[\textup{(a)}] $P$ has nonempty interior (containing the cube
  center $(1/2,\dots,1/2)$), $P\cap V = V\setminus S$, and every
  extreme point (vertex) of $P$ lies on an edge of $Q_D$.
\item[\textup{(b)}] No two vertices of $T$ lie at Hamming distance $2$.
  Consequently, the neighborhoods $\{N(v) : v\in T\}$ are pairwise
  disjoint within each parity, and the subgraph induced by $T$ in $Q_D$
  is a matching (every vertex of $T$ has at most one neighbor in $T$).
\item[\textup{(c)}] For any subset $T^*\subseteq V$ having no
  distance-$2$ pair and satisfying $N(v)\subseteq S$ for every
  $v\in T^*$, setting $r_{v^i,i} := 1/(4D)$ whenever $v\in T^*$
  and setting all other radii to $1/4$ is well-defined and yields
  $T = T^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At the cube center $c=(1/2,\dots,1/2)$, every cut satisfies
$\sum_{i=1}^D \frac{1/2}{r_{v,i}} \ge D/2 \ge 3/2 > 1$, so
$c\in\intr P$. For $u\in V$, $\sum_i |u_i-v_i|/r_{v,i} = 0$ if $u=v$
and $\ge 1/r_{v,j}\ge 1$ if $u\ne v$, so $P\cap V = V\setminus S$.

To see that every extreme point $x$ of $P$ lies on an edge of $Q_D$,
suppose $x$ has at least two interior coordinates ($0<x_i,x_j<1$). If
at most one cut is tight at $x$, we can perturb $(x_i,x_j)$ in opposite
directions along a line preserving that tight cut (if any), so $x$ is
not extreme. If two distinct cuts centered at $v,v'\in S$ are tight at
$x$, then $\sum_l |x_l-v_l|\le 1$ and $\sum_l |x_l-v'_l|\le 1$, so
$\|v-v'\|_1\le 2$.
\begin{itemize}
\item If $\|v-v'\|_1 = 1$, say $v'=v^i$, then
  $1 = |x_i-v_i|+|x_i-v'_i| \le r_{v,i}+r_{v',i}\le 1$, forcing
  $|x_i-v_i|=r_{v,i}$, $|x_i-v'_i|=r_{v',i}$, and $x_l=v_l=v'_l$ for
  all $l\ne i$, so $x$ lies on the edge $vv'$.
\item If $\|v-v'\|_1 = 2$, say $v'=v^{i,j}$, then equality in the
  triangle inequality forces $|x_i-v_i|+|x_j-v_j|=1$,
  $|x_i-v'_i|+|x_j-v'_j|=1$, and $x_l=v_l=v'_l$ for all $l\notin\{i,j\}$,
  with $r_{v,i}=r_{v,j}=r_{v',i}=r_{v',j}=1$ (since $x_i,x_j\in(0,1)$).
  By $r_{v,i}+r_{v^i,i}\le 1$, neither common neighbor $v^i,v^j$ can
  belong to $S$, so both $v^i,v^j$ lie in $P$, and $x$ lies in the open
  segment joining $v^i$ and $v^j$, hence is not extreme.
\end{itemize}

(b) Suppose $v,v^{i,j}\in T$ are at distance $2$, and put $u := v^i$,
$u' := v^j$ (both in $S$). Either
$\frac{r_{u,i}}{r_{u,j}}\cdot\frac{r_{u',j}}{r_{u',i}} \ge 1$ or the
reverse inequality holds (which is the same condition at $v^{i,j}$).
Assuming the former, pick positive $w_i,w_j$ with
$w_i/r_{u,i} \le w_j/r_{u,j}$ and $w_j/r_{u',j} \le w_i/r_{u',i}$.
Setting $w_l := \eta > 0$ for all $l\notin\{i,j\}$ makes the $i$- and
$j$-rows of~\eqref{e-eq:local-sys} at $v$ strictly hold (since $D\ge 3$
adds a positive $\eta/r_{u,l}$ term), and for $\eta$ sufficiently
small all remaining rows $l\notin\{i,j\}$ hold as well (since their
right-hand sides contain $w_i/r_{v^l,i} + w_j/r_{v^l,j} > 0$). Thus
$v\notin T$, contradiction. Hence $T$ has no distance-$2$ pair. If
$v\in T$ had two distinct neighbors $v^i,v^j\in T$, then $v^i,v^j$
would be at distance $2$, impossible; thus $T$ induces a matching.

(c) Because $T^*$ has no distance-$2$ pair, a vertex $u\in S$ cannot
have $u = v^i = (v')^j$ for two distinct $v,v'\in T^*$ (if $i=j$ then
$v = u^i = v'$, while if $i\ne j$ then $v,v'$ lie at distance $2$).
Thus the assignments $r_{v^i,i}=1/(4D)$ never conflict. At $v\in T^*$, \eqref{e-eq:local-sys} reads
$4D w_i < 4\sum_{j\ne i} w_j$ for all $i$, i.e.,
$(D+1)w_i < \sum_{j=1}^D w_j$, impossible by summing over $i$. At any
$v\notin T^*$ with $N(v)\subseteq S$, every $r_{v^i,i}=1/4$, so
$w=(1,\dots,1)$ satisfies $4 < \sum_{j\ne i} 1/r_{v^i,j}$ (each term
$\ge 4$ and $D-1\ge 2$), giving $v\notin T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e-thm:cuts}(a)]
Because $P$ is a polytope, a finite set of directions illuminates $\bd P$
if and only if it illuminates every vertex (target) of $P$. By
Lemma~\ref{e-lem:cuts-geom}(a), the targets are the retained cube vertices
$V\setminus S$ together with the endpoints of the interval
$P\cap(v v^i)$ on each edge $v v^i$ (note every edge meets $P$, since
$r_{v,i}+r_{v^i,i}\le 1$). Since the target set is finite and strict
illumination is open, we may perturb any illuminating list $\mathcal{L}$
so that every direction has all coordinates nonzero, and index each
direction by the cube vertex $v\in V$ from which its signs point
inward.

Every present vertex $v\in V\setminus S$ can only be illuminated by a
direction indexed by $v$, and every edge target on $v v^i$ can only be
illuminated by index $v$ or $v^i$. Thus the set $A\subseteq V$ of
unused indices is an independent subset of $S$.

Consider an edge $v w$ ($w = v^i$) with $w\in S$, and its target $q$ at
distance $r_{w,i}$ from $w$. If $q$ is interior to the edge
($r_{w,i}<1$), the only cuts that can be tight at $q$ are those at $w$
and possibly $v$; any inward direction from $v$ strictly satisfies the
$v$-cut (if present), and strictly satisfies the $w$-cut
$\sum_l |x_l-w_l|/r_{w,l}\ge 1$ precisely when its magnitudes $w_l>0$
obey row $i$ of~\eqref{e-eq:local-sys} at $v$ (moving from $q$ in
direction $(1-2v_l)w_l$ changes $|x_i-w_i|$ by $-w_i$ and each
$|x_j-w_j|$ ($j\ne i$) by $+w_j$). If $r_{w,i}=1$, then $q = v\in P$ is
a present cube vertex, and \emph{every} row $i$ at $v$ with $r_{v^i,i}=1$
must hold simultaneously in a direction serving $v$. Note also that any
proper subset of the $D$ rows of~\eqref{e-eq:local-sys} at any $v$ is
feasible (give a skipped bit magnitude $1$ and all other bits
sufficiently small positive magnitude).

\emph{Lower bound in~\eqref{e-eq:cuts-gen}:} Given an illuminating list
$\mathcal{L}$ with unused index set $A\subseteq S$, if a retained
vertex $v\in T\setminus A$ carries only a single direction in
$\mathcal{L}$, that direction must violate some row $i$ of~\eqref{e-eq:local-sys};
the target for row $i$ must then be served by index $v^i$, forcing
$v^i\notin A$ and $r_{v^i,i}<1$ (since $r_{v^i,i}=1$ places the target
at $v$, which index $v^i$ cannot illuminate), i.e., $i\in J_v$. Thus
every $v\in T\setminus A$ with $J_v=\emptyset$ must carry at least two
directions in $\mathcal{L}$. Likewise, for any adjacent pair
$\{v,w\}\subseteq T\setminus A$ ($w=v^i$) with $v,w\in S$,
$r_{v,i}+r_{w,i}=1$, and $J_v=J_w=\{i\}$, the unique point $q$ of $P$
on edge $vw$ is the target for row $i$ at both $v$ and $w$; if both $v$
and $w$ carried only one direction, both would violate row $i$, leaving
$q$ unilluminated. Thus each such pair forces at least one duplicate
direction. By Lemma~\ref{e-lem:cuts-geom}(b), $T$ induces a matching, so
all counted extra directions occur at disjoint vertices/pairs. Hence
$|\mathcal{L}| \ge 2^D - |A| + p(A)$.

\emph{Upper bound in~\eqref{e-eq:cuts-gen}:} Fix any independent
$A\subseteq S$. Put one direction at every retained vertex outside $T$,
solving all its existing rows (a proper subset if any neighbor is
outside $S$, or the full feasible system if $N(v)\subseteq S$). Put two
directions at each $v\in T\setminus A$ with $J_v=\emptyset$, and put
two directions at one endpoint of each penalty pair $\{v,w\}$: to see
two directions suffice at any $v\in T$, observe that $v$ cannot have
$r_{v^i,i}=1$ for all $i$ (else $w=(1,\dots,1)$ would solve all $D$
rows since $D\ge 3$); pick $i_0$ with $r_{v^{i_0},i_0}<1$, let the
first copy skip row $i_0$ (hence satisfying all rows forced at $v$
itself), and let the second copy skip a different row $i_1\ne i_0$
(covering the target of row $i_0$). For each remaining $v\in T\setminus A$,
pick one row $i\in J_v$ to skip and solve all other rows, ensuring on
each adjacent singleton pair in $T\setminus A$ (a matching, with at
least one endpoint having $|J|\ge 2$ since penalty pairs were handled)
not to skip their shared bit at both endpoints. Every present vertex
and every edge target is then illuminated, using $2^D - |A| + p(A)$
directions.

Finally, if $S$ is independent, then $T\cap S=\emptyset$, every $v\in T$
has $N(v)\subseteq S$, and these neighborhoods are pairwise disjoint by
Lemma~\ref{e-lem:cuts-geom}(b). Taking $A=S$ gives $|A|-p(A)=|S|-|T|$,
and removing any vertex from $A$ reduces $|A|$ by $1$ while removing at
most one penalty from $p(A)$, proving $I(P)=2^D-|S|+|T|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e-thm:cuts}(b)]
Now assume $S=V$ and $0<r_{v,i}<1/2$ for all $v,i$. Then no singleton
edge contacts or $r=1$ cuts exist, so for any independent $A\subseteq V$,
$p(A)$ is simply the number of $v\in T\setminus A$ with $N(v)\subseteq A$.
Equivalently, restoring one neighbor of each such $v$ (decreasing $|A|$
by at most $1$ per penalty) shows that $I(P) = 2N - \max |A|$ over all
independent $A\subseteq V$ such that every $v\in T$ has at least one
neighbor outside $A$ (call such $A$ \emph{admissible}).

Omitting the entire even parity and restoring one even neighbor per
$v\in T_1$ gives an admissible set of size $N - |T_1|$, so
$I(P)\le N + |T_1|$; interchanging parities gives $I(P)\le N + |T_0|$,
proving $I(P)\le N + \min(|T_0|,|T_1|)$.

For the matching lower bound, let $A\subseteq V$ be any admissible
independent set. By relabeling parities if needed, assume its odd part
$U := A\cap V_{\mathrm{odd}}$ is no larger than its even part, and set
$R := N(U)\subseteq V_{\mathrm{even}}$, $a := |U|/N$, $b := |R|/N$,
and $\Delta := |R| - |U|$. By independence, $R\cap A = \emptyset$, and
since $Q_D$ has a perfect matching, $|A|\le N$, whence $a\le 1/2$. We
first prove the expansion inequality
\begin{equation}\label{e-eq:cube-exp}
\Delta \;\ge\; \frac{2(D-1)}{D^2}\,|R|.
\end{equation}
Let $M$ be the adjacency averaging operator on $\{0,1\}^D$:
$(M f)(x) = \frac{1}{D}\sum_{i=1}^D f(x^i)$. Its orthogonal eigenbasis
consists of the parity characters $\chi_I(x) := (-1)^{\sum_{i\in I} x_i}$
($I\subseteq\{1,\dots,D\}$), with eigenvalue $1 - 2|I|/D$. Any
function supported on one parity with mean $0$ on that parity is
orthogonal to both $\chi_\emptyset$ (constant) and $\chi_{\{1,\dots,D\}}$
(full parity), so on the subspace orthogonal to
$\operatorname{span}\{\chi_\emptyset,\chi_{\{1,\dots,D\}}\}$ the
operator norm of $M$ is $1 - 2/D$. For a uniform odd vertex $X$ and a
uniform neighbor $Y$ of $X$, taking $f = \mathbf{1}_U - a$ on
$V_{\mathrm{odd}}$ (zero on $V_{\mathrm{even}}$) and
$g = \mathbf{1}_{V_{\mathrm{even}}\setminus R} - (1-b)$ on
$V_{\mathrm{even}}$ (zero on $V_{\mathrm{odd}}$) gives
$\E[f(X)g(Y)] = -a(1-b)$ (since $X\in U\implies Y\in R$), while
$|\E[f(X)g(Y)]| \le (1-2/D)\sqrt{a(1-a)b(1-b)}$ (the factor $1/2$ from
restricting to one parity cancels on both sides). Squaring and
canceling $a(1-b)$ (if $a=0$ or $b=1$, \eqref{e-eq:cube-exp} is trivial)
gives $a(1-b) \le (1-2/D)^2(1-a)b$, which rearranges to
\[
b - a \;\ge\; \frac{4(D-1)}{D^2}\,b(1-a) \;\ge\; \frac{2(D-1)}{D^2}\,b
\]
using $1-a\ge 1/2$, proving~\eqref{e-eq:cube-exp}.

Next, for each $v\in T_1$ let $l_v := |N(v)\cap R|$. Notice that if
$l_v > 0$, then $l_v\ge 2$: if $v\in U$ then $l_v=D\ge 3$; otherwise
$v$ shares a neighbor in $R$ with some $u\in U$, so $d(u,v)=2$ and
their second common neighbor also belongs to $R$. Now count the $D\Delta$
edges between $R$ and $V_{\mathrm{odd}}\setminus U$. For each $v\in T_1$
with $0 < l_v < D$, there are $l_v$ such edges directly to $v$, plus
for each of its $l_v$ neighbors $r\in N(v)\cap R$ and each of its
$D-l_v$ neighbors $r'\in N(v)\setminus R$, the fourth vertex $w$ of the
square $v-r-w-r'$ is an odd vertex adjacent to $r'\notin R$, hence
$w\notin U$; thus $rw$ is an edge from $R$ to $V_{\mathrm{odd}}\setminus U$.
For fixed $v$, these $l_v + l_v(D-l_v) = l_v(D-l_v+1)$ edges are
distinct (each $rw$ determines $r\in N(v)$ and the bit $r\oplus w = v\oplus r'$).
For distinct $v\in T_1$, their neighborhoods $N(v)$ are disjoint by
Lemma~\ref{e-lem:cuts-geom}(b), so the even endpoints $r\in N(v)\cap R$
are disjoint. Therefore
\[
D\Delta
\;\ge\; \sum_{\substack{v\in T_1\\ 0<l_v<D}} l_v(D-l_v+1)
\;\ge\; \frac{2(D-1)}{D-2}\sum_{\substack{v\in T_1\\ l_v>0}} (D - l_v),
\]
because for integers $2\le l\le D-1$,
$\frac{l(D-l+1)}{D-l} = l + \frac{l}{D-l} \ge 2 + \frac{2}{D-2} = \frac{2(D-1)}{D-2}$
(and $l_v=D$ contributes $0$ on the right). Let $C := |\{v\in T_1 : l_v>0\}|$.
Since $\sum_{v\in T_1} l_v \le |R|$ by disjointness of $N(v)$,
\[
D C \;=\; \sum_{\substack{v\in T_1\\ l_v>0}} l_v + \sum_{\substack{v\in T_1\\ l_v>0}}(D-l_v)
\;\le\; |R| + \frac{D-2}{2(D-1)}\,D\Delta
\;\le\; \frac{D^2}{2(D-1)}\,\Delta + \frac{D(D-2)}{2(D-1)}\,\Delta
\;=\; D\Delta,
\]
using~\eqref{e-eq:cube-exp}. Thus $C\le \Delta = |R|-|U|$. Every
$v\in T_1$ with $l_v=0$ requires a retained even neighbor outside $R$
by admissibility, and these $|T_1|-C$ neighbors are distinct by
disjointness of $N(v)$. Hence the number of retained vertices satisfies
\[
2N - |A|
\;\ge\; (N - |U|) + |R| + (|T_1| - C)
\;=\; N + |T_1| + (\Delta - C)
\;\ge\; N + |T_1| \;\ge\; N + \min(|T_0|,|T_1|),
\]
establishing~\eqref{e-eq:cuts-all}.

Finally, dropping the last bit gives a bijection between subsets of
$V_{\mathrm{even}}$ (or $V_{\mathrm{odd}}$) of pairwise Hamming
distance $\ge 4$ and subsets of $\{0,1\}^{D-1}$ of pairwise distance
$\ge 3$, so $\max|T_0| = \max|T_1| = A(D-1,3)$. Since cross-parity
distances are odd, $T_0$ and $T_1$ can be chosen independently without
creating any distance-$2$ pair, so Lemma~\ref{e-lem:cuts-geom}(c) attains
every integer in $[N,\, N + A(D-1,3)]$.
\end{proof}

\section{Coding bounds and uniform asymptotics: proof of Theorem~\ref{e-thm:coding}}\label{e-sec:coding}

\subsection{Admissibility, covering upper bound, and small-set matching}

Let $D\ge 3$ and $N=2^{D-1}$. For any $S\subseteq V$, partitioning $S$
by parity gives $a = \alpha(S)\ge \lceil |S|/2\rceil$, while $Q_D$ has
a perfect matching, giving $a\le N$; hence $0\le a\le N$ and
$a\le h\le 2a$. Conversely, taking $a$ matching edges along the last
bit and choosing the odd vertex of all $a$ edges plus the even vertex
of $h-a$ of them achieves $|S|=h$ and $\alpha(S)=a$. Also, as noted in
Section~\ref{e-sec:open}, every open-edge body $F\subseteq Q_D$ obeys
$I(F)\ge 2N-a$.

\begin{lemma}[Covering and small-set upper bounds]\label{e-lem:upper-code}
Let $F\subseteq Q_D$ ($D\ge 3$) meet every open edge, and let
$U\subseteq S$ be any independent set of missing vertices of size
$a := |U|$.
\begin{enumerate}
\item[\textup{(a)}] $I(F) \;\le\; 2N - a + \bigl\lfloor a\,K(D-1,1)/N\bigr\rfloor$.
\item[\textup{(b)}] If $a < \lfloor (D+1)^2/4\rfloor$, then
  $I(F) \;\le\; 2N - a + \lfloor a/D\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal{C}\subseteq\{0,1\}^{D-1}$ be a radius-$1$ covering
of size $K(D-1,1)$. Lift $\mathcal{C}$ to
$\widetilde{\mathcal{C}} := \mathcal{C}\times\{0,1\}\subseteq\{0,1\}^D$.
Every $v=(x,b)\in\{0,1\}^D$ has a neighbor in $\widetilde{\mathcal{C}}$:
if $x\in\mathcal{C}$ then $(x,1-b)\in\widetilde{\mathcal{C}}$, while if
$x\notin\mathcal{C}$ then $x$ has a neighbor $x'\in\mathcal{C}$ and
$(x',b)\in\widetilde{\mathcal{C}}$. Translating $\widetilde{\mathcal{C}}$
by a uniform random word $w\in\{0,1\}^D$ hits each $u\in U$ with
probability $|\widetilde{\mathcal{C}}|/2^D = K(D-1,1)/N$, so some
translate $\widetilde{\mathcal{C}}\oplus w$ intersects $U$ in at most
$\lfloor a\,K(D-1,1)/N\rfloor$ vertices. Removing those vertices from
$U$ yields an independent subset $A\subseteq U$ such that every vertex
in $V\setminus A$ has a neighbor in
$\widetilde{\mathcal{C}}\oplus w \subseteq V\setminus A$. Applying
Theorem~\ref{e-thm:open-lift} ($n=0$) gives~(a).

(b) Let $H := \{v\in V\setminus U : N(v)\subseteq U\}$ be the set of
vertices all of whose $D$ neighbors lie in $U$, and put $t := |H|$.
Distinct vertices of $H$ cannot be adjacent (since $H\cap U=\emptyset$
and $N(H)\subseteq U$), so any two distinct vertices of $H$ have
Hamming distance at least $2$ and therefore share at most $2$ neighbors
in $U$. For any $s\le t$ vertices of $H$,
subtracting all pairwise intersections gives
$a \ge sD - 2\binom{s}{2} = s(D+1-s)$. Taking $s := \lfloor D/2\rfloor + 1$
gives $s(D+1-s) = \lfloor (D+1)^2/4\rfloor > a$, forcing
$t \le \lfloor D/2\rfloor$.

Form the graph $\Gamma$ on $H$ joining $v,v'\in H$ iff
$N(v)\cap N(v')\ne\emptyset$, and let $\mu$ be the size of a maximum
matching in $\Gamma$, leaving $b := t - 2\mu$ unmatched vertices (an
independent set in $\Gamma$). Among the $2\mu$ matched vertices there
are at most $\binom{2\mu}{2} = \mu(2\mu-1)$ edges. For each matching
edge $xy$, if $b=0$ it has $0$ edges to unmatched vertices; if $b=1$ it
has at most $2$ edges to the unique unmatched vertex; if $b\ge 2$ it
has at most $b$ edges to the $b$ unmatched vertices (for if $x$ and $y$
both had unmatched neighbors, they could not attach to two distinct
unmatched vertices without augmenting the matching, leaving at most $2\le b$
edges). In every case, $|E(\Gamma)| \le \mu t$ (checking:
$\mu(2\mu-1)+2\mu = \mu t$ for $b=1$, and
$\mu(2\mu-1)+\mu b = \mu(t-1) \le \mu t$ for $b\ge 2$).

Now restore one common neighbor in $U$ for each of the $\mu$ matched
pairs and one neighbor in $U$ for each of the $b = t-2\mu$ unmatched
vertices, restoring at most $\mu + b = t-\mu$ vertices total. Every
vertex of $H$ now has a retained neighbor, and every restored vertex
has all its neighbors outside $U$ by independence of $U$, so
Theorem~\ref{e-thm:open-lift} applies. Finally, since $2t\le D$,
\[
a \;\ge\; tD - 2|E(\Gamma)| \;\ge\; tD - 2\mu t
\;=\; D(t-\mu) + \mu(D - 2t) \;\ge\; D(t-\mu),
\]
so $t-\mu \le \lfloor a/D\rfloor$.
\end{proof}

\subsection{Joint lower-bound construction}

\begin{lemma}[Joint lower bound for prescribed $(h,a)$]\label{e-lem:lower-code}
For every $D\ge 3$ and every admissible pair $(h,a)$,
\[
M_D(h,a) \;\ge\; 2N - a + \min\bigl(\lfloor a/D\rfloor,\, A(D-1,3)\bigr),
\]
attained by a flat-cut polytope containing every edge midpoint and
meeting every edge in a segment of positive length.
\end{lemma}

\begin{proof}
Put $q := \min(\lfloor a/D\rfloor, A(D-1,3))$. Choose $q$ words in
$\{0,1\}^{D-1}$ at pairwise Hamming distance $\ge 3$; their closed
radius-$1$ balls $B_1(c_1),\dots,B_1(c_q)\subseteq\{0,1\}^{D-1}$ are
pairwise disjoint, each of size $D$. Enlarge $\bigsqcup_{r=1}^q B_1(c_r)$
arbitrarily to a subset $U_0\subseteq\{0,1\}^{D-1}$ of size $a$.

Over each $x\in U_0$, consider the matching pair
$\{(x,0),(x,1)\}\subset V$; put its odd-parity vertex into $S$, and
also put its even-parity vertex into $S$ for $h-a$ arbitrary choices of
$x\in U_0$ (leave all vertices outside $U_0\times\{0,1\}$ present in
$P$). Then $|S|=h$ and $\alpha(S)=a$ (the $a$ odd vertices form an
independent set, and each of the $a$ pairs can contribute at most one
vertex to any independent subset of $S$).

For each ball $B_1(c_r)$ ($r=1,\dots,q$), mark the \emph{even} lift
$v_r\in V_{\mathrm{even}}$ of $c_r$; all $D$ neighbors of $v_r$ are odd
lifts over $B_1(c_r)$, hence belong to $S$. If $B_1(c_r)\times\{0,1\}\subseteq S$,
also mark the \emph{odd} lift $v'_r$ of $c_r$ (whose $D$ neighbors are
all even lifts over $B_1(c_r)$, also in $S$). Let $T^*$ be the set of
marked vertices. No two vertices of $T^*$ lie at distance $2$: within
one ball, $v_r$ and $v'_r$ are adjacent (distance $1$); across distinct
balls, $d(c_r,c_{r'})\ge 3$. Construct the flat-cut polytope $P$ via
Lemma~\ref{e-lem:cuts-geom}(c) (all radii $1/4$, except $r_{v^i,i}=1/(4D)$
for $v\in T^*$). Clearly $P$ contains every edge midpoint and meets
every edge in a segment of length at least $1/2$.

Apply Theorem~\ref{e-thm:cuts}(a) (noting all radii are $\le 1/4 < 1/2$,
so no $r=1$ or singleton penalty pairs occur). For any independent
$A\subseteq S$, each pair over $x\in U_0\setminus\bigsqcup B_1(c_r)$
contributes at most $1$ to $|A|$. Over each ball $B_1(c_r)$, $|A|$
contains at most $D$ vertices (at most one per pair). If $A$ contains
all $D$ vertices over $B_1(c_r)$, then by independence of $A$ along
edges of the connected star $B_1(c_r)$, all $D$ chosen vertices must
have the same parity. If some pair over $B_1(c_r)$ has only its odd
vertex in $S$, that forced parity is odd, so all $D$ neighbors of the
marked even vertex $v_r\in T^*$ belong to $A$ (contributing $1$ to
$p(A)$); if all $2D$ vertices over $B_1(c_r)$ lie in $S$, then
whichever parity $A$ selects, the opposite-parity marked lift ($v_r$ or
$v'_r$) has all $D$ neighbors in $A$, again contributing $1$ to $p(A)$.
Thus each of the $q$ disjoint balls contributes at most $D-1$ to
$|A|-p(A)$, giving $|A|-p(A) \le (a-qD) + q(D-1) = a - q$, whence
$I(P) \ge 2N - a + q$. Equality holds here. If $A$ consists of the $a$ odd vertices of $S$, then the
vertices counted by $p(A)$ are exactly the $q$ marked even vertices, so $|A|-p(A)=a-q$.
\end{proof}

\subsection{The binary density limits and completion of Theorem~\ref{e-thm:coding}}

\begin{proposition}[Binary unit-sphere packing and covering density limits]\label{e-prop:kp}
As $n\to\infty$,
\[
\lim_{n\to\infty} \frac{(n+1)\,A(n,3)}{2^n} \;=\; 1,
\qquad\qquad
\lim_{n\to\infty} \frac{(n+1)\,K(n,1)}{2^n} \;=\; 1.
\]
\end{proposition}

\begin{proof}
Define the \emph{density} of a code $C\subseteq\{0,1\}^n$ by
$\rho(C) := |C|(n+1)/2^n$. Clearly $\rho(C)\le 1$ for every distance-$3$
packing and $\rho(C)\ge 1$ for every radius-$1$ covering. Fix an
arbitrary $\varepsilon\in(0,1/4)$. Because $\log_2 3$ is irrational,
its integer multiples are dense modulo $1$, so we may pick large
integers $s,b\ge 1$ such that $Q := 2^s$ and $R := 3^b$ satisfy
$1 < R/Q < 1+\varepsilon$ and $(Q-1)/(R-1) > 1-\varepsilon$ (for
packing), or $1-\varepsilon < R/Q < 1$ and $(Q-1)/(R-1) < 1+\varepsilon$
(for covering). In each case it suffices to take $R/Q$ close enough to $1$ and $Q$ large.

For each integer $j\ge 1$, put $B_j := (R^j-1)/(R-1)$. The $R$-ary
Hamming code $\mathcal{H}_j\subseteq\F_R^{B_j}$ (kernel of a $j\times B_j$
matrix over $\F_R$ with one column per $1$-dimensional subspace of
$\F_R^j$) is a perfect distance-$3$ code of fraction $R^{-j}$: every
word in $\F_R^{B_j}$ lies within Hamming distance $1$ of a unique
codeword. Choose a map $\phi:\F_Q\to\F_R$ that is injective (packing,
$Q<R$) or surjective (covering, $Q>R$), apply $\phi$ coordinatewise to
get $\Phi:\F_Q^{B_j}\to\F_R^{B_j}$, and pull back a translate
$\mathcal{H}_j + w$ ($w\in\F_R^{B_j}$). Averaging over uniform $w$,
some translate gives $C^{(Q)}_j := \Phi^{-1}(\mathcal{H}_j+w)$ of
fraction $\ge R^{-j}$ (packing, preserving minimum distance $\ge 3$) or
$\le R^{-j}$ (covering, since any single-symbol correction in $\F_R$
lifts via surjective $\phi$).

Next, identify $\F_Q$ with $\F_2^s$, label the $Q-1$ coordinates of
$\{0,1\}^{Q-1}$ by all nonzero vectors $\ell_1,\dots,\ell_{Q-1}\in\F_2^s$,
and consider the linear surjection
$\psi:\{0,1\}^{Q-1}\to\F_2^s$, $u\mapsto \sum_{r=1}^{Q-1} u_r \ell_r$.
All fibers of $\psi$ have equal size $2^{Q-1-s}$, any target syndrome
change is achieved by flipping one bit, and flipping $1$ or $2$ bits
always changes the syndrome ($\ell_r\ne 0$ and $\ell_r+\ell_{r'}\ne 0$).
Applying $\psi$ blockwise to $B_j$ blocks of length $Q-1$ pulls back
$C^{(Q)}_j$ to a binary packing (distance $\ge 3$) or covering (radius
$1$) of length $L_j - 1$, where $L_j := 1 + (Q-1)B_j$, with the same
word fraction $\ge R^{-j}$ (packing) or $\le R^{-j}$ (covering). Its
density compares to
\[
\frac{L_j}{R^j} \;=\; \frac{Q-1}{R-1} + \frac{R-Q}{R-1}\,R^{-j},
\]
which lies between $1$ and $(Q-1)/(R-1)$ for all $j\ge 1$.

Now observe the exact density-preserving \emph{doubling operation}:
given a binary packing or covering $C\subseteq\{0,1\}^d$, set
\[
C' \;:=\; \bigl\{(x,y,c)\in\{0,1\}^{2d+1} : x\oplus y\in C,\; \mathrm{parity}(x)\oplus c = 0\bigr\}.
\]
Then $|C'| = 2^d|C|$, so the word fraction halves while the length $+1$
doubles ($2d+2 = 2(d+1)$), leaving the density unchanged. Covering
lifts because flipping one bit of $x$ or $y$ changes $x\oplus y$ in
that bit with the choice of toggling $\mathrm{parity}(x)$ or not, and
flipping $c$ toggles only the parity check. Packing lifts because
changing $1$ or $2$ bits of $(x,y,c)$ can preserve $x\oplus y$ only by
flipping $c$ alone or flipping identical coordinates in $x$ and $y$,
both of which violate the parity check.

Finally, $L_1/Q = 1$ and $L_{j+1} = R L_j + (Q-R)$. In the packing case
($R>Q$), $L_j/Q^j$ increases strictly to $\infty$ with successive
ratios $L_{j+1}/(Q L_j) < R/Q$; write $n+1 = 2^e u$ with $u\in[1,2)$
and take the first $j$ with $L_j/Q^j\ge u$, so
$u\le L_j/Q^j < u(R/Q)$. Since $j$ is bounded depending only on $Q,R$,
for all sufficiently large $n$ we have $e\ge sj$; doubling $e-sj$ times
produces a packing of length $M-1\ge n$ with
$M = 2^{e-sj}L_j \in [n+1,\, (n+1)R/Q)$ and density $\ge (Q-1)/(R-1)$.
Fixing the most frequent suffix of length $(M-1)-n$ and deleting it
produces a packing of length $n$ whose word fraction does not decrease,
hence of density at least $\frac{n+1}{M}\cdot\frac{Q-1}{R-1} > \frac{Q}{R}\cdot\frac{Q-1}{R-1} > (1-\varepsilon)^2$.

In the covering case ($R<Q$), $L_j/Q^j$ decreases strictly to $0$ with
successive ratios $> R/Q$; write $n+1 = 2^e u$ with $u\in(1/2,1]$ and
take the first $j$ with $L_j/Q^j\le u$, so $u(R/Q) < L_j/Q^j \le u$.
For large $n$, doubling $e-sj$ times yields a covering of length
$M-1\le n$ with $M\in((n+1)R/Q,\, n+1]$ and density $\le (Q-1)/(R-1)$.
Appending arbitrary suffixes of length $n-(M-1)$ yields a covering of
length $n$ of identical word fraction, hence density at most
$\frac{n+1}{M}\cdot\frac{Q-1}{R-1} < \frac{Q}{R}\cdot\frac{Q-1}{R-1} < \frac{1+\varepsilon}{1-\varepsilon}$.
Since $\varepsilon>0$ is arbitrary, both limits equal $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e-thm:coding}]
Part~(a) combines Lemmas~\ref{e-lem:upper-code}(a) and~\ref{e-lem:lower-code}.
For~(b), when $D=2^k$, the binary Hamming code of length $D-1$ (words
whose occupied nonzero $k$-bit coordinate labels sum to $0$ in $\F_2^k$)
is a perfect code, so $A(D-1,3) = K(D-1,1) = N/D$, and both sides
of~\eqref{e-eq:coding-sandwich} equal $\lfloor a/D\rfloor$. When
$a < \lfloor (D+1)^2/4\rfloor$, Lemma~\ref{e-lem:upper-code}(b) gives the
upper bound $\lfloor a/D\rfloor$; for the lower bound, the zero word
together with $\lfloor (D-1)/3\rfloor$ words supported on disjoint
triples in $\{0,1\}^{D-1}$ yields
$A(D-1,3) \ge 1 + \lfloor (D-1)/3\rfloor = \lfloor (D+2)/3\rfloor \ge \lfloor a/D\rfloor$
(check: for $D=3$, $a\le 3$ gives $\lfloor a/3\rfloor\le 1 = \lfloor 5/3\rfloor$;
for $D\ge 4$, $a/D < (D+2)/4 \le (D+2)/3$). Thus the lower bound
in~\eqref{e-eq:coding-sandwich} matches the upper bound of
Lemma~\ref{e-lem:upper-code}\textup{(b)}, giving
$M_D(h,a) = 2N - a + \lfloor a/D\rfloor$.

For~(c), when $a < \lfloor (D+1)^2/4\rfloor$ the correction is
\emph{exact} by~(b). When $a \ge \lfloor (D+1)^2/4\rfloor$, we have
$f = \lfloor a/D\rfloor \ge \lfloor D/4\rfloor \to \infty$ uniformly
and $f\le N/D$. By Proposition~\ref{e-prop:kp}, both $A(D-1,3)$ and
$K(D-1,1)$ equal $(1+o(1))N/D$, so dividing~\eqref{e-eq:coding-sandwich}
by $f$ yields $1-o(1) \le (M_D(h,a)-(2N-a))/f \le 1+o(1)$ uniformly in
$a$.

For~(d), prescribing $a$ alone maximizes over $h\in[a,2a]$, leaving
both bounds identical. Prescribing $h$ alone allows $a\ge a_0 := \lceil h/2\rceil$:
the lower bound comes from $M_D(h,a_0)$, while in Lemma~\ref{e-lem:upper-code}
any body with $|S|=h$ has $\alpha(S)\ge a_0$, so we may pick an
independent subset $U\subseteq S$ of size \emph{exactly} $a_0$ (neither
part of Lemma~\ref{e-lem:upper-code} requires $U$ to be maximum),
yielding the identical upper bounds with $a_0$ in place of $a$.
Finally, taking $h=2N, a=N$ (all absent) or $h=N, a=N$ (one full parity
absent) gives $N+(1+o(1))N/D$ and exact $N+N/D$ for $D=2^k$.
\end{proof}

\section{Perfect codes and exact maxima in dimensions $3$ and $7$ (Theorem~\ref{e-thm:perfect})}\label{e-sec:perfect}

Let $D = 2^k - 1$ ($k\ge 2$), $N = 2^{D-1}$, and $m := D+1 = 2^k$. Let
$F\subseteq Q_D$ meet every open edge with $V_{\mathrm{odd}}\subseteq S$
(all odd vertices absent). For each $v\in V$ with $N(v)\subseteq S$,
recall the local system~\eqref{e-eq:local-sys} using the nearest open-edge
distances $r_{v^i,j}\in(0,1)$ of $F$. Define $\widehat T\subseteq V$ to consist
of all even vertices failing~\eqref{e-eq:local-sys} together with all odd
vertices failing~\eqref{e-eq:local-sys} whose $D$ incident edges all meet
$F$ in singletons (note that if an odd vertex $v$ has a singleton
contact on every incident edge, then none of its even neighbors can lie
in $F$, so $N(v)\subseteq S$ automatically). Write $\widehat T = \widehat T_0\sqcup \widehat T_1$ for its even and odd parts. This set is
defined by the contacts of $F$. The hat distinguishes it from the set in Section~\ref{e-sec:cuts}, which belongs to
a flat-cut polytope.

\begin{lemma}[Perfect-code illumination bound]\label{e-lem:perf-bound}
No two vertices of $\widehat T$ lie at Hamming distance $2$, so
$|\widehat T_0|\le N/m$ and $|\widehat T_1|\le N/m$. Moreover, for any binary perfect
code $P = R\sqcup C\subseteq\{0,1\}^D$ (whose $2N/m$ closed radius-$1$
balls partition $Q_D$, with even part $R$ and odd part $C$),
\begin{equation}\label{e-eq:perf-code}
I(F) \;\le\; N + \frac{N}{m} + |P\cap \widehat T|.
\end{equation}
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{e-lem:cuts-geom}(b) depends only on the
inequality $r_{u,i}r_{u',j}\ge r_{u,j}r_{u',i}$ (or its reverse) and
hence also shows that $\widehat T$ has no distance-$2$ pair. For each parity part $\widehat T_\epsilon$ ($\epsilon\in\{0,1\}$), we
double-count distance-$2$ pairs between $\widehat T_\epsilon$ and
$V_\epsilon\setminus \widehat T_\epsilon$: each $v\in \widehat T_\epsilon$ has
$\binom{D}{2} = D(D-1)/2$ vertices of $V_\epsilon\setminus \widehat T_\epsilon$
at distance $2$, while each $w\in V_\epsilon\setminus \widehat T_\epsilon$ has
at most $(D-1)/2$ vertices of $\widehat T_\epsilon$ at distance $2$ (since any
two such flip disjoint coordinate pairs out of the odd number $D$ of
bits). Thus $|\widehat T_\epsilon|\,D(D-1)/2 \le (N-|\widehat T_\epsilon|)(D-1)/2$,
giving $|\widehat T_\epsilon| \le N/(D+1) = N/m$.

Now let $P = R\sqcup C$ be a binary perfect code. Counting both parities
in the partition of $Q_D$ gives $|R|+D|C| = |C|+D|R| = N$, whence
$|R|=|C|=N/m$. Construct a list $\mathcal{L}$ of $N + N/m + |P\cap \widehat T|$
inward directions indexed by $V_{\mathrm{even}}\cup C$ (with duplicates
only at $P\cap \widehat T$) as follows:
\begin{itemize}
\item At each $x\in R$: if $x\notin \widehat T$, take one direction solving~\eqref{e-eq:local-sys};
  if $x\in \widehat T$, take two directions solving two different $(D-1)$-row
  subsystems of~\eqref{e-eq:local-sys}. As in Lemma~\ref{e-lem:stars}, this
  fixed choice illuminates the entire compact contact $F\cap(x x^i)$ on
  every edge incident to $x$ (preference $x$ is served directly;
  preference $y=x^i$ has $p_i=1/r_{y,i}$ and $p_j\ge 1/r_{y,j}$, so row
  $i$ of~\eqref{e-eq:local-sys} guarantees~\eqref{e-eq:neighbor-test};
  zero-loss supports are served because $y\in V_{\mathrm{odd}}$ is
  absent).
\item At each $x\in C$: we need only illuminate singleton edge contacts
  with two preferences incident to $x$. If $x\notin \widehat T$, either at least
  one incident edge is not a singleton (leaving a proper subset of rows
  of~\eqref{e-eq:local-sys}, which is feasible with one direction) or all
  $D$ edges are singletons and~\eqref{e-eq:local-sys} itself is feasible
  with one direction; if $x\in \widehat T$, use two directions skipping two
  different rows.
\item At each $x\in V_{\mathrm{even}}\setminus R$: since $P$ is a
  perfect code, $x$ has a unique neighbor in $C$; give $x$ magnitude
  $1$ in the bit toward that neighbor in $C$, and a common small
  magnitude $\delta > 0$ in all other bits.
\end{itemize}

To verify $\mathcal{L}$ illuminates $\bd F$ for all sufficiently small
$\delta > 0$, let $z\in\bd F$. If $z$ has no positive-loss preference,
every minimal cube face of $z$ contains a present vertex or an even
vertex (retained in $\mathcal{L}$), serving all zero-loss supports. If
$z$ has a unique positive-loss preference that is retained
($V_{\mathrm{even}}\cup C$), its own direction works. If $z$ has two
positive-loss preferences, they are an even vertex $x$ and an odd
vertex $y$: if $x\in R$ or $y\in C$, the fixed directions at $x$ or $y$
illuminate the edge $xy$; otherwise $x\notin R$ and $y\notin C$, so
$x$'s unit bit points toward $C$ (not toward $y$) and its adverse bit
toward $y$ has magnitude $\delta$, which satisfies~\eqref{e-eq:neighbor-test}
for $\delta$ smaller than all finitely many singleton distances $r_{y,k}$.
Finally, suppose $z$ has an omitted odd preference $y\in V_{\mathrm{odd}}\setminus C$.
Let $y^i\in R$ be the unique neighbor of $y$ in $R$. For every $j\ne i$,
the even neighbor $y^j$ lies outside $R$ (since $y$'s only neighbor in
$R$ is $y^i$), so $y^j$ has magnitude $\delta$ toward $y$ and magnitude
$1$ toward $C$. If $|z_j-y_j| > \delta$ for some $j\ne i$, then $y^j$
illuminates $z$ (since $\delta p_j < 1$ and bit $j$ is interior, also
handling zero-loss supports and a possible second preference $y^j$).
Otherwise $|z_j-y_j|\le\delta$ for all $j\ne i$, so $z$ approaches the
compact edge contact $F\cap(y y^i)$ as $\delta\to 0$; by openness of
strict illumination, the fixed direction(s) at $y^i\in R$ illuminate
all such $z$ for all sufficiently small $\delta > 0$.
\end{proof}

\begin{lemma}[Disjoint perfect code in $\F_2^7$]\label{e-lem:f27}
Let $E := \{v\in\F_2^7 : \mathrm{wt}(v) \text{ is even}\}$ be the
$6$-dimensional even subspace of $\F_2^7$, and let $X,Y\subseteq E$
each have pairwise Hamming distance at least $4$. Then there exist a
$3$-dimensional subspace $W\subseteq E$ whose $7$ nonzero vectors all
have weight $4$ and a vector $b\in E$ such that the coset $W+b$ is
disjoint from $X\cup Y$.
\end{lemma}

\begin{proof}
We establish three structural facts for families $Z\subseteq E$ of
minimum distance $\ge 4$ (so pairwise distances lie in $\{4,6\}$):
\begin{enumerate}
\item \emph{Pairwise distance $4$:} If every two distinct elements of
  $Z$ are at distance $4$, then $Z$ lies in a coset of a
  $3$-dimensional subspace $V\subseteq E$ whose nonzero vectors all
  have weight $4$. Indeed, translate one element of $Z$ to $0$; all
  other elements have weight $4$ and pairwise overlap $2$, so they are
  mutually orthogonal (including self-orthogonal) under the $\F_2^7$
  dot product. Since $\mathrm{wt}(u+w) = \mathrm{wt}(u)+\mathrm{wt}(w)-2|u\cap w|\equiv 0\pmod 4$
  for orthogonal weight-$4$ words, every nonzero vector in
  $\operatorname{span}(Z)$ has weight $4$, and
  $V_0 := \operatorname{span}(Z)\subseteq V_0^\perp$ forces
  $2\dim V_0 \le 7$, so $\dim V_0\le 3$. Any such subspace of dimension
  $<3$ extends to dimension $3$: from $0$ pick any weight-$4$ word;
  from one weight-$4$ word pick another overlapping it in $2$ bits;
  from two weight-$4$ words $u,w$ overlapping in $2$ bits, the $7$
  coordinates partition into three disjoint pairs ($u\cap w$,
  $u\setminus w$, $w\setminus u$) plus one leftover coordinate outside
  $u\cup w$, and taking one bit from each pair plus the leftover bit
  gives a third independent orthogonal weight-$4$ generator.
\item \emph{Distance-$6$ pair when $|Z|\ge 5$:} If $|Z|\ge 5$ and $Z$
  contains a distance-$6$ pair, then $|Z|\le 6$ and deleting one word
  leaves a pairwise-distance-$4$ family (its \emph{core}). Indeed,
  translate and permute coordinates so that the distance-$6$ pair becomes $0$ and $e_0 := \{1,2,3,4,5,6\}$.
  Every remaining word $w\in Z$ must have weight $4$ and contain bit
  $7$ (weight $6$ or weight $4$ inside $\{1,\dots,6\}$ gives distance
  $2$ to $e_0$). Removing bit $7$ yields $r := |Z|-2 \ge 3$ triples in
  $\{1,\dots,6\}$ with pairwise intersection $\le 1$. No two triples
  can be disjoint (else any third triple could meet each in at most $1$
  point, giving size $\le 2$). Each point of $\{1,\dots,6\}$ lies in at
  most $2$ triples (else three disjoint pairs would sit inside $5$
  points). Thus $3r\le 6\cdot 2 = 12$, so $r\le 4$ ($|Z|\le 6$), and
  deleting $e_0$ leaves $0$ plus $r$ weight-$4$ words whose triples
  intersect pairwise in exactly $1$ point, giving pairwise distance $4$.
\item \emph{Coset compression of a core:} If $|Z|\ge 5$ has an
  exceptional word outside its core $C$ (so $|C|\in\{4,5\}$) lying in a
  coset of $V_Z$, then there exists a nonzero $h\in V_Z$ such that $C$
  meets at most $3$ cosets of $\operatorname{span}(h)$. For $|C|=4$,
  take $h = c_1+c_2$ for any distinct $c_1,c_2\in C$. For $|C|=5$,
  there are $\binom{5}{2}=10$ pairs in $C$ and only $7$ nonzero vectors
  in $V_Z$, so some $h\in V_Z\setminus\{0\}$ occurs as the difference
  of two necessarily disjoint pairs, collapsing $C$ into at most
  $5-2=3$ cosets of $\operatorname{span}(h)$.
\end{enumerate}

We now choose a $3$-space $W\subseteq E$ of nonzero weight $4$ such
that $X\cup Y$ occupies at most $7$ of the $8$ cosets of $W$ in $E$:
\begin{itemize}
\item If $|X|,|Y|\le 4$: if both have size $\le 3$, any $W$ leaves at
  least $2$ empty cosets. Otherwise assume $|X|=4$; since the words at
  distance $6$ from a fixed $x_0\in X$ are pairwise at distance $2$,
  $X$ has at least one distance-$4$ pair $x_1,x_2$. Pick $W\ni x_1+x_2$
  by Fact~1; then $X$ uses at most $3$ cosets and $Y$ at most $4$,
  total $\le 7$.
\item If one family has size $\le 4$ and the other $\ge 5$: let $W$ be
  the $3$-space of the larger family's core (Facts~1--2). That family
  uses at most $2$ cosets (core in $1$, optional exceptional word in
  $1$), and the smaller uses at most $4$, total $\le 6$.
\item If $|X|,|Y|\ge 5$: let $V_X,V_Y$ be the $3$-spaces of their cores.
  Pick $h\in V_Y\setminus\{0\}$ via Fact~3 if $Y$ has an exceptional
  word, and arbitrarily otherwise. Inside $V_X$, the orthogonal
  complement $V_X\cap h^\perp$ has dimension at least $2$; pick a
  $2$-dimensional subspace $U_0\subseteq V_X\cap h^\perp$. If
  $h\notin U_0$, put $W := U_0 + \operatorname{span}(h)$ (a $3$-space
  of nonzero weight $4$ since $U_0\perp h$); if $h\in U_0$, put
  $W := V_X$. Since $\dim(V_X\cap W)\ge 2$, the core of $X$ uses at
  most $2$ cosets of $W$, so $X$ uses at most $3$ cosets. Since
  $h\in V_Y\cap W$, if $Y$ has no exceptional word then $Y$ lies in at
  most $4$ cosets of $W$, while if $Y$ has an exceptional word then by
  Fact~3 its core uses at most $3$ cosets of $\operatorname{span}(h)$
  (hence $\le 3$ cosets of $W$), so $Y$ again uses at most $4$ cosets.
  In all cases $X\cup Y$ uses at most $3+4=7 < 8$ cosets of $W$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e-thm:perfect}]
For general $D=2^k-1$ ($m=2^k$), indexing the $D$ coordinates by
$\F_2^k\setminus\{0\}$ defines the binary Hamming perfect code
$P_0\subseteq\{0,1\}^D$ of size $2N/m$. Translating $P_0$ by a uniform
random word $w\in\{0,1\}^D$ yields
$\E[|(P_0\oplus w)\cap \widehat T|] = |\widehat T|/m \le 2N/m^2$ (and $\le N/m^2$ when
all even vertices belong to $F$, since then $\widehat T_1=\emptyset$). Choosing
a translate at or below the mean and applying Lemma~\ref{e-lem:perf-bound}
gives $I(F)\le N + N/m + \lfloor 2N/m^2\rfloor$ (or $\lfloor N/m^2\rfloor$).

When $D=3$, $N=4$ and $m=4$, so $\lfloor 2N/m^2\rfloor = 0$ already
gives $I(F)\le 4+1 = 5$. When $D=7$, $N=64$ and $m=8$: set
$X := \widehat T_0\subseteq E$ and $Y := \{\mathbf{1}+v : v\in \widehat T_1\}\subseteq E$.
By Lemma~\ref{e-lem:perf-bound}, $X$ and $Y$ each have minimum distance
$\ge 4$. By Lemma~\ref{e-lem:f27}, there is a $3$-space $W\subseteq E$ of
nonzero weight $4$ and a coset $W+b\subseteq E$ disjoint from
$X\cup Y$. Set $\mathcal{C} := (W+b)\sqcup(\mathbf{1}+W+b)$. Within
$W+b$ (or $\mathbf{1}+W+b$), distinct words differ by a nonzero element
of $W$ (weight $4$); between the two parts, words differ by an element
of $\mathbf{1}+W$ (weight $7$ or $3$). Hence $\mathcal{C}$ has $16$
words at pairwise distance $\ge 3$, so its $16$ disjoint closed
radius-$1$ balls of size $8$ partition $\{0,1\}^7$, making
$\mathcal{C}$ a binary perfect code with
$\mathcal{C}\cap \widehat T = \emptyset$. Lemma~\ref{e-lem:perf-bound} yields
$I(F)\le 64 + 8 + 0 = 72$.

For sharpness in $D=3,7$, take a binary perfect code
$\mathcal{C} = R_0\sqcup R_1$ split into even and odd words; both $R_0$
and $R_1$ have size $N/m$ and pairwise distance $\ge 4$. For all
vertices absent, Theorem~\ref{e-thm:cuts}(b) with $T_0=R_0, T_1=R_1$
gives $I(P) = N + N/m$ ($5$ for $D=3$, $72$ for $D=7$). For precisely
the odd vertices absent, apply Theorem~\ref{e-thm:cuts}(a) with
$S = V_{\mathrm{odd}}$ (independent, with $N(v)\subseteq S$ for every
even $v\in R_0$) and $T = R_0$ (via Lemma~\ref{e-lem:cuts-geom}(c)),
giving $I(P) = 2N - N + |R_0| = N + N/m$.

Finally, for an $n$-dimensional parallelotope base $B$ ($n\ge 1$) whose
vertex fibers $F_b$ alternate the absent parity along every base edge
(for the one-parity-present improvement, require the opposite parity to
be present in each fiber), construct the perfect-code list
$\mathcal{L}_b$ at each base vertex $b$ (with strictly positive
magnitudes everywhere). Because adjacent base vertices retain opposite
full parities, for every cube label $v\in V$ at least one endpoint of
every base edge retains $v$. Hence the exact compact Hausdorff box lift
and normal-cone singleton transfer from the proof of
Theorem~\ref{e-thm:open-lift} apply without change (allowing duplicate
directions at $\mathcal{C}\cap\widehat T$), multiplying the upper bound by
$2^n$. Taking products $[0,1]^n\times P$ with the all-absent extremal
polytopes $P$ shows sharpness of $5\cdot 2^n$ ($D=3$) and $72\cdot 2^n$
($D=7$): indeed, any direction illuminating a point in $\{b\}\times\bd P$
at a base vertex $b\in\{0,1\}^n$ must have strict inward sign at $b$ in
the first $n$ coordinates. So in any illuminating set of $[0,1]^n\times P$ the
directions that serve points of $\{b\}\times\bd P$, for the $2^n$ vertices $b$, form disjoint
subfamilies. (Redundant directions, for instance with a zero base coordinate, may belong to none of
them.) The projection of each subfamily to $\R^D$ illuminates $\bd P$, forcing
$I([0,1]^n\times P)\ge 2^n I(P)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}